\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{{\mathbb R}}
\newcommand{\C}{{\mathbb C}}
\newcommand{\N}{{\mathbb N}}
\newcommand{\Z}{{\mathbb Z}}
\newcommand{\E}{{\mathbb E}}
\newcommand{\PP}{{\mathbb P}}
\newcommand{\one}{{\mathbf 1}}
\newcommand{\con}{{\mathrm{con}}}

\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\newcommand{\papertitle}{Two Entropy Scales and Phase Coexistence in Ising-Weighted Graph Covers}
\hypersetup{pdftitle={\papertitle},pdfauthor={Yusuke Watanabe}}
\title{{\small Statistical Mechanics on the Space of Graph Covers, I}\\[6pt]Two Entropy Scales and Phase Coexistence\\in Ising-Weighted Graph Covers}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Fix a finite connected simple graph $G$ of cycle rank $r$ with positive
Ising couplings and a common real field. Each labelled $M$-sheeted cover
$H$ is a state weighted by a real power $Z_H^q$ of its Ising partition
function. The trivial cover has probability $(M!)^{-r}$ under the uniform
law. At $q=\lambda\log M$, two entropy terms appear, of orders $M\log M$
and $M$.

Suppose $r\ge2$. We compute both terms at sufficiently low temperature
on every base, and at sufficiently high temperature for uniform couplings
under balance and propagation conditions on the shortest cycles. Write
$p_H=M^{-1}\log Z_H$ for the pressure per sheet, $p_B$ for the Bethe
pressure and $a=\log Z_G-p_B$. Uniformly for $x\in[0,1]$, the log
probability under the uniform law that $(p_H-p_B)/a$ lies within
$(\log M)^{-2}$ of $x$ is $-rxM\log M+M g(x)+o(M)$, where
$g(x)=rx-x\log x+(r-1)(1-x)\log(1-x)$. The nonconcavity of $g$ prevents
any real power $Z_H^q$ from making a normalized pressure in $(x_r,1)$
typical, where $x_r\in(0,1/r)$ solves
$\log x_r=r(x_r-1)$.  At the half-probability centre of the critical window
the normalized pressures $x_r$ and $1$ coexist.  The nearest complex zeros
of $q\mapsto\mathbb{E}_0 Z_H^q$ approach the real axis at distance
asymptotic to $\pi/(Ma(1-x_r))$.

For arbitrary positive couplings and $r\ge2$, the first wiring transition
occurs at $\tau=\min\{\sigma,\inf_i(r-1+1/d_i)/(p_i-p_B)\}$, where $\sigma$
is the corresponding threshold for connected covers and $i$ ranges over
finite connected covers of degree $d_i$ and pressure $p_i$. When
$\tau<\sigma$, finitely many lines with rational costs determine the phase
diagram for $\lambda\ge0$, and two pressures coexist at the first transition. If all
active types there have $m$ sheets, the cycle rank $1+m(r-1)$ of the
selected cover governs coexistence. We also compute the optimal exponent
for selecting a pressure by mixing arbitrary real powers.
\end{abstract}

\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{Covers as states}

Let $G=(V,E)$ be a finite connected simple graph with $n=\abs V$ vertices and
cycle rank $r=\abs E-n+1$.  A labelled $M$-sheeted cover $H$ of $G$ is given by
one permutation $\pi_e\in S_M$ for each edge in a fixed orientation, with
the inverse for the reverse direction. The reference law $\PP_0$
takes these permutations independent and uniform, and disconnected covers are
allowed.  Pulling back positive couplings $J=(J_e)_{e\in E}$ and a common real
field $h$, every cover carries its true Ising partition function
\[
 Z_H=Z_H(J,h)=\sum_{\sigma\in\{\pm1\}^{V(H)}}
 \exp\Big(\sum_{uv\in E(H)}J_{uv}\sigma_u\sigma_v+h\sum_{u\in V(H)}\sigma_u\Big).
\]
We regard one labelled cover as one \emph{state}, sum out the spins first, and
then select covers through the weight $Z_H^q$:
\begin{equation}\label{eq:intro-tilt}
 \PP_q(H)=\frac{\PP_0(H)\,Z_H^q}{\E_0Z_H^q},\qquad q\in\R .
\end{equation}
The case $q=1$ is the ordinary cover average, whose $M$-th root has the
Bethe partition function as its upper limit \cite[Def.~32 and
Thm.~33]{vontobel2012countingv2}.  At $q=1$ a family of wirings with probability
$e^{-\Theta(M\log M)}$ remains negligible, since $\log Z_H=O(M)$ uniformly.
For instance, after the sheet names
have been aligned along a spanning tree there remain $r$ independent uniform
permutations, and the trivial cover (all $r$ permutations equal to the
identity, $H=G\sqcup\dots\sqcup G$) has probability $(M!)^{-r}$ and the
largest possible pressure.  The two effects balance when
\[
 q=\lambda\log M,
\]
and this is the scale of the paper.  Throughout we write
\[
 p_H=M^{-1}\log Z_H,\qquad p_G=\log Z_G,\qquad p_B=\log Z_B^*(G;J,h),\qquad
 U_H=\log Z_H-Mp_B\ \ (\ge0),
\]
where $Z_B^*$ is the Bethe partition function at the global minimum of the
Bethe free energy.

\paragraph{The single cycle.}
For a cycle of length $g$ in zero field with $t=\tanh J\in(0,1)$, a cover is
described by one permutation, and a $j$-cycle of that permutation produces an
Ising ring of length $gj$.  With $C_j$ the number of $j$-cycles,
\begin{equation}\label{eq:intro-cycle}
 W_H:=\frac{Z_H}{(2^g\cosh^gJ)^M}=\prod_{j\ge1}(1+t^{gj})^{C_j}.
\end{equation}
A uniform permutation has bounded expected counts at each fixed length,
so $\log W_H=o(M)$ in probability. The identity (probability $1/M!$)
gives $W_H=(1+t^g)^M$. For a cycle type $(C_j)$ the probability is
$\prod_j(j^{C_j}C_j!)^{-1}$. Summing these weights gives
\begin{equation}\label{eq:intro-cycle-limit}
 \lim_{M\to\infty}\frac{\log\E_0W_H^{\lambda\log M}}{M\log M}
 =\big(\lambda\log(1+t^g)-1\big)_+ .
\end{equation}
The kink at $\lambda=1/\log(1+t^g)$ separates long cycles from fixed points.
Conditioning on connectivity removes the kink: a connected cover of a cycle is
a single long ring.  The second-order term at the kink is also explicit for
the cycle (Section~\ref{sec:prelim-cycle}). Writing $a=\log(1+t^g)$,
the log probability under $\PP_0$ of a normalized pressure within
$(\log M)^{-2}$ of $x\in[0,1]$ is
$-xM\log M+M(x-x\log x)+o(M)$.
The second term is concave, and every intermediate pressure on the
cycle is typical under some tilt. For $r\ge2$ the next theorem gives a
regime where this fails.

\subsection{The first answer: low temperature on any base}

\begin{maintheorem}[Binomial count and coexistence]\label{thm:A}
Let $G$ be a finite connected simple graph with $r\ge2$, let $h\in\R$ be a
fixed common field, and let the couplings be positive.  Assume one of:
\begin{enumerate}[label=\textup{(\roman*)}]
\item (low temperature) $J_e\ge J_0$ for every edge, where $J_0=J_0(G,h)$;
the ratios of the couplings are arbitrary;
\item (high temperature) $G$ satisfies the balance and propagation conditions
of Definition~\ref{def:balance} and $J_e\equiv J\in(0,J_1(G,h)]$;
\item the residual estimate \textup{(R)} of Definition~\ref{def:residual}.
\end{enumerate}
Then (i) or (ii) implies (iii), and under (iii), with $a=p_G-p_B>0$,
$X_M=(p_H-p_B)/a\in[0,1]$, $w_M=(\log M)^{-2}$ and
\[
 g(x)=rx-x\log x+(r-1)(1-x)\log(1-x)\qquad(0\log0=0),
\]
the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Binomial count.} Uniformly in $x\in[0,1]$,
\[
 \log\PP_0\{\abs{X_M-x}\le w_M\}=-rxM\log M+Mg(x)+o(M).
\]
\item \emph{Two speeds.} Under $\PP_0$, $X_M$ satisfies a large deviation
principle with speed $M\log M$ and rate $rx$ on $[0,1]$.  If
$q_M=(r/a)\log M+y_M$ with $y_M\to y\in\R$, then under $\PP_{q_M}$ both $X_M$
and the fraction of sheets lying in one-sheet components satisfy large
deviation principles with speed $M$ and rate
$\max_{[0,1]}g_y-g_y(x)$, where $g_y(x)=g(x)+ayx$.
\item \emph{An unreachable interval.}  Let $x_r\in(0,1/r)$ be the root of
$\log x=r(x-1)$.  For every compact $K\subset(x_r,1)$ there is $c_K>0$ such that
$\sup_{q\in\R}\PP_q(X_M\in K)\le e^{-c_KM}$ for large $M$.
\item \emph{Coexistence.}  Fix $\theta\in(x_r,1)$.  For large $M$ there is a
unique $q_M^\circ$ with $\PP_{q_M^\circ}(X_M>\theta)=\tfrac12$; it satisfies
$q_M^\circ=(r/a)\log M+y_c+o(1)$ with
$ay_c=\log\{x_r(1-x_r)^{r-1}\}$.  Under $\PP_{q_M^\circ}$ the law of $X_M$
converges to $\tfrac12(\delta_{x_r}+\delta_1)$, and for every fixed $s\in\R$
the law of $X_M$ under $\PP_{q_M^\circ+s/M}$ converges to the two-point law
on $\{x_r,1\}$ with odds $1:e^{sa(1-x_r)}$.  Changing $\theta$ moves
$q_M^\circ$ by $o(1/M)$.
\item \emph{Zeros in the replica number.}  Let
$\mathfrak d_M=\inf\{\abs{\im q}:\E_0Z_H^q=0\}$.  Then
$M\mathfrak d_M\to\pi/(a(1-x_r))$.  In the coordinate $M(q-q_M^\circ)$ the
zeros converge locally, with multiplicity, to $(2k+1)\pi i/(a(1-x_r))$,
$k\in\Z$, and for each $A<\infty$ every zero with $M\abs{\im q}\le A$ satisfies
$M\abs{\re q-q_M^\circ}\le C_A$.
\end{enumerate}
\end{maintheorem}

Part (a) identifies the leading cost of a pressure window. It equals
the cost of fixing a fraction $x$ of the sheets to leading order and
is cancelled by the tilt $q=(r/a)\log M$.  What
remains at speed $M$ is the binomial term $g$, which counts where the one-sheet
components are placed and how the remaining sheets are wired without creating
new ones.  Because $g''(x)=(rx-1)/(x(1-x))$ changes sign, the concave majorant
of $g$ is a straight line on $[x_r,1]$, and (c) follows: every pressure in
$[p_B,p_G]$ is approached by a sequence of wirings, yet normalized pressures in $(x_r,1)$ are not
typical for any real power, even if $q$ is chosen afresh for every $M$.  Part
(d) is phrased through a threshold on purpose: the constant term $y_c$
locates the centre only up to $o(1)$, which is not enough to see equal weights
in a window of width $1/M$; the centre is the half-probability point of a
threshold event, and the odds $1:e^{sa(1-x_r)}$ are produced by re-tilting
from it.  Part (e) reads the same coexistence off the complex zeros of the
replica partition function $q\mapsto\E_0Z_H^q$, which are not to be confused
with the Lee--Yang zeros of an individual $Z_H$ in the field.

The high-pressure phase need not consist of one-sheet components only: in zero
field and for $r=2$ there are low-temperature examples in which, at the
coexistence centre, the probability that all components are one-sheet tends
to zero (Proposition~\ref{prop:saturation}).

\subsection{General positive couplings}

Without (R) we keep all couplings positive and the field fixed and compare the
tilted moments of all covers with those of connected covers,
\[
 F_M(q)=\log\E_0e^{qU_H},\qquad A_M(q)=\E_0[\one_\con e^{qU_H}],
\]
\[
 L(t)=\limsup_{M}\frac{F_M(t\log M)}{M\log M},\qquad
 L_\con(t)=\limsup_M\frac{\log A_M(t\log M)}{M\log M},
\]
\[
 \tau=\sup\{t\ge0:L(t)=0\},\qquad\sigma=\sup\{t\ge0:L_\con(t)=0\}.
\]
These are the right ends of the \emph{tree phase}, where the pressure stays at
the Bethe value; no limit is assumed to exist.  For a connected finite cover
type $i$ (up to isomorphism over $G$) let $d_i$ be its number of sheets, $a_i$
the number of its covering automorphisms, $p_i$ its pressure per sheet,
$\Delta_i=p_i-p_B>0$ and $b_i=r-1+1/d_i$.  The cost $b_i$ is the price per
sheet, on the scale $M\log M$, of filling a cover with copies of type $i$.

\begin{maintheorem}[The first wiring transition]\label{thm:B}
Let $G$ be finite, connected and simple with $r\ge2$, with arbitrary finite
positive couplings and a fixed common real field.  Then $0<\tau\le\sigma<\infty$,
\[
 \tau=\min\Big\{\sigma,\ \inf_i\frac{b_i}{\Delta_i}\Big\},
\]
and for $0\le t<\sigma$ the limit of $F_M(t\log M)/(M\log M)$ exists and equals
\[
 L(t)=\max\Big\{0,\ \sup_i(t\Delta_i-b_i)\Big\};
\]
for every $t_0<\sigma$ there are $d_*$ and $\kappa>0$ with
$t\Delta_i-b_i\le-\kappa$ for all $t\in[0,t_0]$ and all types with $d_i>d_*$.
If $\tau<\sigma$, then for all $\lambda\ge0$ the limit
$\Phi(\lambda)=\lim(M\log M)^{-1}\log\E_0Z_H^{\lambda\log M}$ exists and is the
maximum of finitely many lines with rational costs; if $d_0$ is the number of
sheets of a type with $\tau\Delta_i=b_i$ and the largest $\Delta_i$ among
these, $\Phi$ has at most $d_0-1$ kinks after $\tau$, every kink
of $\Phi$ carries a second-order term in the sense of
Conjecture~\ref{conj:III}, and the second-order terms at all kinks after the
first are strictly concave.
\end{maintheorem}

The formula holds at every temperature. It involves the unknown $\sigma$ and
all finite types, leaving the question of how to decide $\tau<\sigma$ from
the base alone (Section~\ref{sec:open}). The
strict inequality cannot be weakened to the boundary case in the key estimate:
in the hierarchical models of Appendix~\ref{app:cons} one has $\tau=\sigma$ and
the connected moment has a nonzero second-order term at $\tau$.

\begin{maintheorem}[Coexistence and the rank of the selected cover]\label{thm:C}
Assume the setting of Theorem~\ref{thm:B} and $\tau<\sigma$.  Call a connected
type active if $\tau\Delta_i=b_i$; the active types form a nonempty finite set.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At the first transition two pressures $p_{\rm lo}<p_{\rm hi}$ coexist:
for any threshold strictly between them there is, for large $M$, a unique real
$q_M^\circ=\tau\log M+v_*+o(1)$ at which the threshold event has probability
$\tfrac12$, the pressure converges in law to
$\tfrac12(\delta_{p_{\rm lo}}+\delta_{p_{\rm hi}})$, and at $q_M^\circ+s/M$
the odds are $1:e^{sj}$ with $j=p_{\rm hi}-p_{\rm lo}$.  Here $v_*$ is the unique
real number at which the speed-$M$ variational problem at the first transition
(Proposition~\ref{prop:first-kink}) has two maximizers (Lemma~\ref{lem:Fv}).
No pressure strictly between $p_{\rm lo}$ and $p_{\rm hi}$ is typical for any
real $q$: compact subsets of $(p_{\rm lo},p_{\rm hi})$ have probability
$e^{-\Omega(M)}$ uniformly in $q\in\R$.
\item If all active types have $m$ sheets, then with $D=1+m(r-1)$,
$\Delta=b/\tau$ where $b=r-1+1/m$, and $W=\sum_{i\ \rm active}m/a_i$,
\[
 p_{\rm lo}=p_B+\Delta x_D,\qquad p_{\rm hi}=p_B+\Delta,\qquad
 v_*=\frac{1}{m\Delta}\log\frac{x_D(1-x_D)^{D-1}}{W},
\]
where $x_D\in(0,1/D)$ solves $\log x=D(x-1)$.  The number $D$ is the cycle rank
of each active cover itself.
\item In general, let $z_i$ be the fraction of sheets of active type $i$ in
the high-pressure phase.  Then $L=\tau j$ is the unique positive root of
\[
 L=\sum_iz_i\,b_i\,(1-e^{-d_iL}),
\]
the low-pressure phase has fractions $z_ie^{-d_iL}$, and
$r-1<\tau j\le r(1-x_r)$ with equality on the right if and only if the base
graph itself is the only active type.
\item $M\mathfrak d_M\to\pi/j$, and all zeros of $\E_0Z_H^q$ at height
$O(1/M)$ lie within $O(1/M)$ of $q_M^\circ$.
\end{enumerate}
\end{maintheorem}

Under (R) the base graph $G$ is the only active type and $\tau=r/a<\sigma$
(Remark~\ref{rem:A-from-C}); then $m=1$, $D=r$, $\Delta=a$, $W=1$, $v_*=y_c$
and $\tau j=r(1-x_r)$, so that Theorem~\ref{thm:C} reproduces
Theorem~\ref{thm:A}(d),(e).  The proof of Theorem~\ref{thm:A} does not use
Theorems~\ref{thm:B} and~\ref{thm:C}, and gives the sharper uniform count (a).

\subsection{Selecting a pressure by mixing powers}

Part (c) of Theorem~\ref{thm:A} leaves the question of how expensive it is to
make an unreachable pressure typical when one may mix arbitrary real powers.
With $\widehat g$ the least concave majorant of $g$, the answer is
$\widehat g-g$ per sheet (Theorem~\ref{thm:D} in Section~\ref{sec:selection}),
in terms of both the success probability and the relative entropy, and it is
positive exactly on $(x_r,1)$.

\subsection{How to read the paper}

Section~\ref{sec:prelim} fixes conventions, recalls the Bethe bounds, counts
orbits, and proves two elementary lemmas: a two-logarithm coexistence lemma
and a two-sided bound relating the nearest complex zero of $\E_0Z_H^q$ to the
variance of $p_H$.  Section~\ref{sec:residual} proves the residual estimate
(R) at low temperature, using the high-girth estimate of
Appendix~\ref{app:loc}, and, under the balance and propagation conditions, at
high temperature by a self-contained polymer expansion around the belief
propagation fixed point; this is the only place where the temperature enters.
Section~\ref{sec:A} proves Theorem~\ref{thm:A} from (R) alone.
Section~\ref{sec:B} proves Theorem~\ref{thm:B}; its main input, a subcritical
estimate for connected covers, relies on localization lemmas proved in
Appendix~\ref{app:loc}.  Section~\ref{sec:C} proves Theorem~\ref{thm:C} and
checks the case $m=1$ against Theorem~\ref{thm:A}.  Section~\ref{sec:selection}
treats the selection cost (including the cubic onset of the cost in a
vanishing-field limit, Proposition~\ref{prop:cubic}), Section~\ref{sec:open} states open problems,
and Appendix~\ref{app:cons} contains constructions with hierarchically weak
couplings and vanishing fields which show which features are not determined by
the leading term.

\pagebreak[3]
\begin{samepage}
\paragraph{Scope of the Lean formalization.}
Selected results are formalized in Lean 4.37.0 with Mathlib v4.37.0.
The tag \texttt{v1.0.0} identifies the code for Part~I of the series.
\begin{center}
\url{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.0.0}
\end{center}
For $r\ge2$ the formalization derives Theorem~\ref{thm:A}(a)--(e) from
(R), $a>0$ and the bounds $p_B\le p_H\le p_G$ for all covers.
It proves these inputs at zero field for sufficiently small uniform
positive coupling under balance and propagation. At zero field it also
proves the threshold formula and the leading phase diagram of
Theorem~\ref{thm:B} for sufficiently small positive edge-dependent
couplings, without balance or propagation. The general temperature and
field regimes and the second-order terms at the kinks in
Theorem~\ref{thm:B} remain outside this verification.
For Theorem~\ref{thm:C}, the code proves that the pressure-gap equation
has a unique positive root given the active types and their weights.
For Theorem~\ref{thm:D}, it verifies the finite-sample comparison of
mixtures with a single power under separation and mass hypotheses.
The repository README lists the declarations and their hypotheses.
\par
\end{samepage}

\subsection{Relation to previous work}\label{sec:intro-prior}

\paragraph{Logarithmic tilts and two speeds.}  The closest precedent is the
work of Chakraborty, van der Hofstad and den Hollander
\cite[Thm.~3.1]{chakraborty2025tame} on sparse Erd\H{o}s--R\'enyi graphs
$G(n,\lambda/n)$ tilted by $\exp(\beta\log n\,V_T)$, where $V_T$ is the number
of vertices in triangles.  There the tilt coefficient $\beta=1/3+\theta/\log n$
sits in a critical window, the next order is given by a variational formula,
and $V_T/n$ concentrates at a unique interior maximizer.  Our setting differs in
four respects: (1) the state space consists of covers of a fixed base graph,
so the combinatorics is that of tuples of permutations rather than of a sparse
random graph; (2) the tilt is a power of the true Ising partition function
$Z_H$, not of a subgraph count, so the leading costs are pressures of finite
covers and their Bethe values; (3) the connectivity constraint, which is
negligible in probability under $\PP_0$, changes the transition through the
threshold $\sigma$; (4) at the half-probability centre two different pressures
coexist, whereas in \cite[Thm.~3.1]{chakraborty2025tame} the maximizer is
unique.  Related triangle-weighted models of sparse graphs are studied in
\cite{chakrabortyEtAl2026sparse}.

\paragraph{Weighting graphs by partition functions.}  Choosing a graph with
weight proportional to a power of the partition function of a fast spin system
appears in adaptive-network models \cite[Eqs.~(3)--(4)]{wemmenhoveSkantzos2004adaptive},
\cite[Eqs.~(3)--(5)]{hatchettEtAl2005rewiring}.  The annealed Ising model on
random graphs corresponds to $q=1$; Can, Giardin\`a, Giberti and van der
Hofstad \cite{canGiardinaGibertiHofstad2021annealed} show that the critical
temperature then depends on which graph ensemble is annealed.  For covers of a
fixed graph, the $q=1$ average is Vontobel's characterization of the Bethe
partition function \cite[Thm.~33]{vontobel2012countingv2}, and Ruozzi's
inequalities \cite[Thm.~4.1, Cor.~4.3]{ruozzi2012bethe} give
$Z_B^*(G)^M\le Z_H\le Z_G^M$.  The $M$-layer construction of Altieri et al.\
\cite[Secs.~III--IV]{altieriEtAl2017mlayer} develops a $1/M$ expansion
around the Bethe approximation and discusses both quenched and annealed
averaging over rewirings, as well as the disorder due to rewiring.

\paragraph{Random lifts.}  For connected simple bases of minimum degree
$\delta\ge3$, Amit and Linial \cite[Theorem~1]{amitLinial2002coverings}
prove that a uniform labelled lift is $\delta$-connected with probability
tending to one.  Silas \cite{silas2016lifts} computes the
probability that a random lift of a graph with first Betti number $l$ is
connected, equivalently that $l$ random permutations generate a transitive
group.  We need only the elementary bound
$\PP_0(H\ \text{disconnected})\le\sum_{1\le k\le M/2}\binom Mk^{1-r}$.
Our $\sigma$ records the departure of the connected moment from the
Bethe line.  For $\tau<t<\sigma$ the connected moment is exponentially
smaller than the unrestricted one on the $M\log M$ scale.  Thus connectivity
has vanishing probability under the tilt $Z_H^{t\log M}$ in this interval.  Word maps on random lifts and
fixed points of words \cite{linialPuder2009words,puderparzanchevski2015measure}
enter through a bound on relations of the tilted permutations
(Proposition~\ref{prop:words}).

\paragraph{Ensemble nonequivalence.}  That nonconcave entropies produce
macrostates which no canonical parameter selects is classical; see Touchette
\cite[Thms.~7 and~10]{touchette2015equivalence}, and for networks
\cite{squartini2015breaking}.  Dense exponential random graphs exhibit jumps of
the edge density \cite[Thm.~5.1]{chatterjeeDiaconis2013estimating},
\cite[Thm.~2.1]{radinYin2013transitions}.  What is new here is the computation
of the nonconcave second-order term for covers, uniformly on shrinking windows,
and its identification with the cycle rank of the competing cover.

\paragraph{Zeros in the replica number.}  Zeros of moments $\E Z^q$ as
functions of a complex replica number were studied by Ogure and Kabashima
\cite{ogure2009replicaZeros} and Obuchi, Kabashima and Nishimori
\cite{obuchi2008complex}; two-phase mechanisms for zeros at first-order
transitions are analysed by Biskup et al.\ \cite[Thm.~2.3]{biskupEtAl2004zeros}
and discussed by Chomaz and Gulminelli \cite{chomaz2002bimodal}; for dynamical
transitions and Lee--Yang zeros of generating functions of time-integrated
observables see Flindt and Garrahan \cite{flindtGarrahan2013trajectory}.  The
mechanism producing odd multiples of $\pi i$ from two exponentials is standard;
our contribution is to derive the two phases, their weights and the centre from
the wiring count, and to exclude zeros approaching from all other real parts.

\section{Preliminaries}\label{sec:prelim}

\subsection{Covers, tree alignment and orbit counting}

Throughout, $G=(V,E)$ is a finite connected simple graph, $n=\abs V$,
$r=\abs E-n+1$, $\Delta_G$ its maximum degree.  Fix a spanning tree $T$ and a
reference orientation of each edge.  A labelled $M$-sheeted cover $H$ is given
by permutations $(\pi_e)_{e\in E}$ of $[M]=\{1,\dots,M\}$; the reference law
$\PP_0$ makes them independent and uniform. We write $\PP_0^{(m)}$ and
$\E_0^{(m)}$ when the number $m$ of sheets needs to be explicit.  Renaming the sheets over
each vertex along $T$ (starting from a root) makes all tree permutations the
identity; the remaining $r$ permutations $\pi_1,\dots,\pi_r$ (one per non-tree
edge) are then again independent and uniform, because each was multiplied on
both sides by permutations determined by the tree edges.  We call a copy of $T$
in $H$ a \emph{sheet}.  Connected components of $H$ correspond to orbits of the
group $\langle\pi_1,\dots,\pi_r\rangle$, and $H$ is connected iff this group is
transitive.

A \emph{type} is an isomorphism class of connected finite covers of $G$, where
isomorphisms commute with the projections.  For a type $i$ we write $d_i$ for
its number of sheets, $a_i=\abs{\Aut(H_i)}$ for its number of covering
automorphisms, $p_i=d_i^{-1}\log Z_{H_i}$, $\Delta_i=p_i-p_B$ and
$b_i=r-1+1/d_i$.  Covering automorphisms of a connected cover act freely on a
fibre, so
\begin{equation}\label{eq:aut-bound}
 1\le a_i\le d_i .
\end{equation}
The one-sheet type $i$ is $G$ itself, with $d_i=a_i=1$ and $p_i=p_G$.

\begin{lemma}[Orbit counting]\label{lem:orbit}
For nonnegative integers $(m_i)$ with $\sum_id_im_i=M$, the number of
tree-aligned $r$-tuples in $S_M^r$ whose cover has exactly $m_i$ components of
type $i$ is $M!/\prod_i a_i^{m_i}m_i!$.  In particular a connected type $i$
with $d_i=d$ has probability $(d!)^{1-r}/a_i$ under $\PP_0^{(d)}$, and
\begin{equation}\label{eq:cluster}
 \E_0\big[e^{qU_H}\big]
 =(M!)^{1-r}\sum_{\sum_id_im_i=M}\ \prod_i\frac{(e^{qd_i\Delta_i}/a_i)^{m_i}}{m_i!}.
\end{equation}
\end{lemma}

\begin{proof}
$S_M$ acts on tuples by simultaneous conjugation, which is relabelling of the
sheets, and the orbit of a tuple is its isomorphism class over $G$ with the tree
alignment kept.  The stabilizer of a tuple is the automorphism group of the
corresponding cover, of order $\prod_ia_i^{m_i}m_i!$ (automorphisms of each
component and permutations of isomorphic components).  Divide by $(M!)^r$ and
use that $U_H$ is additive over components.
\end{proof}

\begin{lemma}[Disconnected covers are rare]\label{lem:connprob}
If $r\ge2$ then
\[
 \PP_0(H\ \text{disconnected})\le\sum_{1\le k\le M/2}\binom Mk^{1-r}=O(1/M).
\]
\end{lemma}

\begin{proof}
If $H$ is disconnected, some set $S\subset[M]$ with $1\le\abs S\le M/2$ is
invariant under all $\pi_j$.  A fixed $S$ of size $k$ is invariant under one
uniform permutation with probability $\binom Mk^{-1}$.
\end{proof}

\subsection{Bethe value and the two bounds}

For the Ising model we use the Bethe partition function
$Z_B^*(G;J,h)=\exp(-\min\mathcal F_B)$, where $\mathcal F_B$ is the Bethe free
energy, and $p_B=\log Z_B^*$. More explicitly, $p_B$ is the maximum
over vertex and edge probability tables with matching marginals of
\[
 \sum_{vw\in E}J_{vw}\E_{b_{vw}}\sigma_v\sigma_w
 +h\sum_v\E_{b_v}\sigma_v+\sum_{vw\in E}\mathcal H(b_{vw})
 -\sum_v(\deg v-1)\mathcal H(b_v)
\]
with $\mathcal H$ the Shannon entropy in natural units.  The following facts are known.

\begin{lemma}[Ruozzi's bounds]\label{lem:ruozzi}
For positive couplings and a common real field, every finite cover $H$ of $G$
with $M$ sheets satisfies $(Z_B^*)^M\le Z_H\le Z_G^M$.  Thus $0\le U_H\le aM$
with $a=p_G-p_B$.
\end{lemma}

\begin{proof}
The upper bound is \cite[Thm.~4.1]{ruozzi2012bethe}; the lower bound
$Z_H\ge Z_B(H)\ge Z_B(G)^M$ is used in the proof of
\cite[Cor.~4.3]{ruozzi2012bethe}, the second step because the pullback of a
Bethe-optimal point of $G$ is a feasible point for $H$ with $M$ times the Bethe
free energy.  The model is log-supermodular for positive couplings and any real
field.
\end{proof}

\begin{lemma}[Short cycles raise the pressure]\label{lem:shortcycle}
There is $d_0\in(0,1)$ depending only on $G,J,h$ such that for every cover $H$
and every family $\mathcal C$ of vertex-disjoint simple cycles of $H$,
\[
 2U_H\ge\sum_{C\in\mathcal C}d_0^{\abs C}.
\]
\end{lemma}

The proof (a comparison of $Z_H^2$ with the partition function of a double
cover of $H$) is given in Appendix~\ref{app:loc}, Lemma~\ref{lem:app-shortcycle}.
Applied to $H=G$ with one cycle it gives $a=p_G-p_B>0$ whenever $r\ge1$.

A sequence of covers $X_k$ of a finite graph $X$ is \emph{locally tree-like} if
for each fixed $R$ the fraction of vertices of $X_k$ whose induced ball of
radius $R$ is not a tree tends to zero.  For a finite simple graph $X$ with
positive couplings and a common field we write $B_X=\log Z_B^*(X)$, summed over
the components, so that $B_G=p_B$; the cavity fixed point $x^{*,X}(u)$ and the
magnetizations $m^{*,X}_x(u)$ are defined in Lemma~\ref{lem:app-cavity}.

\begin{lemma}[Locally tree-like covers]\label{lem:treelike}
Let $X$ be a finite simple graph with positive couplings and a common real
field $h$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $h\ge0$,
$B_X(h)=\sum_{e}J_e+\abs{V(X)}h+\int_h^\infty\big(\abs{V(X)}-\sum_{x}m^{*,X}_x(u)\big)\,du$.
\item If $(X_k)$ is a locally tree-like sequence of covers of $X$ with $N_k$
sheets, then $N_k^{-1}\log Z_{X_k}\to B_X$.  Uniform random $N$-sheeted covers
of $X$ have, for each fixed $R$, an expected fraction $O_{X,R}(1/N)$ of
vertices with a non-tree $R$-ball; in particular locally tree-like sequences
exist.
\item If $X$ is an $M$-sheeted cover of $G$, then $B_X=Mp_B$.  Under $\PP_0$,
$p_H\to p_B$ in probability.
\end{enumerate}
\end{lemma}

\begin{proof}
The partition functions are even in $h$, so let $h\ge0$, and denote by $\Phi_X(h)$ the
right side of (a); the integrand lies in $[0,\abs{V(X)}\min(1,2e^{-2u})]$
because $m^{*,X}_x(u)\ge\tanh u$.  For every finite graph $X'$ and $h\ge0$,
\begin{equation}\label{eq:P-integral}
 \log Z_{X'}(h)=\sum_eJ_e+\abs{V(X')}h+\int_h^\infty\Big(\abs{V(X')}-\sum_{x}\langle\sigma_x\rangle_{X',u}\Big)du,
\end{equation}
since the derivative of $\log Z_{X'}(u)-\sum_e J_e-\abs{V(X')}u$ is
$-(\abs{V(X')}-\sum_x\langle\sigma_x\rangle_u)$ and
$\log Z_{X'}(u)-\sum_eJ_e-\abs{V(X')}u=\log\sum_\sigma\exp\{\sum_eJ_e(\sigma_x\sigma_y-1)+u\sum_x(\sigma_x-1)\}\to0$
as $u\to\infty$.

\emph{Step 1: locally tree-like sequences.}  Let $(X_k)$ be locally tree-like
and $u>0$.  If the $R$-ball of a vertex $\tilde x$ of $X_k$ over $x$ is a tree,
the covering map identifies it with the $R$-ball of the universal cover of $X$,
so by Lemma~\ref{lem:app-cavity}(b) (which uses only the GKS inequalities),
$\langle\sigma_{\tilde x}\rangle_{X_k,u}$ lies between the free- and
plus-boundary values $\mu_x((T^X_u)^R0;u)$ and $\mu_x((T^X_u)^{R-1}J;u)$, both of
which tend to $m^{*,X}_x(u)$ as $R\to\infty$ by Lemma~\ref{lem:app-cavity}(a).
The fraction of other vertices tends to zero, so
$N_k^{-1}\sum_{\tilde x}\langle\sigma_{\tilde x}\rangle_{X_k,u}\to\sum_xm^{*,X}_x(u)$
for every $u>0$.  By Lemma~\ref{lem:app-cavity}(c) the integrands in
\eqref{eq:P-integral} for $X'=X_k$, divided by $N_k$, are bounded by
$\abs{V(X)}\min(1,2e^{2\Delta J_{\max}}e^{-2u})$, and dominated convergence gives
$N_k^{-1}\log Z_{X_k}(h)\to\Phi_X(h)$ for $h>0$; for $h=0$ use that both sides
are $\abs{V(X)}$-Lipschitz in $h$.  By the same argument by contradiction, for
every $\epsilon>0$ there are $R$ and $\delta>0$ such that every cover $X'$ of $X$
with $N$ sheets in which at most a fraction $\delta$ of the vertices have a
non-tree $R$-ball satisfies $\abs{N^{-1}\log Z_{X'}-\Phi_X}\le\epsilon$.

\emph{Step 2: random covers.}  Under the uniform law on $N$-sheeted covers of
$X$, the $R$-ball of a fixed vertex is not a tree only if, when the at most
$\abs{V(X)}\Delta^{R+1}$ permutation values that determine it are exposed one by
one, some value hits an already exposed vertex; this has probability
$O_{X,R}(1/N)$.  By Markov's inequality, for fixed $R$ and $\delta$ the
fraction of vertices with non-tree $R$-balls is at most $\delta$ with
probability tending to one.  A diagonal choice of $R=R_N\to\infty$ gives a
locally tree-like sequence.

\emph{Step 3: $\Phi_X=B_X$.}  By Lemma~\ref{lem:ruozzi} (whose lower bound holds
for covers of any finite graph), $\log Z_{X'}\ge NB_X$ for every $N$-sheeted
cover $X'$ of $X$, so Step~1 gives $\Phi_X\ge B_X$.  Conversely, by Vontobel's
theorem \cite[Def.~32, Thm.~33]{vontobel2012countingv2},
$\limsup_NN^{-1}\log\E Z_{X'}=B_X$ for uniform random $N$-sheeted covers $X'$ of
$X$.  (Write the Ising model on $X$ as a normal factor graph with one equality constraint incorporating the
field per non-isolated vertex and one interaction node per edge
(isolated vertices contribute $2\cosh h$ separately). Then an $N$-cover of this factor graph in the
sense of \cite{vontobel2012countingv2} is given by independent uniform
permutations of its edges, and composing the two permutations along each edge
of $X$ gives independent uniform permutations, i.e.\ a uniform random cover of
$X$ with the same partition function.  Its Bethe partition function is
$Z^*_B(X)$.)  By Step~2 and the uniform form of Step~1, with probability
tending to one $\log Z_{X'}\ge N(\Phi_X-\epsilon)$, hence $B_X\ge\Phi_X-\epsilon$.
This proves (a) and (b).

(c) A locally tree-like sequence of covers of $X$ is a locally tree-like
sequence of covers of $G$ with $NM$ sheets; applying (b) to $X$ and to $G$ gives
$B_X=Mp_B$.  The convergence in probability follows from Step~2 and the
uniform form of Step~1 for $X=G$.
\end{proof}

For a cover $H$ and an integer $R$ let $k_R(H)$ be the least number of edges of
$H$ meeting all simple cycles of length at most $R$.

\begin{lemma}[Replicating and rewiring]\label{lem:rewire}
For every $\epsilon>0$ there is $R_0$ such that for $R\ge R_0$, every cover
$H$ of $G$ satisfies
$\log Z_H\le M(p_B+\epsilon)+2J_{\max}k_R(H)$, $J_{\max}=\max_eJ_e$.
\end{lemma}

\begin{proof}
Let $F$ be a minimum cut set, $\abs F=k_R$.  Take $L$ copies of $H$ and rewire
the $L$ copies of each edge of $F$ by independent uniform permutations of the
copies.  A closed non-backtracking walk of length at most $R$ in the new graph
projects to a closed walk in $H$ which uses $F$, and the word it reads in the
rewired edges is reduced and nonempty (two consecutive inverse letters would
enclose a closed non-backtracking walk of length $\le R$ in $H-F$); a fixed
reduced word returns to its start with probability $O_R(1/L)$.
Indeed, up to the first collision of copy labels every step uses a
fresh permutation entry or inverse entry by reduction. At most $R$
labels are forbidden among at least $L-R$ choices at each step.  Hence for
large $L$ some rewiring $H^{(L)}$ has at most a fraction $1/R$ of vertices on
cycles of length $\le R$.  Removing and re-adding an edge changes $\log Z$ by at
most $2J_e$, so $L\log Z_H\le\log Z_{H^{(L)}}+2J_{\max}Lk_R$.  If the claim
failed for arbitrarily large $R$, these rewirings would form a locally
tree-like sequence violating Lemma~\ref{lem:treelike}.
\end{proof}

\subsection{Counting edges that cut short cycles}

\begin{lemma}[Hidden inputs]\label{lem:cutcount}
Let $E_m(s)=s(1+R+\log_+(m/s))$ for $s>0$ and $E_m(0)=0$.  There is $C_G$ such
that for all $m\ge2$, all integers $R\ge3$ and all $k\ge0$,
\[
 \log\PP_0^{(m)}\{k_R(H)=k\}\le-k\log m+C_G\big(E_m(k)+\log m\big).
\]
More generally, if $f$ prescribed inputs of the $r$ non-tree permutations are
required to be fixed points and $l$ further inputs are \emph{hidden} in the
sense below, the probability is at most $\exp(-(f+l)\log m+C_G(E_m(f+l)+\log
m))$ after summing over the choice of inputs.
\end{lemma}

\begin{proof}
Choose $f+l$ inputs among the $rm$ inputs of $\pi_1,\dots,\pi_r$ and label each
``fixed'' or ``hidden'' (at most $\binom{rm}{f+l}2^{f+l}$ choices).  Let $f_j,l_j$
be the numbers for $\pi_j$.  First require the fixed inputs to be fixed
(probability $(m-f_j)!/m!$ for $\pi_j$); conditionally the rest of $\pi_j$ is a
uniform bijection between the remaining inputs and outputs.  Expose all
non-hidden pairs.  Conditionally on what was exposed, the hidden inputs of
$\pi_j$ are matched to the unexposed outputs by a uniform bijection of
$l_j$ elements.  The event to be bounded requires each hidden input to be
matched to an output within distance $R-1$ of it in the graph formed by the
tree edges and the exposed pairs; there are at most $C^R$ such outputs, so the
conditional probability is at most $C^{Rl_j}/l_j!$.  Using
$(m)_f\ge(m/e)^f$ and $\log l!\ge l\log m-l(1+\log(m/l))$, and summing over the
choices, gives the second claim.  This is a union bound over inputs fixed in
advance; no conditional uniformity of a sample-dependent choice is used.

For the first claim, all simple cycles of $H$ use a lift of a non-tree edge,
so the set of these lifts is a cut set; choose an inclusion-minimal cut set
$F$ consisting of lifts of non-tree edges.  Then $\abs F\ge k$, and each $e\in
F$ lies on a cycle of length $\le R$ avoiding $F\setminus\{e\}$.  Hide exactly
$k$ edges of $F$.  The witness cycle of a hidden edge uses only non-cut, hence
exposed, edges besides itself, so its endpoints are at distance $\le R-1$ in
the exposed graph.
\end{proof}

For later use note the absorption estimate: for fixed $c,C>0$ there are
$\alpha,\delta_1>0$ such that with $R=\lfloor\alpha\log m\rfloor$
\begin{equation}\label{eq:absorb}
 \sup_{s\ge0}\{-cs\log m+CE_m(s)\}=O(m^{1-\delta_1}).
\end{equation}
Indeed, take $\alpha,\beta>0$ with $C(\alpha+\beta)<c/2$ and $\beta<1$; for
$s\ge m^{1-\beta}$ the expression is nonpositive once $\log m\ge2C/c$, and
otherwise $E_m(s)=O(m^{1-\beta}\log m)$.

\begin{lemma}[The tree phase is nonempty]\label{lem:tau-positive}
For $0\le\lambda\le1/(2J_{\max})$ we have
\[
 \lim_M(M\log M)^{-1}F_M(\lambda\log M)=0.
\]
In particular $\tau>0$.
\end{lemma}

\begin{proof}
The lower bound is $U_H\ge0$.  Fix $\epsilon>0$ and $R\ge R_0(\epsilon)$ from
Lemma~\ref{lem:rewire}.  On $\{k_R=k\}$, $\lambda\log M\,U_H\le
\lambda\log M(\epsilon M+2J_{\max}k)\le \epsilon\lambda M\log M+k\log M$, and by
Lemma~\ref{lem:cutcount} with $R$ fixed the probability is at most
$\exp(-k\log M+O_R(M))$.  Summing over $k\le\abs EM$ gives
$\limsup(M\log M)^{-1}F_M(\lambda\log M)\le\epsilon\lambda$.
\end{proof}

\subsection{Tilts and the variational identity}

For real $q$ let $\PP_q$ be \eqref{eq:intro-tilt}; equivalently
$d\PP_q\propto e^{qU_H}d\PP_0$, since $Z_H^q=e^{qMp_B}e^{qU_H}$.  Subtracting
from $\log Z_H$ any quantity which depends only on $M$ does not change
$\PP_q$.  The functions $F_M(q)=\log\E_0e^{qU_H}$ are convex, $F_M'(q)=\E_q
U_H$ and $F_M''(q)=\operatorname{Var}_qU_H$.  With $q=\lambda\log M$,
\[
 \frac{d}{d\lambda}\frac{F_M(\lambda\log M)}{M\log M}=\E_q[p_H-p_B],\qquad
 \lambda\,\E_q[p_H-p_B]-\frac{F_M(\lambda\log M)}{M\log M}
 =\frac{D_{\rm KL}(\PP_q\Vert\PP_0)}{M\log M}.
\]
At an interior differentiability point of a pointwise limit, convexity
therefore identifies its slope with the limiting mean pressure excess
over $p_B$ and the negative tangent intercept with the limiting relative
entropy per $M\log M$.  The normalization $q=\lambda\log(M!)/M$, also natural, differs by
$\lambda(1+o(1))$ and shifts constant terms in critical windows by $-\lambda$;
we always use $q=\lambda\log M$.  Since $\abs{p_H}$ is bounded uniformly in $H$
and $M$, for $r\ge1$ the functions $L(t)$ and $L_\con(t)$ are finite, convex,
nondecreasing and Lipschitz. Indeed each is the decreasing limit
of suprema over tails of convex functions with a common Lipschitz
bound, and the connected event has probability at least $1/M$
by requiring one permutation to be an $M$-cycle.

\subsection{The single cycle}\label{sec:prelim-cycle}

On a ring only the empty and full edge sets survive the zero-field
high-temperature expansion. This gives \eqref{eq:intro-cycle}, and long
rings give $p_B=g\log(2\cosh J)$ by Lemma~\ref{lem:treelike}.
Write $a_j=\log(1+t^{gj})$, $a=a_1$, $X_M=\log W_H/(Ma)$.
The following estimate also explains why short cycles of length at least
two cannot change the second term. For $m\le M$, let $R_m(q)$ be the
uniform permutation expectation of $W^q$ with the indicator of no fixed
points on $m$ letters. Set $R_0=1$. The cycle type formula gives
\[
 R_m(q)=[z^m]\exp\Big(\sum_{j=2}^M e^{qa_j}z^j/j\Big).
\]
If $0\le q\le (1/a+\epsilon)\log M$ and
$\gamma=(1/a+\epsilon)a_2<1$, evaluation at $z=1$ bounds
$\log R_m(q)$ above by $O(M^\gamma\log M)=o(M)$, uniformly in $m$.
For $m\ge2$ a single $m$-cycle gives $R_m(q)\ge1/m$.

The contribution of exactly $l$ fixed points to $\E_0W_H^q$ is
$e^{qal}R_{M-l}(q)/l!$. At $q=(\log M)/a+y$ with fixed $y$,
its logarithm is $M(s-s\log s+ays)+o(M)$ uniformly for
$s=l/M$, $l\ne M-1$, by Stirling's formula. The omitted term vanishes.
Moreover, on $X_M-s>\delta$ the contribution is reduced in the upper
bound by a factor $e^{-c_\delta M\log M}$, by using the bound for
$R_{M-l}$ at $(1/a+\epsilon)\log M$ on the remaining letters. Thus
$X_M$ concentrates at $\min(1,e^{ay})$. At $y=0$ the log moment is
$O(M)$, which gives \eqref{eq:intro-cycle-limit} by monotonicity
below the kink and $W_H\le e^{Ma}$ above it, with lower bounds from
one long cycle and the identity respectively. For $\lambda<0$ the
upper bound follows from $W_H\ge1$.

For the stated window probability, the same tilt at $y=0$ bounds the
untilted mass from above. In the window at $x$ only $|s-x|\le2w_M$
need be kept at speed $M$, where $w_M=(\log M)^{-2}$. Indeed, for
$s<x-2w_M$ the preceding penalty is at least
$\epsilon a(x-s)M\log M/2$ in the exponent, which dominates the
possible increase $O(M(x-s)(1+|\log(x-s)|))$ of the entropy term.
Undoing the tilt costs $xM\log M+o(M)$. For the lower bound take
$l$ within two of $xM$ with $M-l\ne1$ and put the remaining letters,
if any, in one cycle. This gives the claimed expansion, including both
endpoints.

The argument extends to every connected base of cycle rank one with
arbitrary positive couplings and a common real field. Sum out the trees
attached to the unique cycle, keeping their root spins. Each root then
carries a positive diagonal weight, including its own field. Let $T$ be
the product in cyclic order of these diagonal matrices alternating with
the edge matrices $(e^{J_e st})_{s,t=\pm1}$. The latter have positive
determinant, so the positive matrix $T$ has two eigenvalues
$\lambda_+>\lambda_->0$. A $j$-cycle contributes
$\operatorname{tr}(T^j)=\lambda_+^j(1+(\lambda_-/\lambda_+)^j)$.
The long connected covers give $p_B=\log\lambda_+$ by
Lemma~\ref{lem:treelike}. Thus one replaces $t^g$ by
$\lambda_-/\lambda_+$ throughout. In particular, inserting
$e^{Mf(p_H)}$ at the kink adds $f(p_B+as)$ to the exponent per sheet
before maximizing over $s\in[0,1]$, by the fixed-$\delta$ tail bound
above and uniform continuity on the pressure range.

\subsection{Two logarithms: a coexistence lemma}

\begin{lemma}\label{lem:coexist-general}
Let $S(x)=A+Bx-\alpha x\log x+\beta(1-x)\log(1-x)$ on $[0,1]$ with $\beta\ge0$,
and let $\Delta>0$.  Consider the maximizers of $S(x)+v\Delta x$, $v\in\R$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\beta=0<\alpha$, the maximizer is unique and equals
$\min\{1,\exp((B+v\Delta)/\alpha-1)\}$.
\item If $\alpha\le0<\beta$, the function is strictly convex and both endpoints
are maximizers only for $v_*=-B/\Delta$ (up to the constant $A$).
\item If $\alpha,\beta>0$, put $D=1+\beta/\alpha$ and let $x_D\in(0,1/D)$ be
the unique root of $\log x=D(x-1)$.  Then exactly for
\[
 v_*=\frac{\alpha+\beta-B+\alpha\log x_D+\beta\log(1-x_D)}{\Delta}
\]
the maximizers are the two points $x_D$ and $1$; for $v<v_*$ the unique
maximizer lies in $(0,x_D)$ and for $v>v_*$ it is $1$.  For every compact
$K\subset(x_D,1)$ there is $\delta>0$ with
$\sup_{x\in K}(S+v\Delta x)\le\max_{\{x_D,1\}}(S+v\Delta x)-\delta$ for all $v\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) are immediate since $S''=-\alpha/x+\beta/(1-x)$.  In (c), $S''$ is
negative on $(0,1/D)$ and positive on $(1/D,1)$, and $S'(0+)=+\infty$, so the
candidates are a local maximum in $(0,1/D)$ and the endpoint $1$.  At a
stationary point, $B+v\Delta=\alpha+\beta+\alpha\log x+\beta\log(1-x)$, and
substituting,
\[
 \big(S(x)+v\Delta x\big)-\big(S(1)+v\Delta\big)=(\alpha+\beta)(x-1)-\alpha\log x
 =\alpha\big(D(x-1)-\log x\big).
\]
On $(0,1/D)$ this is strictly decreasing (derivative $\alpha(D-1/x)<0$), positive
near $0$ and negative at $1/D$ (as $D-1-\log D>0$), so it vanishes exactly at
$x_D$; the local maximizer increases with $v$, whence the stated dichotomy.  For
the uniform gap, at $v=v_*$ the continuous function $S+v_*\Delta x$ is strictly
below its maximum on $K$; for $v\ne v_*$ compare with the endpoint $1$ if
$v>v_*$ and with $x_D$ if $v<v_*$, since $K$ lies to the right of $x_D$ and to
the left of $1$, so the difference changes monotonically in $v$ in the
favourable direction.
\end{proof}

Taking $A=0$, $B=r$, $\alpha=1$, $\beta=r-1$ and $\Delta=a$ gives
$D=r$ and $S(x)+v\Delta x=g_v(x)$ in Theorem~\ref{thm:A}.

\subsection{Complex zeros of the replica partition function}

For real $Z_H>0$ the function $\mathcal Z_M(q)=\E_0e^{q\log Z_H}$ is entire in
$q\in\C$.

\begin{lemma}\label{lem:zeros}
Let $P=M^{-1}\log Z_H$ take values in an interval of length at most $D_0>0$.  For
real $q_0$ let $s$ be the standard deviation of $P$ under $\PP_{q_0}$ and
$d_M$ the distance from $q_0$ to the nearest zero of $\mathcal Z_M$ (infinite if
none). For $s=0$ both bounds below mean infinity. Then
\[
 \frac1{D_0}\log\Big(1+\frac{D_0}{s}\Big)\le Md_M\le\frac{4D_0}{s^2}.
\]
In particular $s\to0$ along a sequence of real $q_0=q_0(M)$ iff $Md_M\to\infty$.
\end{lemma}

\begin{proof}
Let $X=P-\E_{q_0}P$ and $\phi(z)=\E_{q_0}e^{zX}$, so that
$\mathcal Z_M(q_0+z/M)/\mathcal Z_M(q_0)=e^{z\E_{q_0}P}\phi(z)$.  Since
$\abs X\le D_0$, $\E\abs X^k\le D_0^{k-1}s$ for $k\ge1$, and $\E X=0$ gives
$\abs{\phi(z)-1}\le(s/D_0)(e^{D_0\abs z}-1)$; this proves the lower bound.  If
$0<\rho<Md_M$, then $\gamma=\log\phi$ is analytic on the closed disc of radius
$\rho$ with $\gamma(0)=0$, and $\re\gamma(z)=\log\abs{\phi(z)}\le D_0\rho$ on
$\abs z=\rho$.  The function $D_0\rho-\re\gamma$ is nonnegative and harmonic
with mean $D_0\rho$, so each of its Fourier coefficients on the circle has
modulus at most $D_0\rho$.  Since $\gamma(z)=s^2z^2/2+O(z^3)$, the second
coefficient has modulus $s^2\rho^2/4$.  Hence $\rho\le 4D_0/s^2$.
\end{proof}

\begin{lemma}\label{lem:two-point-zeros}
Suppose that under $\PP_{q_M}$ the law of $p_H$ converges to
$\tfrac12(\delta_{p_-}+\delta_{p_+})$ with $j=p_+-p_->0$.  Then
$\mathcal Z_M(q_M+z/M)/\mathcal Z_M(q_M)\to\tfrac12(e^{zp_-}+e^{zp_+})$ uniformly on
compact subsets of $\C$, and in the coordinate $z=M(q-q_M)$ the zeros of
$\mathcal Z_M$ converge locally, with multiplicity, to the simple zeros
$(2k+1)\pi i/j$, $k\in\Z$.
\end{lemma}

\begin{proof}
The ratio is $\E_{q_M}e^{zp_H}$; since $p_H$ is uniformly bounded, the power
series in $z$ converge coefficientwise with uniformly controlled tails.  Apply
Hurwitz's theorem.
\end{proof}

\section{The residual estimate}\label{sec:residual}

Throughout this section $r\ge2$. A \emph{one-sheet component} of a cover is a connected component mapped
bijectively onto $G$.  After tree alignment, one-sheet components are exactly
the common fixed points of $\pi_1,\dots,\pi_r$.

\begin{definition}[Residual estimate (R)]\label{def:residual}
For $m\ge0$ let
\[
 R_m(q)=\E_0^{(m)}\big[\one\{H\text{ has no one-sheet component}\}\,e^{qU_H}\big]
\]
(unnormalized; $R_0=1$, $R_1=0$).  We say that \textup{(R)} holds if there are
$\epsilon,\delta>0$ and $C<\infty$ with
$\log R_m\big((r/a+\epsilon)\log m\big)\le Cm^{1-\delta}$ for all large $m$.
\end{definition}

Since $U_H\ge0$, $R_m$ is nondecreasing in $q$; since the expected number of
common fixed points is $m^{1-r}$, $R_m(q)\ge1-m^{1-r}$ for $q\ge0$.  Thus (R)
is equivalent to $\sup_{0\le q\le(r/a+\epsilon)\log m}\abs{\log R_m(q)}=O(m^{1-\delta})$.
The content of (R) is that, once one-sheet components are excluded, the tilt
may go strictly beyond the critical coefficient $r/a$ without changing the
leading order: the remaining covers have a strict margin between the cost of
their wiring and their gain in pressure.

\begin{definition}[Balance and propagation]\label{def:balance}
Let $g$ be the girth of $G$, $T_G$ the number of its cycles of length $g$, and
for a cover $H$ let $T(H)$ be the number of its cycles of length $g$.  $G$ is
\emph{balanced} if there is a probability distribution on spanning trees such
that every fundamental cycle of every tree in its support has length $g$ and
every shortest cycle is a fundamental cycle with the same probability (hence
$r/T_G$).  For a tree $S$ in the support, call an edge of $H$ a same-sheet edge
if it lifts a tree edge or a fixed point of a non-tree permutation, and let
$U_S(H)$ be the number of cycles of length $g$ of $H$ not contained in same-sheet
edges.  $G$ satisfies \emph{propagation} if there is $\eta>0$ such that
$\E_SU_S(H)\ge\eta\,T(H')$ for every cover $H$, where $H'$ is $H$ with all
one-sheet components removed.
\end{definition}

Complete graphs $K_n$ with $n\ge4$ and complete bipartite graphs $K_{p,q}$
with $p,q\ge2$ and $(p-1)(q-1)\ge2$ are balanced and satisfy propagation.
Remark~\ref{rem:balance-examples} proves this using stars and double stars,
respectively.

\begin{proposition}\label{prop:residual}
Let $G$ be finite, connected and simple with $r\ge2$, and fix $h\in\R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $G$ satisfies balance and propagation, there is $J_1(G,h)>0$ such that
\textup{(R)} holds for every uniform coupling $J\in(0,J_1]$.
\item There is $J_0(G,h)<\infty$ such that \textup{(R)} holds whenever
$J_e\ge J_0$ for all $e$.
\end{enumerate}
\end{proposition}

The constants $\epsilon,\delta$ depend on $G,J,h$; uniformity in the couplings
is not claimed.

\subsection{Counting with fixed points and short cycles}

Write $R=\lfloor\alpha\log m\rfloor$ with $\alpha>0$ to be chosen small, and
$k=k_R(H)$.  Lemma~\ref{lem:cutcount} is the basic estimate.  Under balance and
propagation it improves as follows.

\begin{lemma}\label{lem:cutcount-balanced}
Under balance and propagation there are $\eta_0>0$ and $C<\infty$, depending
only on $G$, such that for all $m\ge2$, all integers $R\ge g$ and all $b,k\ge0$,
\[
\begin{aligned}
 &\log\PP_0^{(m)}\{\text{no one-sheet component},\ T(H)=b,\ k_R=k\}\\
 &\qquad\le-\Big[\frac{r}{T_G}b+\eta_0(b+k)\Big]\log m+C\big(E_m(b+k)+\log m\big).
\end{aligned}
\]
\end{lemma}

\begin{proof}
Every cycle of $H$ projects to a closed non-backtracking walk of $G$, so $H$ has
girth at least $g$, and a cycle of length $g$ in $H$ projects bijectively onto
a shortest cycle $\bar C$ of $G$.  Fix a tree $S$ of the support and align the
sheets along $S$.  If $\bar C$ is a fundamental cycle of $S$ with non-tree edge
$e$, the closed lifts of $\bar C$ are exactly the lifts starting at the fixed
points of $\pi_e$, since the tree permutations are the identity; distinct fixed
points give distinct cycles.  Let $F_S$ be the total number of fixed points of
the $r$ non-tree permutations.  By balance every fundamental cycle of $S$ is a
shortest cycle and every shortest cycle is fundamental with probability
$r/T_G$, so $F_S\le T(H)=b$ and $\E_SF_S=(r/T_G)b$.

We bound the event by two hiding strategies and use the better one; in both,
all $F_S$ fixed points are prescribed.  (1) Remove the lifts of non-tree edges
at fixed points and take an inclusion-minimal set $F_1$ of lifts of non-tree
edges meeting every cycle of length $\le R$ of the remaining graph.  Adding the
removed $F_S$ edges gives a set meeting all short cycles of $H$, so
$\abs{F_1}\ge(k-F_S)_+$.  Each $e\in F_1$ lies on a cycle of length $\le R$
avoiding $F_1\setminus\{e\}$ and the fixed-point lifts.  Hide exactly
$(k-F_S)_+$ edges of $F_1$; the witness cycle of each hidden edge consists of
exposed edges besides itself, as in the proof of Lemma~\ref{lem:cutcount}.  (2) The $U_S$ cycles of
length $g$ not contained in same-sheet edges each meet at most
$g\Delta_G^{g}$ others, so a greedy choice gives at least $\gamma U_S$
pairwise vertex-disjoint ones, $\gamma=(1+g\Delta_G^g)^{-1}$.  Each contains a
lift of a non-tree edge at a non-fixed point; hide one such edge in each of
$\lceil\gamma U_S\rceil$ of the chosen cycles.  The other edges of the cycle are tree edges, prescribed fixed points or
exposed edges, so the endpoints of the hidden edge are at distance $\le g-1\le
R-1$ in the exposed graph.  Thus for this tree we may prescribe $F_S$ inputs and
hide $l_S$ inputs with
\[
 s_S:=F_S+l_S\ \ge\ F_S+\max\{\gamma U_S,\ (k-F_S)_+\}.
\]
Since $x\mapsto(k-x)_+$ is convex and a maximum of convex functions is convex,
Jensen's inequality, balance and propagation (on our event $H'=H$, so
$\E_SU_S\ge\eta b$) give, with $c=r/T_G$ and $\mu=\gamma\eta$,
\[
 \E_Ss_S\ \ge\ cb+\max\{\mu b,\ (k-cb)_+\}\ \ge\ cb+\lambda\mu b+(1-\lambda)(k-cb)
\]
for every $\lambda\in[0,1]$.  With $\lambda=(c+\mu/2)/(c+\mu)$ the right side is
$cb+\frac\mu2b+\frac{\mu}{2(c+\mu)}k\ge cb+\eta_0(b+k)$, where
$\eta_0=\mu/(2\max\{1,c+\mu\})$ depends only on $G$ and $\eta$.  Hence some tree in the
finite support has $s_S\ge cb+\eta_0(b+k)$.  Moreover $U_S\le b$, so
$s_S\le b+\max\{b,k\}\le2(b+k)$, and $E_m(2s)\le2E_m(s)$ since $E_m$ is
nondecreasing and $\log_+$ is nonincreasing in $s$.  The number of trees and of
pairs $(F_S,l_S)$ is polynomial in $m$, so Lemma~\ref{lem:cutcount} with
$f=F_S$ and $l=l_S$ gives the claim.
\end{proof}

\subsection{High temperature: proof of Proposition~\ref{prop:residual}(i)}

In this subsection the coupling is uniform, $J_e\equiv J>0$, the field $h$ is
fixed, and $t_J=\tanh J$.  No regularity of $G$ is assumed: vertex degrees may
differ, and so may the cavity fields below.  We write
$\phi(x)=\operatorname{artanh}(t_J\tanh x)$, so that $\abs{\phi(x)-\phi(x')}\le
t_J\abs{x-x'}$, $\abs{\phi}\le J$ and $\phi(x)$ has the sign of $x$.

\begin{lemma}[Belief reparametrization]\label{lem:bp-rep}
Assume $(\Delta_G-1)t_J<1$.  The cavity equations
\[
 H_{v\to w}=h+\sum_{u\sim v,\ u\ne w}\phi(H_{u\to v})\qquad(\text{$vw$ an oriented edge of $G$})
\]
have a unique solution; every $H_{v\to w}$ has the sign of $h$ (and vanishes if
$h=0$), and $\abs{H_{v\to w}-h}\le(\Delta_G-1)J$.  Put
$H_v=h+\sum_{u\sim v}\phi(H_{u\to v})$, $\mu_v=\tanh H_v$, let $b_v$ be the law on
$\{\pm1\}$ with mean $\mu_v$, and $b_{vw}(\sigma,\sigma')\propto
\exp(J\sigma\sigma'+H_{v\to w}\sigma+H_{w\to v}\sigma')$.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the marginals of $b_{vw}$ are $b_v$ and $b_w$, and
$b_{vw}(\sigma,\sigma')/(b_v(\sigma)b_w(\sigma'))=1+\beta_{vw}Y_vY_w$ with
$Y_v=(\sigma-\mu_v)/\sqrt{1-\mu_v^2}$ and
\begin{equation}\label{eq:beta-explicit}
 \beta_{vw}=\frac{t_J\operatorname{sech}H_{v\to w}\operatorname{sech}H_{w\to v}}
 {\sqrt{(1-t_J^2\tanh^2H_{v\to w})(1-t_J^2\tanh^2H_{w\to v})}}\ \in\ (0,\ t_J/(1-t_J^2)];
\end{equation}
\item there is a constant $p_*=p_*(G,J,h)$ such that every cover $H$ of $G$ with
$m$ sheets satisfies, with the beliefs pulled back along the covering map,
\begin{equation}\label{eq:bp-rep}
 Z_H=e^{mp_*}\,\E_{\otimes_xb_x}\prod_{xy\in E(H)}\big(1+\beta_{xy}Y_xY_y\big).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The map defined by the right side of the cavity equations is a contraction with
constant $(\Delta_G-1)t_J$ in the supremum norm, and it preserves the closed set
of vectors whose entries have the sign of $h$ (zero vector if $h=0$), so the
unique fixed point lies there; $\abs\phi\le J$ gives the distance to $h$.

(a) Summing out $\sigma'$, $b_{vw}(\sigma,\cdot)$ has total mass proportional to
$e^{H_{v\to w}\sigma}\cosh(J\sigma+H_{w\to v})\propto
e^{(H_{v\to w}+\phi(H_{w\to v}))\sigma}=e^{H_v\sigma}$, by the identity
$\log\cosh(J+x)-\log\cosh(-J+x)=2\phi(x)$ and the cavity equation.  For two
$\pm1$ variables with joint law $\propto\exp(J\sigma\sigma'+A\sigma+B\sigma')$,
writing $\alpha=\tanh A$, $\beta=\tanh B$, one has
$\E\sigma=(\alpha+t_J\beta)/(1+t_J\alpha\beta)$,
$\E\sigma\sigma'=(t_J+\alpha\beta)/(1+t_J\alpha\beta)$, hence
\[
 \operatorname{Cov}(\sigma,\sigma')=\frac{t_J(1-\alpha^2)(1-\beta^2)}{(1+t_J\alpha\beta)^2},\qquad
 \operatorname{Var}\sigma=\frac{(1-\alpha^2)(1-t_J^2\beta^2)}{(1+t_J\alpha\beta)^2},
\]
and symmetrically for $\sigma'$; the correlation coefficient is
\eqref{eq:beta-explicit}.  A law on $\{\pm1\}^2$ with marginals $b_v,b_w$ has
density $1+\rho\,Y_vY_w$ with respect to $b_v\otimes b_w$, $\rho$ its correlation
coefficient, because $1,Y_v,Y_w,Y_vY_w$ is an orthonormal basis of functions on
$\{\pm1\}^2$ for $b_v\otimes b_w$ and the marginal conditions fix the
coefficients of $Y_v$ and $Y_w$ to be zero.

(b) Pull back all quantities to $H$; the cavity equations hold on $H$ because
$H$ and $G$ are locally isomorphic.  By (a) and the computation in its proof,
\[
 \frac{b_{xy}(\sigma_x,\sigma_y)}{b_x(\sigma_x)b_y(\sigma_y)}
 =\kappa_{xy}\exp\big(J\sigma_x\sigma_y-\phi(H_{y\to x})\sigma_x-\phi(H_{x\to y})\sigma_y\big),
 \qquad b_x(\sigma_x)=\kappa_xe^{H_x\sigma_x},
\]
with normalizing constants $\kappa$ that depend only on the image in $G$.  Taking
the product over all vertices and edges of $H$, the field at $x$ becomes
$H_x-\sum_{y\sim x}\phi(H_{y\to x})=h$, so
$\prod_xb_x\prod_{xy}b_{xy}/(b_xb_y)=K^m\exp(J\sum_{xy}\sigma_x\sigma_y+h\sum_x\sigma_x)$
with $K=\prod_{v\in V}\kappa_v\prod_{vw\in E}\kappa_{vw}$.  Summing over
configurations gives \eqref{eq:bp-rep} with $p_*=-\log K$.
\end{proof}

Let $\theta_J=2\Delta_G^2e^{2\abs h+2\Delta_GJ}t_J/(1-t_J^2)$ and, for a shortest
cycle $\bar C$ of $G$, $\beta(\bar C)=\prod_{e\in\bar C}\beta_e$.  By
\eqref{eq:beta-explicit} and $\abs{H_{v\to w}-h}\le\Delta_GJ$, there are
$C_h<\infty$ and $J_2(G,h)>0$ such that for $J\le J_2$
\begin{equation}\label{eq:beta-cycle}
 \abs{\beta(\bar C)-A}\le C_hJ^{g+1}\quad\text{for every shortest cycle }\bar C,\qquad
 A:=(J\operatorname{sech}^2h)^g,\qquad \theta_J\le\tfrac12 .
\end{equation}

\begin{lemma}[Polymer bounds]\label{lem:ht-polymer}
Let $J\le J_2$.  For every cover $H$ of $G$ with $m$ sheets and every integer
$R\ge g$,
\begin{equation}\label{eq:ht-expansion}
 \log\Big(1+\sum_{C}\beta(\bar C)\Big)\ \le\ \log Z_H-mp_*\ \le\
 \sum_C\beta(\bar C)+4\theta_J^{g+1}k_R(H)+4\abs E\,m\,\theta_J^{R+1},
\end{equation}
where $C$ runs over the cycles of length $g$ of $H$ and $\bar C$ is the
projection of $C$.  In particular $0\le\log Z_H-mp_*\le(A+C_hJ^{g+1})T(H)
+4\theta_J^{g+1}k_R(H)+4\abs Em\theta_J^{R+1}$.
\end{lemma}

\begin{proof}
Expanding the product in \eqref{eq:bp-rep},
we obtain
\[
 e^{-mp_*}Z_H=\sum_{S\subseteq E(H)}w(S),\qquad
 w(S)=\prod_{e\in S}\beta_e\prod_x\E_{b_x}[Y_x^{\deg_Sx}].
\]
Since $\E Y_x=0$,
$w(S)=0$ unless every vertex of $S$ has degree $\ne1$ in $S$.  For $j\ge1$ the odd moments
$\E Y_x^{2j+1}$ all have the sign of $-h$ (they vanish if $h=0$), because
$\E(\sigma-\mu)^{2j+1}$ has the sign of $-\mu$ for a $\pm1$ variable of mean
$\mu$; since the number of odd-degree vertices of $S$ is even, $w(S)\ge0$, and
$w$ is multiplicative over the vertex-disjoint connected components of $S$.
Hence $1+\sum_{C}w(C)\le e^{-mp_*}Z_H\le\prod_K(1+w(K))$, where $C$ runs over
the cycles of length $g$ (for which $w(C)=\beta(\bar C)$, as $\E Y_x^2=1$) and $K$
over the connected edge sets with all degrees $\ge2$; the upper bound holds
because every admissible $S$ is a disjoint union of distinct such $K$ and all
weights are nonnegative.  This gives the lower bound in \eqref{eq:ht-expansion}
and $\log Z_H-mp_*\le\sum_Kw(K)$.

Since $\abs{Y_x}\le e^{\abs{H_x}}\le e^{\abs h+\Delta_GJ}$ and
$\beta_e\le t_J/(1-t_J^2)$, a set $K$ with $\ell$ edges has
$w(K)\le(\theta_J/\Delta_G^2)^\ell$.  A connected edge set with $\ell$ edges
containing a given edge is the edge set of a closed walk of length $2\ell$ that
starts with that edge and traverses every edge twice; there are at most
$2\Delta_G^{2\ell}$ such walks, so the total weight of such sets is at most
$2\theta_J^\ell$.  Now split $\sum_Kw(K)$ by $\ell=\abs K$.  A connected graph
with all degrees $\ge2$ and $\ell$ edges has at most $\ell$ vertices and
contains a cycle of length at most its number of vertices; if it has fewer
vertices than edges it is not a cycle and contains a cycle of length $<\ell$.
Since $H$ has girth $\ge g$, the sets with $\ell<g$ do not exist and those with
$\ell=g$ are exactly the cycles of length $g$.  A set with $g<\ell\le R$
contains a cycle of length $\le R$, hence an edge of a minimum cut set $F$ of
size $k_R(H)$; their total weight is at most
$k_R\sum_{\ell>g}2\theta_J^\ell\le4\theta_J^{g+1}k_R$.  The sets with $\ell>R$
contain one of the $\abs Em$ edges of $H$ and have total weight at most
$4\abs Em\theta_J^{R+1}$.  The last claim follows from \eqref{eq:beta-cycle}.
\end{proof}

\begin{corollary}\label{cor:ht-constants}
For $J\le J_2$ one has $p_*=p_B$, and
\[
 \log\Big(1+\sum_{\bar C}\beta(\bar C)\Big)\ \le\ a=p_G-p_B\ \le\
 \sum_{\bar C}\beta(\bar C)+8\abs E\,\theta_J^{g+1},
\]
the sums running over the $T_G$ shortest cycles of $G$.  In particular
$a=T_GA+O(J^{g+1})$ with a constant depending only on $G$ and $h$.
\end{corollary}

\begin{proof}
By the lower bound in \eqref{eq:ht-expansion}, $p_H\ge p_*$ for every cover,
and $p_H\to p_B$ in probability under $\PP_0$ (Lemma~\ref{lem:treelike}); hence
$p_B\ge p_*$.  Conversely fix $R\ge g$ and $\epsilon>0$.  Under $\PP_0$ the
expected number of vertices whose ball of radius $R$ is not a tree is $O_R(1)$
(proof of Lemma~\ref{lem:treelike}), and every edge on a cycle of length $\le R$
has such an endpoint, so with probability tending to one $k_R(H)\le\epsilon M$
and $T(H)\le\epsilon M$, while $p_H\ge p_B-\epsilon$.  For such $H$,
\eqref{eq:ht-expansion} gives $p_B-\epsilon\le p_*+(1+4\theta_J^{g+1})\epsilon
+4\abs E\theta_J^{R+1}$; letting $\epsilon\to0$ and $R\to\infty$ gives
$p_B\le p_*$.  For $H=G$ ($m=1$, $T(G)=T_G$, $k_R(G)\le\abs E$) take $R=g$ in \eqref{eq:ht-expansion}.  Finally $\sum_{\bar C}\beta(\bar C)=T_GA+O(J^{g+1})$
by \eqref{eq:beta-cycle}, and $\log(1+u)\ge u-u^2/2$ with $u=O(J^g)$, $2g\ge g+1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:residual}(i)]
Let $\eta_0$ be the constant of Lemma~\ref{lem:cutcount-balanced}; it depends
only on $G$ (through $r/T_G$, $\gamma$ and the propagation constant $\eta$),
not on $J$.  Fix $\epsilon=1$ in Definition~\ref{def:residual}, so
$\Lambda=r/a+1$.  By Corollary~\ref{cor:ht-constants} and \eqref{eq:beta-cycle},
as $J\downarrow0$,
\[
 \Lambda\,(A+C_hJ^{g+1})=\frac{r(A+C_hJ^{g+1})}{T_GA+O(J^{g+1})}+O(J^g)
 =\frac r{T_G}+O(J),\qquad
 4\Lambda\theta_J^{g+1}=O(J^{-g})\,O(J^{g+1})=O(J),
\]
with constants depending on $G,h$.  Choose $J_1(G,h)\le J_2$ such that for
$0<J\le J_1$
\begin{equation}\label{eq:ht-margins}
 \Lambda(A+C_hJ^{g+1})\le\frac r{T_G}+\frac{\eta_0}2,\qquad
 4\Lambda\theta_J^{g+1}\le\frac{\eta_0}2 .
\end{equation}
Fix such $J$, let $q=\Lambda\log m$ and $R=\lfloor\alpha\log m\rfloor$ with
$\alpha>0$ to be chosen (for large $m$, $R\ge g$).  On the event
$\{\text{no one-sheet component},\ T(H)=b,\ k_R(H)=k\}$ we have
$U_H=\log Z_H-mp_B\le(A+C_hJ^{g+1})b+4\theta_J^{g+1}k+4\abs Em\theta_J^{R+1}$ by
Lemma~\ref{lem:ht-polymer} and $p_*=p_B$.  With
Lemma~\ref{lem:cutcount-balanced} and \eqref{eq:ht-margins}, the contribution of
this event to $R_m(q)$ is at most
\[
 \exp\Big\{-\tfrac{\eta_0}2(b+k)\log m+C\big(E_m(b+k)+\log m\big)
 +4\abs E\Lambda\,m\log m\,\theta_J^{\alpha\log m-1}\Big\}.
\]
By \eqref{eq:absorb} with $c=\eta_0/2$ there are $\alpha,\delta_1>0$ such that
the first two terms are $O(m^{1-\delta_1})$ uniformly in $b,k$; the last term is
$O(m^{1-\delta_2}\log m)$ with $\delta_2=\alpha\log(1/\theta_J)>0$, as
$\theta_J\le\frac12$.  Since $b\le T_Gm$ (a shortest cycle of $G$ has at most $m$ closed lifts) and
$k\le\abs Em$, summing over the polynomially many
pairs $(b,k)$ gives $\log R_m(\Lambda\log m)\le Cm^{1-\delta}$ for large $m$,
with $\delta<\min(\delta_1,\delta_2)$.  This is (R) with $\epsilon=1$.
\end{proof}

The constants are explicit up to the choice of $\alpha$ in \eqref{eq:absorb}:
$\eta_0=\gamma\eta/(2\max\{1,r/T_G+\gamma\eta\})$ with $\gamma=(1+g\Delta_G^g)^{-1}$, and
$J_1$ is determined by \eqref{eq:beta-cycle} and \eqref{eq:ht-margins}.

\begin{remark}\label{rem:balance-examples}
\emph{Complete graphs.}  Let $G=K_n$, $n\ge4$, with the uniform distribution on
the $n$ stars.  The fundamental cycles of the star centred at $c$ are the
triangles through $c$, and every triangle is fundamental for exactly three
stars, so $G$ is balanced ($r/T_G=3/n$).  Let $t=\tilde u\tilde v\tilde w$ be a
triangle of a cover $H$, over $u,v,w$.  After alignment along the star centred
at $c$, a sheet is a lift $\tilde c$ of $c$ with its $n-1$ neighbours.  Hence
$t$ is contained in same-sheet edges for every star iff for every
$c\notin\{u,v,w\}$ the three vertices have a common neighbour $\tilde c$ over
$c$; call $t$ \emph{good} in that case and \emph{bad} otherwise.  Suppose that
$t$ and all triangles $\tilde u\tilde v\tilde c$ are good.  For $c\ne c'$ the
common neighbour of $\tilde u,\tilde v,\tilde c$ over $c'$ is the unique
neighbour of $\tilde u$ over $c'$, which is $\tilde c'$; so $\tilde c\sim\tilde
c'$, and $\tilde u,\tilde v,\tilde w$ together with the $\tilde c$ span a copy
of $K_n$, i.e.\ a one-sheet component.  Consequently every triangle of $H'$ is
bad or shares an edge with a bad triangle.  A triangle shares an edge with at
most $3(n-3)$ others, and a bad triangle is counted in $U_S$ for at least one of
the $n$ stars, so $T(H')\le(3n-8)\,n\,\E_SU_S(H)$: propagation holds with
$\eta=1/(n(3n-8))$.

\emph{Complete bipartite graphs.}  Let $G=K_{p,q}$ with parts $P,Q$, $p,q\ge2$,
$(p-1)(q-1)\ge2$, and the uniform distribution on the $pq$ double stars (the
double star of $a\in P$, $b\in Q$ consists of the edges $ay$, $y\in Q$, and
$xb$, $x\in P$).  Its fundamental cycles are the $4$-cycles through the edge
$ab$, and every $4$-cycle is fundamental for exactly four double stars, so $G$
is balanced ($r/T_G=4/(pq)$).  A sheet is a lift $\tilde a\tilde b$ of $ab$
with the other neighbours of $\tilde a$ and of $\tilde b$.  Let
$C=\tilde x_1\tilde y_1\tilde x_2\tilde y_2$ be a $4$-cycle of $H$ contained in
same-sheet edges for every double star (\emph{good}).  Taking $b=y_1$ and
$a\notin\{x_1,x_2\}$, the sheet containing $C$ contains $\tilde y_1$ and its
neighbour $\tilde a$ over $a$, and $\tilde y_2$ must be a neighbour of
$\tilde a$; so $\tilde y_1$ and $\tilde y_2$ have the same neighbours, and
likewise $\tilde x_1$ and $\tilde x_2$.  If in addition all $4$-cycles
$\tilde x_1\tilde y_1\tilde x_2\tilde y_3$, with $\tilde y_3$ a further common
neighbour of $\tilde x_1,\tilde x_2$, are good, then all $q$ neighbours of
$\tilde x_1$ have the same $p$ neighbours, which is a one-sheet component.
Hence every $4$-cycle of $H'$ is bad or shares three vertices with a bad one; a
$4$-cycle shares three vertices with at most $4(\max(p,q)-2)$ others, and
propagation holds with $\eta=1/(pq(4\max(p,q)-7))$.
\end{remark}

\subsection{Low temperature: excess at cut points}

\begin{lemma}\label{lem:lt-excess}
Assume $h\le0$ (the case $h>0$ follows by spin flip), put $z=e^{2h}\in(0,1]$
and $a_J=\max_ee^{-2J_e}$.  For every $u>0$ there is $K>n$ and then $a_0>0$ such
that, whenever $a_J\le a_0$, every $m$-sheeted cover whose components all have
at least $K$ vertices satisfies
\[
 0\le U_H\le u\,k_R(H)+Cme^{-cR}
\]
for every integer $R\ge3$, with $c,C>0$ depending on $G,J,h,u$ but not on $R,m$.
\end{lemma}

\begin{proof}
\emph{Pinning.} Let $F$ be a minimum cut set of cycles of length $\le R$ and $D$
its set of endpoints.  Since $U_H\le am$ (Lemma~\ref{lem:ruozzi}) it suffices
to consider $R\ge R_1$, with $R_1$ depending only on $G$, and to enlarge $C$.
The partial sum of $Z_H$ with all spins on $D$ equal to
the reference spin $-1$ (the spin favoured by the field; it has weight $1$, and
the spin $+1$ has weight $z$, after division of $Z_H$ by $e^{-h\abs{V(H)}}$)
is multiplicative under replication: if $H^{(L)}$ consists of $L$ copies of $H$
in which the $L$ copies of each edge of $F$ are rewired among the copies, then
the pinned partial sum of $H^{(L)}$ (all copies of $D$ pinned) is the $L$-th
power of that of $H$, since both endpoints of every edge of $F$ are pinned.  As
in Lemma~\ref{lem:rewire}, for fixed $H,R$ some rewiring has a fraction
$o_{L\to\infty}(1)$ of vertices on cycles of length $\le R$, hence also a
fraction $o(1)$ of vertices whose ball of radius $k=\lfloor(R-1)/2\rfloor$ is
not a tree (such a ball contains a cycle of length $\le2k+1\le R$ within
distance $k$, and a vertex on a short cycle has at most $\Delta_G^{k+1}$
vertices within distance $k$).  For $a_J$ small the $\tanh J_e$-weighted
non-backtracking radius of the $2$-core of $G$ exceeds $1$, so
Lemma~\ref{lem:app-highgirth} (Appendix~\ref{app:loc}) applies to the rewired
covers and gives
$L^{-1}\log Z_{H^{(L)}}\le mp_B+Cm(e^{-ck}+o_{L\to\infty}(1))$.  Since the pinned
partial sum is at most the full one, letting $L\to\infty$ and
subtracting from $\log Z_H$ gives
\begin{equation}\label{eq:pin}
 U_H\le-\log\PP^{\rm Gibbs}_H(\sigma_D\equiv-1)+Cme^{-cR}.
\end{equation}

\emph{Expansion of small sets.} There are $\gamma,c_0>0$ such that for large
$R$ every vertex set $S$ of $H$ with $1\le\abs S\le e^{c_0R}$ satisfies
$\abs{\partial S}+\abs{D\cap S}\ge2\gamma\abs S$.  Indeed, fix
$0<\theta<\bar d-2$ where $\bar d=2+2(r-1)/n$ is the average degree of $G$.  A
graph of maximum degree $\Delta_G$ and girth $>R$ cannot contain a subgraph on
at most $e^{c_0R}$ vertices with average degree $>2+\theta$: pruning vertices of
degree $\le1$ would leave a graph of minimum degree $\ge2$ in which a positive
fraction $\theta/\Delta_G$ of vertices has degree $\ge3$, and a random
non-backtracking path of length $\lfloor R/3\rfloor$ would have entropy at least
$(\lfloor R/3\rfloor-1)(2\theta/\Delta_G^2)\log2$, for a uniform first directed edge
and uniform subsequent choices. Indeed the uniform law on directed
edges is stationary, since each edge leaving $v$ has $\deg v-1$ possible
predecessors each contributing transition probability $1/(\deg v-1)$.
At each step the probability of reaching degree at least three is thus
at least $2\theta/\Delta_G^2$. By the girth, the endpoints determine the
path, giving entropy at most $2c_0R$, a contradiction for small $c_0$.
Applying
this to $(H-F)[S]$ and comparing with the degree sum
$\sum_{v\in S}\deg_Hv\ge\bar d\abs S-C_G\abs{\partial S}$ (the colour classes of
$S$ differ in size by at most $\abs{\partial S}$ by matching along
a simple path of $G$) yields the claim. Indeed the loss from the degree
sum to twice the number of edges of $(H-F)[S]$ is at most
$\abs{\partial S}+\Delta_G\abs{D\cap S}$.

\emph{Probability of pinning.} In the Fortuin--Kasteleyn representation each
open cluster $C'$ has weight $1+z^{\abs{C'}}$, and given the other edges an edge
is closed with probability at most $2a_J$ (the ratio of the cluster weights
with the edge closed and open is $(1+z^i)(1+z^j)/(1+z^{i+j})\le2$).  Given the
clusters, the spins of distinct clusters are independent and a cluster $C'$
carries the reference spin with probability $(1+z^{\abs{C'}})^{-1}$; by Jensen's
inequality,
\[
 -\log\PP^{\rm Gibbs}_H(\sigma_D\equiv-1)\le\E\sum_{C'\cap D\ne\emptyset}\log(1+z^{\abs{C'}}).
\]
Split clusters into: (1) $\abs{C'}<K$: since the component of $H$ has at least
$K$ vertices, a boundary edge is closed, contributing $O_{G,K}(a_J)\abs D$;
(2) $K\le\abs{C'}\le e^{c_0R}$ with $\abs{\partial C'}\ge\gamma\abs{C'}$:
contributing at most $\abs D\log2\sum_{s\ge K}C_{\Delta}^s(2a_J)^{\gamma s}$;
(3) the same sizes with $\abs{\partial C'}<\gamma\abs{C'}$: by the expansion
such a cluster contains at least $\gamma K$ points of $D$, contributing at most
$\abs D\log2/(\gamma K)$; (4) $\abs{C'}>e^{c_0R}$: at most $nme^{-c_0R}$ such
clusters.  Choose $K$ to make (3) small, then $a_0$ to make (1)--(2) small;
since $\abs D\le2k_R$, the claim follows from \eqref{eq:pin}.
\end{proof}

\subsection{Low temperature: proof of Proposition~\ref{prop:residual}(ii)}

Let $h\le0$ and $z=e^{2h}$ as in Lemma~\ref{lem:lt-excess}.  In this
subsection all partition functions are divided by
$\exp(\sum_eJ_e-h\abs{V})$ (sums over the edges and vertices of the graph in
question), so that a configuration has weight $z^{\#\{x:\sigma_x=+1\}}\prod
e^{-2J_e}$, the product over the edges with unequal end spins; this changes
$p_H$, $p_G$, $p_B$ by the same constant and leaves $U_H$, $a$ and the
$\Delta_F$ unchanged.  With this normalization the partition function of a
tree with $N$ vertices is at most $2(1+a_J)^{N-1}$, and deleting edges does not
decrease a partition function; hence a connected $m$-sheeted cover $H$ has
$p_H\le m^{-1}\log2+n\log(1+a_J)$.  Connected covers exist for every $m$, so by
Lemma~\ref{lem:ruozzi} and Lemma~\ref{lem:treelike}(a)
\[
 0\le p_B\le na_J .
\]
For a fixed connected $d$-sheeted type $F$ the normalized $Z_F$ is a polynomial
in the $e^{-2J_e}$ with constant term $1+z^{nd}$.  Thus, as $a_J\to0$ and
uniformly in the couplings, $p_B\to0$, $a=p_G-p_B\to a_\infty:=\log(1+z^n)>0$
and $p_F\to d^{-1}\log(1+z^{nd})$.  Hence in the limit
$(r/a)\Delta_F\le r/d$, which is smaller than $r-1+1/d$ by
$(r-1)(1-1/d)>0$ for $d\ge2$.  Fix $u>0$ with $(2r/a_\infty+1)u<1/2$, and $K$ by
Lemma~\ref{lem:lt-excess}.  The connected types with fewer than $K$ vertices
and $d_F\ge2$ sheets are finitely many, so after decreasing $a_0$ we have
$a\ge a_\infty/2$ whenever $a_J\le a_0$, and there are
$\epsilon\in(0,1]$ and $\beta>0$ with
\begin{equation}\label{eq:lt-small-types}
 \Lambda\Delta_F\le r-1+1/d_F-\beta\qquad\text{for all these }F,\quad\Lambda=r/a+\epsilon .
\end{equation}
This is the only place where the exclusion of one-sheet components is used.

Decompose a cover without one-sheet components by the numbers $l_F$ of
components of each small type $F$; let $j=\sum_Fd_Fl_F$ and $h'=m-j$, and
require that the remaining $h'$ sheets have no component with fewer than $K$
vertices.  By Lemma~\ref{lem:orbit} the coefficient of the residual expectation
is $(h'!)^{r-1}(m!)^{1-r}\prod_F(a_F^{l_F}l_F!)^{-1}$, whose logarithm is at most
$-\sum_Fb_Fd_Fl_F\log m+O(j(1+\log_+(m/j)))$.  The gain of the small components
at $q=\Lambda\log m$ is $q\sum_Fd_Fl_F\Delta_F$, and with
\eqref{eq:lt-small-types} the small components contribute at most $-\beta
j\log m+O(E_m(j))$.  On the residual part with $k_R=k$ use
Lemma~\ref{lem:cutcount} with $h'$ sheets (replacing $\log h'$ by $\log m$ costs
$O(h'\log(m/h'))=O(j)$) and Lemma~\ref{lem:lt-excess}; since $\Lambda u\le(2r/a_\infty+1)u<1/2$,
\[
 \log(\text{contribution})\le-(\beta j+k/2)\log m+O\big(E_m(j)+E_m(k)+\log m\big)+O(m\log m\,e^{-cR}).
\]
($h'=0$ contributes $1$; $h'=1$ cannot occur.)  With $R=\lfloor\alpha\log m\rfloor$
and $\alpha$ small, \eqref{eq:absorb} makes this $O(m^{1-\delta})$; the number
of type vectors and of values of $k$ is polynomial. \qed

\section{Proof of Theorem~\ref{thm:A}}\label{sec:A}

Throughout this section (R) holds; by Proposition~\ref{prop:residual} this
covers cases (i) and (ii) of Theorem~\ref{thm:A}.  We write $b=r$ for the leading
cost, $a=p_G-p_B$, $X=X_M=U_H/(aM)\in[0,1]$, $w_M=(\log M)^{-2}$.

\subsection{Decomposition by one-sheet components}

Let $l$ be the number of one-sheet components and $m=M-l$.  Specifying $l$ of
them (a set of $l$ common fixed points) and requiring that the remaining $m$
sheets have none gives, by tree alignment, the exact decomposition
\begin{equation}\label{eq:A-decomp}
 \E_0f(l/M,U_H)=\sum_{l=0}^{M}W_M(l)\int f\big(l/M,\ al+v\big)\,\mu_l(dv),\qquad
 W_M(l)=\binom Ml(M)_l^{-r}=\frac1{l!\,(M)_l^{r-1}},
\end{equation}
where $\mu_l$ is the law of $U_H$ on $m$ sheets restricted to the event of no
one-sheet component (a measure on $[0,am]$ of mass at most one; for $m=0$ it is
$\delta_0$).  Indeed, after the $l$ common fixed points are specified, the
restrictions of the $r$ permutations to the other $m$ points are independent and
uniform, and $U_H$ is additive over components, each one-sheet component
contributing exactly $a$.  We will use the following estimates.

\begin{lemma}\label{lem:A-moments}
\textup{(i)} There are $\theta>r/a$ and $\beta<1$ such that
$\int e^{\theta v\log M}\mu_l(dv)\le\exp(O(M^\beta))$ uniformly in $l$.
\textup{(ii)} If $m\ge2$ then $\mu_l([0,\infty))\ge1-m^{1-r}\ge\tfrac12$.
\textup{(iii)} Uniformly in $0\le l\le M$,
$\log W_M(l)=-rl\log M+Mg(l/M)+O(\log M)$.
\end{lemma}

\begin{proof}
(i) The left side is $R_m(\theta\log M)$.  Choose $r/a<\theta<r/a+\epsilon$ and
$\theta/(r/a+\epsilon)<\alpha'<1$.  If $m\ge M^{\alpha'}$ then
$\theta\log M\le(r/a+\epsilon)\log m$ and (R) with monotonicity gives
$\exp(O(M^{1-\delta}))$.  If $m<M^{\alpha'}$ then $v\le am$ gives
$\exp(O(M^{\alpha'}\log M))$.  Take $\max(1-\delta,\alpha')<\beta<1$.  (ii) is the
first-moment bound for common fixed points.  (iii) follows from
$\log k!=k\log k-k+O(\log(k+1))$: with $x=l/M$,
$\log(M)_l=xM\log M-M(1-x)\log(1-x)-Mx+O(\log M)$ and
$\log l!=xM\log M+Mx\log x-Mx+O(\log M)$, so
$-\log W_M(l)=rxM\log M-M[rx-x\log x+(r-1)(1-x)\log(1-x)]+O(\log M)$.
\end{proof}

\subsection{The binomial count}

\begin{proposition}[Theorem~\ref{thm:A}(a)]\label{prop:A-count}
Uniformly in $x\in[0,1]$,
$\log\PP_0\{\abs{X_M-x}\le w_M\}=-rxM\log M+Mg(x)+o(M)$.
\end{proposition}

\begin{proof}
Write $d=l/M$ and $V=U_H-al$, so $X_M=d+V/(aM)\ge d$.

\emph{Upper bound.}  Terms with $d>x+w_M$ do not contribute.  For the others,
by Lemma~\ref{lem:A-moments}(i) and Markov's inequality,
$\mu_l\{V\ge aM(x-w_M-d)\}\le\exp(O(M^\beta)-a\theta(x-w_M-d)_+M\log M)$.  With
(iii) the logarithm of the $l$-th term is at most
\[
 -rdM\log M-a\theta(x-w_M-d)_+M\log M+Mg(d)+O(M^\beta+\log M).
\]
Let $u_M=(\log M)^{-1/2}$.  If $d<x-u_M$, subtracting $-rxM\log M$ leaves at most
$M(-(a\theta-r)u_M\log M+a\theta w_M\log M+O(1))$, which divided by $M$ tends to
$-\infty$ uniformly, since $u_M\log M\to\infty$ and $w_M\log M\to0$.  If
$x-u_M\le d\le x+w_M$, the first two terms are at most $-rxM\log M+rw_MM\log M$
(use $a\theta>r$ when $d<x-w_M$), and $g(d)=g(x)+o(1)$ uniformly by uniform
continuity of $g$.  There are $M+1$ terms.

\emph{Lower bound.}  Let $d'=\min(x,1-w_M/3)$ and $l=\lfloor Md'\rfloor$.  Then
$0\le x-l/M\le w_M/3+1/M$ and $m\ge Mw_M/3\to\infty$, so
$\mu_l([0,\infty))\ge\tfrac12$, while by (i)
$\mu_l\{V>aMw_M/2\}\le\exp(O(M^\beta)-a\theta Mw_M\log M/2)=o(1)$ because
$Mw_M\log M=M/\log M\gg M^\beta$.  On the remaining mass
$\abs{X_M-x}\le w_M$: indeed $l/M\le X_M\le l/M+w_M/2$ and $0\le x-l/M\le
w_M/3+1/M$.  By (iii), $\log W_M(l)\ge-rxM\log M+Mg(x)-o(M)$ uniformly in
$x$, because $l/M\le x$ and $g(l/M)=g(x)+o(1)$ by uniform continuity of $g$.
The rounding $d'\le1-w_M/3$ matters near $x=1$: $l=\lfloor Mx\rfloor$ could
leave $m=1$, where $\mu_l=0$, whereas with $d'$ the number of residual sheets
is $m\ge Mw_M/3\to\infty$ uniformly in $x\in[0,1]$, including $x=1$, so that
(ii) applies.
\end{proof}

The count of labelled wirings, before division by $(M!)^r$, is obtained by
adding $r\log M!$ (or $\abs E\log M!$ before tree alignment); isomorphism classes
are not counted.

\subsection{Two speeds}

\begin{proposition}[Theorem~\ref{thm:A}(b)]\label{prop:A-LDP}
Under $\PP_0$, $X_M$ satisfies an LDP with speed $M\log M$ and rate $rx$ on
$[0,1]$.  If $q_M=(r/a)\log M+y_M$, $y_M\to y$, then
$M^{-1}F_M(q_M)\to\max_{[0,1]}g_y$, and under $\PP_{q_M}$ both $X_M$ and
$D_M=l/M$ satisfy LDPs with speed $M$ and rate $J_y(x)=\max g_y-g_y(x)$.  For
every $\eta>0$, $\PP_{q_M}(\abs{X_M-D_M}>\eta)\le\exp(-c_\eta M\log M)$.
\end{proposition}

\begin{proof}
The first LDP follows by dividing Proposition~\ref{prop:A-count} by $M\log M$.
In the critical window, on $\{\abs{X_M-x}\le w_M\}$ we have
$q_MU_H=rxM\log M+ayxM+o(M)$ uniformly, hence uniformly in $x$
\begin{equation}\label{eq:A-window}
 \log\E_0\big[\one\{\abs{X_M-x}\le w_M\}e^{q_MU_H}\big]=Mg_y(x)+o(M).
\end{equation}
Lower bounds for open sets use one window inside the set; upper bounds for
closed sets cover $[0,1]$ by $O(1/w_M)$ windows and use continuity of $g_y$.
Applying this to $[0,1]$ gives $M^{-1}F_M(q_M)\to\max g_y$ and hence the rate
$J_y$ for $X_M$.  For the last claim, in \eqref{eq:A-decomp} the unnormalized
$\PP_{q_M}$-mass of $\{V>aM\eta\}$ is at most
$\sum_lW_M(l)e^{q_Mal}\exp(O(M^\beta)-(\theta\log M-q_M)aM\eta)$, and
$\sum_lW_M(l)e^{q_Mal}=e^{O(M)}$ by Lemma~\ref{lem:A-moments}(iii); since
$F_M(q_M)=O(M)$ and $\theta>r/a$ the bound is $\exp(-(\theta-r/a)a\eta M\log M+O(M))$.
The LDP for $D_M$ follows from the one for $X_M$ by this exponential
equivalence.
\end{proof}

\subsection{Unreachable pressures and the coexistence centre}

The function $g_y=g+ayx$ is $S(x)+v\Delta x$ in the case $\alpha=1$, $\beta=r-1$,
$D=r$, $A=0$, $B=r$, $\Delta=a$, $v=y$ of Lemma~\ref{lem:coexist-general}.  Thus
$g_y'(x)=ay-\log\{x(1-x)^{r-1}\}$, $g_y''(x)=(rx-1)/(x(1-x))$, the maximizer is
the smaller root of $x(1-x)^{r-1}=e^{ay}$ for $y<y_c$, it is $1$ for $y>y_c$,
and both $x_r$ and $1$ for $y=y_c$, where
$ay_c=\log\{x_r(1-x_r)^{r-1}\}$.

\begin{proposition}[Theorem~\ref{thm:A}(c)]\label{prop:A-gap}
For compact $K\subset(x_r,1)$ there is $c_K>0$ with
$\sup_{q\in\R}\PP_q(X_M\in K)\le e^{-c_KM}$ for large $M$.
\end{proposition}

\begin{proof}
Let $q_0=(r/a)\log M+y_c$ and choose small neighbourhoods $N_-$ of $x_r$ and
$N_+$ of $1$ with $N_-<K<N_+$ (as sets of reals).  By
Proposition~\ref{prop:A-LDP}, $\PP_{q_0}(X\in K)\le e^{-2cM}$ while
$\PP_{q_0}(X\in N_\pm)\ge e^{-cM}$ for large $M$.  For $q\ge q_0$ the ratio
$\PP_q(K)/\PP_q(N_+)$ does not increase, because tilting by $e^{(q-q_0)U_H}$
multiplies masses at larger $U_H$ by more; for $q\le q_0$ use $N_-$.  Hence
$\PP_q(K)\le\PP_q(K)/\PP_q(N_\pm)\le e^{-cM}$.
\end{proof}

\begin{proposition}[Theorem~\ref{thm:A}(d)]\label{prop:A-centre}
Fix $\theta\in(x_r,1)$ and $E_M=\{X_M>\theta\}$.  For large $M$ there is a
unique $q_M^\circ$ with $\PP_{q_M^\circ}(E_M)=\tfrac12$, and
$q_M^\circ=(r/a)\log M+y_c+o(1)$.  Under $\PP_{q_M^\circ}$,
$X_M\to x_r$ in probability conditionally on $E_M^c$ and $X_M\to1$
conditionally on $E_M$; for fixed $s\in\R$,
\[
 \PP_{q_M^\circ+s/M}(E_M)\longrightarrow\frac{e^{sa(1-x_r)}}{1+e^{sa(1-x_r)}},
\]
and the law of $X_M$ under $\PP_{q_M^\circ+s/M}$ converges to the two-point law on
$\{x_r,1\}$ with odds $1:e^{sa(1-x_r)}$.  Replacing $\theta$ by another
$\theta'\in(x_r,1)$ changes $q_M^\circ$ by $o(1/M)$.
\end{proposition}

\begin{proof}
For large $M$ both $E_M$ and $E_M^c$ have positive probability under $\PP_0$, and
$\frac{d}{dq}\log\frac{\PP_q(E_M)}{\PP_q(E_M^c)}=aM\big(\E_q[X\mid E_M]-\E_q[X\mid E_M^c]\big)>0$,
so $q\mapsto\PP_q(E_M)$ is continuous and strictly increasing; it tends to $0$
and $1$ as $q\to\mp\infty$. By Proposition~\ref{prop:A-LDP} and
Lemma~\ref{lem:coexist-general}, for fixed $y<y_c$ (resp.\ $y>y_c$)
$\PP_{(r/a)\log M+y}(E_M)\to0$ (resp.\ $1$).  Squeezing gives the asymptotics of
$q_M^\circ$.  Along any sequence with $q-(r/a)\log M\to y_c$,
Proposition~\ref{prop:A-LDP} applies with $y=y_c$, so $X_M$ concentrates on
$\{x_r,1\}$; with probability $\tfrac12$ on each side of $\theta$, this gives
the conditional limits and $X_M\Rightarrow\frac12(\delta_{x_r}+\delta_1)$ at
$q_M^\circ$.  Since $p_H=p_B+aX_M$ is bounded, re-tilting by
$e^{(s/M)\log Z_H}=e^{sp_H}$ is a bounded continuous reweighting of the
two-point limit, which gives the odds. Finally, for a
second threshold $\theta'$ the limits at $q_M^\circ\pm s/M$ show that
$\PP_q(X>\theta')$ crosses $\tfrac12$ between them for every $s>0$.
\end{proof}

We stress that the proposition does not assert equal weights at
$q=(r/a)\log M+y_c$: the $o(1)$ error in the location of $q_M^\circ$ is not
controlled, and at fixed $y=y_c$ the odds may oscillate with $M$.

\subsection{Complex zeros}

\begin{proposition}[Theorem~\ref{thm:A}(e)]\label{prop:A-zeros}
$M\mathfrak d_M\to\pi/(a(1-x_r))$; the zeros in the coordinate
$M(q-q_M^\circ)$ converge locally to $(2k+1)\pi i/(a(1-x_r))$, and zeros with
$M\abs{\im q}\le A$ have $M\abs{\re q-q_M^\circ}\le C_A$.
\end{proposition}

\begin{proof}
The local convergence is Lemma~\ref{lem:two-point-zeros} applied at
$q_M^\circ$.  Suppose zeros $q=u_M+i\xi_M/M$ with $\abs{\xi_M}\le A$ and
$M\abs{u_M-q_M^\circ}\to\infty$ along a subsequence.  We show that $p_H$
concentrates under $\PP_{u_M}$, which contradicts Lemma~\ref{lem:zeros}.  Pass to
a subsequence with $s_M=u_M-(r/a)\log M\to s\in[-\infty,\infty]$.  By
Lemma~\ref{lem:stoch-mono} (whose proof uses only the definition of $\PP_q$),
the law of $X$ is stochastically nondecreasing in $q$.  If $s=+\infty$
(resp.\ $-\infty$), then $u_M\ge(r/a)\log M+Y$ (resp.\ $\le$) eventually for
every fixed $Y$. For $Y\ne y_c$, by Proposition~\ref{prop:A-LDP} and
Lemma~\ref{lem:coexist-general}, under $\PP_{(r/a)\log M+Y}$ the variable $X$
concentrates at the maximizer of $g_Y$, which is $1$ for $Y>y_c$ and tends to $0$
as $Y\to-\infty$; with $0\le X\le1$ this forces $X\to1$ (resp.\ $X\to0$).  If
$s\ne y_c$ is finite, Proposition~\ref{prop:A-LDP} gives concentration at the
unique maximizer of $g_s$.  If $s=y_c$, then $X$ concentrates on $\{x_r,1\}$ by
Proposition~\ref{prop:A-LDP}.  If moreover $M(u_M-q_M^\circ)\to+\infty$, then for
every $s'>0$ eventually $u_M\ge q_M^\circ+s'/M$, so by monotonicity and
Proposition~\ref{prop:A-centre} $\liminf\PP_{u_M}(E_M)\ge
e^{s'a(1-x_r)}/(1+e^{s'a(1-x_r)})$; letting $s'\to\infty$ gives $X\to1$.  If
$M(u_M-q_M^\circ)\to-\infty$, the same argument with $s'\to-\infty$ gives
$\PP_{u_M}(E_M)\to0$ and $X\to x_r$.  In every case the variance tends to
zero, so $M\cdot\mathrm{dist}(u_M,\text{zeros})\to\infty$ by
Lemma~\ref{lem:zeros}, a contradiction.  This proves the localization of the
zeros.  With $A=2\pi/(a(1-x_r))$, the zeros with $M\abs{\im q}\le A$ lie, in
the coordinate $M(q-q_M^\circ)$, in a fixed compact box, where they converge to
$\pm\pi i/(a(1-x_r))$ and to no other point; hence
$M\mathfrak d_M\to\pi/(a(1-x_r))$.
\end{proof}

\subsection{What coexists}\label{sec:A-saturation}

Let $\mathcal A_M$ be the event that every component is one-sheet; then
$\{X_M=1\}=\mathcal A_M$ under (R). Indeed, equality of the pressure with
$p_G$ forces every component to have that pressure by Lemma~\ref{lem:ruozzi}.
If such a component had type $i$ of degree $d>1$, then for $m$ divisible
by $d$ the cover made of $m/d$ copies of it would contribute to
$R_m((r/a)\log m)$ at least
$\exp\{(1-1/d)m\log m+O(m)\}$ by Lemma~\ref{lem:orbit}, contradicting (R).
Convergence $X_M\to1$ is weaker.

\begin{proposition}\label{prop:saturation}
\textup{(i)} Assume (R) and in addition that some $\xi>0$ satisfies
$U_H\le ma(1-1/r-\xi)$ for every $m$-sheeted cover without one-sheet components.
Then $\PP_q(E_M\setminus\mathcal A_M)\to0$ whenever
$q-(r/a)\log M\to y_c$.  This additional condition holds at sufficiently low
temperature if $r\ge3$ or $h\ne0$.
\textup{(ii)} Let $G$ consist of two cycles of length $\ge3$ sharing exactly one
vertex, in zero field, with couplings constant on each cycle.  There are
couplings in the low-temperature range of Theorem~\ref{thm:A}(i) for which
$\PP_q(\mathcal A_M)\to0$ along $q=(2/a)\log M+O(1)$; in particular
$\PP_{q_M^\circ}(E_M)=\tfrac12$ while $\PP_{q_M^\circ}(\mathcal A_M)\to0$.
\end{proposition}

\begin{proof}
(i) The ratio of the weight of configurations with exactly $m\ge2$ sheets outside
one-sheet components to the weight of $\mathcal A_M$ is
$(M)_m(m!)^{r-1}e^{-qam}R_m(q)$.  Bound $R_m$ at $(r/a)\log m$ by (R) and use
the extra condition only for the part of the tilt beyond $(r/a)\log m$; the
logarithm is at most $-r\xi m\log(M/m)+O(m)$, so for $\epsilon_0$ small
enough the ratios for $m\le\epsilon_0M$ are bounded by $e^{-m}$ and
tend to zero termwise. For $m>\epsilon_0M$, $E_M$ requires
$X$ near $1$ with $D_M\le1-\epsilon_0$, which is exponentially unlikely by
Proposition~\ref{prop:A-LDP}.  At low temperature, with $b_*=\log(1+z^n)$ after a
spin flip ($0<z\le1$), $a\to b_*$; Lemma~\ref{lem:lt-excess} with
$u\abs E<b_*/8$ bounds the excess per sheet of components with at least $K$
vertices by $b_*/8+o(1)$, and a connected $d$-sheeted cover with $d\ge2$ has
excess per sheet tending to $d^{-1}\log(1+z^{nd})\le b_*/2$, strictly if
$z<1$; both are below $a(1-1/r)$ uniformly if $r\ge3$ or $z<1$.

(ii) Put $C=2^n\prod_{e\in E}\cosh J_e$ and define
$W_H=Z_H/C^M$, $W_G=Z_G/C$ and $W_B=e^{p_B}/C$.
Let $\alpha,\beta$ be the monodromies of the two cycles and $p,s\in(0,1)$
the products of $\tanh J_e$ along them. Summing over all spins except
those above the shared vertex gives
$W_H=\E_x\prod_{i=1}^M(1+px_ix_{\alpha(i)})(1+sx_ix_{\beta(i)})$ with i.i.d.\
uniform signs $x_i$ on the shared vertex.  Then $W_G=(1+p)(1+s)$, and for
$\alpha$ an $M$-cycle $W_H\le(1+s)^M(1+p^M)$; since $p_B\le p_H$ for every cover
(Section~\ref{sec:prelim}), letting $M\to\infty$ gives $W_B\le1+s$ and
$a\ge\log(1+p)$.  Fix $s<1$ close
to $1$ and then $p<1$ closer to $1$, so that
$L:=\log\frac{(1+s)^2}{1+s^2}<\log(1+p)\le a$ (note $L<\log2$).  If $\alpha$ is
the identity and $\beta$ a transposition, $W_H/W_G^M=e^{-L}$.  The tilted weight
of this family relative to $\mathcal A_M$ is $\binom M2e^{-qL}=M^{2-2L/a+o(1)}\to\infty$
for $q=(2/a)\log M+O(1)$.
\end{proof}

\begin{remark}\label{rem:A-from-C}
Under (R), connected $m$-sheeted covers with $m\ge2$ have no one-sheet component,
so $A_m(q)\le R_m(q)$ and $L_\con(r/a+\epsilon)=0$, i.e.\ $\sigma>r/a$.  Moreover,
a connected type $i$ with $d_i\ge2$ and $(r/a)\Delta_i\ge b_i$ would, by
iterating it along $M\in d_i\N$ (Lemma~\ref{lem:typeiter} with no one-sheet
component left over), give
$\log R_M((r/a+\epsilon)\log M)\ge\epsilon\Delta_iM\log M+O(M)$, contradicting (R); hence $(r/a)\Delta_i<b_i$ for all such types, $\tau=r/a<\sigma$
and $G$ is the only active type.  Thus Theorem~\ref{thm:C} applies with $m=1$,
and Section~\ref{sec:C-check} verifies that it reproduces Theorem~\ref{thm:A}(d),(e).
\end{remark}

\section{General positive couplings: proof of Theorem~\ref{thm:B}}\label{sec:B}

In this section $G$ is finite, connected and simple with $r\ge2$, the couplings
are arbitrary finite positive numbers and the common real field is fixed.  No
residual estimate is assumed.  Recall $L$, $L_\con$, $\tau$, $\sigma$ from the
introduction and the type notation $d_i,a_i,p_i,\Delta_i,b_i$.  By
Lemma~\ref{lem:shortcycle}, $\Delta_i>0$ for every type (a finite cover of a
graph with $r\ge1$ contains a cycle).

\subsection{Iterating one type}

\begin{lemma}\label{lem:typeiter}
For every type $i$ and $t\ge0$,
$\liminf_M(M\log M)^{-1}\log\E_0\big[\one_{\mathcal E_i}e^{t\log M\,U_H}\big]\ge t\Delta_i-b_i$,
where $\mathcal E_i$ is the event that all components are of type $i$ except at
most $d_i-1$ one-sheet components.  Consequently $L(t)\ge\max(0,t\Delta_i-b_i)$
and, for every $s>0$, $s\Delta_i\le L(s)+b_i$.
\end{lemma}

\begin{proof}
Write $M=d_il+\rho$ with $0\le\rho<d_i$.  By Lemma~\ref{lem:orbit} the event has
probability $(M!)^{1-r}/(l!\,a_i^l\,\rho!)$, whose logarithm is
$-b_iM\log M+O(M)$, and on it $U_H\ge ld_i\Delta_i$.
\end{proof}

\subsection{Subcritical connected moments}

\begin{proposition}\label{prop:subcritical}
Suppose $L_\con(s)=0$ for some $s>0$.  Then for every $0<t<s$ there is
$\delta>0$ with
\[
 \sup_{0\le q\le t\log M}\abs{\log A_M(q)}=O(M^{1-\delta}).
\]
Moreover, under the connected law tilted by $Z_H^q$, $0\le q\le t\log M$,
$\PP\{U_H\ge u\}\le e^{-cu\log M}$ for $u\ge M^{1-\delta}$.
\end{proposition}

The proof needs two lemmas proved in Appendix~\ref{app:loc}.  Let $k=k_R(H)$
and $F$ a minimum cut set of cycles of length $\le R$.

\begin{itemize}
\item \emph{Localization} (Lemma~\ref{lem:app-localize}).  For every $\epsilon>0$
there are $L_\epsilon$ and $C,c>0$ such that if a cover $H'$ of $G$ (any number
of sheets) contains marked edges $F'$ whose radius-$L_\epsilon$ neighbourhood
is isomorphic over $G$, with marks, to that of $F$ in $H$, then
$U_H\le U_{H'}+\epsilon k+CM\log(2M)e^{-cR}$; moreover
$U_H\le Ck+CM\log(2M)e^{-cR}$.
\item \emph{Compression} (Lemma~\ref{lem:app-compress}).  For $L\ge0$ let
$C_L=2\sum_{j\le L}\Delta_G^j$.  For $k\ge1$ and $3C_Lk\le m\le M$, every event
$\mathcal E$ of connected $M$-sheeted covers with a chosen $k$-edge set $F(H)$
can be mapped to an event $\mathcal E'$ of connected $m$-sheeted covers
preserving the marked radius-$L$ neighbourhoods, such that for nonnegative
weights with $w(H)\le e^Bw'(H')$ on corresponding pairs,
$\E_0^{(M)}[\one_{\mathcal E}w]\le\exp\{B+A_{G,L}k(1+\log(M/k))\}\E_0^{(m)}[\one_{\mathcal E'}w']$.
\end{itemize}

\begin{proof}[Proof of Proposition~\ref{prop:subcritical}]
Let $R=\lfloor\alpha\log M\rfloor$.  By Lemma~\ref{lem:cutcount} and
\eqref{eq:absorb} we may choose $\alpha,\beta_0>0$ such that
$\PP_0^{(M)}(k_R=k)\le e^{-k\log M/2}$ for $k\ge M^{1-\beta_0}$.  Choose $b>0$ with
$tb<1/4$ and $\eta>0$ with $t+3\eta<s$; then $\epsilon>0$ with $2s\epsilon<\eta
b/2$, its radius $L=L_\epsilon$, $D=3C_L$, $A=A_{G,L}$; there is $\gamma>0$ with
$CM\log(2M)e^{-cR}=O(M^{1-\gamma})$.  Finally choose $\beta>0$ with
$\beta<\min(\beta_0,\gamma)$, $s(1-\beta)>t+2\eta$ and $A\beta<\eta b/4$.  All
constants are fixed before $M$.  We bound $A_M(t\log M)$; since $A_M(0)\le
A_M(q)\le A_M(t\log M)$ and $A_M(0)\to1$ (Lemma~\ref{lem:connprob}) this
suffices.

If $k<M^{1-\beta}$, localization gives $U_H=O(M^{1-\beta})$ and a contribution
$\exp(O(M^{1-\beta}\log M))$.  If $k\ge M^{1-\beta}$ and $U_H<bk$, the
contribution of each $k$ is at most $e^{tbk\log M-k\log M/2}\le e^{-k\log M/4}$.
If $k\ge M^{1-\beta}$, $U_H\ge bk$ and $Dk>M$, then
$e^{t\log M\,U_H}\le e^{-(s-t)bk\log M}e^{s\log M\,U_H}$ and the contribution is at
most $e^{-(s-t)bk\log M}A_M(s\log M)\le e^{-(s-t)bk\log M/2}$, since
$\log A_M(s\log M)=o(M\log M)$ and $k>M/D$.  Finally, if $Dk\le M$, let $m=Dk$
and compress.  On corresponding pairs localization gives
$U_H\le U_{H'}+\epsilon k+O(M^{1-\gamma})$, and $M^{1-\gamma}\le\epsilon k$ for
large $M$ because $k\ge M^{1-\beta}$ and $\beta<\gamma$; thus
$U_{H'}\ge U_H-2\epsilon k$.  Since $\log m\ge(1-\beta)\log M$, by the choice of
constants
\[
 s\log m\,U_{H'}-t\log M\,U_H\ge(s(1-\beta)-t)bk\log M-2s\epsilon k\log M\ge\eta bk\log M.
\]
The weighted compression with $w=e^{t\log M\,U}$, $w'=e^{s\log m\,U}$ and
$B=-\eta bk\log M$ bounds the contribution by
$\exp\{-\eta bk\log M+Ak(1+\log(M/k))\}A_m(s\log m)\le e^{-\eta bk\log M/2}$,
using $\log A_m(s\log m)=o(m\log m)=o(k\log M)$ uniformly for $m\ge DM^{1-\beta}$
and $A\beta<\eta b/4$.  Summing over $k\le\abs EM$ proves the first claim with
$\delta=\beta/2$.  The second follows from the first applied at some $t'\in(t,s)$
(decreasing $\delta$ to the exponent obtained for $t'$, which also serves for
$t$) and Markov's inequality:
$\PP\{U_H\ge u\}\le e^{-(t'-t)u\log M}A_M(t'\log M)/A_M(q)
\le e^{-(t'-t)u\log M+O(M^{1-\delta})}$, and $M^{1-\delta}=o(u\log M)$ for
$u\ge M^{1-\delta}$.
\end{proof}

The proposition fails at the boundary $s=t$: in the hierarchical models of
Proposition~\ref{prop:cons:counterexample} one has $\tau=\sigma$ and
$M^{-1}\log A_M(\sigma\log M)\to1$.

\begin{proposition}[Relations of the tilted permutations]\label{prop:words}
Under the hypothesis of Proposition~\ref{prop:subcritical} and $0\le q\le t\log M$
there are $\alpha_1,\delta_1,c_1>0$ such that, under the connected law tilted by
$Z_H^q$, the probability that some nontrivial reduced word $w$ of length at
most $\alpha_1\log M$ in $\pi_1,\dots,\pi_r$ fixes at least $M^{1-\delta_1}$
points is at most $\exp(-c_1M^{1-\delta}\log M)$.
\end{proposition}

\begin{proof}
Replacing each letter by the corresponding fundamental closed walk of length
$\le2n-1$ and reducing cyclically gives a nonempty cyclically non-backtracking
closed walk of length $\le l=(2n-1)\abs w$ in $G$ with as many closed lifts as $w(\pi)$ has fixed points.
Indeed, deleting a conjugating path in cyclic reduction relabels the
starting fibre by a bijection.  Each lift contains a simple cycle of length $\le l$, and a
vertex lies on at most $l$ of these lifts, so there are at least
$\abs{\Fix(w(\pi))}/l^2$ vertex-disjoint ones.  By
Lemma~\ref{lem:shortcycle}, $2U_H\ge(d_0^l/l^2)\abs{\Fix(w(\pi))}$ for each such word.  Choose
$\alpha_1,\delta_1$ with $\delta_1+(2n-1)\alpha_1\log(1/d_0)<\delta$ and apply the
tail bound of Proposition~\ref{prop:subcritical}.
\end{proof}

In particular approximate actions of any finitely presented group on the
sheets, in which a fixed freely nontrivial relation holds at a positive fraction of the points,
are exponentially unlikely at speed $M\log M$ in the subcritical connected
regime; compare the fixed-point statistics of words in random permutations
\cite{linialPuder2009words,puderparzanchevski2015measure}.  This does not
assert that such approximate actions can be repaired to exact ones.

\subsection{The leading term below \texorpdfstring{$\sigma$}{sigma}}

\begin{proposition}\label{prop:B-formula}
$0<\tau\le\sigma<\infty$.  For $0\le t<\sigma$ the limit of
$F_M(t\log M)/(M\log M)$ exists and equals
$L(t)=\max\{0,\sup_i(t\Delta_i-b_i)\}$, and $\tau=\min\{\sigma,\inf_ib_i/\Delta_i\}$.
For $[0,t_0]\subset[0,\sigma)$ there are $d_*$ and $\kappa>0$ with
$t\Delta_i-b_i\le-\kappa$ for all $t\le t_0$ and all types with $d_i>d_*$.
\end{proposition}

\begin{proof}
$\tau>0$ is Lemma~\ref{lem:tau-positive}.  For $\sigma<\infty$, consider the
event that $\pi_1=\mathrm{id}$ and $\pi_2$ is an $M$-cycle, of probability
$1/(M!\,M)$: the cover is connected and contains $M$ vertex-disjoint lifts of
the first fundamental cycle, so $U_H\ge cM$ by Lemma~\ref{lem:shortcycle} and
$L_\con(t)\ge tc-1>0$ for large $t$.  Since $A_M\le\E_0e^{qU_H}$, $L\ge
L_\con$ and $\tau\le\sigma$; Lemma~\ref{lem:typeiter} gives $\tau\le\inf_ib_i/\Delta_i$.

Fix $t_0<s<\sigma$.  A connected type with $d_i=d$ contributes at least
$(d!)^{1-r}d^{sd\Delta_i}/a_i$ to $A_d(s\log d)$; with $a_i\le d$ and
$L_\con(s)=0$ this gives $s\Delta_i\le r-1+o(1)$ uniformly over types with
$d_i=d\to\infty$.  Hence $t\Delta_i-b_i\le(t_0/s-1)(r-1)+o(1)$ for $t\le t_0$,
which is the last claim; there are finitely many types with $d_i\le d_*$.

For the upper bound let $v$ be the right side of the formula at $t\le t_0$ and
$D_i=r-1+v-t\Delta_i$, so that $d_iD_i\ge-1$.  By Lemma~\ref{lem:orbit},
\[
 e^{-vM\log M}\E_0e^{t\log M\,U_H}=(M!)^{1-r}M^{(r-1)M}\,[z^M]\exp\Big(\sum_iM^{-d_iD_i}z^{d_i}/a_i\Big).
\]
For each $d$, $\sum_{d_i=d}d^{-dD_i}/a_i=(d!)^{r-1}d^{-d(r-1+v)}A_d(t\log d)\le e^{Cd}$
by Proposition~\ref{prop:subcritical} (applied with $t<s$), and
$M^{-dD_i}\le(M/d)d^{-dD_i}$ because $dD_i\ge-1$.  Evaluating the coefficient at
$z=e^{-C-1}$ gives $[z^M]\exp(\cdots)\le e^{(C+1)M}\exp(M\sum_de^{-d}/d)$, so
$F_M(t\log M)\le vM\log M+O(M)$.  The lower bound is Lemma~\ref{lem:typeiter}
together with $U_H\ge0$.  For $t<\sigma$, $L(t)=0$ iff $t\Delta_i\le b_i$ for all
$i$, which gives the formula for $\tau$.
\end{proof}

\subsection{The second-order term at the first kink}

From now on assume $\tau<\sigma$.  Then $\tau=\inf_ib_i/\Delta_i$, and by
Proposition~\ref{prop:B-formula} the infimum is attained by a nonempty finite set
$\mathcal A$ of \emph{active} types, $\tau\Delta_i=b_i$; all other types satisfy
$\tau\Delta_i\le b_i-\kappa_0$ for some $\kappa_0>0$.  Just to the right of
$\tau$, $L(t)=\max_{i\in\mathcal A}(t\Delta_i-b_i)$.

For fractions $x=(x_i)_{i\in\mathcal A}$, $x_i\ge0$, $y=1-\sum_ix_i\ge0$, put
\begin{equation}\label{eq:first-kink-S}
 \mathcal S(x)=(r-1)(1-y+y\log y)+\sum_{i\in\mathcal A}\frac{x_i}{d_i}\Big(1-\log\frac{a_ix_i}{d_i}\Big),
 \qquad P(x)=p_B+\sum_{i\in\mathcal A}x_i\Delta_i .
\end{equation}

\begin{proposition}\label{prop:first-kink}
Assume $\tau<\sigma$.  For every continuous $f:\R\to\R$,
\[
 \lim_{M\to\infty}\frac1M\log\E_0\exp\{\tau\log M\,U_H+Mf(p_H)\}
 =\max_{x}\{\mathcal S(x)+f(P(x))\}.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:orbit} the expectation equals
$e^{(r-1)M+O(\log M)}\sum\prod_i(c_i^{m_i}/m_i!)e^{Mf(p_H)}$ over all multisets
$(m_i)$ with $\sum d_im_i=M$, where
$c_i=M^{-d_iD_i}/a_i$ and $D_i=r-1-\tau\Delta_i$; active types have $d_iD_i=-1$,
i.e.\ $c_i=M/a_i$, and $d_iD_i\ge-1$ for all types.  By
Proposition~\ref{prop:B-formula} at some $s\in(\tau,\sigma)$ we may fix $L_0$ and
$\eta>0$ such that $D_i\ge2\eta$ for $d_i>L_0$; the finitely many inactive types
with $d_i\le L_0$ satisfy $d_iD_i\ge-1+\eta$.

\emph{Active part.}  With $x_i=d_im_i/M$, Stirling's formula gives uniformly
\[
 \log\prod_{i\in\mathcal A}\frac{(M/a_i)^{m_i}}{m_i!}
 =M\sum_{i\in\mathcal A}\frac{x_i}{d_i}
       \left(1-\log\frac{a_ix_i}{d_i}\right)+O(\log M).
\]

\emph{Inactive part.}  Write $b=r-1$.  Choose
$\tau<t<u<s<\sigma$ so close to $\tau$ that on the inactive types
\[
 d_i(b-t\Delta_i)\ge -1+\eta,\qquad
 b-t\Delta_i\ge\eta\quad(d_i>L_0)
\]
after decreasing $\eta$ if necessary.  This uses the uniform bound on the
large types, the finiteness of the remaining types and boundedness of
$\Delta_i$.  We use the extra tilt $t$ to control the pressure and the
further margin $u$ to control the number of types.

For $0\le k\le M$ and $v\in\{\tau,t\}$ put
\[
 B_d(v)=\sum_{\substack{i\notin\mathcal A\\d_i=d}}
       \frac{M^{-d(b-v\Delta_i)}}{a_i},\qquad
 W_k(v)=[z^k]\exp\Big(\sum_{1\le d\le k} B_d(v)z^d\Big).
\]
We claim, uniformly in $k$, with $y=k/M$,
\begin{equation}\label{eq:inactive-coefficient}
 W_k(v)\le\exp\{bM(y\log y-y)+o(M)\}.
\end{equation}
The case $k=0$ is immediate.  Fix $0<\epsilon<1$ and put
$Y=\max(y,\epsilon)$.  For $L_0<d\le k$ write
$J_d(a)=(d!)^b d^{-bd} A_d(a\log d)$, where $a=t,u$.
By Proposition~\ref{prop:subcritical} at $u<s$ and Stirling,
$J_d(a)\le\exp(-bd+o(d))$.  If $d\ge M^{t/u}$ then
$M^v\le d^u$, so $B_d(v)\le(d/M)^{bd}J_d(u)\le Y^{bd}J_d(u)$.
If $d<M^{t/u}$, retain the factor $(d/M)^{d(b-v\Delta_i)}$
when replacing $M$ by $d$.  This gives
\[
 B_d(v)\le M^{-\eta(1-t/u)d}J_d(t)\le Y^{bd}J_d(t)
\]
for all sufficiently large $M$, depending only on $\epsilon$.
At $z=e^{b-\epsilon}Y^{-b}$ the sum over $d>L_0$ in the exponential
is therefore bounded by $\sum_d\exp(-\epsilon d+o(d))<\infty$.
The terms $d\le L_0$ contribute $O_\epsilon(M^{1-\eta})$.
Bounding the coefficient by the value at $z$ times $z^{-k}$ gives
\[
 \log W_k(v)\le bM(y\log y-y)+
          \epsilon M+bM y\log(Y/y)+o_\epsilon(M).
\]
Since $y\log(Y/y)\le\epsilon/e$, this proves
\eqref{eq:inactive-coefficient} by letting $\epsilon$ decrease to zero.

For fixed active multiplicities, the inactive sheets have total size
$k=My$ and pressure gain $V=\sum_{i\notin\mathcal A}m_i d_i\Delta_i$.
The weight at $\tau$ of terms with $V\ge\delta M$ is at most
$M^{-(t-\tau)\delta M} W_k(t)$ for each fixed $\delta>0$.
This remains negligible after inserting the bounded test on the compact
pressure range.  Otherwise $p_H=P(x)+V/M$ differs from $P(x)$ by at most
$\delta$.  Apply \eqref{eq:inactive-coefficient} at $\tau$, multiply by
the active part and the common prefactor, and sum over at most
$(M+1)^{|\mathcal A|}$ active multiplicity vectors.  Uniform continuity
of $f$ and then $\delta\downarrow0$ give the upper bound.

\emph{Lower bound.}  Fix $x$ with $y>0$, take
$m_i=\lfloor x_iM/d_i\rfloor$ for the active types and put all
$k=yM+O(1)$ remaining sheets in one connected component.  For large $M$
its type is inactive.  Under the uniform $k$-sheet law the event that
the cover is connected and $U_H/k\le\delta$ has probability $1-o(1)$
by Lemma~\ref{lem:connprob} and Proposition~\ref{prop:subcritical} at
$q=0$.  Its tilt weight is at least one.  Thus its contribution to
$W_k(\tau)$ is at least
\[
 (k!)^b M^{-bk}(1-o(1))=\exp\{bM(y\log y-y)+o(M)\}.
\]
Inserting the active factors and then sending $\delta$ to zero gives
$\mathcal S(x)+f(P(x))$.  The face $y=0$ follows by continuity.

The same bounds hold jointly for pressure and active fractions.
Indeed, write $X_{M,i}=d_i m_i/M$ for $i\in\mathcal A$.
Replacing $f(p_H)$ by a continuous $f(p_H,X_M)$ leaves every
inactive estimate unchanged, since $X_M$ is fixed in each inner sum.
In the lower bound $X_M\to x$. Thus the limit is
$\max_x\{\mathcal S(x)+f(P(x),x)\}$.
\end{proof}

\begin{remark}
The proposition says that, at the first transition, the wiring entropy at speed
$M$ consists of a residual tree-phase part, which behaves as if it had no
pressure gain, and the active finite components.  This is the decisive use of
$\tau<\sigma$: Proposition~\ref{prop:subcritical} is applied at tilts in
$(\tau,\sigma)$ to connected covers of every size.  If only one-sheet components are active,
$x=(p-p_B)/a$ and $\mathcal S=g$, the function of Theorem~\ref{thm:A}.
\end{remark}

\subsection{After the first transition}

Two general facts about the tilted laws are used repeatedly from now on.

\begin{lemma}[Stochastic monotonicity]\label{lem:stoch-mono}
For real $q\le q'$ and every $c\in\R$, $\PP_q(p_H>c)\le\PP_{q'}(p_H>c)$ and
$\PP_q(p_H<c)\ge\PP_{q'}(p_H<c)$.
\end{lemma}

\begin{proof}
$\PP_{q'}(p_H>c)=\E_q[\one\{p_H>c\}e^{(q'-q)Mp_H}]/\E_q[e^{(q'-q)Mp_H}]$, and two
nondecreasing functions $\varphi,\psi$ of one real random variable $X$ satisfy
$\E[\varphi(X)\psi(X)]\ge\E\varphi(X)\,\E\psi(X)$, since
$(\varphi(X)-\varphi(X'))(\psi(X)-\psi(X'))\ge0$ for an independent copy $X'$.
\end{proof}

\begin{lemma}[From Laplace limits to concentration]\label{lem:laplace-ld}
Let $X_M$ be random variables with values in a compact interval $I$, and let
$S:I\to[-\infty,\infty)$ be upper semicontinuous and not identically $-\infty$.
Suppose that for every continuous $f:I\to\R$
\[
 \lim_{M\to\infty}\frac1M\log\E e^{Mf(X_M)}=\max_I(S+f)-\max_IS .
\]
Then for closed $F\subseteq I$ and open $O\subseteq I$
\[
 \limsup_M\frac1M\log\PP(X_M\in F)\le\sup_FS-\max_IS,\qquad
 \liminf_M\frac1M\log\PP(X_M\in O)\ge\sup_OS-\max_IS
\]
($\sup\emptyset=-\infty$).  In particular, if $\mathcal M$ is the set of
maximizers of $S$, then for every $\eta>0$ there is $c_\eta>0$ with
$\PP(\mathrm{dist}(X_M,\mathcal M)\ge\eta)\le e^{-c_\eta M}$ for large $M$.
\end{lemma}

\begin{proof}
For $C>0$ let $f_C=-C\min\{1,\mathrm{dist}(\cdot,F)\}$, so $\one_F\le e^{Mf_C}$
and the upper bound holds with $\max_I(S+f_C)$ in place of $\sup_FS$.  Let $u_C$
be a maximizer of the upper semicontinuous function $S+f_C$ on $I$.  If
$\max(S+f_C)\ge-K$ for all $C$, then $\mathrm{dist}(u_C,F)\le(\max S+K)/C$, every
limit point $u$ of $u_C$ lies in $F$, and $S(u)\ge\limsup S(u_C)\ge
\limsup\max(S+f_C)$; hence $\lim_{C\to\infty}\max(S+f_C)\le\sup_FS$ in all
cases.  For the lower bound let $u\in O$ with $S(u)>-\infty$, choose $\rho>0$
with $[u-\rho,u+\rho]\cap I\subseteq O$ and $C>\max S-S(u)$, and let
$f=-C\min\{1,\abs{\cdot-u}/\rho\}$.  Then $e^{Mf}\le\one_O+e^{-CM}$, so
$\liminf M^{-1}\log(\PP(X_M\in O)+e^{-CM})\ge S(u)-\max S>-C$, which gives
$\liminf M^{-1}\log\PP(X_M\in O)\ge S(u)-\max S$.  The last statement is the
upper bound for $F=\{\mathrm{dist}(\cdot,\mathcal M)\ge\eta\}$, on which the
upper semicontinuous $S$ attains a maximum smaller than $\max S$.
\end{proof}

Assume $\tau<\sigma$ for the rest of this section.  Let $i_0$ be an active type
with the largest $\Delta_i$ among active types and $d_0=d_{i_0}$.  (Active types
with equal $\Delta_i$ have equal $b_i$, hence equal $d_i$.)  Since $\Delta_i\le
a=p_G-p_B$ for all types (Lemma~\ref{lem:ruozzi}), every inactive type has
$t\Delta_i-b_i\le-\kappa_0+(t-\tau)a<0$ for $t<\tau+\kappa_0/a$, while the
active lines $(t-\tau)\Delta_i$ are nonnegative for $t\ge\tau$.  Hence by
Proposition~\ref{prop:B-formula}, with $\tau_1=\min\{\sigma,\tau+\kappa_0/a\}$,
\begin{equation}\label{eq:first-right-line}
 L(t)=t\Delta_{i_0}-b_{i_0}\qquad(\tau\le t<\tau_1).
\end{equation}
We call $(\tau,\tau_1)$ the \emph{first right line}.  Write
\[
 \Psi_M(t)=\frac{\log\E_0Z_H^{t\log M}}{M\log M},\qquad
 U(t)=\limsup_M\Psi_M(t)=L(t)+tp_B,\qquad B_i(t)=tp_i-b_i,
\]
so that Lemma~\ref{lem:typeiter} reads $\liminf_M\Psi_M(t)\ge B_i(t)$ for every
type $i$ and every $t\ge0$; in particular $B_i\le U$.  $U$ is convex.  When the
limit exists we write $\Phi(t)=\lim\Psi_M(t)$.

\begin{proposition}\label{prop:after-tau}
Assume $\tau<\sigma$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $t>\tau$ the limit $\Phi(t)=\lim_M\Psi_M(t)$ exists and
\[
 \Phi(t)=\max\{tp_i-b_i:\ d_i\le d_0\},
\]
a maximum over finitely many types; every type active at some $t>\tau$ (i.e.\
with $B_i(t)=\Phi(t)$) has $d_i\le d_0$.  $\Phi$ has at most $d_0-1$ kinks in
$(\tau,\infty)$, the costs $b_i$ of the lines effective on open intervals are
rational and strictly increase from kink to kink, and the last line has slope
$p_G$.
\item For every $t>\tau$ let $A(t)$ be the set of types active at $t$,
$\Sigma_t$ the simplex of $x=(x_i)_{i\in A(t)}$, $x_i\ge0$, $\sum_ix_i=1$, and
\[
 G_t(x)=r-1+\sum_{i\in A(t)}\frac{x_i}{d_i}\Big(1-\log\frac{a_ix_i}{d_i}\Big),\qquad
 P(x)=\sum_{i\in A(t)}x_ip_i .
\]
Then for every continuous $f:\R\to\R$
\begin{equation}\label{eq:after-laplace}
 \lim_{M\to\infty}\frac1M\log\E_0\exp\big\{M\log M\,(tp_H-\Phi(t))+Mf(p_H)\big\}
 =\max_{x\in\Sigma_t}\{G_t(x)+f(P(x))\}.
\end{equation}
The function $S_t(p)=\max\{G_t(x):x\in\Sigma_t,\ P(x)=p\}$ is finite,
continuous and strictly concave on $P(\Sigma_t)=[\Phi'_-(t),\Phi'_+(t)]$.  For
$y\in\R$, $G_t+yP$ has a unique maximizer $x_t(y)$ on $\Sigma_t$, given by
$x_{t,i}(y)=(d_i/a_i)\exp\{d_i(yp_i-\rho_t(y))\}$ with $\rho_t(y)$ fixed by
$\sum_ix_{t,i}(y)=1$; if $t$ is a kink, $\pi_t(y)=P(x_t(y))$ increases strictly
from $\Phi'_-(t)$ to $\Phi'_+(t)$ as $y$ runs over $\R$, and otherwise
$\pi_t\equiv\Phi'(t)$.
\item Let $t>\tau$ and $q_M=t\log M+y_M$ with $y_M\to y\in\R$.  Then for every
$\eta>0$ there is $c>0$ with $\PP_{q_M}(\abs{p_H-\pi_t(y)}\ge\eta)\le e^{-cM}$
for large $M$.  Moreover, for every $t_0>\tau$ and every real sequence
$q_M\ge t_0\log M$, the variance of $p_H$ under $\PP_{q_M}$ tends to zero, and
\[
 M\inf\{\abs{\im q}:\ \E_0Z_H^q=0,\ \re q\ge t_0\log M\}\longrightarrow\infty .
\]
\end{enumerate}
\end{proposition}

The proof rests on an exact splitting of the moment according to the
components with few sheets.

\begin{lemma}[Splitting off small components]\label{lem:split}
Let $D\ge2$ and let $\mathcal T$ be the finite set of types with $d_i<D$.  For
a vector $l=(l_i)_{i\in\mathcal T}$ of nonnegative integers with
$m:=M-\sum_id_il_i\ge0$, let $N_M(l)$ be the event that $H$ has exactly $l_i$
components of type $i$ for every $i\in\mathcal T$.  Let $\mathcal L_m$ be the
event that every component of an $m$-sheeted cover has at least $D$ sheets
($\mathcal L_0$ is the sure event, $\mathcal L_1=\emptyset$).  Then for every
measurable $\varphi:\R\to[0,\infty)$
\[
 \E_0\big[\one_{N_M(l)}\varphi(\log Z_H)\big]
 =C_M(l)\,\E_0^{(m)}\Big[\one_{\mathcal L_m}\varphi\Big(\sum_{i\in\mathcal T}l_i\log Z_{H_i}+\log Z_{H'}\Big)\Big],
\]
where
\[
 C_M(l)=\frac{(m!)^{r-1}}{(M!)^{r-1}\prod_{i\in\mathcal T}a_i^{l_i}l_i!},
\]
and $H'$ is the $m$-sheeted cover under $\E_0^{(m)}$ ($Z_{H'}=1$ if $m=0$).  With
$x_i=d_il_i/M$ and $z=m/M$, uniformly in $l$,
\begin{equation}\label{eq:split-stirling}
\begin{aligned}
 \log C_M(l)&=-M\log M\sum_{i\in\mathcal T}b_ix_i+Mg(x,z)+O(\log M),\\
 g(x,z)&=(r-1)(1-z+z\log z)+\sum_{i\in\mathcal T}\frac{x_i}{d_i}\Big(1-\log\frac{a_ix_i}{d_i}\Big).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
A tree-aligned $r$-tuple in $N_M(l)$ is determined by the set $S\subseteq[M]$ of
sheets lying in components of types in $\mathcal T$ ($\abs S=M-m$), by its
restriction to $S$, which has exactly $l_i$ components of type $i$ and no
others, and by its restriction to $[M]\setminus S$, which lies in
$\mathcal L_m$; conversely every such triple occurs.  By
Lemma~\ref{lem:orbit} on $S$ there are $(M-m)!/\prod_ia_i^{l_i}l_i!$ choices of
the restriction to $S$; dividing $\binom Mm\frac{(M-m)!}{\prod_ia_i^{l_i}l_i!}(m!)^r$
by $(M!)^r$ gives $C_M(l)$, and $\log Z$ is additive over components.  For
\eqref{eq:split-stirling} use $\log k!=k\log k-k+O(\log(k+1))$ for $m$, $M$ and
the $l_i=x_iM/d_i$: the terms $(r-1)(\log m!-\log M!)$ give
$-(r-1)(1-z)M\log M+(r-1)M(1-z+z\log z)$, and $(r-1)(1-z)=(r-1)\sum_ix_i$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:after-tau}]
\emph{Step 1: constants.}  Fix $\tau<s<t_0<\tau_1$.  By
\eqref{eq:first-right-line}, $U(t)=tp_{i_0}-b_{i_0}$ near $s$, so
$U'_+(s)=p_{i_0}$.  Put $D=d_0+1$,
\[
 \alpha=p_{i_0}-\frac1s\Big(\frac1{d_0}-\frac1D\Big),\qquad
 t_*=\frac{s+t_0}2,\qquad
 2\delta=\frac{t_*-s}s\Big(\frac1{d_0}-\frac1D\Big)>0 .
\]
Then $s\alpha=U(s)+r-1+1/D$, and by convexity, for $t\ge t_*$,
\begin{equation}\label{eq:after-margin}
 U(t)\ge U(s)+(t-s)p_{i_0}=U(s)+(t-s)\alpha+\frac{t-s}s\Big(\frac1{d_0}-\frac1D\Big)
 \ge U(s)+(t-s)\alpha+2\delta .
\end{equation}
If $d_i\ge D$, Lemma~\ref{lem:typeiter} gives $sp_i\le U(s)+b_i\le U(s)+r-1+1/D=s\alpha$,
i.e.\ $p_i\le\alpha$; since the pressure of a cover is the sheet-weighted
average of the pressures of its components, $p_{H'}\le\alpha$ on $\mathcal L_m$.
Moreover $B_i(t)=B_i(s)+(t-s)p_i\le U(s)+(t-s)\alpha\le U(t)-2\delta$ for $t\ge t_*$.

\emph{Step 2: the large components.}  Let $t\ge t_*$.  There is $C_t$ such
that for all $M\ge2$ and $0\le m\le M$
\begin{equation}\label{eq:after-residual}
 \log\E_0^{(m)}\big[\one_{\mathcal L_m}Z_{H'}^{t\log M}\big]\le(U(t)-\delta)\,m\log M+C_t\,m\log(M/m)+C_t,
\end{equation}
with $m\log(M/m)=0$ for $m=0$.  Indeed, the case $m=0$ is trivial and
$\mathcal L_1=\emptyset$.  For $m\ge2$ write $t\log M=s\log m+s\log(M/m)+(t-s)\log M$.
On $\mathcal L_m$, $Z_{H'}^{s\log(M/m)}\le e^{sp_Gm\log(M/m)}$ by
Lemma~\ref{lem:ruozzi} and $Z_{H'}^{(t-s)\log M}\le e^{(t-s)\alpha m\log M}$.  By
the definition of $U(s)$ as an upper limit there is $m_0$ with
$\log\E_0^{(m)}Z_{H'}^{s\log m}\le(U(s)+\delta)m\log m\le(U(s)+\delta)m\log M$ for
$m\ge m_0$; here $U(s)\ge sp_B>0$, because every cover satisfies
$Z_H\ge\exp\{M(\sum_eJ_e+n\abs h)\}$ (one constant configuration), so $p_B>0$ by
Lemma~\ref{lem:treelike}.  For $2\le m<m_0$, $\log\E_0^{(m)}Z_{H'}^{s\log m}$ is
bounded by a constant, which is at most $(U(s)+\delta)m\log M$ plus a constant.
Adding the three exponents and using \eqref{eq:after-margin} in the form
$U(s)+\delta+(t-s)\alpha\le U(t)-\delta$ gives \eqref{eq:after-residual} with
$C_t=\max\{sp_G,\ \text{that constant}\}$.

\emph{Step 3: the total bound.}  Apply Lemma~\ref{lem:split} with this $D$, so
that $\mathcal T=\{i:d_i\le d_0\}$, and $\varphi(u)=e^{t\log M\,u}$.  By
\eqref{eq:split-stirling} and \eqref{eq:after-residual}, uniformly in $l$,
\begin{multline}\label{eq:after-total}
 \log\E_0\big[\one_{N_M(l)}Z_H^{t\log M}\big]-M\log M\,U(t)\\
 \le-M\log M\,\Lambda_t(x,z)+M\big(g(x,z)+C_tz\log(1/z)\big)+O(\log M),
\end{multline}
where, using $\sum_ix_i+z=1$,
\[
 \Lambda_t(x,z)=\sum_{i\in\mathcal T}x_i\big(U(t)-B_i(t)\big)+\delta z\ \ge0 .
\]
The events $N_M(l)$ partition the probability space, there are at most
$(M+1)^{\abs{\mathcal T}}$ vectors $l$, and $g$ is bounded on the simplex.

\emph{Step 4: part (a).}  Let $t\ge t_*$ and suppose $B_i(t)<U(t)$ for all
$i\in\mathcal T$.  Then $\Lambda_t\ge\kappa:=\min\{\delta,\min_{\mathcal
T}(U(t)-B_i(t))\}>0$ on the simplex, and \eqref{eq:after-total} gives
$\Psi_M(t)\le U(t)-\kappa+O(1/\log M)$, contradicting the definition of $U(t)$.
Hence $U(t)=\max_{\mathcal T}B_i(t)\le\liminf_M\Psi_M(t)$, the limit exists, and
the types with $d_i\ge D$ are not active at $t$ because $B_i(t)\le U(t)-2\delta$.
Since $s<t_0<\tau_1$ were arbitrary, $t_*$ can be any point of $(\tau,\tau_1)$,
so this holds for every $t>\tau$.  Thus $\Phi$ is, on $(\tau,\infty)$, the
maximum of the finitely many lines $B_i$, $i\in\mathcal T$.  At a kink
$t_k>0$ where the effective line changes from $B_i$ to $B_j$, $p_j>p_i$ and
$t_kp_i-b_i=t_kp_j-b_j$, so $b_j-b_i=t_k(p_j-p_i)>0$.  The costs
$b=r-1+1/d$ of the effective lines therefore increase strictly, i.e.\ $d$
decreases strictly, starting from $d_0$ on the first right line; so there are
at most $d_0$ effective lines and $d_0-1$ kinks in $(\tau,\infty)$.  Finally
$tp_G-r=B_G(t)\le\Phi(t)\le tp_G$ (the upper bound by Lemma~\ref{lem:ruozzi}),
so the slope of the last line is $p_G$.

\emph{Step 5: part (b).}  Fix $t>\tau$ and choose $s<t_0$ above with $t_*<t$.
By part (a), $U(t)=\Phi(t)$ and $A(t)\subseteq\mathcal T$.  Put
$\kappa_t=\min\{\delta,\min_{i\in\mathcal T\setminus A(t)}(U(t)-B_i(t))\}>0$,
so that $\Lambda_t(x,z)\ge\kappa_t\big(z+\sum_{i\notin A(t)}x_i\big)$.  On
$N_M(l)$, $p_H=\sum_{i\in\mathcal T}x_ip_i+zp_{H'}$ with $p_{H'}\in[p_B,p_G]$ (set $p_{H'}=p_B$ when $m=0$),
and all $p_i\in[p_B,p_G]$.

\emph{Upper bound.}  Let $\epsilon>0$.  The vectors $l$ with
$\Lambda_t(x,z)\ge\epsilon$ contribute at most $\exp\{M\log M(U(t)-\epsilon)+O(M)\}$
to $\E_0\exp\{M\log M\,tp_H+Mf(p_H)\}$, since $f$ is bounded on $[p_B,p_G]$.  If
$\Lambda_t(x,z)<\epsilon$, moving the mass $z+\sum_{i\notin A(t)}x_i<\epsilon/\kappa_t$
to one active coordinate produces $\tilde x\in\Sigma_t$ with
$\lVert (x,z)-(\tilde x,0)\rVert_1\le2\epsilon/\kappa_t$; hence
$\abs{p_H-P(\tilde x)}\le(\epsilon/\kappa_t)a$, and by uniform continuity of $g$
on the simplex and of $f$ on $[p_B,p_G]$,
\[
 g(x,z)+C_tz\log(1/z)+f(p_H)\le G_t(\tilde x)+f(P(\tilde x))+\omega(\epsilon),
\]
where $\omega(\epsilon)\to0$ as $\epsilon\to0$ and we used $g(\tilde x,0)=G_t(\tilde x)$.
With \eqref{eq:after-total} and the polynomial number of vectors,
\[
 \limsup_M\frac1M\log\E_0\exp\{M\log M\,(tp_H-\Phi(t))+Mf(p_H)\}
 \le\max_{\Sigma_t}(G_t+f\circ P)+\omega(\epsilon),
\]
and $\epsilon\downarrow0$ gives the upper bound in \eqref{eq:after-laplace}.

\emph{Lower bound.}  Let $x\in\Sigma_t$.  Put $l_i=\lfloor Mx_i/d_i\rfloor$ for
$i\in A(t)$; the remaining $\rho=M-\sum_id_il_i<\sum_{i\in A(t)}d_i$ sheets are
taken as one-sheet components (adding $\rho$ to $l_G$; note $G\in\mathcal T$),
and $l_i=0$ otherwise, so $m=0$.  The actual fractions $x'$ satisfy
$\lVert x'-x\rVert_1=O(1/M)$ and only the $O(1/M)$ fraction $x'_G$ can be inactive.
By Lemma~\ref{lem:split} with $m=0$,
\[
 \log\E_0\big[\one_{N_M(l)}e^{M\log M\,tp_H+Mf(p_H)}\big]
 =M\log M\sum_ix'_iB_i(t)+Mg(x',0)+Mf(P(x'))+O(\log M),
\]
and $\sum_ix'_iB_i(t)\ge U(t)-O(1/M)$, $g(x',0)=G_t(x)+o(1)$, $P(x')=P(x)+O(1/M)$.
Hence the left side of \eqref{eq:after-laplace} is at least $G_t(x)+f(P(x))$.

\emph{The function $S_t$.}  Near $t$, $\Phi$ is the maximum of the lines
$B_i$, $i\in A(t)$, all of which pass through $(t,\Phi(t))$; hence
$\Phi'_\mp(t)$ are the smallest and largest $p_i$, $i\in A(t)$, and
$P(\Sigma_t)=[\Phi'_-(t),\Phi'_+(t)]$.  $G_t$ is continuous and strictly concave
on $\Sigma_t$, being a sum of the strictly concave functions
$x\mapsto(x/d)(1-\log(ax/d))$ (second derivative $-1/(dx)$).  So $S_t$ is
finite on $P(\Sigma_t)$ and upper semicontinuous by compactness.  If $p\ne p'$
and $x,x'$ attain $S_t(p),S_t(p')$, then $x\ne x'$ and
$S_t(\frac{p+p'}2)\ge G_t(\frac{x+x'}2)>\frac12(S_t(p)+S_t(p'))$, so $S_t$ is
strictly concave; a finite concave function on a compact interval is continuous
in the interior and lower semicontinuous at the endpoints along chords, which
with upper semicontinuity gives continuity.  For $y\in\R$, $G_t+yP$ is strictly
concave, so its maximizer $x_t(y)$ is unique.  All its coordinates are positive:
the partial derivative of $G_t$ in $x_i$ is $-d_i^{-1}\log(a_ix_i/d_i)\to+\infty$
as $x_i\downarrow0$, so moving a little mass from a positive coordinate to a
zero coordinate increases $G_t+yP$.  The Lagrange condition
$-d_i^{-1}\log(a_ix_i/d_i)+yp_i=\rho$ gives the formula for $x_t(y)$, and the
implicit function theorem shows that $\rho_t$ and $x_t$ are real analytic in
$y$.  Differentiating $\sum_ix_{t,i}=1$ gives
$\rho_t'=\sum_id_ix_{t,i}p_i/\sum_id_ix_{t,i}$ and
\[
 \frac{d}{dy}\pi_t(y)=\sum_id_ix_{t,i}(y)\,\big(p_i-\rho_t'(y)\big)^2,
\]
which is positive iff the $p_i$, $i\in A(t)$, are not all equal, i.e.\ iff $t$
is a kink.  Since $G_t$ is bounded on $\Sigma_t$, $y\,\pi_t(y)\ge
y\max_{\Sigma_t}P-(\max G_t-\min G_t)$ for $y>0$, so $\pi_t(y)\to\Phi'_+(t)$ as
$y\to+\infty$, and likewise $\pi_t(y)\to\Phi'_-(t)$ as $y\to-\infty$.

\emph{Step 6: part (c).}  Let $q_M=t\log M+y_M$, $y_M\to y$.  For continuous
$\tilde f$,
\[
 \frac{\E_0[Z_H^{q_M}e^{M\tilde f(p_H)}]}{\E_0Z_H^{q_M}}
 =\frac{\E_0\exp\{M\log M(tp_H-\Phi(t))+M(yp_H+\tilde f(p_H))+o(M)\}}
 {\E_0\exp\{M\log M(tp_H-\Phi(t))+M\,yp_H+o(M)\}},
\]
where $o(M)$ bounds $M\abs{y_M-y}\abs{p_H}$ uniformly.  By \eqref{eq:after-laplace},
Lemma~\ref{lem:laplace-ld} applies to $X_M=p_H$ under $\PP_{q_M}$ on
$I=[p_B,p_G]$ with $S(p)=\max\{G_t(x)+yP(x):P(x)=p\}$ ($-\infty$ off
$P(\Sigma_t)$), an upper semicontinuous function whose unique maximizer is
$\pi_t(y)$.  This proves the first claim.

Now let $q_M\ge t_0\log M$ and suppose the variance does not tend to zero.
Pass to a subsequence along which it stays above some $\epsilon_0>0$ and
$q_M/\log M\to t\in[t_0,\infty]$; if $t<\infty$, pass to a further subsequence
with $q_M-t\log M\to y\in[-\infty,\infty]$.  We show that $p_H$ converges in
probability to a constant along the subsequence; as $p_H$ is bounded, its
variance then tends to zero, a contradiction.  The kinks in $(\tau,\infty)$ are
finite in number by (a), and at a non-kink $t'>\tau$ the function $\pi_{t'}$ is
constant equal to $\Phi'(t')$, so $p_H\to\Phi'(t')$ under $\PP_{t'\log M}$.
\begin{itemize}
\item $t<\infty$, $y\in\R$: the first claim.
\item $t<\infty$, $y=+\infty$: for every fixed $Y$, eventually
$t\log M+Y\le q_M\le t'\log M$, where $t'>t$ is chosen with no kink in
$(t,t']$, so that $\Phi'(t')=\Phi'_+(t)$.  By Lemma~\ref{lem:stoch-mono}, for
$c<\pi_t(Y)$, $\PP_{q_M}(p_H<c)\le\PP_{t\log M+Y}(p_H<c)\to0$, and for
$c>\Phi'_+(t)$, $\PP_{q_M}(p_H>c)\le\PP_{t'\log M}(p_H>c)\to0$.  Since
$\pi_t(Y)\to\Phi'_+(t)$ as $Y\to\infty$, $p_H\to\Phi'_+(t)$.
\item $t<\infty$, $y=-\infty$: symmetrically, with $t'\in(\tau,t)$ such that
there is no kink in $[t',t)$ (possible since $t\ge t_0>\tau$), and
$\pi_t(Y)\to\Phi'_-(t)$ as $Y\to-\infty$; $p_H\to\Phi'_-(t)$.
\item $t=\infty$: let $T$ exceed the last kink; then $\Phi'(T)=p_G$ by (a) and
$q_M\ge T\log M$ eventually, so $\PP_{q_M}(p_H<p_G-\eta)\le\PP_{T\log M}(p_H<p_G-\eta)\to0$,
while $p_H\le p_G$ always.
\end{itemize}
For the zeros, suppose $\E_0Z_H^{q}$ vanishes at $q_M=u_M+i\xi_M/M$ with
$u_M\ge t_0\log M$ and $\abs{\xi_M}\le A$ along a subsequence.  Then the distance
$d_M$ from $u_M$ to the nearest zero of $q\mapsto\E_0Z_H^q$ satisfies
$Md_M\le A$, and Lemma~\ref{lem:zeros} with $D_0=a$ gives
$\mathrm{sd}_{\PP_{u_M}}(p_H)\ge a/(e^{aA}-1)>0$, contradicting what was just
proved for the real sequence $u_M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The bounds $0<\tau\le\sigma<\infty$, the formulas for $\tau$ and $L$ on
$[0,\sigma)$, and the uniform bound on large types are
Proposition~\ref{prop:B-formula}.  If $\tau<\sigma$, the limit $\Phi$ exists and
equals $tp_B$ on $[0,\tau]$ by Proposition~\ref{prop:B-formula}, and on
$(\tau,\infty)$ it exists and is a maximum of finitely many lines with rational
costs by Proposition~\ref{prop:after-tau}(a).  At the first kink $\tau$, where
$\Phi(\tau)=\tau p_B$ and hence $\tau\log M\,U_H=M\log M(\tau p_H-\Phi(\tau))$,
Proposition~\ref{prop:first-kink} gives the second-order term
$S_\tau(p)=\max\{\mathcal S(x):P(x)=p\}$, finite and upper semicontinuous on
$[p_B,p_{i_0}]=[\Phi'_-(\tau),\Phi'_+(\tau)]$ by compactness; at every later kink
Proposition~\ref{prop:after-tau}(b) gives a strictly concave second-order term.
\end{proof}

\begin{remark}
The second-order term at the first kink, \eqref{eq:first-kink-S}, is in general
not concave: the residual term $(r-1)(1-y+y\log y)$ is convex.  This is the
source of coexistence in Section~\ref{sec:C}.  At later kinks every component
is a finite type and no residual remains.
\end{remark}

\section{Coexistence at the first transition: proof of Theorem~\ref{thm:C}}\label{sec:C}

Assume $\tau<\sigma$, let $\mathcal A$ be the active set and $b=r-1>0$.  By
Proposition~\ref{prop:first-kink} with $f(p)=vp$ (the constant $vp_B$ being
irrelevant), the tilt $q=\tau\log M+v+o(1)$ leads to the variational problem of
maximizing $\mathcal S(x)+v\sum_ix_i\Delta_i$.  Fix the residual fraction
$y\in[0,1]$ and optimize over the active fractions:
\[
 F_v(y)=b(1-y+y\log y)+\max_{\sum_ix_i=1-y}\sum_{i\in\mathcal A}
 \Big\{\frac{x_i}{d_i}\Big(1-\log\frac{a_ix_i}{d_i}\Big)+v\Delta_ix_i\Big\}.
\]

\begin{lemma}\label{lem:Fv}
For $y<1$ the inner maximizer is unique, with all coordinates positive,
\[
 x_i(y)=\frac{d_i}{a_i}e^{d_i(v\Delta_i-\mu)},\qquad\sum_ix_i(y)=1-y,
\]
where $\mu=\mu(y)$ is increasing in $y$, and
$F_v'(y)=b\log y-\mu$, $F_v''(y)=b/y-1/\sum_id_ix_i(y)$ on $(0,1)$.  The global
maximizers of $F_v$ are contained in $\{0\}\cup\{y_*\}$ for a single interior
point, and an interior maximizer satisfies $y_*>b/(1+b)$.  There is a unique
$v_*$ at which $F_{v_*}$ has exactly two global maximizers $0$ and
$y_*\in(b/(1+b),1)$; for $v<v_*$ the unique maximizer is interior and for $v>v_*$
it is $0$.  The maximizers of $\mathcal S(x)+v\sum_ix_i\Delta_i$ over the
simplex are the points $(x(y),y)$ with $y$ a global maximizer of $F_v$.
\end{lemma}

\begin{proof}
The Lagrange condition $-d_i^{-1}\log(a_ix_i/d_i)+v\Delta_i=\mu$ gives $x_i$;
the inner value is $\sum_ix_i/d_i+\mu(1-y)$, and the envelope theorem gives
$F_v'$.  Differentiating $\sum_ix_i=1-y$ gives $\mu'=1/\sum_id_ix_i$.  As $y$
increases, $b/y$ decreases and $1/\sum d_ix_i$ increases, so $F_v''$ decreases
strictly from $+\infty$ to $-\infty$; $F_v'(0+)=F_v'(1-)=-\infty$.  Hence $F_v'$
increases on the interval where $F_v''>0$ and decreases afterwards, so $F_v$
has at most one interior local maximum, at a point where $F_v''<0$.  There
$b/y<1/\sum_id_ix_i\le1/\sum_ix_i=1/(1-y)$, i.e.\ $y>b/(1+b)$.  A global
maximizer in $(0,1)$ is an interior local maximizer, and $y=1$ is not a
maximizer because $F_v'(1-)=-\infty$; so the global maximizers lie in
$\{0\}\cup\{y_*\}$, where $y_*\in(b/(1+b),1)$ is the interior local maximizer if
it exists.  For fixed $y>0$,
$\partial_v(F_v(y)-F_v(0))=\sum_i\Delta_i(x_i(y)-x_i(0))\le-y\min_i\Delta_i<0$
(envelope theorem), uniformly for $y\in[b/(1+b),1]$; the endpoint $y=1$ is
included.  Hence $\Gamma(v)=\max_{y\ge b/(1+b)}F_v(y)-F_v(0)$ is continuous and strictly
decreasing in $v$, with slope at most $-\frac b{1+b}\min_i\Delta_i$, so it tends
to $\pm\infty$ as $v\to\mp\infty$ and vanishes at a unique $v_*$.  The global
maximum of $F_v$ is $\max\{F_v(0),F_v(0)+\Gamma(v)\}$, and when $\Gamma(v)\ge0$
the maximum over $[b/(1+b),1]$ is attained only at the interior local maximizer.
This gives the trichotomy.  The last statement holds because for each $y<1$ the
inner maximizer is unique, and $y=1$ is not a maximizer.
\end{proof}

\subsection{Part (a): two pressures}

Let $z_i=x_i(0)$ at $v=v_*$ (so $\sum_iz_i=1$) and $x_i^*=x_i(y_*)$.  The
two pressures are
\[
 p_{\rm hi}=p_B+\sum_i\Delta_iz_i,\qquad p_{\rm lo}=p_B+\sum_i\Delta_ix_i^*,
\]
and $p_{\rm hi}-p_{\rm lo}=\sum_i\Delta_i(z_i-x_i^*)>0$.

\begin{proposition}[Theorem~\ref{thm:C}(a)]\label{prop:C-two}
Let $\vartheta\in(p_{\rm lo},p_{\rm hi})$.  For large $M$ there is a unique real
$q_M^\circ$ with $\PP_{q_M^\circ}(p_H>\vartheta)=\tfrac12$; it satisfies
$q_M^\circ=\tau\log M+v_*+o(1)$.  Under $\PP_{q_M^\circ}$, $p_H$ converges in
law to $\tfrac12(\delta_{p_{\rm lo}}+\delta_{p_{\rm hi}})$, and under
$\PP_{q_M^\circ+s/M}$ to the two-point law with odds $1:e^{sj}$,
$j=p_{\rm hi}-p_{\rm lo}$.  For every compact $K\subset(p_{\rm lo},p_{\rm hi})$,
$\sup_{q\in\R}\PP_q(p_H\in K)\le e^{-c_KM}$.
\end{proposition}

\begin{proof}
\emph{Concentration in the critical window.}  Let $q_M=\tau\log M+v_M$ with
$v_M\to v\in\R$.  Since $q_M\log Z_H=\tau\log M\,U_H+Mv(p_H-p_B)+Mp_Bq_M
+M(v_M-v)(p_H-p_B)$ and the last term is $o(M)$ uniformly,
Proposition~\ref{prop:first-kink} applied to $f(p)=v(p-p_B)+\tilde f(p)$ shows
that Lemma~\ref{lem:laplace-ld} applies to $p_H$ under $\PP_{q_M}$ on
$I=[p_B,p_G]$ with
\[
 S_v(p)=\max\{\mathcal S(x)+v(P(x)-p_B):\ P(x)=p\}\qquad(-\infty\text{ if no such }x),
\]
which is upper semicontinuous.  By Lemma~\ref{lem:Fv}, its maximizers are the
images under $P$ of the maximizers $(x(y),y)$ with $y$ a global maximizer of
$F_v$: a single point $\pi(v)$ if $v\ne v_*$, and the two points $p_{\rm hi}$
(from $y=0$) and $p_{\rm lo}$ (from $y=y_*$) if $v=v_*$.  Hence, for every
$\eta>0$, $\PP_{q_M}(\abs{p_H-\pi(v)}\ge\eta)$ (if $v\ne v_*$), respectively
$\PP_{q_M}(\mathrm{dist}(p_H,\{p_{\rm lo},p_{\rm hi}\})\ge\eta)$ (if $v=v_*$),
is at most $e^{-c_\eta M}$ for large $M$, and at $v=v_*$ both
$\PP_{q_M}(\abs{p_H-p_{\rm lo}}<\eta)$ and $\PP_{q_M}(\abs{p_H-p_{\rm hi}}<\eta)$
are at least $e^{-o(M)}$. The joint version of
Proposition~\ref{prop:first-kink} gives exponential concentration of
the pressure and active fractions on
$\{(p_{\rm lo},x^*),(p_{\rm hi},z)\}$ at $v=v_*$, by the same
closed-set bound (the distance proof works on any compact metric space).
Conditioning on either side of $\vartheta$ at the half-probability centre
therefore gives the corresponding fractions in probability. As $v\uparrow v_*$, the interior maximizers $y(v)\in
[b/(1+b),1)$ of $F_v$ accumulate only at global maximizers of $F_{v_*}$ in
$[b/(1+b),1]$, i.e.\ at $y_*$, so $\pi(v)\to p_{\rm lo}$; as $v\downarrow v_*$,
$\pi(v)=p_B+\sum_i\Delta_ix_i(0)\to p_{\rm hi}$, since $x_i(0)$ depends
continuously on $v$.

\emph{The centre.}  Let $E_M=\{p_H>\vartheta\}$.  For large $M$ both $E_M$ and
$E_M^c$ have positive $\PP_0$-probability (the trivial cover has $p_H=p_G>\vartheta$,
and $p_H\to p_B<\vartheta$ in probability by Lemma~\ref{lem:treelike}).  Then
$\frac{d}{dq}\log\frac{\PP_q(E_M)}{\PP_q(E_M^c)}=M\big(\E_q[p_H\mid E_M]-\E_q[p_H\mid E_M^c]\big)>0$,
so $q\mapsto\PP_q(E_M)$ is continuous and strictly increasing, with limits $0$
and $1$ at $\mp\infty$ (the tilted laws concentrate on the minimal and maximal
values of $p_H$, which lie on either side of $\vartheta$).  Hence $q_M^\circ$
exists and is unique.  For $\epsilon>0$ small, $\pi(v_*-\epsilon)<\vartheta<\pi(v_*+\epsilon)$
by the previous paragraph, so
$\PP_{\tau\log M+v_*\mp\epsilon}(E_M)\to0,1$ respectively, and
$\abs{q_M^\circ-\tau\log M-v_*}<\epsilon$ for large $M$.

\emph{Two-point limit and odds.}  Since $q_M^\circ-\tau\log M\to v_*$, the law of
$p_H$ under $\PP_{q_M^\circ}$ concentrates on $\{p_{\rm lo},p_{\rm hi}\}$, and
$\PP_{q_M^\circ}(E_M)=\frac12$ with $p_{\rm lo}<\vartheta<p_{\rm hi}$ forces the
limit $\frac12(\delta_{p_{\rm lo}}+\delta_{p_{\rm hi}})$.  The law under
$\PP_{q_M^\circ+s/M}$ is the law under $\PP_{q_M^\circ}$ reweighted by
$e^{sp_H}/\E_{q_M^\circ}e^{sp_H}$, a bounded continuous function of the bounded
variable $p_H$; it converges to the two-point law with weights proportional to
$e^{sp_{\rm lo}}$ and $e^{sp_{\rm hi}}$, i.e.\ odds $1:e^{sj}$.

\emph{Excluded pressures.}  Let $K\subset(p_{\rm lo},p_{\rm hi})$ be compact.
For each $M$ with $\PP_0(p_H\in K)=0$ the claim holds for all tilts
by absolute continuity. Otherwise choose open intervals $N_-\ni p_{\rm lo}$, $N_+\ni p_{\rm hi}$ with
$\sup N_-<\min K\le\max K<\inf N_+$.  At $q_0=\tau\log M+v_*$, by the first
paragraph, $\PP_{q_0}(p_H\in K)\le e^{-2cM}$ and $\PP_{q_0}(p_H\in N_\pm)\ge
e^{-cM}$ for some $c>0$ and large $M$.  For $q\ge q_0$,
$\frac{d}{dq}\log\frac{\PP_q(K)}{\PP_q(N_+)}=M(\E_q[p_H\mid K]-\E_q[p_H\mid N_+])<0$,
so $\PP_q(K)\le\PP_q(K)/\PP_q(N_+)\le\PP_{q_0}(K)/\PP_{q_0}(N_+)\le e^{-cM}$; for
$q\le q_0$ use $N_-$.
\end{proof}

As in Section~\ref{sec:A}, equality of the weights is asserted only at the
half-probability point $q_M^\circ$, not at $\tau\log M+v_*$.

\subsection{Part (b): equal numbers of sheets}

If all active types have $m$ sheets, then $\tau\Delta_i=r-1+1/m$ for all of them,
so $\Delta_i=\Delta:=(r-1+1/m)/\tau$ is common, and with $x=\sum_ix_i$ the
optimal split is $x_i\propto m/a_i$, i.e.\ $x_i=xm/(a_iW)$,
$W=\sum_{i\in\mathcal A}m/a_i$.  Then
\[
 \mathcal S=(r-1)\big[x+(1-x)\log(1-x)\big]+\frac xm\big(1+\log W-\log x\big),
 \qquad P=p_B+\Delta x .
\]
This is Lemma~\ref{lem:coexist-general} with $\alpha=1/m$, $\beta=r-1$,
$B=r-1+1/m+(\log W)/m$, so
\[
 D=1+m(r-1),\qquad p_{\rm lo}=p_B+\Delta x_D,\qquad p_{\rm hi}=p_B+\Delta,
\]
and $v_*\Delta=\alpha+\beta-B+\alpha\log x_D+\beta\log(1-x_D)
=\frac1m\log\frac{x_D(1-x_D)^{D-1}}{W}$, i.e.\
$v_*=(m\Delta)^{-1}\log\{x_D(1-x_D)^{D-1}/W\}$.  A connected $m$-sheeted cover
of $G$ has $m\abs V$ vertices and $m\abs E$ edges, hence cycle rank
$m(\abs E-\abs V)+1=1+m(r-1)=D$.  The number of active types and their
automorphism groups enter only through $W$, i.e.\ through the constant term of
the centre.

\subsection{Part (c): the pressure gap in general}

\begin{proposition}[Theorem~\ref{thm:C}(c)]\label{prop:C-gap}
$L=\tau j$ is the unique positive root of
$L=\sum_iz_i(b+1/d_i)(1-e^{-d_iL})$, the low-pressure fractions are
$x_i^*=z_ie^{-d_iL}$, and with $L_d=(b+1/d)(1-x_{1+bd})$,
\[
 b<L_{\max_id_i}\le\tau j\le L_{\min_id_i}\le r(1-x_r).
\]
The two middle inequalities are strict if the active types have different
numbers of sheets, and $\tau j=r(1-x_r)$ iff $G$ itself is the only active type.
\end{proposition}

\begin{proof}
Let $\mu_0=\mu(0)$, $\mu_*=\mu(y_*)$ at $v=v_*$ and $L'=\mu_*-\mu_0>0$.  The
formula of Lemma~\ref{lem:Fv} gives $x_i^*=z_ie^{-d_iL'}$; the automorphism
numbers cancel in this ratio.  At the interior maximizer $\mu_*=b\log y_*$, and
$1-y_*=\sum_iz_ie^{-d_iL'}$.  Using the inner values,
\[
 0=F_{v_*}(y_*)-F_{v_*}(0)=L'-by_*-\sum_i\frac{z_i}{d_i}\big(1-e^{-d_iL'}\big)
 =L'-\sum_iz_i\Big(b+\frac1{d_i}\Big)\big(1-e^{-d_iL'}\big).
\]
By activity, $\tau j=\tau\sum_i\Delta_iz_i(1-e^{-d_iL'})=\sum_iz_i(b+1/d_i)(1-e^{-d_iL'})=L'$.
The right side $\varphi(L)$ is strictly concave, bounded, $\varphi(0)=0$ and
$\varphi'(0)=1+b\sum_id_iz_i>1$, so the positive root is unique.

For real $d>0$ let $f_d(l)=(b+1/d)(1-e^{-dl})$.  Its positive fixed point is
$L_d$: with $s=dl$ and $\xi=e^{-s}$ the equation reads $\log\xi=(1+bd)(\xi-1)$.
We have $f_d(b)>b$ since $e^{bd}>1+bd$, so $L_d>b$, and $L_d\to b$ as
$d\to\infty$.  Moreover $d^2e^s\partial_df_d(l)=1+(bd+1)s-e^s$, and at the fixed
point $bd+1=s/(1-e^{-s})$, so
\[
 d^2e^s\partial_df_d(L_d)=1+\frac{s^2}{1-e^{-s}}-e^s
 =\frac{s^2-4\sinh^2(s/2)}{1-e^{-s}}<0 .
\]
Since $\partial_lf_d(L_d)<1$, $L_d$ is strictly decreasing in $d$.  As
$f_d(l)-l$ is positive below $L_d$ and negative above, $\varphi(L)\le L$ at
$L=L_{\min d}$ and $\varphi(L)\ge L$ at $L=L_{\max d}$, with strict inequalities if
the $d_i$ are not all equal.  Finally $L_1=r(1-x_r)$, and the only connected
one-sheet cover is $G$.
\end{proof}

\subsection{Part (d): nearest zeros}

\begin{proposition}[Theorem~\ref{thm:C}(d)]\label{prop:C-zeros}
$M\mathfrak d_M\to\pi/j$, and every zero with $M\abs{\im q}\le A$ satisfies
$M\abs{\re q-q_M^\circ}\le C_A$.
\end{proposition}

\begin{lemma}\label{lem:linear-piece}
Suppose that $\Phi(t)=\lim_M\Psi_M(t)$ exists and is affine with slope $p$ on an
open interval $(t_1',t_2')\subset(0,\infty)$, and let $q_M$ be real with
$t_1'<t_1\le q_M/\log M\le t_2<t_2'$ for large $M$.  Then $p_H\to p$ in
$\PP_{q_M}$-probability.
\end{lemma}

\begin{proof}
Let $\eta>0$, $t_3\in(t_2,t_2')$, $t_0'\in(t_1',t_1)$.  By
Lemma~\ref{lem:stoch-mono} and Markov's inequality,
\[
 \PP_{q_M}(p_H\ge p+\eta)\le\PP_{t_2\log M}(p_H\ge p+\eta)
 \le\exp\big\{M\log M\big(\Psi_M(t_3)-\Psi_M(t_2)-(t_3-t_2)(p+\eta)\big)\big\},
\]
and the bracket tends to $-(t_3-t_2)\eta<0$.  Similarly
$\PP_{q_M}(p_H\le p-\eta)\le\PP_{t_1\log M}(p_H\le p-\eta)\le
\exp\{M\log M(\Psi_M(t_0')-\Psi_M(t_1)+(t_1-t_0')(p-\eta))\}\to0$.
\end{proof}

\begin{proof}[Proof of the proposition]
Lemma~\ref{lem:two-point-zeros} at $q_M^\circ$, which applies by part (a), shows
that in the coordinate $z=M(q-q_M^\circ)$ the zeros converge locally, with
multiplicity, to the simple points $(2k+1)\pi i/j$.  Suppose that
$q_M=u_M+i\xi_M/M$ are zeros with $\abs{\xi_M}\le A$ and
$M\abs{u_M-q_M^\circ}\to\infty$ along a subsequence.  We show that along a
further subsequence $p_H$ converges in $\PP_{u_M}$-probability to a constant.
Since $p_H$ is bounded, its standard deviation then tends to zero, while the
distance from $u_M$ to the nearest zero is at most $A/M$, contradicting
Lemma~\ref{lem:zeros}.  Fix $t_0\in(\tau,\tau_1)$, inside the first right line
\eqref{eq:first-right-line}, and pass to subsequences as needed.
\begin{itemize}
\item If $u_M\ge t_0\log M$ infinitely often, use
Proposition~\ref{prop:after-tau}(c).
\item If $u_M/\log M\to t\in[-\infty,\tau)$, choose $0<t_1<t_2<\tau$ with
$t<t_2$.  For large $M$, $u_M\le t_2\log M$, so by
Lemma~\ref{lem:stoch-mono} and Lemma~\ref{lem:linear-piece} (on $(0,\tau)$,
$\Phi(t)=tp_B$) $\PP_{u_M}(p_H\ge p_B+\eta)\le\PP_{t_2\log M}(p_H\ge p_B+\eta)\to0$;
and $p_H\ge p_B$.
\item If $u_M/\log M\to t\in(\tau,t_0]$, apply Lemma~\ref{lem:linear-piece} on
the first right line; $p_H\to p_{i_0}$.
\item If $u_M/\log M\to\tau$, let $u_M-\tau\log M\to v\in[-\infty,\infty]$.  If
$v\notin\{v_*,\pm\infty\}$, $p_H\to\pi(v)$ by the first paragraph of the proof of
part (a).  If $v=+\infty$, then for every $Y>v_*$ and $t'\in(\tau,\tau_1)$,
eventually $\tau\log M+Y\le u_M\le t'\log M$; for $c<\pi(Y)$,
$\PP_{u_M}(p_H<c)\to0$, for $c>p_{i_0}$, $\PP_{u_M}(p_H>c)\to0$ (by
Lemma~\ref{lem:linear-piece} at $t'$), and $\pi(Y)\to p_{i_0}=p_B+\max_i\Delta_i$
as $Y\to\infty$ because $\mathcal S$ is bounded; so $p_H\to p_{i_0}$.  If
$v=-\infty$, then $u_M\le\tau\log M+Y$ eventually, $\PP_{u_M}(p_H>c)\to0$ for
$c>\pi(Y)$, $\pi(Y)\to p_B$ as $Y\to-\infty$, and $p_H\ge p_B$.  If $v=v_*$ and
$M(u_M-q_M^\circ)\to+\infty$, then for every $s>0$ eventually $u_M\ge
q_M^\circ+s/M$, so $\liminf\PP_{u_M}(p_H>\vartheta)\ge e^{sj}/(1+e^{sj})$ by
Lemma~\ref{lem:stoch-mono} and part (a); as $s$ is arbitrary and $p_H$
concentrates on $\{p_{\rm lo},p_{\rm hi}\}$ (first paragraph of the proof of
part (a)), $p_H\to p_{\rm hi}$.  The case $M(u_M-q_M^\circ)\to-\infty$ gives
$p_H\to p_{\rm lo}$ in the same way.
\end{itemize}
Hence for each $A$ there is $C_A$ such that every zero with $M\abs{\im q}\le A$
has $M\abs{\re q-q_M^\circ}\le C_A$ for large $M$.  Taking $A=2\pi/j$, the zeros
with $M\abs{\im q}\le A$ lie, in the coordinate $z$, in a fixed compact box, in
which they converge to $\pm\pi i/j$; hence $M\mathfrak d_M\to\pi/j$.
\end{proof}

\subsection{The case \texorpdfstring{$m=1$}{m=1} and Theorem~\ref{thm:A}}\label{sec:C-check}

Under (R), Remark~\ref{rem:A-from-C} shows $\tau=r/a<\sigma$ and
$\mathcal A=\{G\}$.  Then $m=1$, $D=1+(r-1)=r$, $x_D=x_r$,
$\Delta=r/\tau=a$, $W=1$, and part (b) gives $p_{\rm lo}=p_B+ax_r$,
$p_{\rm hi}=p_G$ and
$v_*=a^{-1}\log\{x_r(1-x_r)^{r-1}\}=y_c$, while
$\mathcal S(x)=(r-1)[x+(1-x)\log(1-x)]+x-x\log x=g(x)$.  Part (c) gives
$\tau j=r(1-x_r)$, i.e.\ $j=a(1-x_r)$, and (d) gives $M\mathfrak d_M\to\pi/(a(1-x_r))$.
The fixed-point equation of (c) reduces to $L=r(1-e^{-L})$, solved by
$L=r(1-x_r)$ because $\log x_r=r(x_r-1)$.  This is consistent with
Theorem~\ref{thm:A}(d),(e), which was proved without
Proposition~\ref{prop:subcritical} and with the sharper uniform count on windows
of width $(\log M)^{-2}$.

\section{Selecting a pressure by mixing real powers}\label{sec:selection}

\subsection{A general statement}

Let $X_M$ be uniformly bounded random variables under reference laws $\mu_M$,
and suppose that for every continuous $f:\R\to\R$
\begin{equation}\label{eq:sel-laplace}
 \lim_M\frac1M\log\E_{\mu_M}e^{Mf(X_M)}=\max_{[0,1]}(g+f)-\max_{[0,1]}g
\end{equation}
for a continuous $g$ on $[0,1]$ ($X_M$ may take values outside $[0,1]$ at finite
$M$).  For $b\in\R$ let $P_b\propto e^{MbX_M}\mu_M$, and let $\mathcal Q_M$ be the
set of all mixtures of the $P_b$ (the mixing measure may depend on $M$).  If
$X_M$ is a positive affine function of $p_H$ and $\mu_M$ is $\PP_{q_0}$, then
$\mathcal Q_M$ is the set of mixtures of $\PP_q$ over all real $q$.  Let
$\widehat g$ be the least concave majorant of $g$ and
$A_\eta=\{\abs{X_M-x}\le\eta\}$.

\begin{maintheorem}\label{thm:D}
For $0<x<1$, both
\[
 -\frac1M\log\sup_{Q\in\mathcal Q_M}Q(A_\eta)
 \qquad\text{and}\qquad
 \frac1M\inf_{Q\in\mathcal Q_M}D_{\rm KL}\big(\mu_M(\,\cdot\mid A_\eta)\,\Vert\,Q\big)
\]
have upper and lower limits as $M\to\infty$ which converge, as $\eta\downarrow0$,
to $\mathcal D(x)=\widehat g(x)-g(x)$.  In the setting of
Theorem~\ref{thm:A} one may take $\eta=w_M=(\log M)^{-2}$ in a single limit, with
$\mu_M(\cdot\mid A_\eta)$ replaced by $\PP_0(\cdot\mid A_{w_M})$; then
$g(x)=rx-x\log x+(r-1)(1-x)\log(1-x)$ and
\[
 \widehat g(x)=\begin{cases}g(x),&x\le x_r,\\ g(x_r)+(x-x_r)g'(x_r),&x\ge x_r,\end{cases}
\]
so $\mathcal D>0$ exactly on $(x_r,1)$.
\end{maintheorem}

\begin{proof}
Write $\mathcal F(b)=\max_{0\le u\le1}(g(u)+bu)$ and let
$I_\eta=[x-\eta,x+\eta]\subset(0,1)$.  We first show that
\[
 \lim_M\frac1M\log P_b(A_\eta)
 =\max_{u\in I_\eta}(g(u)+bu)-\mathcal F(b).
\]
For the unnormalized integral over $A_\eta$, use
$f(u)=bu-L\,\mathrm{dist}(u,I_\eta)$ in \eqref{eq:sel-laplace} for
an upper bound.  Its limiting maximum decreases to the constrained
maximum as $L\to\infty$ by compactness.  For the lower bound fix an
interior point $v$ of $I_\eta$ and take $f(u)=bu-L\psi(u)$, where
$0\le\psi\le1$ is continuous, zero at $v$ and one off $I_\eta$.
If $\abs{X_M}\le K$, the contribution off $A_\eta$ is at most
$e^{M(K\abs b-L)}$.  Choose $L$ so that this exponent per sheet is
below $g(v)+bv-\mathcal F(0)$.  Subtraction then preserves the lower
bound at $v$.  Approximate the endpoints by interior points and divide
by the normalizing integral.  The convergence is uniform on compact
$b$-intervals since the log probabilities divided by $M$ are
$2K$-Lipschitz there.

For all sufficiently small $\eta$, two fixed intervals in $(0,1)$
lie on opposite sides of $I_\eta$ at distance at least $c>0$ from it.
Both have $\mu_M$-probability at least $e^{-CM}$ for large $M$ by the
preceding argument at $b=0$.  Comparing the numerator to the integral
over the interval in the direction of the tilt gives
$P_b(A_\eta)\le\mu_M(A_\eta)e^{M(C-c\abs b)}$.  Thus $b=0$ beats all
$\abs b>C/c$, independently of the window.  Mixing cannot increase
the supremum.  On compact sets the constrained maximum tends uniformly
to $g(x)+bx$ as $\eta\downarrow0$.  Hence the first cost is
$\inf_b(\mathcal F(b)-bx)-g(x)=\widehat g(x)-g(x)$, by taking a
supporting line of slope $-b$ at the interior point $x$.

For any probability $R$ supported on $A_\eta$ the two-set partition
gives $D_{\rm KL}(R\Vert Q)\ge-\log Q(A_\eta)$.  Conversely, with
$\mu_M^\eta=\mu_M(\cdot\mid A_\eta)$ and the supporting tilt just found,
\[
 D_{\rm KL}(R\Vert P_b)=D_{\rm KL}(R\Vert\mu_M^\eta)
 -\log\mu_M(A_\eta)+\log\E_{\mu_M}e^{MbX_M}-Mb\,\E_R X_M .
\]
Take $R=\mu_M^\eta$ and use $\abs{\E_R X_M-x}\le\eta$ for the matching
upper bound.

In Theorem~\ref{thm:A} take $\mu_M=\PP_{q_0}$ with $q_0=(r/a)\log M$.
Proposition~\ref{prop:A-LDP} at $y=0$ gives \eqref{eq:sel-laplace}.
By Proposition~\ref{prop:A-count} and the variation of the tilt on the
window, $M^{-1}\log\mu_M(A_{w_M})\to g(x)-\mathcal F(0)$.
For the tilted numerator its logarithm per sheet differs from
$M^{-1}\log\mu_M(A_{w_M})+bx$ by at most $\abs b w_M$.
The same two fixed intervals still confine the optimization to a compact
set.  For $R=\PP_0(\cdot\mid A_{w_M})$ the log density relative to
$\mu_M^{w_M}$ is bounded in absolute value by $2rMw_M\log M=o(M)$,
so the extra entropy in the display is negligible as well.

The function $g$ is strictly concave on
$[0,1/r]$ and convex on $[1/r,1]$; by Lemma~\ref{lem:coexist-general} the
tangent at $x_r$ also touches $g$ at $1$ and lies strictly above $g$ in between.
\end{proof}

The theorem is a statement about the best static exponent.  Applied to Markov
chains that change $o(1)$ of the normalized pressure per step and have
stationary laws in $\mathcal Q_M$ with both sides of a cut at $x$ of
probability $e^{-o(M)}$, it gives mixing times at least $e^{M(\mathcal D(x)-o(1))}$
by the usual bottleneck argument.  Indeed, choose the side of mass at
most $1/2$ and start from stationarity conditioned on that side.  An
exit in the first $k$ steps requires a visit to the cut neighbourhood
of width equal to the maximal step size.  Its probability is bounded by
$k$ times the stationary mass of the neighbourhood divided by the
starting side's mass, by stationarity and a union bound.  Apply the
fixed-width estimate above before sending the width to zero.
For comparison with ensemble nonequivalence see
\cite[Thms.~7 and~10]{touchette2015equivalence}; the supporting-line argument is
the same, and what is specific here is the computation of the nonconcave
second-order term $g$ for covers on shrinking windows.

\subsection{Other second-order terms}

Theorem~\ref{thm:D} applies whenever a Laplace principle of the form
\eqref{eq:sel-laplace} is available.  At the later kinks of
Proposition~\ref{prop:after-tau}(b) the second-order term is strictly concave and
$\mathcal D\equiv0$.  At the first kink with $\tau<\sigma$ and equal numbers of
active sheets, $g$ is replaced by the function of Theorem~\ref{thm:C}(b), and
$\mathcal D>0$ exactly on $(x_D,1)$.  In the hierarchical models of
Appendix~\ref{app:cons}, at a non-final kink in a fixed nonzero field one finds
$\mathcal D(x)=\ell H_2(x)+x\log x$ ($\ell$ the number of later non-tree edges),
with maximum $1/e$ for $\ell=1$, while in zero field $\mathcal D\equiv0$.

Under a vanishing field the relevant second-order terms are the functions $g_t$
of Theorem~\ref{thm:cons:vanishing}, and when in addition the last coupling $v$
tends to zero on the scale $t=z/w$, they converge uniformly to the explicit
functions $f_z$ of \eqref{eq:cons:fz} (Theorem~\ref{thm:cons:lastcoupling},
part~1).  The following proposition concerns $f_z$ alone.

\begin{proposition}[The cubic onset of the selection cost]\label{prop:cubic}
Let $f_z$ be as in \eqref{eq:cons:fz}, $z_*=\log\frac32$, and
\[
 \Delta(z)=\max_{0\le x\le1}\big(\widehat f_z(x)-f_z(x)\big),
\]
$\widehat f_z$ the least concave majorant of $f_z$ on $[0,1]$.  Then
$\Delta(z)=0$ for $0\le z\le z_*$, and as $z\downarrow z_*$
\[
 \Delta(z)=\frac8{75}\varepsilon^3\big(1+O(\varepsilon)\big)
 =\frac9{25}(z-z_*)^3\big(1+O(z-z_*)\big),\qquad\varepsilon=e^z-\tfrac32 .
\]
The maximum is attained at $1-x=\frac25\varepsilon(1+O(\varepsilon^{1/2}))$, and
the contact point of the supporting line through $(1,f_z(1))$ is at
$1-x=\frac65\varepsilon(1+O(\varepsilon))$.
\end{proposition}

\begin{proof}
For $z\le z_*$, $f_z$ is concave on $[0,1]$ by
Theorem~\ref{thm:cons:lastcoupling}, so $\widehat f_z=f_z$.  Let $z>z_*$.  By
\eqref{eq:cons:fzsecond}, $f_z''$ has the sign of $4(e^z-1)x^3-(1+x)$, and
$(1+x)/x^3$ is strictly decreasing, so $f_z''<0$ on $(0,x_c)$ and $f_z''>0$ on
$(x_c,1)$ for some $x_c\in(0,1)$; also $f_z(1)=0$.

\emph{Structure of the majorant.}  Put $y=1-x$ and $\varphi_z(y)=f_z(1-y)/y$
for $0<y\le1$.  The function $d_\varsigma(x)$ in \eqref{eq:cons:fz} is a real
analytic function of $(\varsigma,x(1-x))$ near $x(1-x)=0$, and $-x\log x$ is
analytic near $x=1$, so $f_z(1-y)$ is real analytic in $(z,y)$ near
$(z_*,0)$ and vanishes at $y=0$; hence $\varphi_z$ extends analytically to $y=0$
with $\varphi_z(0)=-f_z'(1)=1-z$, and $\varphi$ is jointly continuous on
$[z_*,z_*+1]\times[0,1]$.  For $z=z_*$, $f_{z_*}$ is strictly concave on
$(0,1)$, so the chord slope $-\varphi_{z_*}(y)$ from $1-y$ to $1$ is strictly
increasing in $y$, i.e.\ $\varphi_{z_*}$ is strictly decreasing and attains its
maximum on $[\eta_1,1]$ strictly below $\varphi_{z_*}(0)$ for every $\eta_1>0$.  By
joint continuity, for every $\eta_1>0$ and $z$ close to $z_*$, every maximizer
of $\varphi_z$ on $[0,1]$ lies in $[0,\eta_1)$.  By
Theorem~\ref{thm:cons:lastcoupling}, $\varphi_z$ has a unique maximizer $y_0>0$
for $z>z_*$ (equivalently, $f_z(x)/(1-x)$ has a unique interior maximizer).
Let $\ell(x)=-\varphi_z(y_0)(x-1)$; then $f_z(1-y)=y\varphi_z(y)\le
y\varphi_z(y_0)=\ell(1-y)$ for all $y$, with equality at $y_0$, so $\ell\ge f_z$
on $[0,1]$ and $\ell$ is tangent to $f_z$ at $x_0=1-y_0$.  Since $\ell-f_z\ge0$
has a double zero at $x_0$, $f_z''(x_0)\le0$, i.e.\ $x_0\le x_c$, and $f_z$ is
concave on $[0,x_0]$.  The function $h$ equal to $f_z$ on $[0,x_0]$ and to
$\ell$ on $[x_0,1]$ is therefore concave (the one-sided derivatives agree at
$x_0$) and $\ge f_z$, so $\widehat f_z\le h$; conversely $\widehat f_z\ge f_z$ and,
by concavity, $\widehat f_z$ lies above the chord of $f_z$ between $x_0$ and
$1$, which is $\ell$.  Hence $\widehat f_z=h$ and
\[
 \Delta(z)=\max_{0\le y\le y_0}y\big(\varphi_z(y_0)-\varphi_z(y)\big).
\]

\emph{Expansion.}  By \eqref{eq:cons:fzexp} and its derivation in the proof of
Theorem~\ref{thm:cons:lastcoupling}, the coefficient of $y^3$ in $f_z(1-y)$ is
$-\frac16-(e^z-1)^2=-\frac5{12}-\varepsilon(e^z-\frac12)$, so by analyticity
\[
 \varphi_z(y)=(1-z)+\varepsilon y-\tfrac5{12}y^2+\rho(z,y),\qquad
 \abs{\partial_y\rho(z,y)}\le C(\varepsilon y+y^2),
\]
for $0\le y\le\eta_1$ and $z_*\le z\le z_*+\eta_1$, with $C,\eta_1>0$ fixed.  The
maximizer satisfies $\varphi_z'(y_0)=0$, i.e.\
$\varepsilon-\frac56y_0+\partial_y\rho(z,y_0)=0$, and $y_0<\eta_1$ for $z$ close to
$z_*$; hence $y_0=\frac65\varepsilon(1+O(\varepsilon+y_0))$, and since
$y_0\to0$, $y_0=\frac65\varepsilon(1+O(\varepsilon))$.  For $0\le u\le y_0$,
\[
 \varphi_z'(u)=\tfrac56(y_0-u)+\partial_y\rho(z,u)-\partial_y\rho(z,y_0)
 =\tfrac56(y_0-u)\big(1+O(\varepsilon)\big),
\]
because $\abs{\partial_y^2\rho}\le C'(\varepsilon+y)=O(\varepsilon)$ on
$[0,y_0]$.  Integrating from $y$ to $y_0$,
$\varphi_z(y_0)-\varphi_z(y)=\frac5{12}(y_0-y)^2(1+O(\varepsilon))$, uniformly in
$0\le y\le y_0$.  The maximum of $y(y_0-y)^2$ on $[0,y_0]$ is $4y_0^3/27$, at
$y=y_0/3$, so
\[
 \Delta(z)=\frac5{12}\cdot\frac4{27}y_0^3\big(1+O(\varepsilon)\big)
 =\frac5{81}\Big(\frac65\varepsilon\Big)^3\big(1+O(\varepsilon)\big)
 =\frac8{75}\varepsilon^3\big(1+O(\varepsilon)\big),
\]
attained where $y(y_0-y)^2\ge\frac4{27}y_0^3(1-O(\varepsilon))$, i.e.\ at
$y=\frac{y_0}3(1+O(\varepsilon^{1/2}))$.  Finally
$\varepsilon=\frac32(e^{z-z_*}-1)=\frac32(z-z_*)(1+O(z-z_*))$ and
$\frac8{75}\cdot\frac{27}8=\frac9{25}$.
\end{proof}

A direct numerical evaluation of the least concave majorant of $f_z$ (computing
$G_z$ by quadrature) gives $\Delta(z)/(z-z_*)^3=0.3370,\ 0.3482,\ 0.3540$ for
$z-z_*=0.02,\ 0.01,\ 0.005$, consistent with the limit $9/25=0.36$ and a
relative correction linear in $z-z_*$.

\begin{remark}\label{rem:cubic-model}
In the model of Theorem~\ref{thm:cons:lastcoupling}, if \eqref{eq:sel-laplace}
holds with $g=g_{z/w}$ at fixed last coupling $v$, the selection cost there is
$\mathcal D_v=\widehat g_{z/w}-g_{z/w}$.  Since taking the least concave majorant
is $1$-Lipschitz in the supremum norm, $\abs{\max\mathcal D_v-\Delta(z)}\le
2\sup_{[0,1]}\abs{g_{z/w}-f_z}$, which tends to zero as $v\downarrow0$ by part~1
of Theorem~\ref{thm:cons:lastcoupling}.  Thus the maximal selection cost grows
like $\frac9{25}(z-z_*)^3$ above $z_*$ in the double limit (first $M\to\infty$,
then $v\downarrow0$ at fixed $z=wt$).  This transfer rests on
part~1 of Theorem~\ref{thm:cons:lastcoupling}, proved in
Appendix~\ref{app:cons} under its hypotheses (V1), (V2), and the constants are
not constants of a model with fixed couplings.
\end{remark}

\section{Open problems}\label{sec:open}

\paragraph{The second-order term at a kink.}  Write
$\Phi(\lambda)=\lim_M(M\log M)^{-1}\log\E_0Z_H^{\lambda\log M}$ when it exists.

\begin{conjecture}\label{conj:III}
Let $G$ be finite, connected and simple, with positive couplings and one fixed
real common field.  Suppose that $\Phi$ exists in a neighbourhood of
$\lambda_c>0$ and is there the maximum of two lines with slopes $p_-<p_+$
crossing at $\lambda_c$.  Then there is a finite upper semicontinuous function
$S_c$ on $[p_-,p_+]$ such that for every continuous $f$,
\[
 \lim_{M\to\infty}\frac1M\log\E_0\exp\Big\{M\log M\,\big(\lambda_cp_H-\Phi(\lambda_c)\big)+Mf(p_H)\Big\}
 =\max_{p_-\le p\le p_+}\{S_c(p)+f(p)\}.
\]
\end{conjecture}

Concavity of $S_c$ is not part of the conjecture: Theorem~\ref{thm:A} gives
$S_c(p_B+ax)=g(x)$, which is not concave.  The conjecture holds at every kink
when $\tau<\sigma$ (Theorem~\ref{thm:B}), for cycle rank one
(Section~\ref{sec:prelim-cycle}), and at every kink of the hierarchical models
of Appendix~\ref{app:cons}.  It is open in general, in particular when
$\tau=\sigma$.  The models of Appendix~\ref{app:cons} show that $S_c$ is not
determined by $\Phi$, even when $\Phi$ is unnormalized; this does not contradict
the conjecture.

\paragraph{Finiteness of the phase diagram.}  Is $\Phi$ for every base, every
positive coupling and every fixed field a maximum of finitely many lines, with
rational costs on the lines that are effective on an open interval?  When
$\tau<\sigma$ this follows from Theorem~\ref{thm:B}.  The difficulty is the
connected side: when $\tau=\sigma$ the leading term is decided by connected
covers whose number of sheets grows with $M$.

\paragraph{Deciding $\tau<\sigma$.}  The formula of Theorem~\ref{thm:B} contains
the unknown $\sigma$ and all finite types.  Which bases admit an effective
criterion?  At low temperature and under balance and propagation at high
temperature, (R) implies $\tau=r/a<\sigma$.

\paragraph{When does the one-sheet type enter at the first transition?}
For $r\ge2$, (R) implies $\tau a=r$ and $\tau<\sigma$
(Remark~\ref{rem:A-from-C}). Hierarchical couplings give the opposite
behaviour. By Theorem~\ref{thm:cons:diagram} and
Proposition~\ref{prop:cons:counterexample}, $\tau=\sigma=1/\alpha_1$ and
$a=\sum_{i=1}^r\alpha_i<r\alpha_1$. Thus the one-sheet line is strictly
below the maximum at $\tau$, and (R) fails. For a given base, which
couplings and fields give $\tau a=r$, and which satisfy (R)?
In particular, how do these two conditions vary with temperature
when the coupling is uniform?

\paragraph{Mixing times.}  Is the lower bound $e^{M\mathcal D(x)}$ for local
rewiring dynamics at the coexistence centre sharp on the exponential scale?

\appendix
\section{Short cycles, localization and compression}\label{app:loc}

\paragraph{Conventions.}
In this appendix $G$ is finite, connected and simple with $r\ge1$ (with $r\ge2$
where stated), $n=\abs{V(G)}$, $\Delta=\Delta_G$, the couplings $J_e$ are
positive and finite, $J_{\max}=\max_eJ_e$, and the common field is real.  By a
global spin flip we assume $h\ge0$; the partition functions are even in $h$, and magnetizations change sign.  All
graphs $X$ occurring here are finite simple graphs of maximum degree at most
$\Delta$ carrying couplings in $[0,J_{\max}]$ (covers of $G$, their subgraphs,
and covers of those); $m_{X,x}(u)=\langle\sigma_x\rangle_{X,u}$ is the
magnetization at the common field $u$.  We write $P_X(h)=\log Z_X(h)$, let
$B_X(h)$ be the logarithm of the global Bethe partition function of $X$ (the sum
over the components of $\log Z^*_B$), and put $U_X=P_X-B_X$.  For every finite graph $X$, $U_X\ge0$, since
$Z_X\ge Z_B^*(X)$ for log-supermodular models (the first inequality in the proof
of Lemma~\ref{lem:ruozzi}, \cite{ruozzi2012bethe}), and $B_H=MB_G=Mp_B$ for every $M$-sheeted cover $H$ of $G$
(Lemma~\ref{lem:treelike}(c)).  We use the GKS inequalities in the form
\cite[Thms.~3.5, 3.6(a)]{grimmett2016correlation_v2}: for nonnegative couplings
and fields, $\langle\sigma_A\rangle\ge0$ and $\langle\sigma_A\rangle$ is
nondecreasing in every coupling and every vertex field.  We use the GHS
inequality \cite[Thm.~2]{griffiths1970concavity} in the form
$\kappa_3(\sigma_x,\sigma_y,\sigma_z)=\partial_{h_y}\partial_{h_z}\langle\sigma_x\rangle\le0$
for nonnegative couplings and vertex fields; in particular truncated two-point
functions $\langle\sigma_x;\sigma_y\rangle$ are nonincreasing in every vertex field.
In the four-spin form of GHS use an extra spin $0$ with couplings
$J_{0v}=h_v$ and condition on $\sigma_0=+1$. Repeated indices follow
from $\kappa_3(\sigma_x,\sigma_x,\sigma_y)=-2\langle\sigma_x\rangle
\langle\sigma_x;\sigma_y\rangle\le0$ by GKS.

\subsection{Short cycles}

\begin{lemma}[$=$ Lemma~\ref{lem:shortcycle}]\label{lem:app-shortcycle}
With $K=\max_v(\abs h+\sum_{e\ni v}J_e)$ and
$d_0=2(1+e^{2K})^{-2}\min_e\tanh(2J_e)$, every cover $H$ and every family
$\mathcal C$ of vertex-disjoint simple cycles of $H$ satisfy
$2U_H\ge\sum_{C\in\mathcal C}d_0^{\abs C}$.  (The same proof works with vertex fields $h_v$ pulled back from $G$,
using $|h_v|$ in the maximum and the corresponding Bethe value.)
\end{lemma}

\begin{proof}
Choose one edge $e_C$ on each $C\in\mathcal C$ and let $\widehat H$ be the double
cover of $H$ crossed exactly at the chosen edges; it is a $2M$-sheeted cover of
$G$, so $Z_{\widehat H}\ge(Z_B^*)^{2M}$ by Lemma~\ref{lem:ruozzi}.  It remains to
show $Z_{\widehat H}/Z_H^2\le\exp(-\sum_Cd_0^{\abs C})$, since then
$2Mp_B\le\log Z_{\widehat H}\le2P_H-\sum_Cd_0^{\abs C}$.

Write a configuration of $\widehat H$ as a pair $(\sigma,\tau)$ of
configurations of $H$ (the two layers), and let $D=\{x:\sigma_x\ne\tau_x\}$, so
that $(\sigma,\tau)\leftrightarrow(D,\sigma)$ is a bijection.  For an uncrossed
edge $xy$ the weight is $J(\sigma_x\sigma_y+\tau_x\tau_y)$, which equals
$2J\sigma_x\sigma_y$ if $x,y$ lie on the same side of $D$ and $0$ otherwise; the
fields contribute $2h_x\sigma_x$ off $D$ and $0$ on $D$.  For a crossed edge the
weight $J(\sigma_x\tau_y+\tau_x\sigma_y)$ is the same except that it equals
$-2J\sigma_x\sigma_y$ when $x,y\in D$.  Summing first over $\sigma|_D$ with
$D$ and $\sigma|_{V\setminus D}$ fixed,
\[
 \frac{Z_{\widehat H}}{Z_H^2}=\E\Big[\frac{Z^-_{D}}{Z^+_{D}}\Big],
\]
where the expectation is over two independent Gibbs samples of $H$, $Z^+_D$ is
the zero-field partition function of $H[D]$ with couplings $2J_e$, and $Z^-_D$
is the same with the sign of the coupling reversed on the crossed edges inside
$H[D]$.  Expand both in even subgraphs $S$ of $H[D]$ with weights
$u^S=\prod_{e\in S}u_e$, $u_e=\tanh2J_e$; the term of $S$ in $Z^-_D$ carries the
sign $(-1)^{\abs{S\cap X}}$, $X$ the set of crossed edges.  Let
$\mathcal C_D=\{C\in\mathcal C:V(C)\subseteq D\}$.  The group
$\{0,1\}^{\mathcal C_D}$ acts freely on even subgraphs of $H[D]$ by symmetric
differences with the cycles in $\mathcal C_D$.  The cycles are vertex-disjoint
and each contains exactly one crossed edge, so on an orbit the crossed edges not
on cycles of $\mathcal C_D$ have a constant membership, and the orbit sums
factorize: with $a_C=u^{S\cap C}$, $b_C=u^{C\setminus S}$ (so
$a_C,b_C\le1$, $a_Cb_C=u_C:=\prod_{e\in C}u_e$), the orbit of $S$ contributes
$\pm w\prod_{C\in\mathcal C_D}(a_C-b_C)$ to $Z^-_D$ and
$w\prod_{C\in\mathcal C_D}(a_C+b_C)$ to $Z^+_D$ for a common $w\ge0$.  Since
$a_C\in[u_C,1]$, $\abs{a_C-b_C}/(a_C+b_C)=\abs{a_C^2-u_C}/(a_C^2+u_C)\le
(1-u_C)/(1+u_C)$.  Hence
\[
 \frac{Z_{\widehat H}}{Z_H^2}\le\E\prod_{C\in\mathcal C}\Big(1-q_C\one_{\{V(C)\subseteq D\}}\Big),
 \qquad q_C=\frac{2u_C}{1+u_C}\ge u_C .
\]
Conditionally on both samples at all other vertices, $\sigma_x=+1$ has
probability in $[\delta,1-\delta]$, $\delta=(1+e^{2K})^{-1}$, and the same holds
for $\tau_x$ independently, so $x\in D$ with conditional probability at least
$\min\{2\delta(1-\delta),\delta^2+(1-\delta)^2\}\ge p:=2\delta^2$.  By the chain
rule over the vertices of $C$, $\PP(V(C)\subseteq D\mid\text{configurations off
}C)\ge p^{\abs C}$.  The factors of the other cycles are functions of the
configurations off $C$, so conditioning successively on the cycles gives
$Z_{\widehat H}/Z_H^2\le\prod_C(1-p^{\abs C}q_C)\le\exp\{-\sum_C(p\min_eu_e)^{\abs
C}\}$, and $p\min_eu_e=d_0$.
\end{proof}

When all fields have the same sign, a similar bound with $\log(1+\prod_{e\in C}\beta_e)$
in place of $d_0^{\abs C}/2$ follows by pulling back the Bethe-optimal BP fixed
point with nonnegative magnetizations \cite[Lemma~3.3 and Thm.~3.4]{koehler2019fast}
(numbering of the NeurIPS proceedings version) and the nonnegativity of the
loop-series terms for attractive models \cite[Eqs.~(12)--(14), Thm.~1]{sudderth2007attractive};
we do not use this.

\subsection{The cavity map}

For a graph $X$ let $\vec E(X)$ be its set of directed edges.  For $e=(y\to x)$
put $f_e(s)=\operatorname{artanh}(\tanh J_e\tanh s)$, and for $u\ge0$ define the
cavity map on $[0,\infty)^{\vec E(X)}$ by
\[
 (T^X_u\xi)_{y\to x}=f_{yx}\Big(u+\sum_{z\sim y,\ z\ne x}\xi_{z\to y}\Big).
\]
Each $f_e$ is odd, increasing, strictly concave on $[0,\infty)$, with
$f_e(0)=0$, $f_e'(0)=\tanh J_e$, $f_e<J_e$ and $\tanh J_e\tanh s\le f_e(s)\le
\min(s\tanh J_e,J_e)$ for $s\ge0$; in particular $f_e$ is $1$-Lipschitz and
$f_e(s)<s\tanh J_e$ for $s>0$.  Hence $T^X_u$ is nondecreasing in $\xi$ and in
$u$, and maps $[0,J]^{\vec E(X)}$ into itself, where $J$ denotes the vector
$(J_e)$.  For $x\in V(X)$ and $\xi$ put
$\mu_x(\xi;u)=\tanh(u+\sum_{y\sim x}\xi_{y\to x})$.  When $X$ is a cover of $G$
with covering map $\pi$, the lift $\pi^*\xi$ of a vector on $\vec E(G)$
satisfies $T^X_u\pi^*\xi=\pi^*T^G_u\xi$, because $\pi$ is a bijection from the
edges at a vertex of $X$ to the edges at its image.

\begin{lemma}[Cavity fixed point and balls]\label{lem:app-cavity}
Let $X$ have positive couplings (edges of coupling $0$ may be deleted) and $u>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $T^X_u$ has a unique fixed point $x^{*,X}(u)$ in $[0,\infty)^{\vec E(X)}$;
$(T^X_u)^t0\uparrow x^{*,X}(u)$ and $(T^X_u)^tJ\downarrow x^{*,X}(u)$ as
$t\to\infty$.  If $X$ is a cover of $G$ then $x^{*,X}(u)=\pi^*x^*(u)$, where
$x^*(u)=x^{*,G}(u)$.  We put $m^{*,X}_x(u)=\mu_x(x^{*,X}(u);u)$ and
$m^*_v=m^{*,G}_v$.
\item If $\ell\ge1$ and the induced ball $B^X_\ell(x)$ is a tree, then
\[
 \mu_x\big((T^X_u)^\ell0;u\big)\ \le\ m_{X,x}(u)\ \le\ \mu_x\big((T^X_u)^{\ell-1}J;u\big).
\]
\item $0\le1-m_{X,x}(u)\le2e^{2\Delta J_{\max}}e^{-2u}$, and the same bound holds
for $1-m^{*,X}_x(u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The sequences $(T^X_u)^t0$ and $(T^X_u)^tJ$ are monotone and bounded, so they
converge to fixed points $\xi^-\le\xi^+$ by continuity.  If there are no edges the fixed point is the empty vector. Otherwise both are at least
$T^X_u0$, whose entries $f_e(u)$ are positive.  Let $\alpha$ be the largest
number with $\xi^-\ge\alpha\xi^+$; then $0<\alpha\le1$.  If $\alpha<1$, then for
every $e=(y\to x)$, with $S=\sum_{z\sim y,z\ne x}\xi^+_{z\to y}$,
\[
 \xi^-_e\ge f_e(u+\alpha S)>f_e(\alpha(u+S))\ge\alpha f_e(u+S)=\alpha\xi^+_e,
\]
using that $f_e$ is increasing and concave with $f_e(0)=0$; since $\vec E(X)$
is finite this contradicts the maximality of $\alpha$.  So $\xi^-=\xi^+$.  A
nonnegative fixed point $\xi$ satisfies $\xi=T^X_u\xi\le J$, hence
$(T^X_u)^t0\le\xi\le(T^X_u)^tJ$ for all $t$, and $\xi=\xi^\pm$.  For a cover,
$\pi^*x^*(u)$ is a nonnegative fixed point of $T^X_u$.

(b) Let $B=B^X_\ell(x)$.  By GKS, deleting all edges of $X$ not in $B$ does not
increase $m_{X,x}$; in the resulting graph $x$ only interacts with the tree $B$
with free boundary.  On a tree, summing out the branch behind a directed edge
$y\to x$ replaces it by the field $f_{yx}(u+\sum\text{(messages into $y$ from its
other neighbours)})$ on $x$; a vertex at distance $\ell$ sends $f_e(u)$.  Since
$B$ is a tree, the non-backtracking walks of length $<\ell$ starting at a
neighbour of $x$ are paths in $B$, so the message received by $x$ from $y$ is
exactly $((T^X_u)^\ell0)_{y\to x}$.  This gives the lower bound.  For the upper bound raise the fields at
all vertices outside $B^X_{\ell-1}(x)$ to $+\infty$; by GKS this does not
decrease $m_{X,x}$, and in the limit these spins are fixed to $+1$.  The
vertices of $B^X_{\ell-1}(x)$ interact with fixed spins only through edges to the
sphere of radius $\ell$; as $B$ is a tree, every vertex of that sphere has a
unique neighbour in $B^X_{\ell-1}(x)$ and there are no edges inside spheres.  So
each such edge $e$ acts as the field $J_e$, which is the message of the initial
vector $J$, and the same recursion gives $\mu_x((T^X_u)^{\ell-1}J;u)$.

(c) $m\ge0$ by GKS.  Conditionally on the other spins the local field at $x$ is
at least $u-\Delta J_{\max}$, so $\PP(\sigma_x=-1\mid\cdot)\le
e^{2\Delta J_{\max}}e^{-2u}$ and $1-m_{X,x}=2\PP(\sigma_x=-1)$.  For $m^{*,X}_x\ge\tanh u$
use $1-\tanh u\le2e^{-2u}$.
\end{proof}

Lemma~\ref{lem:treelike} identifies $B_X$ with these fixed points:
\begin{equation}\label{eq:app-B-integral}
 B_X(h)=\sum_{e\in E(X)}J_e+\abs{V(X)}h+\int_h^\infty\Big(\abs{V(X)}-\sum_{x\in V(X)}m^{*,X}_x(u)\Big)du\qquad(h\ge0),
\end{equation}
while for every finite graph, exactly,
\begin{equation}\label{eq:app-P-integral}
 P_X(h)=\sum_{e\in E(X)}J_e+\abs{V(X)}h+\int_h^\infty\Big(\abs{V(X)}-\sum_{x\in V(X)}m_{X,x}(u)\Big)du\qquad(h\ge0),
\end{equation}
because $\partial_uP_X=\sum_xm_{X,x}$ and
$P_X(u)-\sum_eJ_e-\abs{V(X)}u=\log\sum_\sigma\exp\{\sum_eJ_e(\sigma_x\sigma_y-1)+u\sum_x(\sigma_x-1)\}\to0$
as $u\to\infty$.  Both integrands are bounded by
$\abs{V(X)}\min(1,2e^{2\Delta J_{\max}}e^{-2u})$ by
Lemma~\ref{lem:app-cavity}(c).

\begin{lemma}[The Bethe magnetization dominates]\label{lem:app-bethemag}
Let $X$ be a finite cover of $G$ (with any number of sheets, not necessarily
connected), $\pi$ its covering map, and $u>0$.  Then $m_{X,x}(u)\le
m^*_{\pi(x)}(u)$ for every $x\in V(X)$.  Consequently, for $0\le a<b\le\infty$,
\begin{equation}\label{eq:app-U-integral}
 U_X(a)-U_X(b)=\int_a^b\sum_{x\in V(X)}\big(m^*_{\pi(x)}(u)-m_{X,x}(u)\big)\,du\ \ge0,
 \qquad U_X(\infty):=\lim_{b\to\infty}U_X(b)=0;
\end{equation}
in particular $U_X$ is nonincreasing on $[0,\infty)$.
\end{lemma}

\begin{proof}
Let $(X_N)$ be covers of $X$ such that for each fixed $R$ the fraction of
vertices of $X_N$ whose $R$-ball is not a tree tends to $0$ (uniform random
$N$-sheeted covers of $X$ have this property with probability tending to one,
see the proof of Lemma~\ref{lem:treelike}).  By
\cite[Thm.~6.9, Eq.~(6.3)]{watanabe2026firstcover}, applied to the cover $X_N\to X$ with
the pulled-back couplings and the constant field $u\ge0$, every lift $\tilde x$
of $x$ satisfies $m_{X_N,\tilde x}(u)\ge m_{X,x}(u)$.  (That theorem compares
the magnetization of one prescribed lift with that of its image, for an
arbitrary finite cover, positive couplings and nonnegative vertex fields.)
Average over the $N$ lifts of $x$.  The fraction of lifts whose $R$-ball is not
a tree is at most $\abs{V(X)}$ times the corresponding fraction for $X_N$, which
tends to $0$; for the other lifts Lemma~\ref{lem:app-cavity}(b) and
$T^{X_N}_u\pi_N^*=\pi_N^*T^G_u$ (for the composed covering map $\pi_N:X_N\to G$)
give $m_{X_N,\tilde x}(u)\le\mu_{\pi(x)}((T^G_u)^{R-1}J;u)$.  Letting $N\to\infty$
and then $R\to\infty$ (Lemma~\ref{lem:app-cavity}(a)) gives $m_{X,x}(u)\le
m^*_{\pi(x)}(u)$.  For \eqref{eq:app-U-integral} subtract
\eqref{eq:app-B-integral}, written for $B_X=Mp_B=MB_G$ with
$\sum_{x}m^*_{\pi(x)}=M\sum_vm^*_v$, from \eqref{eq:app-P-integral}; the
integrand is nonnegative and bounded by
$\abs{V(X)}\min(1,2e^{2\Delta J_{\max}}e^{-2u})$, which gives $U_X(b)\to0$.
\end{proof}

\subsection{The core}

Assume $r\ge2$.  The $2$-core $G_c$ of $G$ (the largest subgraph of minimum
degree at least $2$) is obtained by repeatedly deleting leaves; it is connected,
induced, has cycle rank $r$, and is not a cycle.  $G-E(G_c)$ is a forest each
of whose components meets $G_c$ in one vertex, its root; its components have
depth less than $n$.  A directed edge of $G$ not in $\vec E(G_c)$ is
\emph{inward} if it points towards the root of its tree and \emph{outward}
otherwise.  For an $M$-sheeted cover $H$ the $2$-core of $H$ is
$H_c=\pi^{-1}(G_c)$: this subgraph has minimum degree at least $2$, and since
trees are simply connected the preimage of each tree of $G-E(G_c)$ consists of
$M$ disjoint copies, each attached to $H_c$ at one vertex.  In particular every
simple cycle of $H$ lies in $H_c$, and the notions of inward and outward edges
lift.  For $\xi\ge0$ and every inward edge $e$ the value $((T^X_u)^t\xi)_e$
does not depend on $\xi$ or $t$ once $t\ge n$, as long as $X$ contains the tree
behind $e$; for $X=H$ or a subgraph of $H$ containing all edges outside $H_c$ it
equals $x^*_{\pi(e)}(u)$.

Let $A$ be the $\vec E(G_c)\times\vec E(G_c)$ matrix with $A_{ef}=\tanh J_e$ if
$f$ is a non-backtracking input of $e$, i.e.\ $f=(z\to y)$, $e=(y\to x)$,
$z\ne x$, and $A_{ef}=0$ otherwise.  This is the derivative at $0$ of $T^G_0$
restricted to the core, i.e.\ the $\tanh J_e$-weighted non-backtracking matrix of
$G_c$; let $\rho$ be its spectral radius.

\begin{lemma}\label{lem:app-core}
Assume $r\ge2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A$ is irreducible.
\item If $\rho>1$ there is $m_1>0$, depending only on $G,J$, such that
$x^*_e(u)\ge m_1$ for all $e\in\vec E(G_c)$ and all $u>0$.
\item If $\rho\le1$ then $x^*(u)\to0$ as $u\downarrow0$, and hence
$m^*_{\max}(u):=\max_vm^*_v(u)\to0$.
\item For $0<m\le C$ there is $\eta\in(0,\frac12]$, depending only on $m,C$ and
the couplings, such that for every edge $e$, $b\ge0$, $s\in[m,C]$ and
$\alpha\in[0,1]$,
\begin{equation}\label{eq:app-ratio}
 f_e(b+\alpha s)\ge\big(\alpha+\eta\alpha(1-\alpha)\big)f_e(b+s).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $f\Rightarrow e$ if $f$ is a non-backtracking input of $e$; we show that
the digraph $\Rightarrow$ on $\vec E(G_c)$ is strongly connected.  First, every
$e=(y\to x)$ is connected to its reverse $\bar e$ by a non-backtracking walk
$e,\dots,\bar e$ (read in the direction of travel).  The component of $x$ in
$G_c-\{xy\}$ contains a cycle: if $xy$ is not a bridge this component has
cycle rank $r-1\ge1$; if it is a bridge and the component were a tree, it would
have at least two leaves or be the single vertex $x$, but all its vertices
other than $x$ have degree at least $2$ in it and $x$ has degree at least $1$.
Take a shortest path $P$ in $G_c-\{xy\}$ from $x$ to a cycle $C$, go around $C$
and back along $P$, and then traverse $x\to y$; no step backtracks.  Second, a
walk in the line graph that is allowed to backtrack reaches every directed edge
from $e$ (as $G_c$ is connected), and each backtracking step can be replaced by
such a detour.

(b) By (a) and the Perron--Frobenius theorem $A\varphi=\rho\varphi$ for some
$\varphi>0$.  Let $\xi=\epsilon\varphi$ on $\vec E(G_c)$ and $\xi=0$
elsewhere.  For $e\in\vec E(G_c)$, using $f_e(s)\ge\tanh J_e\tanh s\ge\tanh
J_e(s-s^3/3)$ and that $e$ has at least one core input,
$(T^G_u\xi)_e\ge f_e(\epsilon(A\varphi)_e/\tanh J_e)\ge\epsilon\rho\varphi_e(1-\epsilon^2S^2/3)$
with $S=\max_e(A\varphi)_e/\tanh J_e$; for $\epsilon$ small this is at least
$\epsilon\varphi_e$, and $\xi\le J$.  Off the core $(T^G_u\xi)_e\ge0=\xi_e$.  So
$\xi\le T^G_u\xi$, hence $\xi\le(T^G_u)^t\xi\le(T^G_u)^tJ\to x^*(u)$ for every
$u>0$.  Take $m_1=\epsilon\min\varphi$.

(c) $x^*(u)$ is nondecreasing in $u$ (since $(T^G_u)^t0$ is), so
$\xi^0=\lim_{u\downarrow0}x^*(u)$ exists and $T^G_0\xi^0=\xi^0$.  By induction
on the depth, $\xi^0=0$ on inward edges.  On the core,
$\xi^0_e=f_e(\sum_f\xi^0_f)\le(A\xi^0)_e$, with strict inequality whenever
$\xi^0_e>0$.  If $\xi^0\ne0$ on the core, pairing with a positive left Perron
vector $\psi$ of $A$ gives $\psi^\top\xi^0<\psi^\top A\xi^0=\rho\psi^\top\xi^0\le
\psi^\top\xi^0$, a contradiction.  Then $\xi^0=0$ on outward edges too.

(d) For fixed $\alpha<1$ the map $b\mapsto f_e(b+\alpha s)/f_e(b+s)$ is
nondecreasing on $b\ge0$, because $\log f_e$ is concave on $(0,\infty)$ (the
logarithm of a positive concave function), so $f_e'/f_e$ is nonincreasing.  It
therefore suffices to take $b=0$.  Put
$\psi_{e,s}(\alpha)=f_e(\alpha s)/f_e(s)-\alpha$, a smooth function of
$(\alpha,s)\in[0,1]\times[m,C]$ that vanishes at $\alpha=0,1$ and is strictly
concave in $\alpha$, hence positive on $(0,1)$.  The function
$\psi_{e,s}(\alpha)/(\alpha(1-\alpha))$ extends continuously to $\alpha=0,1$
with the values $sf_e'(0)/f_e(s)-1$ and $1-sf_e'(s)/f_e(s)$, both positive by
strict concavity and $f_e(0)=0$.  Its minimum over the compact set
$[0,1]\times[m,C]$ and the finitely many edges is positive; let $\eta$ be the
smaller of it and $\frac12$.
\end{proof}

We shall iterate the function
\[
 g(v)=g_\eta(v)=v-\eta v(1-v),\qquad v\in[0,1],
\]
which is increasing ($g'\ge1-\eta>0$), convex, and satisfies $g(0)=0$,
$g(1)=1$, $g(v)\le v$.

\begin{lemma}\label{lem:app-iter}
Let $\eta\in(0,\frac12]$, $\gamma_\eta=\frac12\log(1+\eta/2)$ and
$0<\delta\le1$.  Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_{i\ge0}g^{\circ i}(1-\delta)\le1+\eta^{-1}+\log_+(1/(2\delta))/\log(1+\eta/2)$;
\item if $j\ge0$ and $\delta\ge e^{-\gamma_\eta j}$, then $g^{\circ j}(1-\delta)\le e^{-\eta j/4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $v_i=g^{\circ i}(1-\delta)$, a nonincreasing sequence, and $i_0$ the first
index with $v_{i_0}\le\frac12$.  While $v_i>\frac12$,
$1-v_{i+1}=(1-v_i)(1+\eta v_i)\ge(1+\eta/2)(1-v_i)$, so $(1+\eta/2)^i\delta<\frac12$
for $i<i_0$ and $i_0\le1+\log_+(1/(2\delta))/\log(1+\eta/2)$.  For $i\ge i_0$,
$v_{i+1}=v_i(1-\eta(1-v_i))\le(1-\eta/2)v_i$, so
$v_i\le\frac12(1-\eta/2)^{i-i_0}$.  Summing gives (a).  For (b) the case $j=0$
is trivial.  If $j\ge1$ and $\delta\ge e^{-\gamma_\eta j}$, then
$\log_+(1/(2\delta))\le\gamma_\eta j$, so $i_0\le1+j/2$, which is at most $j$
for $j\ge2$, and $i_0\le1=j$ for $j=1$ because $i_0$ is an integer.  Hence
$v_j\le\frac12(1-\eta/2)^{j-i_0}\le\frac12(1-\eta/2)^{j/2-1}\le(1-\eta/2)^{j/2}\le
e^{-\eta j/4}$, using $(1-\eta/2)^{-1}\le2$.
\end{proof}

\subsection{Exponential precision in high girth}

\begin{lemma}\label{lem:app-highgirth}
Assume $r\ge2$ and $\rho>1$.  There are $C,c>0$, depending only on $G$ and $J$,
such that for every cover $H$, every $h\in\R$ and every integer $k\ge1$,
$0\le p_H(h)-p_B(h)\le C(e^{-ck}+b_k)$, where $b_k$ is the fraction of vertices
of $H$ whose ball of radius $k$ is not a tree.
\end{lemma}

\begin{proof}
The lower bound is Lemma~\ref{lem:ruozzi}.  Both sides are even and continuous
in $h$, so let $h>0$.  Fix the constants: $m_1$ from
Lemma~\ref{lem:app-core}(b), $\eta$ from Lemma~\ref{lem:app-core}(d) with
$m=m_1$ and $C=\Delta J_{\max}$, $\gamma=\gamma_\eta$, and
$c_0=\tanh(1)\min_e(\tanh J_e)/J_e\in(0,1)$.

\emph{Convergence of the iteration on $G$.}  Let $u>0$, $\xi^{(t)}=(T^G_u)^t0\le
x^*(u)$, and for $e\in\vec E(G_c)$ write the fixed-point equation as
$x^*_e=f_e(b_e+s_e)$, where $b_e$ is $u$ plus the inward inputs of $e$ and
$s_e\in[m_1,\Delta J_{\max}]$ is the sum of its core inputs.  For $t\ge n$ the
inward inputs of $\xi^{(t)}$ are exact, so with
$\alpha_t=\min_{e\in\vec E(G_c)}\xi^{(t)}_e/x^*_e(u)$ and
\eqref{eq:app-ratio},
\[
 \xi^{(t+1)}_e\ge f_e(b_e+\alpha_ts_e)\ge(\alpha_t+\eta\alpha_t(1-\alpha_t))x^*_e,
 \qquad\text{i.e.}\qquad 1-\alpha_{t+1}\le g(1-\alpha_t).
\]
Since $\xi^{(t)}_e\ge f_e(u)\ge\tanh J_e\tanh u$ for $t\ge1$ and $x^*_e\le J_e$,
$1-\alpha_n\le1-c_0\min(u,1)$.  Hence on the core
$x^*_e-\xi^{(n+j)}_e\le J_{\max}g^{\circ j}(1-c_0\min(u,1))$.  An outward edge
at depth $d\le n$ below the core is obtained from core and inward edges by $d$
applications of $1$-Lipschitz maps with at most $\Delta$ inputs, and
$\xi^{(t)}$ is nondecreasing in $t$, so
\begin{equation}\label{eq:app-iter-G}
 \|x^*(u)-(T^G_u)^{t}0\|_\infty\le\Delta^nJ_{\max}\,g^{\circ(t-2n)}\big(1-c_0\min(u,1)\big)\qquad(t\ge2n).
\end{equation}
By Lemma~\ref{lem:app-iter}(b) the right side is at most
$\Delta^nJ_{\max}e^{-\eta(t-2n)/4}$ whenever $c_0\min(u,1)\ge e^{-\gamma(t-2n)}$.

\emph{Integration.}  By \eqref{eq:app-U-integral} with $b=\infty$,
$p_H(h)-p_B(h)=M^{-1}U_H(h)=M^{-1}\int_h^\infty\sum_x\delta_x(u)\,du$ with
$\delta_x=m^*_{\pi(x)}-m_{H,x}\in[0,1]$, and $\delta_x(u)\le1-m_{H,x}(u)\le
C_2e^{-2u}$, $C_2=2e^{2\Delta J_{\max}}$ (Lemma~\ref{lem:app-cavity}(c)).  The
$nb_kM$ vertices with a non-tree $k$-ball contribute at most
$nb_k\int_0^\infty\min(1,C_2e^{-2u})du\le nb_k(1+C_2)$ after division by $M$.
If the $k$-ball of $x$ is a tree, Lemma~\ref{lem:app-cavity}(b) (with the
lifted iterates) and the $1$-Lipschitz property of $\tanh$ give
$\delta_x(u)\le\Delta\|x^*(u)-(T^G_u)^k0\|_\infty$.  Let
$k_1=2n+\lceil\log(1/c_0)/\gamma\rceil$, and for $k\ge k_1$ put $j=k-2n$, so that
$c_0\ge e^{-\gamma j}$, and $u_0=e^{-\gamma j}/c_0\le1$.  Splitting $(0,\infty)$
at $u_0$ and at $j$, these vertices contribute at most
\[
 n\Big(u_0+j\,\Delta^{n+1}J_{\max}e^{-\eta j/4}+\tfrac12C_2e^{-2j}\Big)
\]
after division by $M$, since $c_0\min(u,1)\ge e^{-\gamma j}$ for $u\ge u_0$.  This is at
most $C'e^{-c'k}$ with $c'=\min(\gamma,\eta/8)$ and $C'$ depending on $G,J$.
For $k<k_1$ use $p_H-p_B\le M^{-1}\int_0^\infty\sum_x\delta_x\le n(1+C_2)$.
\end{proof}

\subsection{Locality of correlations in a positive field}

\begin{lemma}\label{lem:app-locality}
Let $X$ be a finite graph of maximum degree $\Delta$ with couplings in
$[0,J_*]$ and fields $b_v\ge h>0$.  For $A$ a set of one or two vertices,
$\sigma_A=\prod_{v\in A}\sigma_v$ and $B_R(A)$ the induced ball of radius $R\ge1$,
\[
 0\le\langle\sigma_A\rangle_X-\langle\sigma_A\rangle_{B_R(A)}\le\frac{\abs A\Delta J_*}{hR},
\]
the second expectation being taken with free boundary.
\end{lemma}

\begin{proof}
The left inequality is GKS (deleting edges and isolating vertices).  Let $S_j$
be the sphere of radius $j$ around $A$, $0\le j<R$.  Raising the fields outside
$B_j(A)$ to $+\infty$ does not decrease $\langle\sigma_A\rangle_X$ (GKS) and
fixes those spins to $+1$; the result is the model on $B_j(A)$ with additional
fields $a^{(j)}_w\le\Delta J_*$ on $S_j$, and by GKS once more it is at most
$\langle\sigma_A\rangle$ in the model on $B_R(A)$ with the additional fields
$a^{(j)}$ on $S_j$.  We bound the effect of a nonnegative field increment $a$
on the model $B_R(A)$ with fields $b$.  Write $\chi_{vw}(b')=\langle\sigma_v;\sigma_w\rangle_{b'}$,
which is nonincreasing in $b'$ by GHS.  For $\abs A=1$,
$\partial_{b_w}\langle\sigma_v\rangle=\chi_{vw}$.  For $A=\{v,v'\}$, GHS
($\kappa_3\le0$) and $0\le\langle\sigma\rangle\le1$ give
\[
 \partial_{b_w}\langle\sigma_v\sigma_{v'}\rangle
 =\kappa_3(\sigma_v,\sigma_{v'},\sigma_w)+\langle\sigma_v\rangle\chi_{v'w}+\langle\sigma_{v'}\rangle\chi_{vw}
 \le\chi_{vw}+\chi_{v'w}.
\]
Integrating along $b+\theta a$, $0\le\theta\le1$, and using that $\chi$ decreases,
the increase of $\langle\sigma_A\rangle$ is at most $\sum_{v\in
A}\sum_wa_w\chi_{vw}(b)$.  Moreover $\sum_wb_w\chi_{vw}(b)\le
\int_0^1\sum_wb_w\chi_{vw}(\theta b)\,d\theta=\langle\sigma_v\rangle_b\le1$,
so $\sum_w\chi_{vw}(b)\le1/h$.  Summing over the $R$ disjoint spheres,
$R(\langle\sigma_A\rangle_X-\langle\sigma_A\rangle_{B_R(A)})\le\sum_{v\in
A}\sum_{w}\Delta J_*\chi_{vw}(b)\le\abs A\Delta J_*/h$.
\end{proof}

\subsection{Localization of the excess at a cut}

For a graph $X$, a set $F$ of edges and $L\ge0$, let $N_L(X,F)$ be the subgraph
induced by the vertices at distance at most $L$ from an endpoint of $F$, with
the edges of $F$ marked.  For covers $H,H'$ of $G$ an isomorphism
$N_L(H,F)\cong N_L(H',F')$ \emph{over $G$ with marks} is a graph isomorphism
commuting with the covering maps and mapping $F$ onto $F'$.  It maps each
endpoint $v$ of $F$ to an endpoint $v'$ of $F'$ and the induced ball
$B_L(\{v,w\})$ of an edge $vw\in F$ onto $B_L(\{v',w'\})$, because shortest
paths of length at most $L$ from the endpoints stay inside $N_L$.

\begin{lemma}[Localization]\label{lem:app-localize}
Let $r\ge2$.  For an integer $R\ge1$ and an $M$-sheeted cover $H$ let $F$ be a
set of edges of minimum size meeting all simple cycles of length at most $R$,
$k=\abs F=k_R(H)$.  For every $\epsilon>0$ there are $L_\epsilon$ and $C,c>0$,
depending only on $G,J,h,\epsilon$ (and not on $R,M,H$), such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if a cover $H'$ of $G$ with any number of sheets contains a set $F'$ of
edges with $N_{L_\epsilon}(H,F)\cong N_{L_\epsilon}(H',F')$ over $G$ with marks,
then $U_H\le U_{H'}+\epsilon k+CM\log(2M)e^{-cR}$;
\item $0\le U_H\le Ck+CM\log(2M)e^{-cR}$.
\end{enumerate}
\end{lemma}

The rest of this subsection proves Lemma~\ref{lem:app-localize}.  Since
$U_H\le aM$ (Lemma~\ref{lem:ruozzi}), it suffices to prove (a) and (b) for
$R\ge R_0$ with $R_0$ depending on $G$ only, and to enlarge $C$ by the factor
$ae^{cR_0}$.  Every edge of $F$ lies on a simple cycle of length at most $R$
(otherwise it could be removed), so $F\subseteq E(H_c)$.  Put $Y=H-F$, whose
girth exceeds $R$, and
\[
 U_H=U_Y+D_H,\qquad D_H=(P_H-P_Y)-(B_H-B_Y).
\]
The three regimes are: (I) $h>0$; (II) $h=0$, $\rho\le1$; (III) $h=0$,
$\rho>1$.  The common field is fixed throughout; $Y'=H'-F'$.

\subsubsection*{Step 1: the part without $F$}

\emph{(I).}  Let $X$ be any graph of maximum degree $\le\Delta$, couplings in
$(0,J_{\max}]$ and girth larger than $R\ge3$, and $\ell=\lfloor(R-1)/2\rfloor$.
Then for every $h>0$
\begin{equation}\label{eq:app-Y-pos}
 0\le U_X(h)\le C_h\abs{V(X)}e^{-c_hR},
\end{equation}
with $C_h,c_h$ depending on $h,\Delta,J_{\max}$.  Indeed, every ball of radius
$\ell$ in $X$ is a tree, since a non-tree ball of radius $\ell$ contains a cycle
of length at most $2\ell+1\le R$.  For $u\ge h$ let $\xi^{(t)}=(T^X_u)^t0$ and
$\alpha_t=\min_e\xi^{(t)}_e/x^{*,X}_e(u)$.  With $S_e\le\Delta J_{\max}$ the sum
of the inputs of $e$ at the fixed point, concavity and $f_e(0)=0$ give
$\xi^{(t+1)}_e\ge f_e(u+\alpha_tS_e)\ge\lambda f_e(u+S_e)$ for
$\lambda=(u+\alpha_tS_e)/(u+S_e)\ge\alpha_t+(1-\alpha_t)\theta$,
$\theta=h/(h+\Delta J_{\max})$.  Hence $1-\alpha_t\le(1-\theta)^t$ and, by
Lemma~\ref{lem:app-cavity}(b), $m^{*,X}_x(u)-m_{X,x}(u)\le\Delta
J_{\max}(1-\theta)^\ell$.  Writing $U_X(h)$ as the difference of
\eqref{eq:app-B-integral} and \eqref{eq:app-P-integral}, splitting at $u=\ell$
and using Lemma~\ref{lem:app-cavity}(c),
$U_X(h)\le\abs{V(X)}(\ell\Delta J_{\max}(1-\theta)^\ell+e^{2\Delta J_{\max}}e^{-2\ell})$.
We apply this to $X=Y$, $\abs{V(Y)}=nM$.

\emph{(II).}  Let $h=0$ and $\rho\le1$.  Then
\begin{equation}\label{eq:app-Y-zero}
 0\le U_Y(0)\le C_{\rm II}M\log(2M)\,t_{\max}^{\lfloor R/2\rfloor},\qquad t_{\max}=\max_e\tanh J_e<1,
\end{equation}
with $C_{\rm II}$ depending on $G,J$.  The even-subgraph expansion
\[
 Z_X(0)=2^{\abs{V(X)}}\prod_{e\in E(X)}\cosh J_e\sum_{S}\prod_{e\in S}\tanh J_e
\]
(over even subgraphs $S$ of $X$) has nonnegative terms, so for covers $Y_N$ of
$Y$ with $N$ sheets
$N^{-1}\log Z_{Y_N}(0)\ge\abs{V(Y)}\log2+\sum_{e\in E(Y)}\log\cosh J_e$, and by
Lemma~\ref{lem:treelike}(b) the same lower bound holds for $B_Y(0)$.  Hence
$U_Y(0)\le\log\sum_S\prod_{e\in S}\tanh J_e$.  Decomposing each even subgraph
into edge-disjoint simple cycles is injective from even subgraphs to finite sets
of distinct simple cycles and preserves the weight, so
$U_Y(0)\le\log\prod_C(1+w(C))\le\sum_Cw(C)$, the sum over simple cycles of $Y$
with $w(C)=\prod_{e\in C}\tanh J_e$.  Every simple cycle of $Y$ has length
$j>R$ and lies in $H_c$.  Root it at one of its $2j$ directed edges; the first
$j-l$ steps, $l=\lfloor R/2\rfloor$, form a non-backtracking path in $H_c$, and
the remaining path of length $l$ back to the start is the unique path of length
$l$ between its endpoints, since two distinct such paths would close a cycle of
length at most $2l\le R$ in $Y$.  The weighted number of non-backtracking paths
of length $t$ in $H_c$ from a given directed edge equals that in $G_c$ from its
projection, which is at most $\kappa_\varphi\rho^t\le\kappa_\varphi$,
$\kappa_\varphi=\max\varphi/\min\varphi$, with the positive Perron vector
$\varphi$ of the irreducible matrix $A^\top$ (Lemma~\ref{lem:app-core}(a)).
Thus the weight of rooted cycles of length $j$ is at most
$2M\abs E\kappa_\varphi t_{\max}^l$, and summing over $R<j\le nM$ with the
factor $1/(2j)$ gives \eqref{eq:app-Y-zero}.

\emph{(III).}  At the positive field $u=1$, \eqref{eq:app-Y-pos} gives
$U_Y(1)\le C_1nMe^{-c_1R}$; the passage from $0$ to $1$ is Step~4.

\subsubsection*{Step 2: the difference at $F$ in a positive field}

Let $u>0$ be a common field and $L\ge1$.  We claim
\begin{equation}\label{eq:app-D-local}
 \abs{D_H(u)-D_{H'}(u)}\le\frac{8\Delta J_{\max}^2\,k}{uL}\quad\text{whenever}\quad N_L(H,F)\cong N_L(H',F')\ \text{over $G$ with marks},
\end{equation}
and $\abs{D_H(u)}\le2J_{\max}k$ for every $u\ge0$.  For $0\le s\le1$ let $H_s$
be $H$ with the couplings of $F$ multiplied by $s$, so that $H_0=Y$ (with $F$
present with coupling $0$, which does not change distances) and
\[
 P_H(u)-P_Y(u)=\int_0^1\sum_{e=vw\in F}J_e\langle\sigma_v\sigma_w\rangle_{H_s,u}\,ds .
\]
Each integrand lies in $[0,1]$, which gives $\abs{P_H-P_Y}\le J_{\max}k$.  Let
$(H_N)$ be covers of $H$ with $N$ sheets whose fractions of vertices with non-tree
$R'$-balls tend to $0$ for each $R'$, and $Y_N=H_N-\pi_N^{-1}(F)$, which are
such covers of $Y$.  By Lemma~\ref{lem:treelike}(b),
\[
 B_H(u)-B_Y(u)=\lim_{N\to\infty}\int_0^1\sum_{e\in F}J_e\,\frac1N\sum_{\tilde e\in\pi_N^{-1}(e)}\langle\sigma_{\tilde v}\sigma_{\tilde w}\rangle_{H_{N,s},u}\,ds ,
\]
which again gives $\abs{B_H-B_Y}\le J_{\max}k$.  Now let
$\phi:N_L(H,F)\to N_L(H',F')$ be an isomorphism over $G$ with marks and
$e'=\phi(e)$.  By Lemma~\ref{lem:app-locality} with $A=\{v,w\}$, $J_*=J_{\max}$
and the field $u$, $\langle\sigma_v\sigma_w\rangle_{H_s,u}$ is within $2\Delta
J_{\max}/(uL)$ of the same expectation on the induced ball $B_L(\{v,w\})$ of
$H_s$, and the latter is mapped by $\phi$ onto the ball of $e'$ in $H'_s$ with
the same couplings (they depend only on the projection to $G$ and the marks).
So the $P$-parts of $D_H$ and $D_{H'}$ differ by at most $4\Delta J_{\max}^2k/(uL)$.
For the $B$-parts, if the $(L+1)$-ball of $\tilde v$ in $H_N$ is a tree, the
ball $B_L(\{\tilde v,\tilde w\})$ is a tree, and the covering map induces an
isomorphism, preserving marks and projections to $G$, from it onto the tree formed by joining two roots by $e$ and growing from each root
the non-backtracking walks of length at most $L$ whose first edge is
not $e$. In this description these walks stay in $N_L(H,F)$, so this marked tree is
determined by $N_L(H,F)$ and is isomorphic, via $\phi$, to the corresponding
tree for $e'$ in $H'$.  The fraction of lifts $\tilde e$ of $e$ whose
$(L+1)$-ball is not a tree tends to $0$ as $N\to\infty$.  Applying
Lemma~\ref{lem:app-locality} in $H_{N,s}$ and $H'_{N,s}$ to the good lifts and
the bound $2$ to the others, the limits of the $B$-parts differ by at most
$4\Delta J_{\max}^2k/(uL)$.  This proves \eqref{eq:app-D-local}.

\subsubsection*{Step 3: the difference at $F$ in zero field when $\rho\le1$}

Let $h=0$ and $\rho\le1$.  For every graph $X$ among $H_s$, $H_{N,s}$, $H'_s$,
$H'_{N,s}$ and every edge $vw$ of $X$,
\begin{equation}\label{eq:app-two-point-shift}
 0\le\langle\sigma_v\sigma_w\rangle_{X,u}-\langle\sigma_v\sigma_w\rangle_{X,0}\le m^*_{\max}(u)^2\qquad(u>0).
\end{equation}
Indeed the left inequality is GKS.  By GHS the truncated function
$\langle\sigma_v;\sigma_w\rangle$ is nonincreasing in the common field, so
$\langle\sigma_v\sigma_w\rangle_{X,u}\le\langle\sigma_v\sigma_w\rangle_{X,0}+m_{X,v}(u)m_{X,w}(u)$;
by GKS $m_{X,v}(u)$ is at most the magnetization in the cover $H$, $H_N$, $H'$
or $H'_N$ of $G$ with unweakened couplings, which is at most
$m^*_{\max}(u)$ by Lemma~\ref{lem:app-bethemag}.  Integrating
\eqref{eq:app-two-point-shift} as in Step~2 gives $\abs{D_X(0)-D_X(u)}\le
J_{\max}k\,m^*_{\max}(u)^2$ for $X=H$ and $X=H'$ (both the $P$-part and the
$B$-part move in the same direction by at most this amount).  Given $\epsilon>0$
choose, by Lemma~\ref{lem:app-core}(c), $u_\epsilon>0$ with
$2J_{\max}m^*_{\max}(u_\epsilon)^2\le\epsilon/2$, and then
$L\ge16\Delta J_{\max}^2/(\epsilon u_\epsilon)$.  With
\eqref{eq:app-D-local} at $u_\epsilon$,
\begin{equation}\label{eq:app-D-zero}
 \abs{D_H(0)-D_{H'}(0)}\le\epsilon k .
\end{equation}

\subsubsection*{Step 4: from zero field to a small field when $\rho>1$}

Let $\rho>1$.  We show that there are $C_4,c_4>0$ and $R_0$, depending only on
$G,J$, such that for all $0<a\le1$ and $R\ge R_0$
\begin{equation}\label{eq:app-small-field}
 0\le U_H(0)-U_H(a)\le C_4a\big(1+\log(1/a)\big)k+C_4Me^{-c_4R}.
\end{equation}
The left inequality is Lemma~\ref{lem:app-bethemag}.  Fix $m_1$ and $\eta$ as in
the proof of Lemma~\ref{lem:app-highgirth} and $c_0$ as there; let
$\ell=\lfloor(R-1)/2\rfloor$, $j=\ell-2n$ and $R_0=8n+6$, so that $j\ge R/4$
for $R\ge R_0$.  Fix $u\in(0,1]$.

\emph{Free-boundary lower bound.}  The balls of radius $\ell$ in $Y$ are trees.
By GKS and Lemma~\ref{lem:app-cavity}(b) in $Y$, $m_{H,x}(u)\ge
m_{Y,x}(u)\ge\mu_x(y^{(\ell)};u)$ with $y^{(t)}=(T^Y_u)^t0$, which we extend by
$0$ to the directed edges of $F$.  Since $\tanh$ is $1$-Lipschitz and
$x^{*,H}=\pi^*x^*$,
\begin{equation}\label{eq:app-deficit-sum}
 \sum_{x\in V(H)}\big(m^*_{\pi(x)}(u)-m_{H,x}(u)\big)\le\sum_{e\in\vec E(H)}d_e,\qquad d_e=x^*_{\pi(e)}(u)-y^{(\ell)}_e .
\end{equation}

\emph{Deficits along the core.}  Inward edges are exact for $t\ge n$, so their
$d_e$ vanish.  Let $\vec F$ be the $2k$ directed edges of $F$, and let $D$ be
the set of core directed edges of $H$ that lie in $\vec F$ or have an input in
$\vec F$; $\abs D\le2k\Delta$.  On the core directed edges not in $\vec F$ put
$z^{(t)}_e=1-y^{(t)}_e/x^*_{\pi(e)}$, and on $\vec F$ put $z^{(t)}_e=1$.
On the core of $H$ define the stochastic matrix $K_{ef}=x^*_{\pi(f)}/s_{\pi(e)}$
for $f\Rightarrow e$, where $s_{\pi(e)}\in[m_1,\Delta J_{\max}]$ is the sum of the
core inputs of $\pi(e)$ at the fixed point; it is the lift of the
corresponding matrix $K^G$ on $\vec E(G_c)$, whose nonzero entries are at least
$\kappa=m_1/(\Delta J_{\max})$ and which is irreducible by
Lemma~\ref{lem:app-core}(a).  Its stationary distribution $\nu$ (a row vector,
$\nu K^G=\nu$) satisfies $\nu_f\ge\nu_e\kappa^{\abs{\vec E}}$ for all $e,f$ (follow
a path of length less than $\abs{\vec E}$ from $e$ to $f$), hence
$\nu_{\min}:=\min\nu\ge\kappa^{\abs{\vec E}}/\abs{\vec E}$.  The lift
$\tilde\nu=\nu\circ\pi$ is stationary for $K$ (the edges $e$ having a given
$f$ as an input are in bijection with those of $\pi(f)$) and has total mass $M$.

Let $t_0=n$.  For $t\ge t_0$ the inward inputs of $y^{(t)}$ are exact, and
$y^{(t)}_e\ge f_e(u)$ gives $z^{(t)}_e\le1-c_0u=:\beta$ off $\vec F$.  If $e\notin
D$, all inputs of $e$ are present in $Y$, and writing
$\sum_fy^{(t)}_f=s_{\pi(e)}(1-(Kz^{(t)})_e)$ in \eqref{eq:app-ratio} gives
\[
 z^{(t+1)}_e\le g\big((Kz^{(t)})_e\big)\qquad(e\notin D,\ t\ge t_0).
\]
Let $(W_i)_{i\ge0}$ be the Markov chain with transition matrix $K$, $W_0=e$, and
$T$ its first hitting time of $D$ ($T=0$ if $e\in D$).  We claim
\begin{equation}\label{eq:app-walk}
 z^{(t_0+i)}_e\le w^{(i)}_e:=\E_e\big[g^{\circ\min(T,i)}(\beta)\big]\qquad(e\ \text{a core directed edge},\ e\notin\vec F,\ i\ge0),
\end{equation}
where $w^{(i)}_e$ is defined by the same formula for every core directed edge.  For $i=0$ and for $e\in
D\setminus\vec F$ this is $z\le\beta$.  If $e\notin D$, then $T=1+T\circ\theta$
for the shifted chain, so by the induction hypothesis, monotonicity of $g$ and
Jensen's inequality for the convex $g$,
\[
 z^{(t_0+i+1)}_e\le g\big((Kw^{(i)})_e\big)=g\Big(\E_e\big[g^{\circ\min(T,i+1)-1}(\beta)\big]\Big)\le\E_e\big[g^{\circ\min(T,i+1)}(\beta)\big].
\]
(The inputs $f$ of $e\notin D$ are not in $\vec F$, so the hypothesis applies to
them.)  Started from $\tilde\nu$, the chain has law $\tilde\nu$ at every time,
so $\PP_{\tilde\nu}(T=i)\le\tilde\nu(D)\le\abs D$, and with $g^{\circ i}(\beta)$
nonincreasing in $i$,
\[
 \sum_{e\notin\vec F}z^{(t_0+i)}_e\le\nu_{\min}^{-1}\E_{\tilde\nu}\big[g^{\circ\min(T,i)}(\beta)\big]
 \le\nu_{\min}^{-1}\Big(Mg^{\circ i}(\beta)+2k\Delta\sum_{i'<i}g^{\circ i'}(\beta)\Big).
\]
By Lemma~\ref{lem:app-iter}(a) the last sum is at most
$C(1+\log(1/u))$ with $C$ depending on $\eta,c_0$.

\emph{Back to the vertices.}  The sequence $y^{(t)}$ is nondecreasing in $t$, so
$z^{(t)}$ is nonincreasing, and $x^*-y^{(t)}\le J_{\max}z^{(t)}$ on all core
directed edges (on $\vec F$ because $y=0$ and $z=1$ there).  Write $d^{(t)}_e$
for the deficit at time $t$.  Inward edges have $d^{(t)}_e=0$ for $t\ge n$.  An
outward edge at depth $d\le n$ below the core satisfies $d^{(t)}_e\le\sum_f
d^{(t-1)}_f$ over its inputs, because $f_e$ is $1$-Lipschitz; unwinding, its
deficit at time $\ell$ is at most a sum of at most $\Delta^n$ core deficits at
times $\ge\ell-n=t_0+j$, and each core directed edge occurs in the unwinding of
at most $C_G$ outward edges (those of the trees hanging at its head).  Hence the
right side of \eqref{eq:app-deficit-sum} is at most
$(1+C_G\Delta^n)J_{\max}\sum_ez^{(t_0+j)}_e$, summed over the core directed
edges, of which those in $\vec F$ contribute $2k$.  Altogether
\[
 \sum_{x\in V(H)}\big(m^*_{\pi(x)}(u)-m_{H,x}(u)\big)\le C_3\Big(Mg^{\circ j}(1-c_0u)+k\big(1+\log(1/u)\big)\Big),
\]
with $C_3$ depending only on $G,J$.

\emph{Integration.}  By \eqref{eq:app-U-integral},
$U_H(0)-U_H(a)=\int_0^a\sum_x(m^*_{\pi(x)}-m_{H,x})du$.  The term with $k$
integrates to $C_3ka(2+\log(1/a))$.  For the other, $g^{\circ j}\le1$ for
$c_0u<e^{-\gamma_\eta j}$ and $g^{\circ j}(1-c_0u)\le e^{-\eta j/4}$ otherwise
(Lemma~\ref{lem:app-iter}(b)), so it integrates to at most
$C_3M(e^{-\gamma_\eta j}/c_0+e^{-\eta j/4})$.  Since $j\ge R/4$ this proves
\eqref{eq:app-small-field}.

\subsubsection*{Step 5: conclusion and choice of constants}

\emph{(I), $h>0$.}  Take $L_\epsilon=\lceil8\Delta J_{\max}^2/(h\epsilon)\rceil$.
By \eqref{eq:app-Y-pos}, \eqref{eq:app-D-local} and $U_{Y'}\ge0$,
$U_H=U_Y+D_H\le C_hnMe^{-c_hR}+D_{H'}+\epsilon k\le U_{H'}+\epsilon
k+C_hnMe^{-c_hR}$.  Also $U_H\le C_hnMe^{-c_hR}+2J_{\max}k$.

\emph{(II), $h=0$, $\rho\le1$.}  Take $L_\epsilon$ as in Step~3.  By
\eqref{eq:app-Y-zero} and \eqref{eq:app-D-zero}, $U_H(0)\le
C_{\rm II}M\log(2M)t_{\max}^{\lfloor R/2\rfloor}+D_{H'}(0)+\epsilon k\le U_{H'}(0)+\epsilon
k+C_{\rm II}M\log(2M)t_{\max}^{\lfloor R/2\rfloor}$, and $U_H(0)\le
C_{\rm II}M\log(2M)t_{\max}^{\lfloor R/2\rfloor}+2J_{\max}k$.

\emph{(III), $h=0$, $\rho>1$.}  Choose $a=a_\epsilon\in(0,1]$ with
$C_4a(1+\log(1/a))\le\epsilon/2$ and then
$L_\epsilon=\lceil16\Delta J_{\max}^2/(a\epsilon)\rceil$.  By
\eqref{eq:app-small-field}, case (I) at the field $a$ with $\epsilon/2$, and
the monotonicity $U_{H'}(a)\le U_{H'}(0)$ of Lemma~\ref{lem:app-bethemag}
(applied to the cover $H'$ of $G$),
\[
 U_H(0)\le U_H(a)+\tfrac\epsilon2k+C_4Me^{-c_4R}
 \le U_{H'}(a)+\epsilon k+(C_ane^{-c_aR}+C_4e^{-c_4R})M
 \le U_{H'}(0)+\epsilon k+CMe^{-cR}.
\]
For (b), \eqref{eq:app-small-field} with $a=1$ and case (I) at the field $1$ give
$U_H(0)\le(C_4+2J_{\max})k+(C_1n+C_4)Me^{-\min(c_1,c_4)R}$.

In all cases the order of choices is: the field ($h$, or $u_\epsilon$, or
$a_\epsilon$), then the radius $L_\epsilon$, then $C,c$; none of them depends on
$R$, $M$, $H$ or $H'$.  This completes the proof of
Lemma~\ref{lem:app-localize}. \qed

\subsection{Compression of marked neighbourhoods}

\begin{lemma}[Compression]\label{lem:app-compress}
Let $r\ge1$, $L\ge0$, $C_L=2\sum_{j=0}^L\Delta_G^j$, $k\ge1$ and $3C_Lk\le
m\le M$.  Let $\mathcal E$ be an event of connected labelled $M$-sheeted covers
and choose for each $H\in\mathcal E$ a set $F(H)$ of $k$ edges.  There is an
event $\mathcal E'$ of connected $m$-sheeted covers, each of which contains, for
some $H\in\mathcal E$, marked edges $F'$ with $N_L(H',F')\cong N_L(H,F(H))$
over $G$ with marks, such that
\[
 \PP_0^{(M)}(\mathcal E)\le\exp\{A_{G,L}k(1+\log(M/k))\}\PP_0^{(m)}(\mathcal E'),
\]
with $A_{G,L}$ depending only on $G$ and $L$.  More generally, if $w,w'\ge0$ and
$w(H)\le e^Bw'(H')$ whenever $H'$ is a compression of $H$ (an element of the set
$\mathrm{Comp}(H)$ constructed in the proof), then
$\E_0^{(M)}[\one_{\mathcal E}w]\le\exp\{B+A_{G,L}k(1+\log(M/k))\}\E_0^{(m)}[\one_{\mathcal E'}w']$.
\end{lemma}

\begin{proof}
Let $S$ be the set of sheets meeting $N_L(H,F)$.  There are at most $2k$ centres and each
ball of radius $L$ has at most $\sum_{j\le L}\Delta_G^j$ vertices, so $1\le
s=\abs S\le C_Lk$.  The \emph{record} of $H$ consists of $s$, the restriction of
each non-tree permutation $\pi_a$ to the pairs $(i,\pi_a(i))\in S\times S$
(relabelled increasingly as $[s]$), which is a partial injection with $e_a$
pairs and $h_a=s-e_a$ unmatched inputs, and the set $F$ (a set of $k$ edges of
the recorded subcover).  The record determines the marked graph $N_L(H,F)$: a
vertex at distance $<L$ from an endpoint lies on a sheet of $S$, and each of its
neighbours lies at distance $\le L$, so on a sheet of $S$ as well, and the
corresponding pair is recorded.

\emph{Completions.}  On $m$ sheets, put the record on the first $s$ sheets and
let $u=m-s\ge3C_Lk-s\ge2s$ be the number of outer sheets.  Complete each
$\pi_a$ by arranging the outer sheets in a cycle and inserting the $h_a$ maximal
open paths of the partial injection into distinct gaps of that cycle (a path
inserted into the gap $o\to o'$ becomes $o\to\text{path}\to o'$).  This gives
$(u-1)!\,(u)_{h_a}$ distinct permutations for each $a$; let
$\mathrm{Comp}(H)$ be the resulting set of $m$-sheeted covers.  In each of them
the pairs between inner sheets are exactly the recorded ones, and unmatched
ends lead to outer sheets.  Hence $N_L(H',F)\cong N_L(H,F)$ over $G$ with marks,
by induction on the distance (a step from a vertex at distance $<L$ uses a
recorded pair, as shown above).  Every $H'\in\mathrm{Comp}(H)$ is connected:
the outer sheets lie on one cycle of $\pi_1$, and every connected component of
the recorded subcover has an unmatched end, since otherwise its sheets would be
invariant under all $\pi_a$ in the connected cover $H$, forcing $s=M>C_Lk$.
Under $\PP_0^{(m)}$ the probability of $\mathrm{Comp}(H)$ is
\[
 \prod_a\frac{(u-1)!\,(u)_{h_a}}{m!}
 =\prod_a\frac1{(m)_{e_a}}\cdot\frac1u\prod_{i=0}^{h_a-1}\frac{u-i}{u+h_a-i}
 \ge u^{-r}3^{-\sum_ah_a}\prod_a(m)_{e_a}^{-1},
\]
using $m-e_a=u+h_a$ and $(u-i)/(u+h_a-i)\ge(u-h_a)/(u+h_a)\ge\frac13$ for
$u\ge2h_a$.

\emph{Comparison.}  Under $\PP_0^{(M)}$ the probability that $H\in\mathcal E$ has a
given record is at most the probability that, for some $S$ of size $s$, each
$\pi_a$ contains the $e_a$ prescribed pairs, i.e.\ at most $\binom
Ms\prod_a(M)_{e_a}^{-1}$.  Since $(m)_{e}\le(M)_e$, $h_a\le s$, $u\le M$ and
$s\log(eM/s)$ is increasing in $s\le M$, the ratio of the two probabilities is
at most
\[
 \binom Msu^r3^{rs}\le\exp\{C_Lk\log(eM/(C_Lk))+r\log M+rC_Lk\log3\}\le\exp\{A'k(1+\log(M/k))\},
\]
where we used $\log M\le k(1+\log(M/k))$ for $1\le k\le M$.  An $m$-sheeted
cover $H'$ belongs to $\mathrm{Comp}(H)$ for records that are determined by $s$
and the marked set (the recorded pairs are the pairs of $H'$ between its first
$s$ sheets), so to at most $C_Lk\binom{\abs{E(G)}C_Lk}{k}\le e^{A''k}$ records.
Let $\mathcal E'=\bigcup_{H\in\mathcal E}\mathrm{Comp}(H)$.  Summing over
records gives the first claim with $A_{G,L}=A'+A''$.  For the weighted form,
for $H$ with a given record, $w(H)\le e^B\min_{\mathrm{Comp}(H)}w'\le e^B$ times
the $\PP_0^{(m)}$-average of $w'$ over $\mathrm{Comp}(H)$, and the same summation applies.
\end{proof}

\section{Hierarchical couplings and vanishing fields}\label{app:cons}

\providecommand{\consB}{\mathcal B}
\providecommand{\consEnt}{\operatorname{Ent}}
\providecommand{\consKL}{D_{\mathrm{KL}}}
\providecommand{\consCov}{\operatorname{Cov}}
\providecommand{\consFix}{\operatorname{Fix}}

This appendix constructs, on every base graph, couplings for which the
leading term and the second-order term of the tilted wiring problem can be
computed at every kink. The construction keeps the spanning-tree couplings
arbitrary and makes the non-tree couplings successively weaker. Each
statement below records what is fixed before the number of sheets $M$ tends
to infinity, which normalization of the tilt exponent is used, and which
limits, if any, are taken afterwards.

\emph{Position in the paper.} Nothing in the proofs of
Theorems~\ref{thm:A}--\ref{thm:D} uses this appendix. Its results are examples:
they show that the boundary case $\tau=\sigma$ occurs
(Proposition~\ref{prop:cons:counterexample}), that the leading term does not
determine the second-order term (Proposition~\ref{prop:cons:identical}), and
how coexistence appears when the field vanishes together with $M\to\infty$
(Section~\ref{app:cons:vanishing}). The only comparison between true pressures
and block values proved here (Proposition~\ref{prop:cons:compare}) assumes that
every link coupling is small compared with the inverse square of the atom
degree; all statements below work inside this range, which is part of
Definition~\ref{def:cons:hier}.

Throughout, $G=(V,E)$ is a finite connected simple graph with cycle rank
$r\ge1$, $T$ is a spanning tree, and the non-tree edges are listed in an
arbitrary order $e_1,\dots,e_r$, $e_i=x_iy_i$. Couplings $J_e>0$ are finite
and the field $h\in\R$ is common to all vertices. For $0\le j\le r$ put
\[
  B_j=T\cup\{e_1,\dots,e_j\}.
\]
After aligning sheet names along $T$ (Section~\ref{sec:prelim}), a labelled
$M$-sheet cover $H$ is the same as an $r$-tuple
$(\pi_1,\dots,\pi_r)\in S_M^r$, the lift of $e_j$ joining $x_j$ in sheet $a$ to
$y_j$ in sheet $\pi_j(a)$; under $\PP_0$ the $\pi_j$ are independent and
uniform. We work with the spin partition function $Z_H$; all pressures below
include the full constants of $Z_H$, so $p_H=M^{-1}\log Z_H$,
$p_B=\log Z_B^*(G;J,h)$ and $p_G=\log Z_G$ exactly as in the main text.

\subsection{Block Bethe values and the block variational formula}
\label{app:cons:block}

\subsubsection{Atoms, blocks and the block value}

Let $H$ be a finite graph with couplings $J_e>0$ and field $h$ (not
necessarily a cover). We fix a partition of $V(H)$ into \emph{atoms}; each
atom $\mathsf a$ carries its \emph{atom edges} (edges with both ends in
$\mathsf a$ that we decide to keep inside the atom), and every remaining edge
is a \emph{link}. The links are split into \emph{internal} and
\emph{external} links. A \emph{block} is a connected component of the graph
on $V(H)$ formed by atom edges and internal links. External links may join
two vertices of the same block. The \emph{atom multigraph} has the atoms as
vertices and one edge for every link; in it a link inside an atom is a loop
(a cycle of length $1$) and two links joining the same two atoms form a cycle
of length $2$.

For a block $A$ let $w_A(\sigma)=\exp\bigl(\sum_{e=uv\subset A}J_e\sigma_u\sigma_v
+h\sum_{v\in A}\sigma_v\bigr)$, the sum running over atom edges and internal
links of $A$. For $J\ge0$ and $m,n\in[-1,1]$ let
\begin{equation}\label{eq:cons:F}
  F_J(m,n)=\max\Bigl\{J\,\E_q[\sigma\tau]-I_q(\sigma;\tau):\ q\ \text{a law on}\
  \{\pm1\}^2,\ \E_q\sigma=m,\ \E_q\tau=n\Bigr\},
\end{equation}
where $I_q$ is the mutual information (natural logarithms). Since $I_q\ge0$
and the product law is admissible, $Jmn\le F_J(m,n)\le J$, so
$|F_J|\le J$.

\begin{definition}[Block value]\label{def:cons:block}
For laws $\mu_A$ on $\{\pm1\}^{V(A)}$, one for each block, write
$m_v=\E_{\mu_A}\sigma_v$ for $v\in A$. The \emph{block value} of $H$ (for the
given atoms and links) is
\begin{multline}\label{eq:cons:blockvalue}
  \consB(H)=\max_{(\mu_A)}\Bigl\{\sum_A\bigl[\consEnt(\mu_A)+\langle\log w_A,\mu_A\rangle\bigr] \\
   +\sum_{e=uv\ \text{external}}F_{J_e}(m_u,m_v)\Bigr\},
\end{multline}
with $\consEnt$ the Shannon entropy. For an external link the coupling
$q$ in~\eqref{eq:cons:F} only matches the two one-point marginals; even when
$u,v$ lie in the same block it is not tied to the two-point marginal of
$\mu_A$.
\end{definition}

\begin{remark}\label{rem:cons:extremes}
(i) If every edge is internal, $\consB(H)=\log Z_H$ by the Gibbs variational
principle. (ii) If every edge is an external link and atoms are single
vertices, \eqref{eq:cons:blockvalue} is minus the minimum of the Bethe free
energy, i.e.\ $\consB(H)=\log Z_B^*(H)$. (iii) If the internal edges of
$H=G$ form the spanning tree $T$ and all non-tree edges are external, then
again $\consB(G)=\log Z_B^*(G)=p_B$: for a law $\mu$ on a tree with pair
marginals $\mu_{e}$ one has
$\consEnt(\mu)\le\sum_v\consEnt(\mu_v)-\sum_{e\in T}I(\mu_e)$, with equality
for the tree-Markov law with these marginals, so maximizing over $\mu$ with
prescribed pair marginals turns each tree edge into the term
$F_{J_e}(m_u,m_v)$ of~(ii).
\end{remark}

Given $H$ and $L\ge1$, an \emph{$L$-rewiring} $H^{(L)}$ is the graph made of
$L$ copies of $H$ in which every atom edge and every internal link is kept
inside its copy, while for each external link $e=uv$ an independent uniform
permutation $\varpi_e\in S_L$ joins $u$ in copy $c$ to $v$ in copy
$\varpi_e(c)$. Every $H^{(L)}$ is an $L$-sheeted cover of $H$; its atoms are
the copies of atoms of $H$ and its blocks are the copies of blocks of $H$.

\subsubsection{The edge term}

\begin{lemma}[Edge term]\label{lem:cons:edge}
There is $J_0>0$ such that on $[0,J_0]\times[-1,1]^2$ the function
$F_J(m,n)$ is real-analytic in $(J,m,n)$ on the interior and $C^2$ up to the
boundary, with
\begin{equation}\label{eq:cons:Fexp}\begin{gathered}
  F_J(m,n)=Jmn+O(J^2)\quad\text{in }C^2([-1,1]^2),\\
  \partial_m\partial_nF_J(m,n)=J+O(J^2)>0\quad(0<J\le J_0).
\end{gathered}\end{equation}
\end{lemma}

\begin{proof}
Write $p=(1+m)/2$, $q=(1+n)/2$ and let $x$ be the mass of $(+,+)$; the table
is $\bigl(\begin{smallmatrix}x&p-x\\ q-x&1-p-q+x\end{smallmatrix}\bigr)$,
admissible for $x\in[\max(0,p+q-1),\min(p,q)]$, and
$\E[\sigma\tau]=1-2p-2q+4x$. The objective is strictly concave in $x$ with
derivative $4J-\log\frac{x(1-p-q+x)}{(p-x)(q-x)}$, which vanishes iff
\[
  \Gamma(x;J,p,q):=x-pq-(e^{4J}-1)(p-x)(q-x)=0 .
\]
At the two ends of the admissible interval $\Gamma\le0$ and $\Gamma\ge0$
respectively (for instance $\Gamma(\min(p,q))=\min(p,q)(1-\max(p,q))\ge0$),
and $\partial_x\Gamma=1+(e^{4J}-1)(p+q-2x)\ge 1-2(e^{4J}-1)>0$ for small $J$.
Hence the maximizer $x_J(p,q)$ is the unique root of $\Gamma$, and by the
implicit function theorem it is analytic in $(J,p,q)$ on a neighbourhood of
$[0,J_0]\times[0,1]^2$, with $x_0=pq$. By the envelope theorem
$\partial_JF_J(m,n)=1-2p-2q+4x_J(p,q)$, which at $J=0$ equals
$(1-2p)(1-2q)=mn$. Integrating in $J$ from $0$ (where $F_0\equiv0$) gives the
expansion, and $\partial_m\partial_n F_J=\int_0^J\partial_p\partial_q x_s\,ds
=J+O(J^2)$ because $\partial_p\partial_q(pq)=1$.
\end{proof}

\begin{lemma}[Two-point separation]\label{lem:cons:sep}
Let $K\subset(-1,1)^2$ be compact and $\kappa\ge1$. There are $J_1>0$ and $C$
such that for $0<J\le J_1$ the following holds. Let $(m_0,n_0),(m_1,n_1)\in K$
satisfy either $(m_0,n_0)=(m_1,n_1)$, or $(m_1-m_0)(n_1-n_0)>0$ and
$|n_1-n_0|/|m_1-m_0|\in[\kappa^{-1},\kappa]$. Then there are $C^1$ functions
$U,V$ on $[-1,1]$ with
\[
  F_J(m,n)\le U(m)+V(n)\qquad\bigl((m,n)\in[-1,1]^2\bigr),
\]
with equality of values and of both partial derivatives at the two given
points, and with $\operatorname{Lip}(U'),\operatorname{Lip}(V')\le CJ$.
Moreover, writing $\varphi$ for the increasing piecewise-linear bijection of
$[-1,1]$ through $(-1,-1)$, the given points and $(1,1)$, the gap
$D(m,n)=U(m)+V(n)-F_J(m,n)$ is $\ge0$ and vanishes exactly on the graph of
$\varphi$.
\end{lemma}

\begin{proof}
The slopes of $\varphi$ lie in a compact subset of $(0,\infty)$ depending
only on $K$ and $\kappa$. Define $U(-1)=0$, $U'(m)=\partial_mF_J(m,\varphi(m))$,
and $V(n)=F_J(\varphi^{-1}(n),n)-U(\varphi^{-1}(n))$. Differentiating,
$V'(n)=\partial_nF_J(\varphi^{-1}(n),n)$; at the break points of $\varphi$
both one-sided derivatives agree, so $U,V\in C^1$. By~\eqref{eq:cons:Fexp},
$\frac{d}{dm}U'(m)=\partial_m^2F_J+\partial_m\partial_nF_J\,\varphi'=O(J)$, and
likewise for $V'$. For fixed $n$, $\partial_m[F_J(m,n)-U(m)]
=\partial_mF_J(m,n)-\partial_mF_J(m,\varphi(m))$ has the sign of
$n-\varphi(m)$, because $\partial_m\partial_nF_J>0$. Hence $m\mapsto
F_J(m,n)-U(m)$ has its unique maximum at $m=\varphi^{-1}(n)$, with value
$V(n)$. This proves the bound, the characterization of $\{D=0\}$, and the
matching of values and gradients at the two points, which lie on the graph
of $\varphi$.
\end{proof}

\subsubsection{The block variational formula for the mean}

\begin{proposition}[Block variational formula]\label{prop:cons:mean}
For every finite $H$ with any choice of atoms and links, and any positive
couplings and real field,
\[
  \lim_{L\to\infty}L^{-1}\log\E Z_{H^{(L)}}=\consB(H),
\]
the expectation being over the independent uniform permutations
$(\varpi_e)$ of the external links.
\end{proposition}

\begin{proof}
A spin configuration on $H^{(L)}$ assigns to each block $A$ and copy $c$ a
configuration of $A$; let $\mu_A$ be the empirical law of these $L$
configurations. Given the configurations, the factor of an external link
$e=uv$ is $\exp(J_e\sum_c\sigma_u^{(c)}\sigma_v^{(\varpi_e c)})$. The columns
$(\sigma_u^{(c)})_c$ and $(\sigma_v^{(c)})_c$ have prescribed numbers of
$+$ signs, $L(1+m_u)/2$ and $L(1+m_v)/2$; the empirical joint law $q$ of
$(\sigma_u^{(c)},\sigma_v^{(\varpi_ec)})_c$ is a $2\times2$ table with these
margins, and for a uniform $\varpi_e$ the probability of a given table is the
product of the row and column factorials divided by $L!$ times the product
of the cell factorials, i.e.\ $\exp(-LI_q+O(\log L))$ uniformly. Different
external links use independent permutations. The number of configurations
with given block types $(\mu_A)$ is a product of multinomial coefficients,
$\exp(L\sum_A\consEnt(\mu_A)+O(\log L))$. Hence
\begin{multline*}
  \E Z_{H^{(L)}}=\sum_{(\mu_A),(q_e)}\exp\Bigl(L\Bigl[\sum_A\bigl(\consEnt(\mu_A) \\
  +\langle\log w_A,\mu_A\rangle\bigr)+\sum_e\bigl(J_e\E_{q_e}\sigma\tau-I_{q_e}\bigr)\Bigr] \\
  +O(\log L)\Bigr),
\end{multline*}
the sum running over types with denominator $L$ and compatible margins.
There are polynomially many types, which gives the upper bound
$\limsup\le\consB(H)$. For the lower bound take a maximizer of the
right-hand side of~\eqref{eq:cons:blockvalue} with optimal tables $q_e$;
round each $\mu_A$ to a type with denominator $L$, and in each $2\times2$
table round the free cell within the interval allowed by the new margins.
The objective is continuous on the compact set of admissible $(\mu,q)$, so
the rounding changes it by $o(1)$.
\end{proof}

\subsubsection{Cluster expansion over weak links}

For a set $S$ of atoms let $\nu_S$ be the product over $\mathsf a\in S$ of
the Gibbs laws of the atoms (atom edges and field only), and for complex
$w=(w_e)$ indexed by the links inside $S$ put
\[
  Y_S(w)=\E_{\nu_S}\prod_{e=uv\ \text{link in }S}\bigl(1+w_e g_e\bigr),
  \qquad g_e=e^{J_e(\sigma_u\sigma_v-1)}-1\in[e^{-2J_e}-1,0].
\]
At $w\equiv1$ one has $Z_H=\exp(\sum_{\text{links}}J_e)\prod_{\mathsf a}Z_{\mathsf a}
\cdot Y_{\mathrm{all}}(1)$. Let $\Delta$ be the maximal number of link ends
at one atom and $u$ the maximal link coupling.

\begin{lemma}[Expansion]\label{lem:cons:expansion}
Assume $\sum_{l\ge1}(8\Delta^2u)^l\le\frac12$. Then for every set $S$ of atoms
and every $w$ with $|w_e|\le2$, $Y_S(w)\neq0$ and
$|Y_S(w)/Y_{S\setminus\{\mathsf b\}}(w)-1|\le\frac12$ for $\mathsf b\in S$.
Consequently $\phi(\zeta)=\log Y_{\mathrm{all}}(\zeta\mathbf1)$ is analytic for
$|\zeta|\le2$ with $|\phi|\le2m$, $m$ the number of atoms; the coefficient of
$\zeta^k$ is a sum over connected sets $F$ of at most $k$ links (connected in
the atom multigraph) of quantities determined by the joint $\nu$-law of the
spins at the ends of $F$; and
\begin{equation}\label{eq:cons:tail}
  \Bigl|\phi(1)-\sum_{k\le R}[\zeta^k]\phi\Bigr|\le 2m\,2^{-R}\qquad(R\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Expanding the product, $Y_S(w)=\sum_{\mathcal F}\prod_{F\in\mathcal F}\psi(F)$,
where $\mathcal F$ runs over families of connected link sets $F$ that are
pairwise atom-disjoint, and $\psi(F)=\E_\nu\prod_{e\in F}w_eg_e$; this uses
that $\nu$ is a product over atoms. Since $|w_eg_e|\le4u$,
$|\psi(F)|\le(4u)^{|F|}$, and a connected set of $l$ links containing a given
atom can be traversed by a closed walk of length $2l$, so there are at most
$\Delta^{2l}$ of them. Separating the polymer that touches $\mathsf b$,
\[
  \frac{Y_S}{Y_{S\setminus\{\mathsf b\}}}-1=\sum_{F\ni\mathsf b}\psi(F)
  \frac{Y_{S\setminus V(F)}}{Y_{S\setminus\{\mathsf b\}}},
\]
$V(F)$ being the atoms touched by $F$. By induction on $|S|$, the last ratio
is a product of at most $|F|$ inverse ratios of the same kind for smaller
sets, each of modulus $\le2$. Hence the right-hand side has modulus at most
$\sum_l\Delta^{2l}(4u)^l2^l\le\frac12$, which closes the induction. Summing
logarithms of the ratios gives $|\log Y|\le m\max_{|z-1|\le1/2}|\log z|\le2m$.
If the support of a monomial in the multivariate expansion of $\log Y$
splits into two atom-disjoint parts, $Y$ restricted to these variables
factorizes, so the monomial vanishes; the coefficient of a monomial with
support $F$ is computed from $Y$ with all other variables set to $0$, i.e.\
from the joint law of the end spins of $F$. Finally Cauchy's estimate on
$|\zeta|=2$ gives $|[\zeta^k]\phi|\le2m\,2^{-k}$, whence~\eqref{eq:cons:tail}.
\end{proof}

\subsubsection{Short cycles through external links}

Let $k_R(H)$ be the least number of external links meeting every cycle of
length at most $R$ in the atom multigraph that contains an external link. In
a minimal such set every link lies on a cycle of length $\le R$ containing no
other link of the set.

\begin{lemma}[Hidden-input count]\label{lem:cons:cut}
Let $\widetilde H$ be a finite graph with atoms and links, with $L$ atoms,
maximal atom degree $\Delta$, and the following random structure. The
external links form $N$ families. In family $f$ there is a set $D_f$ of
atoms carrying one outgoing end and a set $R_f$ of atoms carrying one incoming
end, $D_f$ and $R_f$ are partitioned into at most $b$ prescribed classes
$D_{f,c}$, $R_{f,c}$ with $|D_{f,c}|=|R_{f,c}|$, and the links of family $f$
join $\alpha\in D_f$ to $\varpi_f(\alpha)$, where $\varpi_f$ is uniform among
the bijections $D_f\to R_f$ mapping each $D_{f,c}$ onto $R_{f,c}$,
independently over $f$; all other edges are deterministic. (For a $p$-rewiring of a graph with $m$ atoms and
$N$ external links use $L=pm$ and $b=1$. For each link the source
and target sets are the $p$ copies of its respective endpoint atoms.) Then for $1\le k\le NL$,
\[
  \PP\bigl(k_R(\widetilde H)=k\bigr)\le\exp\Bigl(-k\log L+C_0k\bigl(1+R+\log_+(L/k)\bigr)\Bigr),
\]
with $C_0=\max(2,\log\max(2,\Delta),\log(e^2N^2b))$ when $N\ge1$.
If $N=0$ the cut size is identically zero.
\end{lemma}

\begin{proof}
The argument is the hidden-input count of Lemma~\ref{lem:cutcount}, run
conditionally. If $S$ is a cut of minimal size $k$, then for each $e\in S$
the set $S\setminus\{e\}$ is not a cut, so $e$ lies on a cycle of length $\le
R$ meeting $S$ only in $e$. Fix a set $S$ of $k$ random links (\emph{hidden
inputs}); there are at most $\binom{NL}k\le(eNL/k)^k$ choices. Reveal all
other values of the bijections. If $S$ is a minimal cut, each hidden link
$\alpha\mapsto\varpi_f(\alpha)$ lies on a cycle of length $\le R$ using no
other hidden link, so $\varpi_f(\alpha)$ is within distance $R-1$ of $\alpha$
in the revealed graph: at most $\max(2,\Delta)^R$ candidates. For the count below
use $\Delta\gets\max(2,\Delta)$. Given the revealed
values, the $k_{fc}$ hidden inputs of family $f$ in class $c$ are mapped by a
uniform bijection onto the $k_{fc}$ unrevealed incoming ends of $R_{f,c}$, so
the probability that all land in their candidate sets is at most
$\Delta^{Rk_{fc}}/k_{fc}!$. Since $\sum k_{fc}=k$ over at most $Nb$ pairs,
$\prod k_{fc}!\ge(k/(eNb))^k$. Multiplying,
$\PP(k_R=k)\le\bigl(e^2N^2b\,\Delta^R L/k^2\bigr)^k$, which is the claim
because $L/k^2=L^{-1}(L/k)^2$.
\end{proof}

\subsubsection{Comparison with the block value}

\begin{proposition}[Comparison]\label{prop:cons:compare}
Let $H$ be finite with atoms and links, all link couplings $\le u$ with
$\sum_l(8\Delta^2u)^l\le\frac12$, let $\tau$ be the largest external coupling
($\tau=0$ if there is none) and $m$ the number of atoms. Then for every
$R\ge1$
\begin{equation}\label{eq:cons:compare}
  |\log Z_H-\consB(H)|\le2\tau k_R(H)+4m\,2^{-R},
\end{equation}
and moreover $\log Z_H\ge\consB(H)$.
\end{proposition}

\begin{proof}
Let $S$ be a minimal cut with $|S|=k_R(H)$ and $H'=H\setminus S$. Deleting an
external link of coupling $J$ changes $\log Z$ by at most $J$ in absolute
value, and changes the objective in~\eqref{eq:cons:blockvalue} by at most $J$
for every $\mu$ since $|F_J|\le J$; so both sides move by at most $\tau
k_R(H)$.

In $H'$ no cycle of length $\le R$ of the atom multigraph contains an
external link. Hence in every connected link set $F$ with $|F|\le R$ all
external links are bridges of $F$. Let $H'^{(L)}$ be any $L$-rewiring of
$H'$. A connected link set $\widetilde F$ of $H'^{(L)}$ with
$|\widetilde F|\le R$ projects onto a connected set $F$ of $H'$ with $|F|\le
R$; as the lift is trivial on atom edges and internal links and the external
links of $F$ are bridges, the preimage of $F$ consists of $L$ disjoint
isomorphic copies of $F$, one of which is $\widetilde F$. The atoms touched by
$\widetilde F$ are copies of those touched by $F$, with the same Gibbs laws.
By Lemma~\ref{lem:cons:expansion} the coefficients of $\zeta^k$, $k\le R$, of
$\log Y$ for $H'^{(L)}$ are exactly $L$ times those for $H'$, and with the
tail bound~\eqref{eq:cons:tail}
\[
  \bigl|\log Z_{H'^{(L)}}-L\log Z_{H'}\bigr|\le 4Lm\,2^{-R}
\]
for \emph{every} rewiring. Averaging and applying
Proposition~\ref{prop:cons:mean} to $H'$ gives
$|\consB(H')-\log Z_{H'}|\le4m\,2^{-R}$, and~\eqref{eq:cons:compare} follows.

For the lower bound, apply~\eqref{eq:cons:compare} to an $L$-rewiring
$H^{(L)}$ of $H$ (same $\Delta$ and $u$, $Lm$ atoms). Using the same block
law in every copy shows $\consB(H^{(L)})\ge L\consB(H)$. By
Lemma~\ref{lem:cons:cut}, for fixed $R$ and $\delta>0$ there is, for large
$L$, a rewiring with $k_R(H^{(L)})\le\delta L$. For it,
$\log Z_{H^{(L)}}\ge L\consB(H)-2\tau\delta L-4Lm2^{-R}$. Since the
ferromagnetic Ising model with real field is log-supermodular,
$Z_{H^{(L)}}\le Z_H^L$ for every $L$-sheeted cover \cite[Thm.~4.1]{ruozzi2012bethe}.
Therefore $\log Z_H\ge\consB(H)-2\tau\delta-4m2^{-R}$; let $\delta\to0$ and
$R\to\infty$.
\end{proof}

\begin{remark}\label{rem:cons:typical}
Combining the lower bound $\log Z_{H^{(L)}}\ge\consB(H^{(L)})-\dots\ge
L\consB(H)-o(L)$ (valid with probability $1-o(1)$ by Lemma~\ref{lem:cons:cut})
with Markov's inequality and Proposition~\ref{prop:cons:mean}, one also gets
$L^{-1}\log Z_{H^{(L)}}\to\consB(H)$ in probability under the hypotheses of
Proposition~\ref{prop:cons:compare}. This typical-value statement is not
needed below.
\end{remark}

\subsection{Comparison at a single weak edge}\label{app:cons:weak}

Throughout this subsection $B$ is a fixed finite connected graph with
positive couplings and field $h$ (later $B=B_{i-1}$), $e=xy$ is a new edge
between two vertices of $B$ with coupling $u>0$, and $E'$ is a finite list of
further edges between vertices of $B$ (later the lifts of $e_{i+1},\dots,e_r$)
with largest coupling $\tau\ge0$; $B+e+E'$ is simple. Constants $C,c$ depend
on $B$, $h$, the list $E'$ and its endpoints, but never on $u,\tau$, the
number of copies or the wiring.

\subsubsection{Strict monotonicity of the end-point covariance}

\begin{lemma}\label{lem:cons:ghs}
Let $B$ be finite and connected with positive couplings and arbitrary real
fields $(h_v)$, and let $x\ne y$. Then $c=\consCov_B(\sigma_x,\sigma_y)>0$. If
$h_v>0$ for all $v$, then $\partial_{h_v}c<0$ for every vertex $v$; if
$h_v<0$ for all $v$, then $\partial_{h_v}c>0$.
\end{lemma}

\begin{proof}
We follow Lebowitz's two-replica proof of the GHS inequality
\cite[§1, (1.8), and §2]{lebowitz1974ghs} and track where it is strict. Let
$\sigma,\sigma'$ be independent copies and $D=\{v:\sigma_v\ne\sigma'_v\}$.
Given $D$, on $D$ the pair is determined by $\sigma$, which has weight
$\exp(2\sum_{uv\subset D}J_{uv}\sigma_u\sigma_v)$ (field cancels), on $D^c$ it
has weight $\exp(2\sum_{uv\subset D^c}J_{uv}\sigma_u\sigma_v+2\sum_{v\in D^c}h_v\sigma_v)$,
and edges between $D$ and $D^c$ contribute $1$. So the two parts are
independent, and $D$ has law proportional to
$W(D)=Z_D(2J,0)\,Z_{D^c}(2J,2h)$, where $Z_S$ denotes the partition function
of the induced subgraph on $S$. Since
$\sigma_x-\sigma'_x=2\sigma_x\one_{x\in D}$ and
$\sigma_v+\sigma'_v=2\sigma_v\one_{v\notin D}$,
\begin{gather*}
  c=2\E f(D),\quad f(D)=\one_{\{x,y\}\subset D}\langle\sigma_x\sigma_y\rangle_{D,2J,0},\\
  \partial_{h_v}c=4\consCov\bigl(f(D),g(D)\bigr),\quad g(D)=\one_{v\notin D}\langle\sigma_v\rangle_{D^c,2J,2h}.
\end{gather*}
Here $\partial_{h_v}$ of the two-replica expectation of a function not
depending on $h$ is its covariance with $\sigma_v+\sigma'_v$.

By the GKS inequalities \cite[Thms.~3.5, 3.6(a)]{grimmett2016correlation_v2},
$f\ge0$, and $f(V)=\langle\sigma_x\sigma_y\rangle_{V,2J,0}>0$ because $B$ is
connected; as $W>0$, $c>0$ for arbitrary real fields. Now let all $h_v>0$.
$S\mapsto\log Z_S(2J,2h)$ is supermodular: $Z_S$ equals, up to the modular
factor $2^{|V\setminus S|}$, the partition function on all of $V$ with
couplings $K_{uv}=2J_{uv}\one_{u,v\in S}$ and fields $2h_v\one_{v\in S}$;
$\log Z$ is nondecreasing in $(K,h)$ with nonnegative mixed partial
derivatives (GKS, loc.\ cit.), and $S\mapsto(K,h)$ is nondecreasing and maps
$S\cup S'$, $S\cap S'$ to at least the join and exactly the meet. The same
holds for $\log Z_D(2J,0)$, and complementation preserves supermodularity.
Hence $W$ is log-supermodular and the FKG inequality
\cite[Prop.~1]{fortuin1971correlation} applies to the law of $D$. By GKS, $f$
is nondecreasing and $g$ is nonincreasing in $D$, so $\partial_{h_v}c\le0$.

For strictness let $P$ be an induced shortest path from $x$ to $y$ and $w\in
P$ a vertex of $P$ closest to $v$. Condition on $E=D\setminus\{w\}$:
\[
  \consCov(f,g)=\E\bigl[\consCov(f,g\mid E)\bigr]+\consCov\bigl(\E[f\mid E],\E[g\mid E]\bigr).
\]
Given $E$, $D\in\{E,E\cup\{w\}\}$, with probability
$p(E)=W(E\cup w)/(W(E)+W(E\cup w))\in(0,1)$ of the larger set, so
$\consCov(f,g\mid E)=p(1-p)(f(E\cup w)-f(E))(g(E\cup w)-g(E))\le0$.
For $E=P\setminus\{w\}$ the first factor is strictly positive: $f(P)>0$,
while $f(P\setminus\{w\})=0$ because $P\setminus\{w\}$ either misses $x$ or
$y$ or disconnects them, and the zero-field two-point function of two
disconnected vertices vanishes. The second factor is strictly negative: if
$v=w$ then $g(P)=0<g(P\setminus\{w\})$; otherwise a shortest path from $v$ to
$w$ avoids $P\setminus\{w\}$, and adding $w$ to $D^c$, first with its edges
at zero field (GKS: no decrease) and then with its field $2h_w>0$, strictly
increases $\langle\sigma_v\rangle$, since
$\partial_{h_w}\langle\sigma_v\rangle=\consCov(\sigma_v,\sigma_w)>0$ by the first
part. Hence the first term is strictly negative. The second term is
$\le0$ by FKG applied to the law of $D$: $p(E)$ is nondecreasing in $E$ by
log-supermodularity, so $D\mapsto\E[f\mid D\setminus w]=(1-p)f(E)+pf(E\cup w)$
is nondecreasing and $D\mapsto\E[g\mid D\setminus w]$ is nonincreasing. Spin
reversal gives the case of negative fields.
\end{proof}

\subsubsection{Closing one weak edge}

Let $p_-$ be the block value~\eqref{eq:cons:blockvalue} of the graph
$B+e+E'$ with $B$ one block and $e$ and $E'$ external (so each edge of
$E'\cup\{e\}$ is a link of the single atom), and $p_+$ the block value with
$B+e$ one block and only $E'$ external.

\begin{lemma}\label{lem:cons:perturb}
For $u,\tau$ small the maximizers $\mu^\pm$ of $p_\pm$ are unique, lie in a
fixed compact subset of the open simplex, and have magnetizations $m^\pm$
with
\begin{equation}\label{eq:cons:perturb}
  p_+-p_-=u\,c+O\bigl(u(u+\tau)\bigr),\qquad
  m_v^+-m_v^-=u\,\partial_{h_v}c+O\bigl(u(u+\tau)\bigr)\quad(v\in V(B)),
\end{equation}
where $c=\consCov_B(\sigma_x,\sigma_y)$ and $\partial_{h_v}c$ are computed in
$B$ alone at field $h$ (one may give each vertex its own field and set them
equal afterwards). In particular, if $h\ne0$ all differences $m^+_v-m^-_v$
are nonzero with the sign of $-h$ and their ratios lie in a compact subset of
$(0,\infty)$; if $h=0$, $m^+=m^-=0$.
\end{lemma}

\begin{proof}
On the simplex the Hessian of $\consEnt$ is $\le-\mathrm{Id}$ and blows up at
the boundary while the link terms have second derivatives $O(u+\tau)$ in
$\mu$ by Lemma~\ref{lem:cons:edge}; hence both objectives are strictly concave
with a unique interior maximizer, which depends analytically on all couplings
and on vertex fields $(h_v)$ near $u=\tau=0$, where it is the Gibbs law of
$B$. At $u=0$ the two problems coincide. By the envelope theorem
$\partial_up_+=\E_{\mu^+}[\sigma_x\sigma_y]$ and
$\partial_up_-=\E_{q^*}[\sigma\tau]$, the latter equal to $m^-_xm^-_y$ at
$u=0$ by Lemma~\ref{lem:cons:edge}. At $u=0$ the common maximizer is the
Gibbs law of $B$ up to $O(\tau)$, so the difference of the $u$-derivatives
is $c+O(u+\tau)$; integrate in $u$. Since $\partial_{h_v}p_\pm=m^\pm_v$ (again
by the envelope theorem), differentiating the analytic remainder in $h_v$
gives the second formula. The sign statement follows from
Lemma~\ref{lem:cons:ghs}; for $h=0$ use uniqueness and spin-flip symmetry.
\end{proof}

\subsubsection{A separating bound valid for all wirings}

Apply Lemma~\ref{lem:cons:sep} to each $f=ab\in E'$ with the two points
$(m^-_a,m^-_b)$ and $(m^+_a,m^+_b)$; by Lemma~\ref{lem:cons:perturb} they are
equal ($h=0$) or ordered the same way with bounded ratio of increments
($h\ne0$), uniformly in small $u,\tau$. We obtain $U_f,V_f$ and set
\begin{equation}\label{eq:cons:Udef}
  \mathcal U(m)=\sum_{f=ab\in E'}\bigl[U_f(m_a)+V_f(m_b)\bigr],\qquad
  m\in[-1,1]^{V(B)}.
\end{equation}
Then $\operatorname{Lip}(\nabla\mathcal U)=O(\tau)$ by
Lemma~\ref{lem:cons:sep}. This gives a uniform quadratic Taylor bound,
including at the break points. The function $\mathcal U$ agrees with
$\sum_fF_{J_f}(m_a,m_b)$ together with its gradient at $m^-$ and at $m^+$, and
for \emph{any} graph made of copies of $B$ in which each $f\in E'$ is lifted
by an arbitrary permutation of the copies (the lift of $f$ at copy $\beta$
going to copy $\varpi_f(\beta)$, $\varpi_f$ a permutation),
\begin{multline}\label{eq:cons:sepall}
  \sum_{f\in E'}\sum_\beta F_{J_f}\bigl(m_a^{(\beta)},m_b^{(\varpi_f\beta)}\bigr) \\
  =\sum_\beta\mathcal U(m^{(\beta)})-\sum_{f,\beta}D_f\bigl(m_a^{(\beta)},m_b^{(\varpi_f\beta)}\bigr),
\end{multline}
with $D_f=U_f+V_f-F_{J_f}\ge0$ as in Lemma~\ref{lem:cons:sep}.

\subsubsection{Entropy controls magnetization uniformly along cycles}

For $j\ge1$ let $W_j$ be the graph made of copies $B^{(1)},\dots,B^{(j)}$ of
$B$ with the lift of $e$ joining $x^{(\beta)}$ to $y^{(\beta+1)}$ (indices mod
$j$; for $j=1$ this is $B+e$).

\begin{lemma}\label{lem:cons:kl}
There are $u_0,c_*>0$ such that for $u\le u_0$, every $j\ge1$, every
additional real field vector $v$ on $V(W_j)$ with $\|v\|_\infty\le1$, the
Gibbs law $Q$ of $W_j$ tilted by $v$, and every law $\mu$ on
$\{\pm1\}^{V(W_j)}$,
\[
  \consKL(\mu\Vert Q)\ge c_*\sum_{\beta=1}^j\|m^{(\beta)}-\bar m^{(\beta)}\|_2^2,
\]
where $m^{(\beta)},\bar m^{(\beta)}$ are the magnetization vectors of copy
$\beta$ under $\mu$ and $Q$.
\end{lemma}

\begin{proof}
We first show that every row of the covariance matrix of $Q$ has absolute sum
at most $K$, uniformly in $j$ and in the tilt. For $j=1$ the row sum
is at most $|V(B)|$. For $j\ge2$ take $u_0$ so small that
$2(e^{4u_0}-1)<1$. Fix a copy $\beta_0$. Given
the neighbouring copies, the conditional law of a copy $\beta$ changes by at
most $\epsilon=e^{4u}-1$ in total variation when one neighbouring copy is
changed, because the density ratio lies in $[e^{-4u},e^{4u}]$ (for $j=2$ the
two neighbours are the same copy, joined by two links, and the change is at
most $1-e^{-8u}\le2\epsilon$, which is what the recursion below uses). For two
configurations $s,t$ of copy $\beta_0$ run the heat-bath dynamics of the
other copies (a uniformly chosen copy is resampled from its conditional law)
under the two boundary conditions, with the same copy chosen and the two
resamplings maximally coupled, starting from equal configurations. With
$b_\beta(n)$ the probability that copy $\beta$ disagrees at time $n$ and
$b_{\beta_0}\equiv1$, one has
$b_\beta(n+1)\le(1-\tfrac1{j-1})b_\beta(n)+\tfrac{\epsilon}{j-1}(b_{\beta-1}(n)+b_{\beta+1}(n))$,
so $b(n)\le\bar b$ for all $n$, where $\bar b$ is the minimal nonnegative
solution of $\bar b_\beta=\epsilon(\bar b_{\beta-1}+\bar b_{\beta+1})$
($\beta\ne\beta_0$), $\bar b_{\beta_0}=1$; summing, $\sum_{\beta\ne\beta_0}\bar
b_\beta\le2\epsilon/(1-2\epsilon)$. A subsequential limit of the coupled law is
a coupling of the two conditional laws of the other copies under which copy
$\beta$ disagrees with probability $\le\bar b_\beta$. For a vertex $a$ of copy
$\beta_0$ and $s,t$ independent samples of copy $\beta_0$,
$\consCov(\sigma_a,\sigma_{a'})=\frac12\E[(s_a-t_a)(\E[\sigma_{a'}\mid s]-\E[\sigma_{a'}\mid t])]$,
and $|\E[\sigma_{a'}\mid s]-\E[\sigma_{a'}\mid t]|\le2\bar b_\beta$ for $a'$ in
copy $\beta$. Summing over $a'$ gives the row bound
$K=|V(B)|(1+4/(1-2\epsilon))$.

Consequently the log-moment generating function
$\Lambda(\theta)=\log\E_Q e^{\theta\cdot\sigma}$ has Hessian of operator norm
$\le K$ for all $\theta$ with $\|v+\theta\|_\infty\le2$ (the row bound applies
to these tilts as well), so $\Lambda(\theta)-\theta\cdot\bar m\le K\|\theta\|^2/2$
there. Nonnegativity of relative entropy with respect to
$e^{\theta\cdot\sigma-\Lambda(\theta)}Q$ gives
$\consKL(\mu\Vert Q)\ge\theta\cdot(m-\bar m)-K\|\theta\|^2/2$; with
$\theta=(m-\bar m)/K$, which is admissible since $\|m-\bar m\|_\infty\le2$
and $K\ge2$, we get the claim with $c_*=1/(2K)$.
\end{proof}

\subsubsection{The transfer matrix of a weak cycle}

Let $v=\nabla\mathcal U(m^-)$, $a_0=\mathcal U(m^-)-v\cdot m^-$,
$\tilde w(s)=w_B(s)e^{v\cdot s}$ for $s\in\{\pm1\}^{V(B)}$, and
$\mathsf T(s,s')=\tilde w(s)e^{u s_xs'_y}$. $\mathsf T$ has positive entries
and rank at most $2$; let $\gamma$ be its Perron root, $\gamma'$ the other
eigenvalue ($0$ if none) and $\rho=\gamma'/\gamma$.

\begin{lemma}\label{lem:cons:perron}
$p_-=a_0+\log\gamma$ and $m^-=\nabla_v\log\gamma$; moreover
$|\rho|+\|\nabla_v\rho\|=O(u)$.
\end{lemma}

\begin{proof}
Replacing $\sum_fF_{J_f}$ by $\mathcal U$, and then $\mathcal U$ by its
linearization $a_0+v\cdot m$ at $m^-$, does not change the maximal value or
the maximizer of the $p_-$ problem: in both cases $\mu^-$ still satisfies the
first-order condition (the gradients agree at $m^-$) and the objective stays
strictly concave. Hence $p_-=a_0+\max_\mu\{\consEnt(\mu)+\langle\log\tilde
w,\mu\rangle+F_u(m_x,m_y)\}$. For laws $q$ on pairs $(s,s')$ with equal
marginals $\mu$, let $\varphi$ be the right Perron vector and
$P(s,s')=\mathsf T(s,s')\varphi(s')/(\gamma\varphi(s))$; then
$\E_q\log\mathsf T+\consEnt(q)-\consEnt(\mu)=\log\gamma-\sum_s\mu(s)\consKL(q(\cdot\mid
s)\Vert P(s,\cdot))$, since the $\varphi$ terms cancel. So $\log\gamma$ is the
maximum of the left-hand side. On the other hand
$\consEnt(q)-\consEnt(\mu)=\consEnt(\mu)-I_q(s;s')$ and
$I_q(s;s')\ge I(s_x;s'_y)$, with equality when $s$ and $s'$ are drawn
independently from $\mu(\cdot\mid s_x)$, $\mu(\cdot\mid s'_y)$ given a coupling
of $(s_x,s'_y)$. Maximizing first over that coupling turns the left-hand side
into $\consEnt(\mu)+\langle\log\tilde w,\mu\rangle+F_u(m_x,m_y)$, proving the
first identity; the second is the envelope theorem. At $u=0$, $\mathsf T$ has
rank one and $\gamma'=\operatorname{tr}\mathsf T-\gamma=0$ for all $v$; both are
analytic near $u=0$ because $\gamma$ is simple.
\end{proof}

\begin{proposition}[Cycles of a weak edge]\label{prop:cons:cycles}
There are $u_0,\tau_0,C,c_1>0$ such that for $u\le u_0$, $\tau\le\tau_0$ the
following holds. Let $H$ consist of $M$ copies of $B$, with $e$ lifted by an
arbitrary permutation $\pi$ (internal) and each $f\in E'$ lifted by an
arbitrary permutation (external); atoms are the copies, blocks the cycles of
$\pi$. Let $n_j$ be the number of $j$-cycles of $\pi$ and let the target
magnetization of a copy be $m^*_\beta=m^+$ if $\pi(\beta)=\beta$ and
$m^*_\beta=m^-$ otherwise. Then for every block law $\mu$, the objective
$\Psi(\mu)$ of~\eqref{eq:cons:blockvalue} satisfies
\begin{multline}\label{eq:cons:cycles}
  \Psi(\mu)\le n_1p_++\sum_{j\ge2}n_j\bigl\{jp_-+Cj(Cu)^j\bigr\} \\
  -c_1\sum_\beta\|m^{(\beta)}-m^*_\beta\|^2 \\
  -\sum_{f,\beta}D_f\bigl(m_a^{(\beta)},m_b^{(\varpi_f\beta)}\bigr).
\end{multline}
In particular $\consB(H)\le n_1p_++\sum_{j\ge2}n_j\{jp_-+Cj(Cu)^j\}$,
uniformly in $M$ and in the wiring of $E'$.
\end{proposition}

\begin{proof}
By~\eqref{eq:cons:sepall}, $\Psi(\mu)$ equals the sum over cycles $\mathsf c$
of $\pi$ of $\Psi_{\mathsf c}(\mu_{\mathsf c})=\consEnt(\mu_{\mathsf c})
+\langle\log w_{W_j},\mu_{\mathsf c}\rangle+\sum_{\beta\in\mathsf c}\mathcal
U(m^{(\beta)})$, minus the $D_f$ terms; so it suffices to bound each
$\Psi_{\mathsf c}$ for a $j$-cycle.

For $j=1$ write $\mathcal U(m)\le\mathcal U(m^+)+v^+\cdot(m-m^+)+C\tau\|m-m^+\|^2$
with $v^+=\nabla\mathcal U(m^+)$. The first-order condition of the $p_+$
problem says that $\mu^+$ is the Gibbs law $Q^+$ of $B+e$ tilted by $v^+$, so
by the Gibbs variational identity
$\consEnt(\mu)+\langle\log w,\mu\rangle+v^+\cdot m=\log Z_{Q^+}-\consKL(\mu\Vert
Q^+)$, and $p_+=\log Z_{Q^+}+\mathcal U(m^+)-v^+\cdot m^+$. With
Lemma~\ref{lem:cons:kl} ($\bar m=m^+$),
$\Psi_{\mathsf c}\le p_+-(c_*-C\tau)\|m-m^+\|^2$.

For $j\ge2$ linearize at $m^-$ instead:
$\mathcal U(m)\le a_0+v\cdot m+C\tau\|m-m^-\|^2$. Let $Q_j$ be the Gibbs law of $W_j$ tilted by $v$ in every copy; its
partition function is $\operatorname{tr}\mathsf T^j$, so by the Gibbs
variational principle and Lemma~\ref{lem:cons:perron}
\[
  \max_\mu\Bigl\{\consEnt(\mu)+\langle\log w_{W_j},\mu\rangle+\sum_\beta\bigl(a_0+v\cdot
  m^{(\beta)}\bigr)\Bigr\}=ja_0+\log\operatorname{tr}\mathsf T^j=jp_-+\log(1+\rho^j).
\]
By cyclic symmetry each copy has $Q_j$-magnetization
\[
  \bar m=\tfrac1j\nabla_v\log\operatorname{tr}\mathsf T^j=m^-+\frac{\rho^{j-1}\nabla_v\rho}{1+\rho^j}
  =m^-+O((Cu)^j).
\] Using Lemma~\ref{lem:cons:kl} and
$\|m-\bar m\|^2\ge\frac12\|m-m^-\|^2-\|\bar m-m^-\|^2$,
\[
  \Psi_{\mathsf c}\le jp_-+|\rho|^j+c_*j\,O((Cu)^{2j})-\bigl(\tfrac{c_*}2-C\tau\bigr)\sum_{\beta\in\mathsf c}\|m^{(\beta)}-m^-\|^2 .
\]
Choosing $\tau_0$ with $C\tau_0\le c_*/4$ and $c_1=c_*/4$ gives the claim.
\end{proof}

\subsection{The multi-stage phase diagram}\label{app:cons:diagram}

\subsubsection{Hierarchical couplings}

For $0\le j\le r$ let $p^{(j)}$ be the block value~\eqref{eq:cons:blockvalue}
of $G$ with a single block $B_j$ and external edges $e_{j+1},\dots,e_r$. By
Remark~\ref{rem:cons:extremes}, $p^{(0)}=p_B$ and $p^{(r)}=p_G$. Put
\[
  \alpha_i=p^{(i)}-p^{(i-1)},\qquad c_i=\consCov_{B_{i-1}}(\sigma_{x_i},\sigma_{y_i})\in(0,1]\qquad(1\le i\le r),
\]
where $c_i$ is computed in the Ising model on $B_{i-1}$ with its couplings and
the field $h$; $c_i>0$ by Lemma~\ref{lem:cons:ghs} and $c_i$ depends only on
the tree couplings, $h$ and $u_1,\dots,u_{i-1}$, where $u_j=J_{e_j}$.

\begin{definition}[Hierarchical couplings]\label{def:cons:hier}
Fix $G$, $T$, the order $e_1,\dots,e_r$, arbitrary positive finite couplings
on $T$, and $h\in\R$. We say that a statement holds \emph{for hierarchical
couplings} if there are thresholds $\bar u_1>0$ depending on
$(G,T,J|_T,h)$ and, for $i\ge2$, $\bar u_i>0$ depending in addition on
$u_1,\dots,u_{i-1}$, such that the statement holds whenever
$0<u_i<\bar u_i$ for every $i$. All couplings, and $h$, are fixed before
$M\to\infty$. Later statements may shrink the thresholds finitely many
times. We always require $\bar u_1\le 1/(96r^2)$ and $\bar u_i\le u_{i-1}$,
so that every non-tree coupling $u$ satisfies
$\sum_{l\ge1}(8(2r)^2u)^l\le\frac12$: every comparison with a block value
below (Proposition~\ref{prop:cons:compare}) is made with atoms of degree at
most $2r$ and link couplings at most $\max_iu_i=u_1$, i.e.\ inside the range
in which Proposition~\ref{prop:cons:compare} is proved.
\end{definition}

\begin{theorem}[Leading term]\label{thm:cons:diagram}
For hierarchical couplings (in particular, all non-tree couplings lie in the
small-link range of Proposition~\ref{prop:cons:compare}) the following hold.
\begin{enumerate}
\item $c_iu_i/2\le\alpha_i\le2c_iu_i$ and $\alpha_1>\alpha_2>\dots>\alpha_r>0$;
in particular $p_B=p^{(0)}<p^{(1)}<\dots<p^{(r)}=p_G$ and
$\lambda_i=1/\alpha_i$ satisfy $0<\lambda_1<\dots<\lambda_r$.
\item For every $\lambda\ge0$,
\begin{multline}\label{eq:cons:diagram}
  \Phi(\lambda):=\lim_{M\to\infty}\frac{\log\E_0Z_H^{\lambda\log M}}{M\log M} \\
  =\max_{0\le j\le r}\bigl(\lambda p^{(j)}-j\bigr) \\
  =\lambda p_B+\sum_{i=1}^r(\lambda\alpha_i-1)_+ .
\end{multline}
Equivalently $\lim F_M(\lambda\log M)/(M\log M)=\max_j(\lambda(p^{(j)}-p_B)-j)$.
\item The same limit holds with the exponent $\lambda\log(M!)/M$ and the
normalization $\log(M!)$ in place of $\lambda\log M$ and $M\log M$.
\end{enumerate}
\end{theorem}

Each of the $r+1$ branches is the unique maximizer on an interval of positive
length, so there are exactly $r$ kinks, at $\lambda_1<\dots<\lambda_r$. The
thresholds depend on $h$; uniformity in $h$ on bounded intervals is discussed
in Lemma~\ref{lem:cons:uniformh}.

\subsubsection{Forcing the strong permutations to the identity}

\begin{lemma}[Forcing]\label{lem:cons:force}
Fix $1\le i\le r$ and the couplings $u_1,\dots,u_{i-1}$. There are $C$
(depending on $r$ only) and $\bar u>0$ such that if $u_i\le\bar u$ and all
later couplings are $\le u_i$, the following holds. Let
$\pi_1=\dots=\pi_{i-1}=\mathrm{id}$, let $\pi_{i+1},\dots,\pi_r$ be arbitrary,
and let $\pi_i$ move $d$ points. Then
\[
  \log Z_H\big|_{\pi_i=\mathrm{id}}-\log Z_H\ \ge\ \tfrac12c_iu_id .
\]
Consequently, if $q\ge\Lambda_i\log M$ with $\Lambda_i=8/(c_iu_i)$, then
$\sum_{\pi_i\in S_M}Z_H^q\le(1+2M^{-1})Z_H^q|_{\pi_i=\mathrm{id}}$ for all
$M\ge2$, uniformly in the other permutations.
\end{lemma}

\begin{proof}
Let $D$ be the set of moved points. Interpolate: for $t\in[0,1]$ give the
lifts $x_i^{(a)}y_i^{(\pi_ia)}$, $a\in D$, coupling $(1-t)u_i$ and new edges
$x_i^{(a)}y_i^{(a)}$, $a\in D$, coupling $tu_i$. Then
\begin{multline*}
  \frac{d}{dt}\log Z_t=u_i\sum_{a\in D}\Bigl(\langle\sigma_{x_i}^{(a)}\sigma_{y_i}^{(a)}\rangle_t \\
  -\langle\sigma_{x_i}^{(a)}\sigma_{y_i}^{(\pi_ia)}\rangle_t\Bigr).
\end{multline*}
Fix $a\in D$, so $\pi_ia\ne a$, and condition on all spins outside the two
copies $a,\pi_ia$ of $B_{i-1}$. Each copy meets at most $2(r-i)+3$ weak edges,
all of coupling $\le u_i$, so the conditional law of the two copies has
density in $[e^{-Cu_i},e^{Cu_i}]$ (after normalization) with respect to the
product of two Gibbs laws of $B_{i-1}$. Hence the first correlation is
$\langle\sigma_{x_i}\sigma_{y_i}\rangle_{B_{i-1}}+O(u_i)$ and the second is
$\langle\sigma_{x_i}\rangle_{B_{i-1}}\langle\sigma_{y_i}\rangle_{B_{i-1}}+O(u_i)$,
uniformly in the conditioning, and the difference is $\ge c_i-Cu_i\ge c_i/2$
for $u_i\le c_i/(2C)$. Integrating over $t$ gives the first claim. For the
second, at most $\binom Md d!\le M^d$ permutations move $d$ points and each
has weight at most $e^{-qc_iu_id/2}\le M^{-4d}$ times the identity, and
$\sum_{d\ge1}M^{-3d}\le2M^{-1}$.
\end{proof}

\subsubsection{Uniformity of the constants}

In Section~\ref{app:cons:weak} the constants are allowed to depend on the
base $B$ and the field. When $B=B_{i-1}$, they depend on the parameter
$\omega=(J|_T,h,u_1,\dots,u_{i-1})$, and we need them to be locally uniform in
$\omega$, including the boundary values $h=0$ and $u_k=0$ ($k<i$). An edge of
coupling $0$ may be deleted, so for every $\omega$ in
\[
  \Omega_i=(0,\infty)^{E(T)}\times\R\times[0,\infty)^{i-1}
\]
$B_{i-1}$ is a connected graph (it contains $T$) with nonnegative couplings, and
Lemmas~\ref{lem:cons:ghs}--\ref{prop:cons:cycles} apply to it. We write
$g_v(h)=\partial_{h_v}c$ for the derivative of the end-point covariance
$c=\consCov_{B_{i-1}}(\sigma_{x_i},\sigma_{y_i})$ in the field at $v$,
evaluated at the common field $h\mathbf1$.

\begin{lemma}[Locally uniform constants]\label{lem:cons:unifconst}
Fix $1\le i\le r$ and a compact set $\mathcal K\subset\Omega_i$. There are
$\bar u(\mathcal K)>0$, $C(\mathcal K)<\infty$ and $c(\mathcal K)>0$ such that
for every $\omega\in\mathcal K$, every $u_i\in(0,\bar u]$ and all later
couplings with $\tau_i=\max_{l>i}u_l\le u_i$ the following hold, with
$B=B_{i-1}$, $e=e_i$ and $E'=\{e_{i+1},\dots,e_r\}$.
\begin{enumerate}
\item $c\le c_i\le1$, and $g_v(h)/h\le-c$ for every vertex $v$ and $h\ne0$.
\item The conclusions of Lemmas~\ref{lem:cons:perturb}
and~\ref{lem:cons:perron}, Proposition~\ref{prop:cons:cycles} and
Lemma~\ref{lem:cons:force} hold, with all $O(\cdot)$ constants, all
thresholds and the constants $C,c_1$ bounded by $C$ and below by $c$
respectively.
\item For every vertex $v$, $m^+_v-m^-_v$ has the sign of $-h$ and
$cu_i|h|\le|m^+_v-m^-_v|\le Cu_i|h|$. Consequently
Lemma~\ref{lem:cons:sep} applies to the two points
$(m^\mp_a,m^\mp_b)$ of every later edge $ab$ with constants depending only on
$\mathcal K$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Compactness.} Enlarge $\mathcal K$ by including the fields $sh$
for $-1\le s\le1$ at each of its parameter values, a compact enlargement
that allows differentiation along the segment to zero below.
Let $\widetilde{\mathcal K}$ be the set of $(\omega,\vartheta)$
with $\omega\in\mathcal K$ and vertex fields $h_v=h+\vartheta_v$,
$|\vartheta_v|\le1$; it is compact. The maximizers $\mu^\pm$ of
Lemma~\ref{lem:cons:perturb} are the unique interior critical points of
objectives that are real-analytic in $(\mu,\omega,\vartheta,u_i,(u_l)_{l>i})$
(Lemma~\ref{lem:cons:edge}), with entropy Hessian $\le-\mathrm{Id}$ and link
Hessians $O(u_i+\tau_i)$; at $u_i=\tau_i=0$ they equal the Gibbs law of
$B_{i-1}$, whose weights are bounded below by $e^{-C}$ on
$\widetilde{\mathcal K}$. By the holomorphic implicit function theorem each
point of $\widetilde{\mathcal K}\times\{0\}$ has a complex polydisc
neighbourhood on which $\mu^\pm$, $p_\pm$, $m^\pm$ and, as functions of an
additional tilt vector $v$ with $\|v\|\le1$, the Perron data
$\gamma,\gamma',\rho$ of Lemma~\ref{lem:cons:perron} (the Perron root is simple
there because $\mathsf T$ has rank one at $u=0$) are holomorphic and bounded.
Finitely many of these neighbourhoods cover $\widetilde{\mathcal K}\times\{0\}$,
so there are $r_0>0$ and $C$ such that all these functions are holomorphic and
bounded by $C$ on the complex $r_0$-neighbourhood $N_0$ of
$\widetilde{\mathcal K}\times\{0\}$ (in all variables, $h$ included). Each
remainder in~\eqref{eq:cons:perturb} and in Lemma~\ref{lem:cons:perron} is a
holomorphic function on $N_0$ vanishing to the order stated at
$u_i=\tau_i=0$; by the Schwarz lemma and Cauchy's estimates on $N_0$ it is
bounded by a constant depending only on $\mathcal K$ times the stated power of
$|u_i|+|\tau_i|$ on the $r_0/2$-neighbourhood. This gives the uniform form of
Lemmas~\ref{lem:cons:perturb} and~\ref{lem:cons:perron}. The constant $c_*$ of
Lemma~\ref{lem:cons:kl} depends only on $|V|$, and the constant of
Lemma~\ref{lem:cons:force} only on $r$.

\emph{Part~1.} $c_i$ is a continuous function of $\omega$, positive on
$\Omega_i$ by Lemma~\ref{lem:cons:ghs}, hence bounded below on $\mathcal K$.
For the second claim, the function $c$ of the vertex fields is even under
$h_\bullet\mapsto-h_\bullet$, so $g_v$ is odd and $g_v(0)=0$. For $w\ne v$,
Lemma~\ref{lem:cons:ghs} extended by continuity to nonnegative fields gives
$\partial_{h_v}c\le0$ at the field $se_w$ ($s>0$), and $\partial_{h_v}c=0$ at
zero field, so $\partial_{h_w}\partial_{h_v}c(0)\le0$. With a field only at
$v$ and $t=\tanh h_v$, the weight is proportional to $1+t\sigma_v$, and
zero-field symmetry gives $\langle\sigma_x\sigma_y\rangle=\langle\sigma_x\sigma_y\rangle_0$ and
$\langle\sigma_x\rangle=t\langle\sigma_x\sigma_v\rangle_0$, so
$c=\langle\sigma_x\sigma_y\rangle_0-t^2\langle\sigma_x\sigma_v\rangle_0\langle\sigma_y\sigma_v\rangle_0$
($x=x_i$, $y=y_i$) and $\partial_{h_v}^2c(0)=-2\langle\sigma_x\sigma_v\rangle_0\langle\sigma_y\sigma_v\rangle_0<0$,
the correlations being positive by GKS and connectivity of $T$. Hence
$g_v'(0)=\sum_w\partial_{h_w}\partial_{h_v}c(0)<0$. For $h\ne0$,
$g_v(h)/h<0$ by Lemma~\ref{lem:cons:ghs}. The function
$(\omega,h)\mapsto g_v(h)/h=\int_0^1g_v'(sh)\,ds$ is continuous and negative
on the compact set $\mathcal K$, hence $\le-c$.

\emph{Part~3.} By Lemma~\ref{lem:cons:perturb},
$m^+_v-m^-_v=u_ig_v(h)+R_v$ with $R_v$ holomorphic on $N_0$ and $|R_v|\le
C|u_i|(|u_i|+|\tau_i|)$ there. Spin reversal maps the two problems at $h$ to
those at $-h$, so $m^\pm(-h)=-m^\pm(h)$ and $R_v$ is odd in $h$. Hence
$R_v=hR'_v$ with $R'_v=\int_0^1\partial_hR_v(sh)\,ds$, and Cauchy's estimate
in the variable $h$ gives $|R'_v|\le C'u_i(u_i+\tau_i)$ for real parameters.
Therefore $(m^+_v-m^-_v)/(u_ih)=g_v(h)/h+O(u_i+\tau_i)\in[-C,-c/2]$ once
$\bar u$ is small, which is part~3 with $c/2$ in place of $c$. The points
$(m^\pm_a,m^\pm_b)$ lie in a compact subset of $(-1,1)^2$ depending only on
$\mathcal K$, and for $h\ne0$ the ratio of their increments lies in
$[c/(2C),2C/c]$; for $h=0$ they coincide. So the constants $J_1,C$ of
Lemma~\ref{lem:cons:sep} depend only on $\mathcal K$.

\emph{Part~2 for Proposition~\ref{prop:cons:cycles}.} Its constants come
from Lemma~\ref{lem:cons:kl} ($c_*$), Lemma~\ref{lem:cons:perron} ($|\rho|$ and
$\nabla_v\rho$, with $v$ in the compact set $\|v\|\le C\tau_i$) and the bound
$\operatorname{Lip}(\nabla\mathcal U)=O(\tau)$, whose constant is that of
Lemma~\ref{lem:cons:sep}; all are uniform by the above. The threshold of
Lemma~\ref{lem:cons:force} is $u_i\le c_i/(2C)$ with $C$ depending on $r$
only, uniform by part~1.
\end{proof}

\subsubsection{Proof of Theorem~\ref{thm:cons:diagram}}

\emph{Choice of thresholds.} Suppose $u_1,\dots,u_{i-1}$ are fixed. We apply
Section~\ref{app:cons:weak} with $B=B_{i-1}$, $e=e_i$ and $E'$ the edges
$e_{i+1},\dots,e_r$ regarded as links of the single atom $B_{i-1}$, so that
$p_-=p^{(i-1)}$, $p_+=p^{(i)}$, and with $\tau=\tau_i=\max_{l>i}u_l$. We
require: (R1) $u_i\le\bar u(\mathcal K_i)$ and $\tau_i\le u_i$, where
$\mathcal K_i=\{\omega\}$ is the actual parameter, so that
Lemmas~\ref{lem:cons:perturb}--\ref{lem:cons:perron},
Proposition~\ref{prop:cons:cycles} and Lemma~\ref{lem:cons:force} hold with the
constants of Lemma~\ref{lem:cons:unifconst}, and
$\sum_l(8(2r)^2u_i)^l\le\frac12$; (R2) the remainder
in~\eqref{eq:cons:perturb} is at most $c_iu_i/2$ whenever $\tau_i\le u_i$, so
that $c_iu_i/2\le\alpha_i\le2c_iu_i$; (R3) with the constant $C$ of
Proposition~\ref{prop:cons:cycles}, $\Lambda_iCj(Cu_i)^j\le\frac12$ for all
$j\ge2$; (R4) $u_i\le\min_{k<i}c_ku_k/32$. By
Lemma~\ref{lem:cons:unifconst}, (R1)--(R3) are of the form $u_i\le\bar u_i$
with $\bar u_i>0$ depending only on $\omega$ (for (R2) and (R3) because the
remainder is $\le C u_i(u_i+\tau_i)$ and $\Lambda_iCj(Cu_i)^j\le
8C^{j+1}ju_i^{j-1}/c_i$), and the bound depends on $\omega$ only through
constants that are uniform on compact subsets of $\Omega_i$; so these are
admissible thresholds. From (R4) and $c_i\le1$, $c_iu_i\le c_{i-1}u_{i-1}/32$, hence
$\Lambda_1<\Lambda_2<\dots<\Lambda_r$, $2\lambda\tau_i\le\frac12$ for
$\lambda\le\Lambda_i$, and $\lambda_{i-1}\le2/(c_{i-1}u_{i-1})<1/(2c_iu_i)\le\lambda_i$,
which proves part~1. The last expression in~\eqref{eq:cons:diagram} equals the
maximum because $\lambda p^{(j)}-j=\lambda p_B+\sum_{i\le j}(\lambda\alpha_i-1)$
and the $\alpha_i$ decrease.

\emph{Lower bound.} Fix $0\le j\le r$. On the event $\pi_1=\dots=\pi_j=\mathrm{id}$,
of probability $(M!)^{-j}$, take the sheets (copies of $B_j$) as atoms and
the lifts of $e_{j+1},\dots,e_r$ as external links. Using in every sheet the
maximizer of $p^{(j)}$ gives $\consB(H)\ge Mp^{(j)}$, because all sheets have
the same magnetizations and each external lift contributes exactly the term
it contributes to $p^{(j)}$. By Proposition~\ref{prop:cons:compare},
$\log Z_H\ge Mp^{(j)}$ for every such $H$, so $\E_0Z_H^q\ge(M!)^{-j}e^{qMp^{(j)}}$
and $\liminf(M\log M)^{-1}\log\E_0Z_H^{\lambda\log M}\ge\lambda p^{(j)}-j$.

\emph{Upper bound.} Let $q=\lambda\log M$. If $\lambda\ge\Lambda_r$, apply
Lemma~\ref{lem:cons:force} successively for $i=1,\dots,r$; the cover becomes
$M$ disjoint copies of $G$ and $\E_0Z_H^q\le(1+2M^{-1})^r(M!)^{-r}Z_G^{qM}$,
which gives $\lambda p^{(r)}-r$. Otherwise $\Lambda_{i-1}\le\lambda<\Lambda_i$
for some $1\le i\le r$ ($\Lambda_0=0$). Forcing $\pi_1,\dots,\pi_{i-1}$ costs
the factor $(1+2M^{-1})^{i-1}(M!)^{-(i-1)}$. With these identities, take the
sheets as atoms, the lifts of $e_i$ as internal links and the lifts of
$e_{i+1},\dots,e_r$ as external links; the atom degree is at most $2r$. By
Propositions~\ref{prop:cons:compare} and~\ref{prop:cons:cycles}, for every
$\pi_i$ with cycle counts $(n_j)$ and every later wiring,
\[
  \log Z_H\le Mp^{(i-1)}+n_1\alpha_i+\sum_{j\ge2}Cj(Cu_i)^jn_j+2\tau_ik_R(H)+4M2^{-R}.
\]
Conditionally on $\pi_i$ the later permutations are independent and uniform,
so by Lemma~\ref{lem:cons:cut} (with $L=M$, $b=1$) and $2q\tau_i\le\frac12\log M$,
\begin{multline*}
  \E\bigl[e^{2q\tau_ik_R}\bigm|\pi_i\bigr]\le\sum_{k\ge0}\exp\bigl(-\tfrac k2\log M+C_0k(1+R+\log_+(M/k))\bigr) \\
  \le e^{O_R(M)} .
\end{multline*}
By the cycle index of $S_M$, with $y_1=M^{\lambda\alpha_i}$ and
$y_j=M^{\lambda Cj(Cu_i)^j}\le M^{1/2}$ for $j\ge2$ by (R3),
\begin{multline*}
  \E\Bigl[\prod_jy_j^{n_j}\Bigr]=[z^M]\exp\Bigl(\sum_{j\ge1}\frac{y_jz^j}j\Bigr) \\
  \le\sum_{s=0}^M\frac{y_1^s}{s!}\exp\Bigl(M^{1/2}\sum_{j=2}^M\frac1j\Bigr) \\
  \le e^{M^{1/2}\log M}\sum_{s=0}^M\frac{M^{\lambda\alpha_is}}{s!},
\end{multline*}
where we truncated the exponential series at $j\le M$ and evaluated its
nonnegative coefficients at $z=1$. Since $\log s!=s\log M+O(M)$ uniformly in
$s\le M$, the last sum is $\exp(M\log M(\lambda\alpha_i-1)_++O(M))$.
Collecting,
\[
  \limsup_{M\to\infty}\frac{\log\E_0Z_H^{\lambda\log M}}{M\log M}\le
  \lambda p^{(i-1)}-(i-1)+(\lambda\alpha_i-1)_++4\lambda2^{-R}.
\]
Let $R\to\infty$; the right-hand side is
$\max(\lambda p^{(i-1)}-(i-1),\lambda p^{(i)}-i)\le\Phi(\lambda)$.

\emph{Normalization.} $q\mapsto\log\E_0Z_H^q-qMp_B=F_M(q)$ is nondecreasing
because $U_H\ge0$, and $\log(M!)/M=\log M-1+o(1)$. Since the limit
in~\eqref{eq:cons:diagram} is continuous in $\lambda$, sandwiching
$\lambda\log(M!)/M$ between $(\lambda\pm\epsilon)\log M$ proves part~3. \qed

\begin{remark}\label{rem:cons:diagramscope}
Theorem~\ref{thm:cons:diagram} concerns all labelled covers (disconnected ones
included) and $\lambda\ge0$, with all couplings and $h$ fixed before
$M\to\infty$. It does not assert that the same thresholds work for all
fields, nor anything about connected covers; the latter are treated in
Section~\ref{app:cons:counter}.
\end{remark}

\subsection{Second-order terms at every kink}\label{app:cons:second}

We keep the setting of Theorem~\ref{thm:cons:diagram}. For $1\le i\le r$ let
\begin{gather*}
  \ell_i=(r-i)\,\one_{\{h\ne0\}},\qquad p(x)=p^{(i-1)}+\alpha_ix\quad(0\le x\le1),\\
  H_2(x)=-x\log x-(1-x)\log(1-x),
\end{gather*}
with $0\log0=0$, and let $s_i=|\consFix(\pi_i)|$. The tilt exponent is
$q=\lambda\log M$ (not $\lambda\log(M!)/M$); at the kink $\lambda_i$,
$\Phi(\lambda_i)=\lambda_ip^{(i-1)}-(i-1)=\lambda_ip^{(i)}-i$ and
\begin{equation}\label{eq:cons:tiltid}
  M\log M\bigl(\lambda_ip_H-\Phi(\lambda_i)\bigr)=\lambda_i\log M\bigl(\log Z_H-Mp^{(i-1)}\bigr)+(i-1)M\log M .
\end{equation}

\begin{theorem}[Second-order term]\label{thm:cons:second}
For hierarchical couplings (so in the small-link range of
Proposition~\ref{prop:cons:compare}), fixed $h$ and
fixed $1\le i\le r$, and for every continuous $f:\R\to\R$,
\begin{multline}\label{eq:cons:second}
  \lim_{M\to\infty}\frac1M\log\E_0\exp\Bigl\{M\log M\bigl(\lambda_ip_H-\Phi(\lambda_i)\bigr)+Mf(p_H)\Bigr\} \\
  =\max_{0\le x\le1}\bigl\{S_i(x)+f(p(x))\bigr\},
\end{multline}
\[
  S_i(x)=i-1+x-x\log x-\ell_iH_2(x).
\]
In particular Conjecture~\ref{conj:III} holds at every kink $\lambda_i$, with
$p_-=p^{(i-1)}$, $p_+=p^{(i)}$ and $S_c(p(x))=S_i(x)$.
\end{theorem}

Here the couplings and $h$ are fixed first and the only limit is
$M\to\infty$. The term $-\ell_iH_2(x)$ is the logarithmic cost of making the
$r-i$ later permutations preserve the set of fixed points of $\pi_i$; it is
present exactly when $h\neq0$ and $i<r$. The proof rests on the following
two-sided count.

\begin{proposition}[Counting by fixed points]\label{prop:cons:fixedpoints}
There are $\epsilon,\delta>0$ such that, uniformly for real $q$ with
$|q/\log M-\lambda_i|\le\epsilon$ and for $0\le s\le M$, $s\ne M-1$, with
$x=s/M$,
\begin{multline}\label{eq:cons:fixedpoints}
  \E_0\Bigl[\one_{\{s_i=s\}}e^{qM(p_H-p(x))}\Bigr] \\
  =\frac{\exp\bigl(O(M^{1-\delta})\bigr)}{(M!)^{i-1}\,s!\,\binom Ms^{\ell_i}} .
\end{multline}
\end{proposition}

\subsubsection{The crossing loss}

\begin{lemma}[Crossing loss]\label{lem:cons:cross}
Let $h\ne0$ and $i<r$. Let $\pi_1=\dots=\pi_{i-1}=\mathrm{id}$, let
$A=\consFix(\pi_i)$, $|A|=s$, and for $l>i$ let $d_l=|\pi_l(A)\setminus A|$.
Take the sheets as atoms, lifts of $e_i$ internal and later lifts external.
Then there is $c>0$, depending on all couplings and on $h$, with
\[
  \consB(H)\le Mp(s/M)+\sum_{j\ge2}Cj(Cu_i)^jn_j-c\sum_{l>i}d_l .
\]
\end{lemma}

\begin{proof}
Start from~\eqref{eq:cons:cycles} with $B=B_{i-1}$, $e=e_i$; note
$n_1p^{(i)}+\sum_{j\ge2}jn_jp^{(i-1)}=Mp(s/M)$. Exactly $d_l$ lifts of $e_l$
go from a sheet of $A$ to a sheet of $A^c$ and $d_l$ go the other way. For
such a crossing lift of $f=e_l=ab$ the target point is $(m^+_a,m^-_b)$ or
$(m^-_a,m^+_b)$. As $h\ne0$, $m^+_b\ne m^-_b$ by Lemma~\ref{lem:cons:perturb},
so the target is off the graph of the interpolation $\varphi_f$ of
Lemma~\ref{lem:cons:sep}, where $D_f>0$. Let $K\le2r$ bound the number of
external lift ends at a sheet. The continuous function
$(m,n)\mapsto D_f(m,n)+\frac{c_1}K\bigl(|m-m^*_a|^2+|n-m^*_b|^2\bigr)$ on
$[-1,1]^2$ is positive everywhere (it could vanish only at the target point),
so it is bounded below by some $c_f>0$; there are finitely many pairs
$(f,\text{target})$. Since
$c_1\|m^{(\beta)}-m^*_\beta\|^2\ge\frac{c_1}K\sum_{\text{ends }v\text{ at }\beta}|m_v^{(\beta)}-m^*_{\beta,v}|^2$,
the last two terms of~\eqref{eq:cons:cycles} are at most
$-\min_fc_f\cdot\#\{\text{crossing lifts}\}=-2\min_fc_f\sum_ld_l$.
\end{proof}

\subsubsection{Proof of Proposition~\ref{prop:cons:fixedpoints}}

By part~1 of Theorem~\ref{thm:cons:diagram} and (R4),
$\Lambda_{i-1}<\lambda_i<\Lambda_i$, so we can choose $\epsilon>0$ with
$\lambda_\pm=\lambda_i\pm\epsilon\in(\Lambda_{i-1},\Lambda_i)$. Then for
$\lambda_-\log M\le q\le\lambda_+\log M$ the forcing of
Lemma~\ref{lem:cons:force} applies to $\pi_1,\dots,\pi_{i-1}$, (R3) holds,
and $2q\tau_i\le\frac12\log M$.

\emph{Upper bound.} Forcing the first $i-1$ permutations does not change
the number $s_i$; it costs the factor $(1+2M^{-1})^{i-1}(M!)^{-(i-1)}$. Condition on $\pi_i$ and, if
$h\ne0$, on the data $\mathcal D$ recording for every $l>i$ and every sheet
$a$ whether $\pi_l(a)\in A$. Given $(\pi_i,\mathcal D)$ the later permutations
are independent and uniform among bijections respecting two prescribed
partitions into two classes, so Lemma~\ref{lem:cons:cut} applies with $b=2$.
By Proposition~\ref{prop:cons:compare} and Lemma~\ref{lem:cons:cross} (for
$h=0$ or $i=r$ use Proposition~\ref{prop:cons:cycles} and drop the crossing
term),
\begin{multline*}
  \log Z_H-Mp(x)\le\sum_{j\ge2}Cj(Cu_i)^jn_j\\-c\,\one_{\{\ell_i\ge1\}}\sum_{l>i}d_l+2\tau_ik_R+4M2^{-R}.
\end{multline*}
Take $R=\lfloor\alpha\log M\rfloor$. Lemma~\ref{lem:cons:cut} bounds the
$k$-th term of $\E[e^{2q\tau_ik_R}\mid\pi_i,\mathcal D]$ by
$\exp(-\frac k2\log M+C_0k(1+\alpha\log M+\log_+(M/k)))$. Choose $\alpha$ with
$C_0\alpha\le\frac18$ and $\beta>0$ with $C_0\beta\le\frac18$: for
$k\ge M^{1-\beta}$ the term is at most $M^{-k/8}$ for large $M$, and for
$k<M^{1-\beta}$ it is at most $\exp(C_0M^{1-\beta}(1+\log M))$. Since $2^{-R}\le2M^{-\alpha\log2}$, also
$4qM2^{-R}=O(M^{1-\alpha\log2}\log M)$. Altogether, this gives
\[
  \E\bigl[e^{q(2\tau_ik_R+4M2^{-R})}\bigm|\pi_i,\mathcal D\bigr]\le e^{O(M^{1-\delta})}
\]
uniformly in $(\pi_i,\mathcal D)$, for some $\delta>0$. If $\ell_i\ge1$,
average the crossing factor over $\mathcal D$ given $\pi_i$: the $d_l$ are
independent and $d_l$ is the number of elements outside $A$ of a uniform
$s$-subset, so
\begin{multline*}
  \E\bigl[e^{-cqd_l}\bigm|\pi_i\bigr]=\binom Ms^{-1}\sum_{d}\binom sd\binom{M-s}de^{-cqd} \\
  \le\binom Ms^{-1}\Bigl(\sum_d\frac{(Me^{-cq/2})^d}{d!}\Bigr)^2 \\
  \le\binom Ms^{-1}e^{2M^{1-c\lambda_-/2}},
\end{multline*}
using $\binom sd\binom{M-s}d\le M^{2d}/(d!)^2$. Finally, by the cycle index,
with $y_j=e^{qCj(Cu_i)^j}\le M^{1/2}$,
\begin{multline*}
  \E\Bigl[\one_{\{s_i=s\}}\prod_{j\ge2}y_j^{n_j}\Bigr]=\frac1{s!}[z^{M-s}]\exp\Bigl(\sum_{j\ge2}\frac{y_jz^j}j\Bigr)\\
  \le\frac1{s!}e^{M^{1/2}\log M}.
\end{multline*}
Multiplying
the four factors gives the upper bound in~\eqref{eq:cons:fixedpoints} for every
$\delta>0$ smaller than $\beta$, $\alpha\log2$, $c\lambda_-/2$ and $\frac12$.

\emph{Lower bound.} Let $E_s$ be the event that $\pi_1=\dots=\pi_{i-1}=\mathrm{id}$,
that $\pi_i$ fixes exactly a set $A$ with $|A|=s$ and is a single cycle on
$A^c$ (if $s\le M-2$; if $s=M$, $\pi_i=\mathrm{id}$), and, when $\ell_i\ge1$,
that $\pi_l(A)=A$ for all $l>i$. Then
\begin{multline*}
  \PP_0(E_s)=\frac1{(M!)^{i-1}}\cdot\frac{\binom Ms(M-s-1)!}{M!}\cdot\binom Ms^{-\ell_i} \\
  =\frac1{(M!)^{i-1}\,s!\,(M-s)\binom Ms^{\ell_i}}\qquad(s\le M-2),
\end{multline*}
and $\PP_0(E_M)=(M!)^{-i}$. On $E_s$ take as atoms the copies of $B_i$ on $A$
and the copies of $B_{i-1}$ on $A^c$, with the lifts of $e_i$ on $A^c$ and
all later lifts as external links. Put the maximizer of $p^{(i)}$ on the
sheets of $A$ and that of $p^{(i-1)}$ on $A^c$. If $h\ne0$, every external
lift joins two sheets of the same group, so it contributes exactly its term
in the corresponding single-sheet problem; if $h=0$ all optimal
magnetizations vanish, so every external lift contributes $F_J(0,0)$
whatever it joins. Hence $\consB(H)\ge sp^{(i)}+(M-s)p^{(i-1)}=Mp(x)$, and by
Proposition~\ref{prop:cons:compare} $p_H\ge p(x)$ on $E_s$. Since
$M-s\le M$, the lower bound in~\eqref{eq:cons:fixedpoints} follows. \qed

\subsubsection{Proof of Theorem~\ref{thm:cons:second}}

Write $q_i=\lambda_i\log M$. By~\eqref{eq:cons:tiltid} and
$\lambda_ip(x)-\Phi(\lambda_i)=i-1+x$,
\begin{multline*}
  \E_0e^{M\log M(\lambda_ip_H-\Phi(\lambda_i))+Mf(p_H)} \\
  =\sum_{s\ne M-1}e^{M\log M(i-1+x)}\,\E_0\Bigl[\one_{\{s_i=s\}}e^{q_iM(p_H-p(x))}e^{Mf(p_H)}\Bigr].
\end{multline*}
Let $N_s$ denote the right-hand side of~\eqref{eq:cons:fixedpoints} without
the factor $e^{O(M^{1-\delta})}$. Applying~\eqref{eq:cons:fixedpoints} at
$q_i\pm\epsilon\log M$ and at $q_i$, for fixed $\eta>0$,
\begin{multline*}
  \E_0\Bigl[\one_{\{s_i=s\}}e^{q_iM(p_H-p(x))}\one_{\{\pm(p_H-p(x))\ge\eta\}}\Bigr] \\
  \le e^{-\epsilon\eta M\log M}\,\E_0\Bigl[\one_{\{s_i=s\}}e^{(q_i\pm\epsilon\log M)M(p_H-p(x))}\Bigr] \\
  \le N_se^{-\epsilon\eta M\log M+O(M^{1-\delta})}.
\end{multline*}
Since $p_B\le p_H\le p_G$ (Section~\ref{sec:prelim}) and $f$ is uniformly
continuous on $[p_B,p_G]$ with modulus $\omega$, the $s$-th expectation
equals $N_s\exp(Mf(p(x))+O(M\omega(\eta))+O(M^{1-\delta}))$, the
contribution of $|p_H-p(x)|\ge\eta$ being negligible against the lower bound.
Stirling's formula gives, uniformly in $s$,
\[
  M\log M(i-1+x)-(i-1)\log M!-\log s!-\ell_i\log\binom Ms=M\,S_i(x)+O(\log M).
\]
There are $M$ terms, the points $s/M$ ($s\ne M-1$) become dense in $[0,1]$,
and $S_i+f\circ p$ is continuous; letting $M\to\infty$ and then $\eta\to0$
gives~\eqref{eq:cons:second}. \qed

\subsubsection{Selection and coexistence}

\begin{corollary}[Field-dependent coexistence]\label{cor:cons:coexist}
In the setting of Theorem~\ref{thm:cons:second}, let $y\in\R$ be fixed and
$q=\lambda_i\log M+y+o(1)$, and let $\PP_q\propto Z_H^q\,\PP_0$. Put
$g_y(x)=S_i(x)+\alpha_iyx$. Then $p_H$ concentrates on $p(\arg\max g_y)$ at
speed $M$: outside any fixed neighbourhood of this set $\PP_q$ is
$e^{-\Omega(M)}$, and each maximizer's neighbourhood has probability
$e^{-o(M)}$.
\begin{enumerate}
\item If $\ell_i=0$ (zero field, or the last kink $i=r$), $g_y$ is strictly
concave with unique maximizer $x=\min(1,e^{\alpha_iy})$; every pressure in
$(p^{(i-1)},p^{(i)}]$ is selected by some finite $y$. The lower endpoint
is approached as $y\to-\infty$.
\item If $\ell_i\ge1$ (nonzero field and $i<r$),
$g_y''(x)=(\ell_i-1+x)/(x(1-x))>0$ on $(0,1)$ and $g_y(1)-g_y(0)=1+\alpha_iy$:
the maximizer is $0$ for $y<-\lambda_i$, $1$ for $y>-\lambda_i$, and both
endpoints for $y=-\lambda_i$. For every compact $K\subset(p^{(i-1)},p^{(i)})$
there is $c_K>0$ with $\sup_{q\in\R}\PP_q(p_H\in K)\le e^{-c_KM}$ for large $M$.
\end{enumerate}
\end{corollary}

In the notation of Lemma~\ref{lem:coexist-general},
$g_y(x)=(i-1)+(1+\alpha_iy)x-(1-\ell_i)x\log x+\ell_i(1-x)\log(1-x)$, i.e.\
$\beta=\ell_i$ and $\alpha=1-\ell_i$: case 1 is the single moving point
($\beta=0<\alpha$), case 2 the case $\alpha\le0<\beta$ in which both endpoints
coexist.

\begin{proof}
Apply~\eqref{eq:cons:second} with $f(p)=yp+\phi(p)$ for continuous $\phi$;
the $o(1)$ in $q$ multiplies a bounded $\log Z_H/M$ and costs $o(M)$. The
concentration statements follow by the usual choice of $\phi$ (a large
multiple of the distance to a closed set for the upper bound, a narrow bump
for the lower bound). The derivative computations are elementary. For the
uniform bound over all real $q$ in case 2: at $q=\lambda_i\log M-\lambda_i$
the set $p^{-1}(K)$ carries an exponentially small fraction of the mass
relative to small neighbourhoods $N_0,N_1$ of the two endpoints, both of
probability $e^{-o(M)}$; increasing $q$ does not increase the ratio
$\PP_q(K)/\PP_q(N_1)$ and decreasing $q$ does not increase
$\PP_q(K)/\PP_q(N_0)$, because $K$ lies to the left of $N_1$ and to the right
of $N_0$.
\end{proof}

\subsubsection{Uniformity in the field and non-commuting limits}

\begin{lemma}\label{lem:cons:uniformh}
Let $0<h_0<\infty$. The thresholds of Definition~\ref{def:cons:hier} can be
chosen independently of $h\in[-h_0,h_0]$, so that
Theorems~\ref{thm:cons:diagram} and~\ref{thm:cons:second} hold, with the same
couplings, for every $h\in[-h_0,h_0]$; in addition the conclusions of
Lemmas~\ref{lem:cons:perturb}, \ref{lem:cons:force}
and~\ref{lem:cons:unifconst} hold with constants independent of $h$. (The
constants $c$ of Lemma~\ref{lem:cons:cross} and $\epsilon,\delta$ of
Proposition~\ref{prop:cons:fixedpoints} may depend on $h$.)
\end{lemma}

\begin{proof}
Let $\bar c_k=\min_{|h|\le h_0}c_k(h)$, which is positive by
Lemma~\ref{lem:cons:unifconst}(1) applied to
$\mathcal K=\{J|_T\}\times[-h_0,h_0]\times\{(u_1,\dots,u_{k-1})\}$. Choose the
couplings inductively: given $u_1,\dots,u_{i-1}$, let
$\mathcal K_i=\{J|_T\}\times[-h_0,h_0]\times\{(u_1,\dots,u_{i-1})\}$ and
require $u_i\le\bar u(\mathcal K_i)$, $u_i\le\min_{k<i}\bar c_ku_k/32$ and the
bounds (R2), (R3) with the constants of Lemma~\ref{lem:cons:unifconst} for
$\mathcal K_i$ and $c_i$ replaced by $\bar c_i$. These are thresholds in the
sense of Definition~\ref{def:cons:hier} that do not depend on $h$. For each
$h\in[-h_0,h_0]$ the point $(J|_T,h,u_{<i})$ lies in $\mathcal K_i$, so (R1)--(R3)
hold, and (R4) holds because $\bar c_k\le c_k(h)$. The proofs of
Theorems~\ref{thm:cons:diagram} and~\ref{thm:cons:second} use only
(R1)--(R4) and constants that are then fixed for the given $h$; hence both
theorems hold for every $h\in[-h_0,h_0]$. The uniformity of the remaining
constants is Lemma~\ref{lem:cons:unifconst} for $\mathcal K_i$.
\end{proof}

\begin{remark}[Two orders of limits]\label{rem:cons:noncommute}
Fix couplings as in Lemma~\ref{lem:cons:uniformh} and $1\le i<r$, and let
\[
  D_{i,M}(h)=\frac1M\log\Bigl[(M!)^{i-1}\E_0\bigl(Z_H(h)e^{-Mp^{(i-1)}(h)}\bigr)^{\lambda_i(h)\log(M!)/M}\Bigr].
\]
Here the exponent is $\lambda_i\log(M!)/M=\lambda_i\log M-\lambda_i+o(1)$;
by~\eqref{eq:cons:tiltid}, Theorem~\ref{thm:cons:second} with
$f(p)=-\lambda_i(p-p^{(i-1)})$ and Stirling,
\begin{multline*}
  \lim_{M\to\infty}D_{i,M}(h)=\max_{0\le x\le1}\{-x\log x-\ell_iH_2(x)\} \\
  =\begin{cases}e^{-1},&h=0,\\0,&0<|h|\le h_0.\end{cases}
\end{multline*}
For fixed $M$, $D_{i,M}$ is continuous in $h$, so letting $h\to0$ first and
then $M\to\infty$ gives $e^{-1}$, while the opposite order gives $0$. For the
last kink $i=r$ the limit is $e^{-1}$ for every $h$. The crossover between
the two values occurs on the scale $h^2\log M\asymp1$; it is described in
Section~\ref{app:cons:vanishing}.
\end{remark}

\subsection{Identical leading terms with different second-order terms}
\label{app:cons:identical}

Theorem~\ref{thm:cons:second} shows that, for hierarchical couplings, the
second-order term at the $i$-th kink depends on whether $h=0$ through
$\ell_i$, while the leading term depends on the field only through the
numbers $p^{(j)}$. Matching these numbers across two fields gives two models
with the same leading term and different second-order terms.

\begin{proposition}[Same leading term, different coexistence]\label{prop:cons:identical}
Let $G$ have cycle rank $r\ge2$, fix $T$, the order $e_1,\dots,e_r$, a tree
edge $g_0\in T$, positive couplings on $T\setminus\{g_0\}$, and $h_*\ne0$.
There are couplings $J^0$ and $J^*$ on $E(G)$, equal on
$T\setminus\{g_0\}$, such that the model $(J^0,h=0)$ and the model
$(J^*,h=h_*)$ are both hierarchical in the sense of
Definition~\ref{def:cons:hier} (so that
Theorems~\ref{thm:cons:diagram} and~\ref{thm:cons:second} apply to each),
and their numbers $p^{(0)},\dots,p^{(r)}$ coincide. Consequently, with the
true partition functions and no adjustment of additive constants:
\begin{enumerate}
\item the two leading terms $\Phi(\lambda)$ coincide for every $\lambda\ge0$,
with the same kinks $\lambda_1<\dots<\lambda_r$;
\item at each kink $i\le r-1$ the second-order terms differ:
$S^{(0)}_i(x)=i-1+x-x\log x$ is strictly concave, while
$S^{(*)}_i(x)=S^{(0)}_i(x)-(r-i)H_2(x)$ is strictly convex on $(0,1)$; at the
last kink both equal $r-1+x-x\log x$;
\item at $q=\lambda_i\log M-\lambda_i+o(1)$, $i\le r-1$, the zero-field model
concentrates at the interior pressure $p(e^{-1})$ while the other model
has both $p^{(i-1)}$ and $p^{(i)}$ as maximizers at speed $M$.
For each $i$ there is a choice of the $o(1)$ correction for which the
second model converges to the equal mixture of those two pressures.
\end{enumerate}
\end{proposition}

Both models satisfy Conjecture~\ref{conj:III} at every kink. The proposition
is therefore \emph{not} a counterexample to Conjecture~\ref{conj:III}; it
refutes only the stronger expectation that the base graph and the leading
term $\Phi$ determine the second-order term $S_c$ (and with it the presence
or absence of coexistence). For $r=1$ there is a single kink and, in the
hierarchical regime, $S_1(x)=x-x\log x$ for every $h$, so no such example
exists there. Note also that the two models differ in their couplings; this
is not a comparison of one coupling vector at two fields (for that, see
Remark~\ref{rem:cons:noncommute}).

\begin{proof}
Write $v$ for the coupling of $g_0$ and $u=(u_1,\dots,u_r)$ for the non-tree
couplings, and consider, for each of the two fields, the map
$(v,u)\mapsto(p^{(0)},\alpha_1,\dots,\alpha_r)$.

\emph{Matching the tree value.} At $u=0$ all $p^{(j)}$ equal $\log Z_T$. Fix
$v^*>0$ for the field $h_*$. Since $\partial_h\log Z_T(h)$ is the total
magnetization, which has the sign of $h$, $\log Z_T(v^*,h_*)>\log
Z_T(v^*,0)$; at zero field $\partial_v\log Z_T=\tanh v>0$ and $\log
Z_T(v,0)\to\infty$, so there is $v^0>v^*$ with $\log Z_T(v^0,0)=\log
Z_T(v^*,h_*)=:p_*$.

\emph{Inverse function theorem.} Near $u=0$ the maps are real-analytic: the
maximizers of the block problems are the unique interior critical points of
strictly concave functions (as in Lemma~\ref{lem:cons:perturb}). If $u_i=0$
the edge $e_i$ contributes nothing whether internal or external, so
$\alpha_i=u_i\,\tilde c_i(v,u)$ with
$\tilde c_i(v,0)=\consCov_{T,h}(\sigma_{x_i},\sigma_{y_i})>0$ by
Lemma~\ref{lem:cons:perturb}. Also $\partial_vp^{(0)}|_{u=0}
=\langle\sigma\sigma\rangle_{T,h}$ across $g_0$, which is positive (by GKS for
$h\ge0$, and by spin reversal otherwise). Hence the Jacobian at $(v,0)$ is
triangular with nonzero diagonal, and both maps are local diffeomorphisms.
For small $\eta\ge0$ prescribe $p^{(0)}=p_*$ and $\alpha_i=\eta^i$; this
defines $(v(\eta),u(\eta))$ for each model, real-analytic in $\eta$ on some
$[0,\eta_0]$, with $(v(0),u(0))=(v^*,0)$ or $(v^0,0)$ and
$u_i(\eta)=\eta^i/\tilde c_i(v(\eta),u(\eta))$, so that $u_i(\eta)>0$ for
$\eta>0$ and $u_i(\eta)/u_{i-1}(\eta)=O(\eta)$.

\emph{Hierarchical regime.} Fix one of the two models and its field
$h_\bullet\in\{0,h_*\}$, and for $1\le i\le r$ let
\[
  \mathcal K_i=\bigl\{(J|_T(\eta),h_\bullet,u_1(\eta),\dots,u_{i-1}(\eta)):0\le\eta\le\eta_0\bigr\},
\]
where $J|_T(\eta)$ is the tree coupling vector with $v(\eta)$ on $g_0$. It is
the continuous image of $[0,\eta_0]$, hence a compact subset of $\Omega_i$
(its point at $\eta=0$ has $u_1=\dots=u_{i-1}=0$ and tree couplings in
$(0,\infty)$). Lemma~\ref{lem:cons:unifconst} gives $\bar u(\mathcal K_i)>0$
and constants $C,c$ valid along the whole curve. Now (R1)--(R4) hold for all
small $\eta>0$: $u_i(\eta)\to0$ gives $u_i\le\bar u(\mathcal K_i)$ and
$\sum_l(8(2r)^2u_i)^l\le\frac12$; $\tau_i(\eta)=O(\eta u_i(\eta))\le u_i(\eta)$;
(R2) and (R3) hold because the remainder is $\le Cu_i(u_i+\tau_i)$ and
$\sup_{j\ge2}\Lambda_iCj(Cu_i)^j\le\sup_{j\ge2}8C^{j+1}ju_i^{j-1}/c=O(u_i)$;
and (R4) holds because $u_i/u_k=O(\eta)$ for $k<i$ while $c_k\ge c$ on
$\mathcal K_k$. Also $u_1(\eta)\le1/(96r^2)$ and $u_i\le u_{i-1}$ for small
$\eta$. Any further thresholds used in Theorem~\ref{thm:cons:second} are those
of Lemma~\ref{lem:cons:unifconst} and (R1)--(R4); the crossing constant
$c>0$ of Lemma~\ref{lem:cons:cross} and the constants $\epsilon,\delta$ of
Proposition~\ref{prop:cons:fixedpoints} are chosen after all couplings are
fixed, so no uniformity in $\eta$ is required for them. Fix $\eta>0$ so small
that the above holds for both models.

The two models now have $p^{(j)}=p_*+\sum_{k\le j}\eta^k$ for all $j$, hence
the same $\Phi$ by~\eqref{eq:cons:diagram}, and
Theorem~\ref{thm:cons:second} gives part~2, with $\ell_i=0$ for $h=0$ and
$\ell_i=r-i$ for $h_*$. Part~3 is Corollary~\ref{cor:cons:coexist} with
$y=-\lambda_i$: the unique maximizer of $x-x\log x-x$ is $e^{-1}$.
For the second model fix a threshold strictly between the endpoints.
At $y=-\lambda_i\pm\epsilon$ the upper tail tends to $1$ for the plus sign
and to $0$ for the minus sign by Corollary~\ref{cor:cons:coexist}.
For large $M$ both sides have positive mass. The log odds have strictly
positive derivative in $q$ as in Proposition~\ref{prop:C-two}, giving
a unique half-probability centre. Squeezing for all $\epsilon>0$ gives
the required $o(1)$, and concentration on the two endpoints there
forces the equal mixture.
\end{proof}

\subsection{A vanishing field}\label{app:cons:vanishing}

Remark~\ref{rem:cons:noncommute} shows that at a kink $i<r$ the limits
$h\to0$ and $M\to\infty$ do not commute. Here the field is sent to zero
together with $M$, on the scale $h_M^2\log M$. Throughout this subsection
$r\ge2$, $1\le i<r$, $\ell=r-i\ge1$, $h_0>0$ is fixed, and the couplings are
hierarchical uniformly for $|h|\le h_0$ (Lemma~\ref{lem:cons:uniformh}). We
write $p^{(j)}(h)$, $\alpha_i(h)$, $\lambda_i(h)$, $c_i(h)$,
$p(x,h)=p^{(i-1)}(h)+\alpha_i(h)x$, and $\bar c_i=\min_{|h|\le h_0}c_i(h)>0$.
By Lemma~\ref{lem:cons:edge} there is an absolute constant $C_F\ge2$ with
$|\partial^\gamma F_J|\le C_FJ$ on $[-1,1]^2$ for $|\gamma|=1,2$ and
$|\partial_JF_J(m,n)-mn|\le C_FJ$, for $0\le J\le J_0$; moreover all
derivatives of $F_J$ of order $\le4$ are bounded on
$[-1+\eta,1-\eta]^2$, $\eta=1-\tanh(h_0+\sum_{e\in T}J_e+2)$, by a constant
depending only on $\eta$ ($F_J$ is analytic on the interior). We impose two further smallness conditions, which are
admissible thresholds in the sense of Definition~\ref{def:cons:hier} because
the constants in them depend only on $J|_T$, $h_0$ and $u_1,\dots,u_{i-1}$:
\begin{itemize}
\item[(V1)] $u_i\le J_0$, $64r^2\abs{V}C_Fu_i\le1$, and $u_i\le\bar c_i/(12C_1)$,
with the constant $C_1$ of Lemma~\ref{lem:cons:quadratic}(iii) below
(depending only on $r$, $\abs V$ and $C_F$);
\item[(V2)] $\tau_i=\max_{l>i}u_l\le\eta_iu_i$, with $\eta_i>0$ fixed in the
proof of Lemma~\ref{lem:cons:quadratic} (it depends on the constants of
Lemma~\ref{lem:cons:unifconst} for
$\mathcal K=\{J|_T\}\times[-h_0,h_0]\times\{u_{<i}\}$ and on $\bar c_i$).
\end{itemize}
All later statements hold for every such choice of couplings, and every
comparison with a block value below is made with atom degree at most $2r$ and
link couplings at most $u_i$, inside the range of
Proposition~\ref{prop:cons:compare}.

\subsubsection{The susceptibility loss}

Fix $A\subset[M]$ with $|A|=s$, $m=M-s$, and consider covers with
$\pi_1=\dots=\pi_{i-1}=\mathrm{id}$, $\pi_i(a)=a$ for $a\in A$ and
$\pi_i(A^c)=A^c$; we allow $\pi_i$ to have fixed points in $A^c$ unless said
otherwise. Take the sheets as atoms, with blocks $B_i$ on $A$ and $B_{i-1}$ on
$A^c$, and the lifts of $e_i$ on $A^c$ and all later lifts as external links;
let $\consB_s(h)$ be the block value. A sheet is coloured $+$ if it lies in $A$
and $-$ otherwise. Let $C_+$ and $C_-$ be the zero-field covariance matrices
of the Ising models on $B_i$ and $B_{i-1}$, and for an external link $e$ of
coupling $J$ let
\[
  Q_e=\nabla^2F_J(0,0)=\begin{pmatrix}-\sinh^2J&\sinh J\cosh J\\ \sinh J\cosh J&-\sinh^2J\end{pmatrix},
\]
acting on the coordinates of the two end points (this is
$\frac1{1-d^2}\bigl(\begin{smallmatrix}-d^2&d\\ d&-d^2\end{smallmatrix}\bigr)$ with
$d=\tanh J$: the Hessian at $0$ of the concave conjugate of the two-spin
log-partition function is minus the inverse of
$\bigl(\begin{smallmatrix}1&d\\ d&1\end{smallmatrix}\bigr)$, and subtracting the two
one-spin entropies adds the identity). Put
\[
  C_0=\operatorname{diag}_\beta\bigl(C_{\pm(\beta)}\bigr),\qquad
  Q=\sum_{e\ \mathrm{external}}Q_e,\qquad K_H=C_0^{-1}-Q,
\]
let $K_\pm$ be the corresponding one-sheet matrices in which every external
end returns to the same sheet (for $K_-$ the link $e_i$ included),
$z_\pm=K_\pm^{-1}\mathbf1$, $\chi_\pm=\mathbf1^{\mathsf T}z_\pm$,
$\delta=z_+-z_-\in\R^V$, $B_l=\sinh u_l\cosh u_l$, $e_l=v_lw_l$, and
\[
  Y_H=\tfrac12\bigl(s\chi_++m\chi_--\mathbf1^{\mathsf T}K_H^{-1}\mathbf1\bigr).
\]
Let $\bar z\in\R^{V\times M}$ be the vector with $z_{\pm(\beta)}$ in sheet
$\beta$ (the \emph{group targets}) and $g_H=\mathbf1-K_H\bar z$.

\begin{lemma}[Quadratic response]\label{lem:cons:quadratic}
There are constants $c,C>0$, depending on the couplings and $h_0$ but not on
$M$, $A$, the wiring or $h\in[-h_0,h_0]$, such that the following hold.
\begin{enumerate}
\item[(i)] $\bigl|\consB_s(h)-Mp(s/M,h)+h^2Y_H\bigr|\le CMh^4$.
\item[(ii)] $Y_H=\sum_{l>i}B_l\delta_{v_l}\delta_{w_l}d'_l-\frac12g_H^{\mathsf T}K_H^{-1}g_H$ with
$d'_l=|\pi_l(A)\setminus A|$, where $g_H$ is supported on the ends of lifts that
join a $+$ sheet to a $-$ sheet and $\|g_H\|^2\le8r\sum_lB_l^2\|\delta\|_\infty^2d'_l$.
Moreover $c\sum_{l>i}d'_l\le Y_H\le C\sum_{l>i}d'_l$.
\item[(iii)] If $\pi_i$ has no fixed point in $A^c$, then for $R\ge1$
\[
  0\le\log Z_H-\consB_s(h)\le b_*k_R+4M2^{-R},\qquad b_*=C_1(u_i^2+\tau_i),
\]
with $k_R$ as in Section~\ref{app:cons:block} for these atoms and links and
$C_1$ depending only on $r$, $\abs V$, $C_F$; and $\frac32\lambda_i(0)b_*\le\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Reduction to magnetizations.} For a block $D\in\{B_i,B_{i-1}\}$ and
$\mu\in(-1,1)^V$ let $\psi_D(\mu)=\max\{\consEnt(\nu)+\sum_{e\in D}J_e\E_\nu\sigma_u\sigma_v:
\E_\nu\sigma=\mu\}$. By Legendre duality $\psi_D$ is the concave conjugate of
$\theta\mapsto\log Z_D(\theta)$, real-analytic on $(-1,1)^V$, with
$\nabla\psi_D(\mu)=-\theta(\mu)$ and $\nabla^2\psi_D(\mu)=-\consCov_{\theta(\mu)}^{-1}$,
where $\theta(\mu)$ is the field under which the Gibbs law of $D$ has
magnetization $\mu$. All entries of a covariance matrix of $\pm1$ spins are at
most $1$ in modulus, so $\nabla^2\psi_D\le-\abs V^{-1}\mathrm{Id}$. Writing the block
value in terms of the one-point marginals,
\[
  \consB_s(h)=\max_{\mu}\Psi_h(\mu),\qquad
  \Psi_h(\mu)=\sum_\beta\bigl[\psi_{D(\beta)}(\mu^{(\beta)})+h\mathbf1\cdot\mu^{(\beta)}\bigr]
  +\sum_{e\ \mathrm{external}}F_{J_e}(\mu_{e^-},\mu_{e^+}),
\]
over $\mu\in((-1,1)^V)^M$, where $\mu_{e^\pm}$ are the magnetizations at the
two ends of $e$. Every coordinate $(\beta,v)$ is an end of at most $2r$
links, of coupling at most $u_i$, so the Hessian of the link terms has
$\ell^\infty$ operator norm (and hence, being symmetric, $\ell^2$ norm) at most
$4rC_Fu_i\le(16r\abs V)^{-1}$ by (V1). Hence $\Psi_h$ is strongly concave
with modulus $(2\abs V)^{-1}$ and has a unique maximizer $\mu(h)$. It is the
unique fixed point of
$\mathcal T_h(\mu)^{(\beta)}=\mathrm{Mag}_{D(\beta)}\bigl(h\mathbf1+\vartheta^{(\beta)}(\mu)\bigr)$,
where $\mathrm{Mag}_D=\nabla\log Z_D$ and $\vartheta^{(\beta)}_v(\mu)$ is the sum of
$\partial F_{J_e}$ over the link ends at $(\beta,v)$, taken in the variable of
that end. Since $\mathrm{Mag}_D$ is Lipschitz in $\ell^\infty$ with constant
$\le\abs V$ (row sums of a covariance matrix), and $\vartheta$ with constant
$\le4rC_Fu_i$, $\mathcal T_h$ is an $\ell^\infty$-contraction with constant
$\le\frac1{16}$. Also $|\vartheta|\le2rC_Fu_i\le1$, so every coordinate of
$\mu(h)$ lies in $[-1+\eta,1-\eta]$, because $|h|\le h_0$ and the non-tree
couplings have sum at most $ru_1\le1/96$.

\emph{Part~(i).} Differentiating the fixed-point equation $k\le3$ times in
$h$ gives $\mu^{(k)}=\partial_\mu\mathcal T_h\,\mu^{(k)}+P_k$, where $P_k$ is a
sum of multilinear expressions in $\mathbf1,\mu^{(1)},\dots,\mu^{(k-1)}$ with
coefficients that are derivatives of order $\le4$ of $\mathrm{Mag}_D$ and of the
$F_{J_e}$ at $\mu(h)$, all bounded on $[-1+\eta,1-\eta]$; the
$(\beta,v)$-coordinate of $P_k$ involves only the coordinates of $\beta$ and of
the at most $2r$ sheets linked to it. By induction
$\|\mu^{(k)}\|_\infty\le2\|P_k\|_\infty\le C$ for $k\le3$, uniformly in $M$,
$A$, the wiring and $|h|\le h_0$. Let $\phi(h)=\consB_s(h)=\Psi_h(\mu(h))$. By
the envelope theorem $\phi'(h)=\sum_{\beta,v}\mu^{(\beta)}_v(h)$, so
$|\phi^{(4)}|\le C\abs VM$. Spin reversal gives $\Psi_{-h}(-\mu)=\Psi_h(\mu)$,
hence $\mu(-h)=-\mu(h)$, $\mu(0)=0$ and $\phi$ is even. Differentiating
$\nabla\Psi_0(\mu(h))+h\mathbf1=0$ at $h=0$ gives $\mu'(0)=K_H^{-1}\mathbf1$, since
$-\nabla^2\Psi_0(0)=C_0^{-1}-Q=K_H$. Taylor's formula gives
$\phi(h)=\phi(0)+\frac{h^2}2\mathbf1^{\mathsf T}K_H^{-1}\mathbf1+O(Mh^4)$. The same
argument for the one-sheet problems gives
$p^{(i)}(h)=p^{(i)}(0)+\frac{h^2}2\chi_++O(h^4)$ and
$p^{(i-1)}(h)=p^{(i-1)}(0)+\frac{h^2}2\chi_-+O(h^4)$. Finally
$\phi(0)=\Psi_0(0)=s\psi_{B_i}(0)+m\psi_{B_{i-1}}(0)+\sum_eF_{J_e}(0,0)
=sp^{(i)}(0)+mp^{(i-1)}(0)=Mp(s/M,0)$, because there are $m$ lifts of $e_i$
and $M$ lifts of each later edge. Subtracting gives~(i).

\emph{Part~(ii).} By the strong concavity above, $K_H\ge(2\abs V)^{-1}\mathrm{Id}$.
Put $\mathcal Q_H(z)=\mathbf1\cdot z-\frac12z^{\mathsf T}K_Hz$, whose maximum is
$\frac12\mathbf1^{\mathsf T}K_H^{-1}\mathbf1$, and similarly $\mathcal Q_\pm$ with
maximum $\frac12\chi_\pm$ at $z_\pm$. Then
$Y_H=\sum_\beta\mathcal Q_{\pm(\beta)}(z_{\pm(\beta)})-\max\mathcal Q_H$. In
$\mathcal Q_H(\bar z)$ the diagonal blocks and the terms $(Q_e)_{11},(Q_e)_{22}$
are the same as in $\sum_\beta\mathcal Q_{\pm(\beta)}(z_{\pm(\beta)})$; only the
cross term $B_lz_{v_l}z'_{w_l}$ of a later lift $\beta\to\pi_l\beta$ differs,
where $z$ and $z'$ are the targets of the two end sheets. The lifts of $e_i$
join two $-$ sheets and contribute equally. For a lift from $A$ to $A^c$ the
difference is $B_lz_{+,v_l}(z_{-,w_l}-z_{+,w_l})=-B_lz_{+,v_l}\delta_{w_l}$, for a
lift from $A^c$ to $A$ it is $B_lz_{-,v_l}\delta_{w_l}$, and there are
$d'_l$ lifts of each kind. Hence
$\mathcal Q_H(\bar z)=\sum_\beta\mathcal Q_{\pm(\beta)}(z_{\pm(\beta)})-\sum_lB_l\delta_{v_l}\delta_{w_l}d'_l$,
and since $\max\mathcal Q_H-\mathcal Q_H(\bar z)=\frac12g_H^{\mathsf T}K_H^{-1}g_H$,
the identity follows. In the coordinate $(\beta,v)$, $(K_H\bar z)_{\beta,v}$
differs from $(K_{\pm(\beta)}z_{\pm(\beta)})_v=1$ only through the cross terms
of the crossing lifts ending at $(\beta,v)$, each contributing $\pm
B_l\delta_w$; there are at most $2r$ of them, and $4d'_l$ crossing ends of
$e_l$ in all, which gives the bound on $\|g_H\|^2$ by Cauchy--Schwarz.

Now $\delta_v=\frac{d}{dh}(m^+_v-m^-_v)|_{h=0}$, where $m^\pm(h)$ are the
maximizers of the one-sheet problems, because their derivatives at $0$ are
$z_\pm$ (as for $\mu'(0)$ above). By Lemma~\ref{lem:cons:unifconst}(3) for
$\mathcal K=\{J|_T\}\times[-h_0,h_0]\times\{u_{<i}\}$, every $\delta_v$ lies in
$[-C_\delta u_i,-c_\delta u_i]$ with $0<c_\delta\le C_\delta$. Hence, using
$K_H^{-1}\le2\abs V$,
\[
  Y_H\ge\sum_ld'_lB_l\bigl(c_\delta^2u_i^2-8r\abs VB_lC_\delta^2u_i^2\bigr)
  \ge\tfrac12c_\delta^2u_i^2\sum_lB_ld'_l
\]
provided $B_l\le2u_l\le2\tau_i\le c_\delta^2/(16r\abs VC_\delta^2)$; we let
$\eta_i$ in (V2) be small enough for this (recall $u_i\le1$), and also
$\eta_i\le\bar c_i/(12C_1)$. The upper bound $Y_H\le\sum_lB_l\delta_{v_l}\delta_{w_l}d'_l
\le2C_\delta^2u_i^2\tau_i\sum_ld'_l$ is immediate. As $B_l\ge u_l$, (ii)
follows with $c=\frac12c_\delta^2u_i^2\min_lu_l$.

\emph{Part~(iii).} The lower bound is Proposition~\ref{prop:cons:compare}.
For the upper bound we repeat the proof of
Proposition~\ref{prop:cons:compare}: let $S$ be a minimal cut, $|S|=k_R$,
$H'=H\setminus S$; the second paragraph of that proof gives
$|\log Z_{H'}-\consB(H')|\le4M2^{-R}$. Delete the links of $S$ one at a time.
For a later lift, $\log Z$ and $\consB$ each change by at most $u_l\le\tau_i$.
For a lift of $e_i$, which joins $(\beta,x)$ to $(\beta',y)$ with $\beta\ne\beta'$
because $\pi_i$ has no fixed point in $A^c$, let $H_t$ be the current graph
with this link at coupling $t\in[0,u_i]$. Then
$\frac d{dt}\log Z_{H_t}=\langle\sigma_x\sigma_y\rangle_t$ and, by the envelope theorem
(the maximizer of $\Psi$ is unique and smooth in $t$),
$\frac d{dt}\consB(H_t)=\partial_JF_J(\mu_x,\mu_y)|_{J=t}$. Let $\nu$ be the Gibbs
law of $B_{i-1}$ at field $h$ and $\bar\mu=\E_\nu\sigma$. Conditionally on all
spins outside the sheets $\beta,\beta'$, the law of these two sheets has
density with respect to $\nu\otimes\nu$ in $[e^{-8ru_i},e^{8ru_i}]$ (at most
$4r$ links touch them), so
$|\langle\sigma_x\sigma_y\rangle_t-\bar\mu_x\bar\mu_y|\le e^{8ru_i}-1$. On the other
side $\mu^{(\beta)}=\mathrm{Mag}_{B_{i-1}}(h\mathbf1+\vartheta^{(\beta)})$ with
$|\vartheta|\le2rC_Fu_i$, so $|\mu_x-\bar\mu_x|\le2r\abs VC_Fu_i$, and
$|\partial_JF_J(\mu_x,\mu_y)-\mu_x\mu_y|\le C_Ft$. Hence the two derivatives
differ by at most $C_1u_i/2$ and the deletion changes $\log Z-\consB$ by at
most $C_1u_i^2$, for a constant $C_1\ge2$ depending only on $r,\abs V,C_F$.
Summing over $S$ gives the claim with $b_*=\max(C_1u_i^2,2\tau_i)\le
C_1(u_i^2+\tau_i)$. Finally $\lambda_i(0)\le2/(\bar c_iu_i)$ by
Theorem~\ref{thm:cons:diagram}(1), so $\frac32\lambda_i(0)b_*\le3C_1(u_i+\tau_i/u_i)/\bar c_i\le\frac12$
by (V1) and (V2).
\end{proof}

\subsubsection{Neighbourhood types and the limit \texorpdfstring{$L_t$}{L\_t}}

Let $\E_s$ denote the law under which $A$ is fixed, $\pi_i$ is a uniform
fixed-point-free permutation of $A^c$ (the identity on $A$; $m\ne1$), and the
later permutations are independent and uniform, and let $\widetilde\E_s$ be
the same law with $\pi_i|_{A^c}$ uniform among \emph{all} permutations of
$A^c$. Under $\E_s$ the $d'_l$ are independent with
$\PP(d'_l=d)=\binom sd\binom{m}d/\binom Ms$, since $\pi_l(A)$ is a uniform
$s$-subset. Put
\[
  G_z(x)=\max_{0\le d\le\min(x,1-x)}\Bigl\{xH_2\bigl(\tfrac dx\bigr)+(1-x)H_2\bigl(\tfrac d{1-x}\bigr)-H_2(x)-zd\Bigr\}
  \qquad(z\ge0).
\]

For $x=0,1$ the term with vanishing prefactor is defined by
continuity, so $G_z(0)=G_z(1)=0$.

\emph{Types.} The \emph{sheet graph} $\Gamma$ has vertex set $[M]$, colours
$\pm$, and an oriented edge $\beta\to\pi_l(\beta)$ labelled $l$ for every
$l>i$ and $\beta\in[M]$, and for $l=i$ and $\beta\in A^c$. Every vertex has
one outgoing and one incoming $l$-edge for each $l>i$ and, if it is coloured
$-$, one outgoing and one incoming $i$-edge; these are its \emph{ports}.
Unrolling $\Gamma$ from $\beta$ gives a rooted tree $\mathbb T(\beta)$ (the
universal cover of $\Gamma$, whose vertices are the reduced edge paths from
$\beta$), each vertex carrying a colour and the same port structure. Let
$\tau_R(\beta)$ be the isomorphism class of the ball of radius $R$ about the
root of $\mathbb T(\beta)$, as a coloured rooted tree with labelled oriented
edges, and $\mathcal T_R$ the finite set of such classes; $a_\pm\in\mathcal
T_R$ are the monochromatic classes.

\emph{Walk sums.} Expanding $(C_0Q)^jC_0\mathbf1$ at $(\beta,v)$ gives a sum over
sequences of $j$ moves, each move using an entry of some $Q_e$ at the current
sheet: a diagonal entry (stay) or an off-diagonal one (cross $e$). A sequence
projects to a walk in $\Gamma$ from $\beta$, which lifts uniquely to
$\mathbb T(\beta)$, and its weight depends only on the colours of the visited
vertices and the labels and orientations of the links used. Hence
$[(C_0Q)^jC_0\mathbf1]_{\beta,v}=w_j(\tau_j(\beta))_v$ for a function $w_j$ on
$\mathcal T_j$; the same holds for $K_\pm$, whose sheet graph is one vertex
with loops and whose unrolled tree is monochromatic. Every row of $Q$ has
absolute sum at most $4rC_Fu_i$ and every row of $C_0$ at most $\abs V$, so
$\|C_0Q\|_{\ell^\infty\to\ell^\infty}\le4r\abs VC_Fu_i\le
\theta:=1/(16r)$ by (V1). This bound on the absolute walk sums
also holds on the unrolled trees and for either monochromatic graph.
Thus $K_H^{-1}=\sum_{j\ge0}(C_0Q)^jC_0$, and $\|w_j\|_\infty\le\abs V\theta^j$.
For $a\in\mathcal T_R$ let
$F_R(a)=\frac12\sum_{j\le R}\mathbf1\cdot\bigl(w_j(a_{\pm(a)})-w_j(a)\bigr)$ and
$Y_R=\sum_\beta F_R(\tau_R(\beta))$. Then $|F_R|\le2\abs V^2$ and
\begin{equation}\label{eq:cons:YR}
  |Y_H-Y_R|\le M\varepsilon_R,\qquad \varepsilon_R=2\abs V^2\theta^{R+1}.
\end{equation}

\begin{lemma}\label{lem:cons:Lt}
There is a continuous function $(t,x)\mapsto L_t(x)$ on $[0,\infty)\times[0,1]$
such that for every $T<\infty$
\[
  \sup_{0\le t\le T}\ \sup_{0\le s\le M,\ s\ne M-1}\Bigl|\frac1M\log\E_se^{-tY_H}-L_t(s/M)\Bigr|\longrightarrow0,
\]
and the same holds with $\widetilde\E_s$ in place of $\E_s$. Moreover
$t\mapsto L_t(x)$ is convex and nonincreasing, $L_0=0$, $L_t(0)=L_t(1)=0$,
$\ell G_{Ct}(x)\le L_t(x)\le\ell G_{ct}(x)$ with $c,C$ from
Lemma~\ref{lem:cons:quadratic}(ii), $L_t(x)>-\ell H_2(x)$ for $0<x<1$, and
$L_t\to-\ell H_2$ uniformly as $t\to\infty$.
\end{lemma}

\begin{proof}
\emph{Step 1: tables.} For $a,b\in\mathcal T_R$ and a label $l$ write
$a\to_lb$ if the branch of $a$ through its outgoing $l$-port, of depth $R-1$,
equals the ball of radius $R-1$ of $b$ with the branch through its incoming
$l$-port removed, and symmetrically with the roles of $a,b$ and of the two
ports exchanged. \emph{Claim:} if $\beta\mapsto a(\beta)$ is an assignment of
classes with the right colours and the permutations satisfy
$a(\beta)\to_la(\pi_l\beta)$ whenever $\pi_l\beta$ is defined, then
$\tau_R(\beta)=a(\beta)$ for all $\beta$. Indeed, by induction on $k\le R$, the
ball of radius $k$ about $\beta$ is determined by the colour of $\beta$ and,
for each port, by the ball of radius $k-1$ about the neighbour $\beta'$ across
it with the reverse branch removed; by induction that ball is the truncation
of $a(\beta')$, and by $\to_l$ it equals the corresponding branch of
$a(\beta)$. Conversely every configuration satisfies the hypothesis with
$a=\tau_R$. For a configuration let $n_a=\#\{\beta:\tau_R(\beta)=a\}$ and
$n^l_{ab}=\#\{\beta:\tau_R(\beta)=a,\ \tau_R(\pi_l\beta)=b\}$ ($\beta\in A^c$ if
$l=i$); this is the \emph{table} $\mathsf t$ of the configuration. By the claim, the
configurations with a given type assignment and table are exactly those in
which each $\pi_l$ maps the type-$a$ participants to type-$b$ participants
$n^l_{ab}$ times; counting the type assignments and these bijections,
\begin{equation}\label{eq:cons:table}
  \widetilde\PP_s(\mathsf t)=\frac{s!\,m!}{\prod_an_a!}\prod_{l\ge i}\frac{\prod_a(n_a!)^2}{N_l!\prod_{a,b}n^l_{ab}!},
\end{equation}
with $N_i=m$, $N_l=M$ for $l>i$, products over participating types (only
$-$ types for $l=i$), and $\widetilde\PP_s(\mathsf t)=0$ unless
$n^l_{ab}>0$ implies $a\to_lb$. Let $\mathcal P_R(x)$ be the polytope of
nonnegative $\xi=(\nu,(P^l)_{l\ge i})$ with $\sum_{a:+}\nu_a=x$,
$\sum_{a:-}\nu_a=1-x$, $P^l_{ab}=0$ unless $a\to_lb$, and row and column sums
of $P^l$ equal to $\nu$ on the participating types; let $\mathcal
P_R=\bigcup_x\mathcal P_R(x)$. Put
\[
  E_R(\xi)=-\sum_a\nu_a\log\nu_a-H_2(x)-\sum_{l\ge i}\Bigl(\sum_{a,b}P^l_{ab}\log P^l_{ab}
  -2\sum_a\nu_a\log\nu_a+|P^l|\log|P^l|\Bigr),
\]
the inner sums over participating types and $|P^l|$ the total mass; $E_R$ is
continuous on the compact set $\mathcal P_R$. With
$|\log n!-n\log n+n|\le2\log(n+2)$ and the cancellation of the linear and
$\log M$ terms (both sides of~\eqref{eq:cons:table} are homogeneous), $\log
\widetilde\PP_s(\mathsf t)=ME_R(\mathsf t/M)+O_R(\log M)$ uniformly, and $\mathsf t/M\in
\mathcal P_R(s/M)$.

\emph{Step 2: the truncated limit.} Let
$V^t_R(x)=\max_{\mathcal P_R(x)}\{E_R(\xi)-t\langle F_R,\nu\rangle\}$, and note
$Y_R=M\langle F_R,\nu\rangle$ on the event of a table. For $\xi\in\mathcal
P_R(x)$ and $w\in[0,1]$, the mixture of $\xi$ with weight $w$ of the
monochromatic $a_\pm$ (with the diagonal cells $P^l_{a_\pm a_\pm}$) lies in
$\mathcal P_R$, because $a_\pm\to_la_\pm$; choosing $w$ moves $x$ continuously
up ($a_+$) or down ($a_-$). Hence $x\mapsto\mathcal P_R(x)$ is continuous in
the Hausdorff sense, and $V_R$ is jointly continuous on $[0,\infty)\times[0,1]$.
There are at most $(M+1)^{K_R}$ tables, so
$M^{-1}\log\widetilde\E_se^{-tY_R}\le V^t_R(s/M)+O_R(\log M/M)$ uniformly. For
the lower bound let $s_M/M\to x$, $t_M\to t$ and $\xi\in\mathcal P_R(x)$, and
let $\epsilon>0$. Rational points are dense in the rational polytope $\mathcal
P_R$ and in its faces $\mathcal P_R(0)$, $\mathcal P_R(1)$; choose a rational
$\xi'$ within $\epsilon$ of $\xi$ whose $+$ mass $x'$ equals $x$ if
$x\in\{0,1\}$ and satisfies $|x'-x|\le\frac\epsilon2\min(x,1-x)$ otherwise.
With $Q$ a common denominator and $k_M=\lfloor(1-\epsilon)M/Q\rfloor$, the
integer table $k_MQ\xi'$ uses $k_MQx'$ sheets of colour $+$ and
$k_MQ(1-x')$ of colour $-$; for large $M$ these are at most $s_M$ and
$M-s_M$, and we complete the table by the monochromatic types $a_+$, $a_-$ on
the remaining sheets. The resulting tables $\mathsf t_M$ are realizable and
$\mathsf t_M/M$ is within $O(\epsilon)$ of $\xi$ for large $M$. Hence
$\liminf M^{-1}\log\widetilde\E_{s_M}e^{-t_MY_R}\ge E_R(\xi)-t\langle
F_R,\nu\rangle-\omega(C\epsilon)$, with $\omega$ a modulus of continuity of the objective on
$\mathcal P_R\times[0,T]$;
let $\epsilon\to0$ and maximize over $\xi$. If the convergence were not uniform
in $s$ and $t\le T$, a sequence violating it would have a subsequence with
$s_M/M\to x$, $t_M\to t$, contradicting these bounds and the continuity of
$V_R$. So $\sup_{t\le T,s}|M^{-1}\log\widetilde\E_se^{-tY_R}-V^t_R(s/M)|\to0$.

\emph{Step 3: fixed points.} For $m\ge2$ the probability that a uniform
permutation of $A^c$ has no fixed point lies in $[\frac13,\frac12]$, so
$\E_s[X]\le3\widetilde\E_s[X]$ for $X\ge0$ (for $m=0$ the two laws agree).
For a lower bound fix a table $\mathsf t$ with $\widetilde\PP_s(\mathsf t)>0$ and
condition on the type assignment and on the sets of sources and targets of
each cell. Then within the cell $(a,a)$ of $\pi_i$ the bijection is uniform,
so the expected number of its fixed points is at most $1$, and the expected
number of fixed points of $\pi_i$ in $A^c$ is at most $|\mathcal T_R|$. Hence
with conditional probability $\ge\frac12$ there are at most $\sqrt M$ of them
(for $M\ge4|\mathcal T_R|^2$). On such a configuration redefine $\pi_i$ on
its fixed points: if there are $f\ge2$, permute them cyclically; if $f=1$,
with fixed point $\beta$, choose a non-fixed $\beta'$ and set
$\pi_i(\beta)=\pi_i(\beta')$, $\pi_i(\beta')=\beta$. Here $\beta'$ is chosen in $A^c$, which is possible since $m\ne1$.
The new restriction to $A^c$ is fixed-point-free and at most $\sqrt M+1$ values change; only sheets within
distance $R+1$ of a changed value change type, so $Y_R$ changes by at most
$C_R\sqrt M$, and each image has at most $M^{2(\sqrt M+1)}$ preimages. As
$\widetilde\PP_s$ is uniform on configurations,
$\widetilde\E_s[e^{-tY_R}\one_{\mathrm{fpf}}]\ge\frac12M^{-2(\sqrt M+1)}e^{-tC_R\sqrt M}
\widetilde\PP_s(\mathsf t)e^{-tM\langle F_R,\nu_{\mathsf t}\rangle}$. Maximizing over
$\mathsf t$ and comparing with the upper bound of Step~2,
$M^{-1}\log\E_se^{-tY_R}=V^t_R(s/M)+o_R(1)$ uniformly in $s$ and $t\le T$.

\emph{Step 4: $R\to\infty$.} By~\eqref{eq:cons:YR},
$|M^{-1}\log\E_se^{-tY_H}-M^{-1}\log\E_se^{-tY_R}|\le T\varepsilon_R$, and the
same for $\widetilde\E_s$. Comparing two radii along sequences $s_M/M\to x$
and using the continuity of $V_R$ gives
$\sup_{t\le T,x}|V^t_R(x)-V^t_{R'}(x)|\le2T\varepsilon_R$ for $R<R'$. Thus
$V_R$ converges uniformly on compact sets to a continuous $L$, and
$\sup_{t\le T,s}|M^{-1}\log\E_se^{-tY_H}-L_t(s/M)|\le2T\varepsilon_R+o_R(1)$
for every $R$, which proves the first assertion.

\emph{Step 5: properties.} $M^{-1}\log\E_se^{-tY_H}$ is convex in $t$ and,
as $Y_H\ge0$, nonincreasing; both properties pass to the limit, and $L_0=0$.
For $s\in\{0,M\}$ all $d'_l$ vanish, so $Y_H=0$ by
Lemma~\ref{lem:cons:quadratic}(ii), whence $L_t(0)=L_t(1)=0$. By the same
lemma $e^{-tC\sum_ld'_l}\le e^{-tY_H}\le e^{-tc\sum_ld'_l}$, the $d'_l$ are
independent, and $\log\binom nk=nH_2(k/n)+O(\log(n+1))$ gives
$M^{-1}\log\E_se^{-zd'_l}\to G_z(x)$ uniformly; this is the two-sided bound.
Write $\varphi(x,d)=xH_2(d/x)+(1-x)H_2(d/(1-x))$, which is uniformly
continuous and vanishes at $d=0$. Taking $d=0$ gives $G_z\ge-H_2$; for
$0<x<1$ and small $d>0$, $\varphi(x,d)\ge d\log(x/d)>zd$, so $G_z(x)>-H_2(x)$
and $L_t(x)\ge\ell G_{Ct}(x)>-\ell H_2(x)$. Finally
$G_z(x)+H_2(x)\le\max_{d\le d_0}\varphi(x,d)+(2\log2-zd_0)_+$, which is small
uniformly in $x$ if $d_0$ is small and then $z$ large; so $G_z\to-H_2$ and
$L_t\to-\ell H_2$ uniformly.
\end{proof}

\subsubsection{The wiring term on the field scale}

\begin{proposition}[Counting at a vanishing field]\label{prop:cons:vancount}
Let $h_M\to0$ and $T<\infty$. Uniformly for real $q$ with
$\frac12\lambda_i(0)\log M\le q\le\frac32\lambda_i(0)\log M$ and $qh_M^2\le T$,
and for $0\le s\le M$, $s\ne M-1$, with $x=s/M$,
\[
  (M!)^{i-1}s!\,\E_0\Bigl[\one_{\{s_i=s\}}e^{qM(p_H-p(x,h_M))}\Bigr]=\exp\bigl(ML_{qh_M^2}(x)+o(M)\bigr).
\]
\end{proposition}

\begin{proof}
\emph{Forcing.} By Theorem~\ref{thm:cons:diagram}(1) and the uniform form of
(R4) in Lemma~\ref{lem:cons:uniformh},
$\frac12\lambda_i(0)\ge\frac1{4u_i}\ge\Lambda_j(h)$ for all $j<i$ and
$|h|\le h_0$. Applying Lemma~\ref{lem:cons:force} for $j=1,\dots,i-1$ (with
constants uniform in $h$) and the symmetry of the law of $\pi_i$ given
$\consFix\pi_i$,
\[
  \E_0\bigl[\one_{\{s_i=s\}}X\bigr]=e^{O(1/M)}(M!)^{-(i-1)}\PP(s_i=s)\,\E_s[X],\qquad
  X=e^{qM(p_H-p(x,h_M))},
\]
where the upper bound uses the forcing and the lower bound restricts to
$\pi_1=\dots=\pi_{i-1}=\mathrm{id}$. Moreover $s!\PP(s_i=s)$ is the
probability that a uniform permutation of $m$ points has no fixed point, which
lies in $[\frac13,1]$ for $m\ne1$. It remains to show
$M^{-1}\log\E_sX=L_{qh_M^2}(x)+o(1)$.

\emph{Lower bound.} By Lemma~\ref{lem:cons:quadratic}(i),(iii),
$\log Z_H-Mp(x,h_M)\ge\consB_s(h_M)-Mp(x,h_M)\ge-h_M^2Y_H-CMh_M^4$, so
$\E_sX\ge e^{-CqMh_M^4}\E_se^{-qh_M^2Y_H}$. Since $qMh_M^4\le TMh_M^2=o(M)$,
Lemma~\ref{lem:cons:Lt} gives the lower bound.

\emph{Upper bound.} Fix a type radius $R$ and let $R'=\lfloor\alpha\log M\rfloor$
with $\alpha>0$ chosen below. By Lemma~\ref{lem:cons:quadratic} and
\eqref{eq:cons:YR}, on fixed-point-free configurations
\[
  X\le e^{CqMh_M^4+4qM2^{-R'}+TM\varepsilon_R}\,e^{qb_*k_{R'}}\,e^{-qh_M^2Y_R},
\]
and the right-hand side is defined for every configuration, so $\E_sX\le
3\widetilde\E_s[\text{right-hand side}]$. The prefactor is
$e^{TM\varepsilon_R+o(M)}$. Condition on the type assignment and the source
and target sets of all cells of the table. Then $Y_R$ is fixed, and the
bijections are independent and uniform within the cells, so
Lemma~\ref{lem:cons:cut} applies with $N=\ell+1$, $b=|\mathcal T_R|^2$,
$\Delta=2r$, $L=M$ and radius $R'$. Since $qb_*\le\frac32\lambda_i(0)b_*\log M\le
\frac12\log M$,
\[
  \E\bigl[e^{qb_*k_{R'}}\bigm|\cdot\bigr]\le\sum_{k\ge0}\exp\Bigl(-\tfrac k2\log M+C_0k\bigl(1+\alpha\log M+\log_+(M/k)\bigr)\Bigr).
\]
Choose $\alpha,\beta>0$ with $C_0(\alpha+\beta)\le\frac18$. For $k\ge M^{1-\beta}$
the $k$-th term is at most $e^{-k}$ for large $M$; for $k<M^{1-\beta}$ it is at
most $\exp(2C_0M^{1-\beta}\log M)$. So the conditional expectation is
$e^{o(M)}$ uniformly, and $\E_sX\le e^{TM\varepsilon_R+o(M)}\widetilde\E_s
e^{-qh_M^2Y_R}\le\exp(M(L_{qh_M^2}(x)+3T\varepsilon_R)+o(M))$ by Steps~2--4 of
the proof of Lemma~\ref{lem:cons:Lt}. Let $R\to\infty$ after $M\to\infty$.
\end{proof}

\begin{theorem}[Vanishing field]\label{thm:cons:vanishing}
Assume (V1), (V2). Let $h_M\to0$ with $\lambda_i(0)\,h_M^2\log M\to
t\in[0,\infty)$, and let $q=\lambda_i(h_M)\bigl(\log(M!)/M+b_M\bigr)$ with
$b_M\to b\in\R$. For every continuous $f$ on $[0,1]\times\R$,
\begin{multline*}
  \lim_{M\to\infty}\frac1M\log\Bigl[(M!)^{i-1}\E_0e^{qM(p_H-p^{(i-1)}(h_M))+Mf(s_i/M,\,p_H)}\Bigr] \\
  =\max_{0\le x\le1}\bigl\{g_t(x)+bx+f\bigl(x,p(x,0)\bigr)\bigr\},
\end{multline*}
\[
  g_t(x)=-x\log x+L_t(x).
\]
In particular $D_{i,M}(h_M)\to\max g_t$, which decreases continuously and
strictly from $e^{-1}$ at $t=0$ to $0$ as $t\to\infty$.
\end{theorem}

Here the couplings and $h_0$ are fixed first and the single limit is
$M\to\infty$ along the sequence $h_M$; the centring $q$ uses
$\lambda_i(h_M)\log(M!)/M$, recomputed for each $h_M$, and $t$ is the limit of
$h_M^2\log M$ multiplied by $\lambda_i(0)$. For $t=0$ the right-hand side is
the zero-field value $\max\{-x\log x+bx+f\}$, and as $t\to\infty$ it tends to
the fixed-field value with $-\ell H_2$.

\begin{proof}
Write the expectation as a sum over $s\ne M-1$. Since
$q\alpha_i(h_M)=\log(M!)/M+b_M$, the $s$-th term is
\[
  (M!)^{x}e^{Mb_Mx}\,(M!)^{i-1}\E_0\Bigl[\one_{\{s_i=s\}}e^{qM(p_H-p(x,h_M))}e^{Mf(x,p_H)}\Bigr],\qquad x=\frac sM .
\]
For large $M$, $q$ and $q\pm\epsilon'\log M$ (with $\epsilon'=\lambda_i(0)/4$)
satisfy the hypotheses of Proposition~\ref{prop:cons:vancount}, with
$qh_M^2\to t$. For fixed $\eta>0$,
\[
  \E_0\bigl[\one_{\{s_i=s\}}e^{qM(p_H-p)}\one_{\{\pm(p_H-p)\ge\eta\}}\bigr]
  \le e^{-\epsilon'\eta M\log M}\,\E_0\bigl[\one_{\{s_i=s\}}e^{(q\pm\epsilon'\log M)M(p_H-p)}\bigr],
\]
and by the proposition (note $|L|\le\ell\log2$) this is
$e^{-\epsilon'\eta M\log M+O(M)}$ times the same expectation without the
indicator. On $|p_H-p(x,h_M)|<\eta$ we have $|f(x,p_H)-f(x,p(x,0))|\le
\omega(\eta+o(1))$, $\omega$ a modulus of continuity of $f$ on the bounded set
$[0,1]\times[\min p_B,\max p_G]$, because $p(x,h_M)\to p(x,0)$ uniformly. By
Stirling, $\log((M!)^x/s!)=-Mx\log x+O(\log M)$ uniformly, and $L_{qh_M^2}\to
L_t$ uniformly by continuity. Hence the $s$-th term equals
$\exp\bigl(M[g_t(x)+bx+f(x,p(x,0))]+O(M\omega(2\eta))+o(M)\bigr)$ uniformly in
$s$. There are at most $M+1$ terms, the points $s/M$ ($s\ne M-1$) are dense, and
the exponent is continuous in $x$; let $M\to\infty$ and then $\eta\to0$.

$D_{i,M}(h_M)$ is the case $b_M=0$, $f=0$. The function $t\mapsto\max g_t$ is
continuous by the joint continuity of $L$ and nonincreasing because $L_t$ is.
For $t>0$, Jensen's inequality and Lemma~\ref{lem:cons:quadratic}(ii) give
$L_t(x)\ge-Ct\sum_l\lim M^{-1}\E_sd'_l=-C\ell tx(1-x)$, so $g_t>0$ near $0$,
while $g_t(0)=g_t(1)=0$; hence every maximizer $x_t$ is interior. For interior
$x$, $t\mapsto L_t(x)$ is convex, nonincreasing and tends to
$-\ell H_2(x)<L_{t'}(x)$ for every $t'$, so it is strictly decreasing (a
convex nonincreasing function that is constant on an interval stays constant
afterwards). Hence for $t<t'$, $\max g_{t'}=g_{t'}(x_{t'})<g_t(x_{t'})\le\max
g_t$. At $t=0$, $\max(-x\log x)=e^{-1}$, and as $t\to\infty$, $g_t\to-x\log
x-\ell H_2(x)\le(1-x)\log(1-x)\le0$ uniformly, with equality at $x=0$.
\end{proof}

\subsubsection{Onset of coexistence}

The endpoint $x=1$ corresponds to the high-pressure end $p^{(i)}(0)$. Let
$b_s(t)$ be the least $b$ for which $x=1$ maximizes $g_t(x)+bx$. Since
$g_t(1)=0$, $x=1$ is a maximizer iff $g_t(x)\le b(1-x)$ for all $x$, so
\[
  b_s(t)=\max_{0\le x\le1}R_t(x),\qquad R_t(x)=\frac{g_t(x)}{1-x}\ (x<1),\quad R_t(1)=1-\rho t,
\]
where $\rho$ is the constant of the next theorem.

\begin{theorem}[Onset of coexistence]\label{thm:cons:onset}
Assume (V1), (V2).
\begin{enumerate}
\item There is $\rho>0$, with $c\ell/2\le\rho\le C\ell$ for the constants $c,C$
of Lemma~\ref{lem:cons:quadratic}(ii), such that for every
$T<\infty$, $L_t(1-y)=-t\rho y+O_T(ty^2)$ uniformly for $0\le t\le T$,
$0\le y\le1$; in particular $R_t$ is continuous on $[0,1]$.
\item There is $t_*\in(0,1/\rho)$ such that for $t<t_*$,
$b_s(t)=1-\rho t$, $x=1$ is the only maximizer at $b=b_s(t)$, and all
maximizers tend to $1$ as $b\uparrow b_s(t)$; for $t>t_*$,
$b_s(t)>1-\rho t$, and at $b=b_s(t)$ the maximizers are $x=1$ together with
a nonempty set of interior points bounded away from $1$.
\item For $t>t_*$ and any $x_0$ strictly between the largest interior
maximizer and $1$, there is, for large $M$, a unique $b_M$ such that
$\PP_q\bigl((p_H-p^{(i-1)}(h_M))/\alpha_i(h_M)>x_0\bigr)=\frac12$ under the
tilt $\PP_q\propto Z_H^q\PP_0$ with $q$ as in Theorem~\ref{thm:cons:vanishing},
and $b_M\to b_s(t)$; at this centre the upper part concentrates at $x=1$ and
the lower part on the interior maximizers.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{A representation of $Y_H$.} Let $Z_+\in\R^{V\times M}$ carry $z_+$ in
every sheet and $\mathcal R=\mathbf1-K_HZ_+$. In a $+$ sheet every link end sees
$z_+$ on the other side, exactly as in $K_+$, so $\mathcal R$ vanishes there;
in a $-$ sheet it equals $b_0:=\mathbf1-K_-z_+=K_-(z_--z_+)$. Using
$\mathbf1^{\mathsf T}K_H^{-1}\mathbf1=M\chi_++(K_H^{-1}\mathbf1)^{\mathsf T}\mathcal R$ and
$\chi_--\chi_+=z_-^{\mathsf T}b_0$, the definition of $Y_H$ becomes
\begin{equation}\label{eq:cons:Yline}
  2Y_H=\sum_{a\in A^c}\varphi(a),\qquad
  \varphi(a)=b_0^{\mathsf T}\bigl[K_-^{-1}b_0-(K_H^{-1}\mathcal R)_a\bigr].
\end{equation}
As for the walk sums above, $(K_H^{-1}\mathcal R)_a$ is the sum over walks from
the root of $\mathbb T(a)$, weighted as before and evaluated at the end
point by $b_0$ if it is coloured $-$ and by $0$ otherwise. So
$\varphi(a)=\Phi(\mathbb T(a))$ for a function $\Phi$ of coloured port trees,
defined by the same convergent series on infinite trees, and
$|\Phi(\mathbb T)-\Phi(\mathbb T')|\le C\theta^D$ if $\mathbb T,\mathbb T'$ have the
same colours up to depth $D-1$ (walks of length $<D$ have the same weights).

\emph{The line tree.} In $\mathbb T(a)$, $a\in A^c$, the vertices reached from
the root through $i$-ports only form a bi-infinite line of $-$ vertices,
because $\pi_i$ maps $A^c$ to itself. Let $\Lambda$ be the tree in which this
line is coloured $-$ and all other vertices $+$, and
$\rho=\frac12\Phi(\Lambda)$. If $\mathbb T(a)\ne\Lambda$, let $D(a)$ be the depth
of the nearest $-$ vertex off the line. The geodesic to it consists of $j\ge0$
steps along the line in one direction, followed by a nonempty reduced word $u$
in the later labels (its intermediate vertices are $+$, which have no
$i$-ports), and $D(a)=j+|u|$; in $\Gamma$ its end point is
$\pi_u(\pi_i^{\pm j}a)\in A^c$, where $\pi_u$ applies the letters of $u$ in
order. Since $\pi_i^{\pm j}$ is a bijection of $A^c$,
$\sum_{a\in A^c}\one\{\pi_u\pi_i^{\pm j}a\in A^c\}=N_u:=|A^c\cap\pi_u(A^c)|$.
Bounding $\theta^{D(a)}$ by the sum over all such $(j,\pm,u)$,
\begin{equation}\label{eq:cons:Wbound}
  |Y_H-\rho m|\le C_WW,\qquad W=\sum_{k\ge1}\theta^k\sum_{|u|=k}N_u,
\end{equation}
the inner sum over reduced words of length $k$ in $\pi_{i+1}^{\pm1},\dots,\pi_r^{\pm1}$.
Since there are at most $(2\ell)^k$ of them and $2\ell\theta\le\frac18$,
$W\le m/7$ and $S:=\sum_{k\ge1}(2\ell\theta)^k\le\frac17$.

\emph{Exponential moments of $W$.} We show: if $m/M\to y$ then for every
$a\ge0$
\begin{equation}\label{eq:cons:Wmoment}
  \limsup_{M\to\infty}\frac1M\log\E_se^{aW}\le(e^{3aS}-1)y^2 .
\end{equation}
$W$ depends only on $A$ and the later permutations, which are independent of
$\pi_i$. Fix $K$ and let $W_K$ be the part of $W$ with $|u|\le K$; then
$W\le W_K+M8^{-K}$, and by convexity of the exponential with weights
$\theta^{|u|}/S_K$, $S_K=\sum_{|u|\le K}\theta^{|u|}\le S$,
$\E e^{aW_K}\le\max_{1\le|u|\le K}\E e^{aSN_u}$. Fix such a word $u$ and
$b=aS$. The law of the later permutations is invariant under simultaneous
conjugation, and $N_u(A,\sigma\pi\sigma^{-1})=N_u(\sigma^{-1}A,\pi)$; so $N_u$ has the
same law as $|X\cap\pi_u(X)|$ with $X$ a uniform $m$-subset independent of
the permutations. Given $g=\pi_u$, $|X\cap g(X)|$ is the number of fixed
points of $g$ in $X$ plus the number of edges $(g^{-1}x,x)$, $x$ not fixed,
with both ends in $X$. These edges form disjoint directed cycles of length
$\ge2$ and can be split into three classes, each consisting of pairwise
disjoint pairs. For one class of $J$ pairs, with $V$ the number of pairs inside
$X$, expanding $\prod_j(1+(e^{3b}-1)\one\{p_j\subset X\})$ and using
$\PP(p_{j_1},\dots,p_{j_k}\subset X)=(m)_{2k}/(M)_{2k}\le(m/M)^{2k}$ gives
$\E e^{3bV}\le(1+(e^{3b}-1)(m/M)^2)^J\le\exp(M(e^{3b}-1)(m/M)^2)$. By
H\"older's inequality over the three classes,
\[
  \E e^{bN_u}\le\E\bigl[e^{b|\consFix\pi_u|}\bigr]\exp\bigl(M(e^{3b}-1)(m/M)^2\bigr).
\]
Finally $M^{-1}\log\E e^{b|\consFix\pi_u|}\to0$. Indeed, let $\Gamma'$ be the
graph on $[M]$ with the edges $\beta\pi_l(\beta)$, $l>i$; it is an
$M$-rewiring of one vertex with $\ell$ loops. If $\pi_u\beta=\beta$, the walk
from $\beta$ along $u$ is closed, of length $k=|u|$, and never traverses an
edge and then immediately the same edge backwards ($u$ is reduced); its
shortest closed subwalk with distinct vertices is a cycle of length $\le k$
(a loop if it has length $1$, two distinct parallel edges if $2$). So every
fixed point of $\pi_u$ is within distance $2k$ of an edge of a minimal cut,
and $|\consFix\pi_u|\le4(2\ell)^{2k}k_k(\Gamma')$. By Lemma~\ref{lem:cons:cut}
($N=\ell$, $b=1$, $\Delta=2\ell$), $\PP(|\consFix\pi_u|\ge\epsilon M)\le
e^{-c_{u,\epsilon}M\log M}$ for large $M$, hence $\E e^{b|\consFix\pi_u|}\le
e^{b\epsilon M}+e^{bM-c_{u,\epsilon}M\log M}$ for every $\epsilon>0$. Collecting,
$\limsup M^{-1}\log\E_se^{aW}\le a8^{-K}+(e^{3aS}-1)y^2$; let $K\to\infty$.

\emph{Part~1.} By~\eqref{eq:cons:Wbound},
$\E_se^{-tY_H}=e^{-t\rho m}\E_se^{-t(Y_H-\rho m)}$ lies between
$e^{-t\rho m}e^{-tC_W\E_sW}$ (Jensen) and $e^{-t\rho m}\E_se^{tC_WW}$.
By~\eqref{eq:cons:Wmoment} with $a=tC_W\le TC_W$ and with $a=1$ (and
$\E W\le\log\E e^W$), the lower and upper logarithms divided by $M$ have
liminf at least $-t\rho y-C_Tty^2$ and limsup at most
$-t\rho y+C_Tty^2$, respectively, where
$C_T=C_W\max(3Se^{3TC_WS},e^{3S})$. With Lemma~\ref{lem:cons:Lt} this gives
$L_t(1-y)=-t\rho y+O_T(ty^2)$. For the bounds on $\rho$ compare with
$\ell G_{Ct}\le L_t\le\ell G_{ct}$ at $t=1$: taking $d=y(1-y)$ (where the entropy part of the objective in $G_z$ vanishes) gives $G_z(1-y)\ge-zy$; and for $d<y/2$, using
$nH_2(k/n)\le k\log(en/k)$ and $H_2(y)\ge y\log(1/y)$, the bracket is at most
$-\frac y2\log\frac1y+O(y)\le-\frac{zy}2$ for small $y$, while for $d\ge y/2$ the entropy part is at most zero
by concavity of $H_2$ and $-zd\le-zy/2$; so $G_z(1-y)\le-zy/2$ for $y\le y_0(z)$. Dividing by $y$
and letting $y\to0$ gives $c\ell/2\le\rho\le C\ell$. Continuity of $R_t$ at
$1$ follows from $-(1-y)\log(1-y)=y+O(y^2)$.

\emph{Part~2.} $R_t(x)$ is convex in $t$ for each $x<1$ (as $L_t$ is) and
$R_t(1)$ is affine, so $b_s$ is convex and $\Xi(t):=b_s(t)-(1-\rho t)\ge0$
is convex and finite, hence continuous. For $y\in(0,1]$,
$-(1-y)\log(1-y)\le y-y^2/2$ and part~1 give $R_t(1-y)\le1-\frac y2-\rho
t+C_Tty\le1-\rho t$ if $t\le\min(T,1/(2C_T))$; so $\Xi=0$ near $0$. By
the Jensen bound in the proof of Theorem~\ref{thm:cons:vanishing}, $g_t>0$
somewhere, so $b_s(t)>0$ and $\Xi(1/\rho)>0$. The zero set of $\Xi$ is
therefore an interval $[0,t_*]$ with $0<t_*<1/\rho$, and $\Xi>0$ beyond.
For $0<t<t_*$ write $t=\lambda t_*$; since $R_0(x)=-x\log x/(1-x)<1$ for
$x<1$ and $R_{t_*}(x)\le1-\rho t_*$, convexity gives $R_t(x)<1-\rho t$ for
$x<1$, so $x=1$ is the only maximizer of $g_t+b_sx$; by compactness every
limit of maximizers as $b\uparrow b_s$ maximizes $g_t+b_sx$, hence equals
$1$. For $t>t_*$, $R_t(1)<b_s(t)$ and $R_t(0)=L_t(0)=0<b_s(t)$, so the set
of maximizers of $R_t$ is a nonempty compact subset of $(0,1)$; at $b=b_s$
the maximizers of $g_t+bx$ are $1$ and the points of this set.

\emph{Part~3.} Let $\bar x<1$ be the largest interior maximizer at $b_s$. For
$b<b_s$ and $x>\bar x$,
$g_t(x)+bx-g_t(\bar x)-b\bar x\le-(b_s-b)(x-\bar x)<0$, so all maximizers of
$g_t+bx$ are $\le\bar x<x_0$; for $b>b_s$ the only maximizer is $1$. By
Theorem~\ref{thm:cons:vanishing} with the usual choice of $f$ (a large
multiple of the distance to a closed set), the probability of the event
$\{(p_H-p^{(i-1)}(h_M))/\alpha_i(h_M)>x_0\}$ under the tilt tends to $0$ for
fixed $b<b_s$ and to $1$ for fixed $b>b_s$. It is continuous and strictly
increasing in $b$ (the derivative of its log-odds is $M\lambda_i(h_M)$ times
the difference of the conditional means of $p_H$ on the event and its
complement, which is positive when both have positive probability). Hence
$b_M$ exists and is unique for large $M$, and $b_M\to b_s$. With $b_M\to b_s$
in Theorem~\ref{thm:cons:vanishing}, the pair $(s_i/M,p_H)$ concentrates near
the maximizers at $b_s$, which gives the last assertion.
\end{proof}

\subsubsection{The last coupling tends to zero}

Now let $i=r-1$ (so $\ell=1$), $e_r=ab$ and $v=u_r$. Keep all other
couplings fixed and let $\delta(0)=z_+-z_-$ be computed at $v=0$. Put
\[
  w=v\,\delta_a(0)\delta_b(0)>0,
\]
which is positive because all components of $\delta(0)$ lie in
$[-C_\delta u_i,-c_\delta u_i]$ (Lemma~\ref{lem:cons:unifconst}(3) with no later
edge, as in the proof of Lemma~\ref{lem:cons:quadratic}(ii)), and for $z\ge0$,
$0\le x\le1$,
\begin{equation}\label{eq:cons:fz}\begin{gathered}
  f_z(x)=-x\log x+G_z(x),\qquad G_z(x)=-\int_0^zd_\varsigma(x)\,d\varsigma,\\
  d_\varsigma(x)=\frac{2x(1-x)}{1+\sqrt{1+4(e^\varsigma-1)x(1-x)}},
\end{gathered}\end{equation}
where $d_\varsigma$ is the maximizer in $G_\varsigma$, i.e.\ the root of
$(e^\varsigma-1)d^2+d=x(1-x)$; $G_z$ is the function of Lemma~\ref{lem:cons:Lt}.

\begin{theorem}[Double limit]\label{thm:cons:lastcoupling}
Assume (V1), (V2) for $i=r-1$, with all couplings except $v$ fixed. Let
$t_*(v)$ be the onset of Theorem~\ref{thm:cons:onset} for the model with last
coupling $v$. The following limits are taken \emph{after} $M\to\infty$:
\begin{enumerate}
\item $g_{z/w}\to f_z$ as $v\downarrow0$, uniformly in $x\in[0,1]$ and $z$ in
bounded subsets of $[0,\infty)$, and $\rho/w\to1$;
\item $\displaystyle\lim_{v\downarrow0}w\,t_*(v)=z_*:=\log\tfrac32$.
\end{enumerate}
The limit function $f_z$ satisfies $f_z'(1)=z-1$ and
\begin{equation}\label{eq:cons:fzsecond}
  f_z''(x)=\frac{x-\bigl[1+4(e^z-1)x(1-x)\bigr]^{-1/2}}{x(1-x)}\qquad(0<x<1),
\end{equation}
so $f_z''(x)>0$ iff $4(e^z-1)x^3>1+x$; $f_z$ is strictly concave on $(0,1)$
iff $z\le z_*$, and for $z>z_*$ it has a convex interval adjacent to $x=1$.
Near $x=1$, with $y=1-x$ and $\varepsilon=e^z-\tfrac32$,
\begin{equation}\label{eq:cons:fzexp}
  f_z(1-y)=(1-z)y+\varepsilon y^2-\tfrac5{12}y^3+O(\varepsilon y^3+y^4),
\end{equation}
uniformly for bounded $z$. For $z>z_*$ the function $x\mapsto f_z(x)/(1-x)$
has a unique interior maximizer; for $z=z_*$ the maximizer of $f_{z_*}(x)+bx$
satisfies $1-x\sim(2/\sqrt5)\sqrt{1-z_*-b}$ as $b\uparrow1-z_*$.
\end{theorem}

The constants $\log\frac32$, $\frac5{12}$ and $2/\sqrt5$, and the cubic law
of Corollary~\ref{cor:cons:cubic}, are constants of this double limit (first
$M\to\infty$, then the last coupling $v\downarrow0$, on the scale $t=z/w$).
They are not constants of a model with fixed couplings: for fixed $v>0$ the
onset is $t_*(v)$, and only $w\,t_*(v)\to\log\frac32$ is asserted; nothing is
claimed about the type of contact at $t=t_*(v)$ for fixed $v$.

\begin{proof}
\emph{Properties of $f_z$.} By the envelope theorem $\partial_zG_z=-d_z$ and
$G_0=0$, which gives~\eqref{eq:cons:fz}. Writing $\kappa=x(1-x)$ and
$a=e^\varsigma-1$, $d_\varsigma=(\sqrt{1+4a\kappa}-1)/(2a)$, so
$\partial_\kappa d=(1+4a\kappa)^{-1/2}$ and $\partial_\kappa^2d=-2a(1+4a\kappa)^{-3/2}$;
with $(\partial_x\kappa)^2=1-4\kappa$ this gives
$\partial_x^2d_\varsigma=-2(1+a)(1+4a\kappa)^{-3/2}$. Integrating in
$\varsigma$ (substitute $a=e^\varsigma-1$) gives
$G_z''=\kappa^{-1}\bigl(1-(1+4(e^z-1)\kappa)^{-1/2}\bigr)$, and adding
$(-x\log x)''=-1/x$ gives~\eqref{eq:cons:fzsecond}. The sign condition is
$x^2(1+4(e^z-1)\kappa)>1$, i.e.\ $4(e^z-1)x^3>1+x$; since $(1+x)/x^3$
decreases to $2$ at $x=1$, a convex region exists iff $2(e^z-1)>1$, i.e.\
$z>\log\frac32$, and it is then an interval $(x_c,1)$. For~\eqref{eq:cons:fzexp},
expand $d_\varsigma=\kappa-a\kappa^2+2a^2\kappa^3+O(\kappa^4)$ with $\kappa=y-y^2$:
$d_\varsigma=y-e^\varsigma y^2+2(e^{2\varsigma}-e^\varsigma)y^3+O(y^4)$, so
$G_z(1-y)=-zy+(e^z-1)y^2-(e^z-1)^2y^3+O(y^4)$, while
$-(1-y)\log(1-y)=y-\frac{y^2}2-\frac{y^3}6+O(y^4)$. Summing,
$f_z(1-y)=(1-z)y+(e^z-\frac32)y^2-(\frac16+(e^z-1)^2)y^3+O(y^4)$, and
$\frac16+(\frac12+\varepsilon)^2=\frac5{12}+\varepsilon+\varepsilon^2$. In
particular $f_z'(1)=z-1$ and $f_z''(1^-)=2e^z-3$. At $z=z_*$, $f_{z_*}$ is
strictly concave with $f_{z_*}'(1)=z_*-1$, so for $b<1-z_*$ the maximizer of
$f_{z_*}+bx$ is interior and tends to $1$ as $b\uparrow1-z_*$; maximizing
$(1-z_*)y-\frac5{12}y^3+b(1-y)$ over small $y$ gives $\frac54y^2=1-z_*-b$. For
$z>z_*$, the numerator $N=(1-x)f_z'+f_z$ of the derivative of $f_z/(1-x)$
tends to $+\infty$ as $x\downarrow0$, vanishes at $x=1$, and has derivative
$(1-x)f_z''$, negative on $(0,x_c)$ and positive on $(x_c,1)$; so $N<0$ on
$(x_c,1)$ and $N$ has a single zero, in $(0,x_c)$.

\emph{Part~1.} By Lemma~\ref{lem:cons:quadratic}(ii) with $\ell=1$ and
$d=d'_r$, $Y_H=B(v)\delta_a(v)\delta_b(v)d-\frac12g_H^{\mathsf T}K_H^{-1}g_H$
with $B(v)=\sinh v\cosh v=v+O(v^3)$ and
$\frac12g_H^{\mathsf T}K_H^{-1}g_H\le8r\abs VB(v)^2\|\delta(v)\|_\infty^2d$. The
matrices $K_\pm(v)$ are analytic and invertible near $v=0$, so
$\delta(v)=\delta(0)+O(v)$. Hence
\begin{equation}\label{eq:cons:Ywd}
  |Y_H-wd|\le C_*v^2d,
\end{equation}
uniformly in $M$, $A$ and the wiring. With $C=C_*/(\delta_a(0)\delta_b(0))$,
$e^{-z(1+Cv)d}\le e^{-(z/w)Y_H}\le e^{-z(1-Cv)d}$, so by the hypergeometric
limit in Step~5 of the proof of Lemma~\ref{lem:cons:Lt},
$G_{z(1+Cv)}\le L_{z/w}\le G_{z(1-Cv)}$. As $|\partial_zG_z|=d_z\le\frac12$,
$|L_{z/w}-G_z|\le Cvz/2$, which gives $g_{z/w}\to f_z$ uniformly. For the
second claim, part~1 of Theorem~\ref{thm:cons:onset} at $t=1/w$ (for fixed
$v$) gives $\rho/w=-\lim_{y\downarrow0}L_{1/w}(1-y)/y$, while
$G_{1\pm Cv}(1-y)/y\to-(1\pm Cv)$ by the expansion of $G_z(1-y)$ above. So
$|\rho/w-1|\le Cv$.

\emph{Part~2, upper limit.} Let $z>z_*$. By~\eqref{eq:cons:fzexp} there is
$x_0<1$ with $\eta_0:=f_z(x_0)-(1-z)(1-x_0)>0$. By part~1, for small $v$,
$g_{z/w}(x_0)\ge f_z(x_0)-Cvz$ and $1-\rho z/w\le1-z(1-Cv)$, so
$R_{z/w}(x_0)-(1-\rho z/w)\ge(\eta_0-2Cvz)/(1-x_0)>0$. Hence
$b_s(z/w)>1-\rho z/w$, i.e.\ $z/w>t_*(v)$, and $\limsup_{v\downarrow0}wt_*(v)\le z$.

\emph{A second-order comparison.} We show that, for $0<v\le v_1$,
\begin{equation}\label{eq:cons:cauchy}
  \bigl|Y_H-\rho m-w(d-m)\bigr|\le C_2v^2W
\end{equation}
with $W$ as in~\eqref{eq:cons:Wbound} and $C_2$ independent of $v$, $M$, $A$
and the wiring; a bound $O(v^2)m$ would not suffice near $x=1$. Fix $A$ and
the wiring and let $v$ be complex with $|v|\le v_1$. The entries of the
$Q_e$ of the lifts of $e_r$ are entire in $v$ and bounded by $2|v|$, so for
$v_1<u_i$ small enough the absolute row sums still give the
same uniform ratio bound $\theta=1/(16r)$ on a neighbourhood of the
closed disc, since $C_F\ge2$ in (V1).
Hence $z_\pm(v)$, $\delta(v)$, $Y_H(v)$ (defined by the same formula) and
$\rho(v)=\frac12\Phi(\Lambda)(v)$ are analytic in $|v|<v_1$, and the proof
of~\eqref{eq:cons:Wbound}, which only uses absolute bounds, gives
$|Y_H(v)-\rho(v)m|\le C_WW$ there. At $v=0$: $g_H=0$, so $Y_H(0)=0$ by the
identity in Lemma~\ref{lem:cons:quadratic}(ii), which is algebraic and holds
for complex $v$; and $\rho(0)=0$, because without later links the line of
$\Lambda$ is decoupled, $K_\Lambda^{-1}\mathcal R$ is constant $K_-^{-1}b_0$ on
it, and $\Phi(\Lambda)=0$. By the same identity
$Y_H'(0)=\delta_a(0)\delta_b(0)d$, since $B'(0)=1$ and $g_H=O(v)$; and
$\rho'(0)=\lim\rho(v)/v=\delta_a(0)\delta_b(0)$ by part~1. So
$\mathcal E(v)=Y_H(v)-\rho(v)m-v\delta_a(0)\delta_b(0)(d-m)$ is analytic with
$\mathcal E(0)=\mathcal E'(0)=0$, and on $|v|=v_1$,
$|\mathcal E|\le C_WW+v_1\delta_a(0)\delta_b(0)|m-d|\le C_3W$, because
$m-d=|A^c\cap\pi_r(A^c)|=N_{\pi_r}\le W/\theta$. The maximum principle for
$\mathcal E(v)/v^2$ gives~\eqref{eq:cons:cauchy} with $C_2=C_3/v_1^2$.

\emph{Part~2, lower limit.} Fix $0<z<z_*$ and $p>1$ with $pz<z_*$, and let
$p'=p/(p-1)$. By~\eqref{eq:cons:cauchy} and $w\ge c_0v$,
$-(z/w)(Y_H-\rho m)\le z(m-d)+C_zvW$. By H\"older's inequality,
\[
  \E_se^{-(z/w)Y_H}\le e^{-(z/w)\rho m}\bigl(\E_se^{pz(m-d)}\bigr)^{1/p}\bigl(\E_se^{p'C_zvW}\bigr)^{1/p'}.
\]
With $m/M\to y$, $M^{-1}\log\E_se^{pz(m-d)}\to pzy+G_{pz}(1-y)$, which is
$\ge0$ because $G_{pz}(1-y)\ge-pzy$; and by~\eqref{eq:cons:Wmoment} the last
factor contributes at most $C_{z,p}vy^2$ for $v\le1$. Hence
\[
  L_{z/w}(1-y)+(z/w)\rho y\le pzy+G_{pz}(1-y)+C_{z,p}vy^2 .
\]
Since $pz<z_*$, $f_{pz}''<0$ on $(0,1)$, with $f_{pz}''\to-\infty$ at $0$ and
$f_{pz}''(1^-)=2e^{pz}-3<0$, so $f_{pz}''\le-2c_{z,p}<0$ and
$f_{pz}(1-y)\le(1-pz)y-c_{z,p}y^2$. Adding $-(1-y)\log(1-y)$,
\[
  g_{z/w}(1-y)\le f_{pz}(1-y)+pzy-(z/w)\rho y+C_{z,p}vy^2\le\bigl(1-\rho z/w\bigr)y-(c_{z,p}-C_{z,p}v)y^2,
\]
which is $\le(1-\rho z/w)y$ for all $y\in[0,1]$ once $v\le c_{z,p}/C_{z,p}$.
So $R_{z/w}\le1-\rho z/w$, $b_s(z/w)=1-\rho z/w$, $z/w\le t_*(v)$, and
$\liminf_{v\downarrow0}wt_*(v)\ge z$.
\end{proof}

For a continuous function $\phi$ on $[0,1]$ let $\widehat\phi$ denote its
least concave majorant. To apply Theorem~\ref{thm:D} to real powers
of $Z_H$, take the reference law at
$q_0=\lambda_i(h_M)\log(M!)/M$ and use
\[
 X_M=\frac{p_H-p^{(i-1)}(h_M)}{\alpha_i(h_M)} .
\]
By Theorem~\ref{thm:cons:vanishing} with $b_M=0$, subtracting its
value at zero test function gives \eqref{eq:sel-laplace} with $g=g_t$.
Indeed, the displayed affine map converges uniformly on the bounded
pressure range to the map sending $p(x,0)$ to $x$.
Tilting by $e^{MbX_M}$ now changes the replica number by precisely
$b/\alpha_i(h_M)$. Hence the cost for normalized pressure is
$\widehat g_t-g_t$. Using $s_i/M$ directly in the tilt would instead
reward fixed points.

\begin{corollary}[Selection cost in the double limit]\label{cor:cons:cubic}
In the setting of Theorem~\ref{thm:cons:lastcoupling}, for every $z\ge0$,
\[
  \lim_{v\downarrow0}\max_{[0,1]}\bigl(\widehat g_{z/w}-g_{z/w}\bigr)=\Delta(z):=\max_{[0,1]}\bigl(\widehat f_z-f_z\bigr).
\]
By Proposition~\ref{prop:cubic}, $\Delta(z)=0$ for $z\le z_*$ and
$\Delta(z)\sim\frac9{25}(z-z_*)^3$ as $z\downarrow z_*$.
\end{corollary}

\begin{proof}
The map $\phi\mapsto\widehat\phi$ is $1$-Lipschitz for the supremum norm
(if $\phi\le\psi+\epsilon$ then $\widehat\phi\le\widehat\psi+\epsilon$), so the
limit follows from part~1 of Theorem~\ref{thm:cons:lastcoupling}.
\end{proof}

\subsection{The connected threshold can coincide with the first kink}
\label{app:cons:counter}

We use the notation of the main text:
\begin{gather*}
  F_M(q)=\log\E_0e^{qU_H},\qquad A_M(q)=\E_0[\one_{\con}e^{qU_H}],\\
  L(t)=\limsup_{M\to\infty}\frac{F_M(t\log M)}{M\log M},\qquad
  L_\con(t)=\limsup_{M\to\infty}\frac{\log A_M(t\log M)}{M\log M},\\
  \tau=\sup\{t\ge0:L(t)=0\},\qquad\sigma=\sup\{t\ge0:L_\con(t)=0\}.
\end{gather*}
The normalization is $q=t\log M$.

\begin{proposition}\label{prop:cons:counterexample}
Let $G$ have cycle rank $r\ge2$, let $h\in\R$ be fixed, and let the
couplings be hierarchical as in Theorem~\ref{thm:cons:second}; all of them
are fixed before $M\to\infty$. Put $t_1=\lambda_1=1/(p^{(1)}-p_B)$. Then:
\begin{enumerate}
\item for every $t\ge0$ the limit $L(t)=\lim F_M(t\log M)/(M\log M)$ exists
and equals $\max_{0\le j\le r}\bigl(t(p^{(j)}-p_B)-j\bigr)$;
\item $L_\con(t)=0$ for $0\le t\le t_1$ and $L_\con(t)\ge t(p^{(1)}-p_B)-1>0$
for $t>t_1$; hence $\tau=\sigma=t_1$;
\item $\displaystyle\lim_{M\to\infty}\frac1M\log A_M(t_1\log M)=1$.
\end{enumerate}
In particular $L_\con(\sigma)=0$ while $\log A_M(\sigma\log M)=M+o(M)$.
Hence an estimate of the form
$\sup_{0\le q\le t\log M}|\log A_M(q)|=O(M^{1-\delta})$, which holds for
$t<s$ whenever $L_\con(s)=0$, cannot be extended to $s=t$: here $s=t=\sigma$
and $\log A_M(\sigma\log M)$ is of order $M$.
\end{proposition}

This is a counterexample to the extension of the subcritical estimate to the
endpoint, not to the existence of the limits: all limits in the proposition
exist.

\begin{proof}
Part~1 is~\eqref{eq:cons:diagram} with $\lambda=t$, since
$F_M(q)=\log\E_0Z_H^q-qMp_B$.

Part~2. For $t\le t_1$ and $j\ge1$,
$t(p^{(j)}-p_B)-j=\sum_{k\le j}(t\alpha_k-1)\le0$ because
$\alpha_k\le\alpha_1=1/t_1$; hence $L(t)=0$. Since $U_H\ge0$,
$\PP_0(\con)\le A_M(q)\le\E_0e^{qU_H}$ for $q\ge0$, and
$\PP_0(\con)\ge\PP_0(\pi_2\text{ is an }M\text{-cycle})=1/M$ (the tree
connects each sheet, and an $M$-cycle connects all sheets). Thus
$0\le L_\con\le L$, so $L_\con=0$ on $[0,t_1]$. Let $\mathcal E$ be the event
that $\pi_1=\mathrm{id}$ and $\pi_2$ is an $M$-cycle; it has probability
$1/(M!\,M)$ and consists of connected covers. On $\mathcal E$, taking the
sheets (copies of $B_1$) as atoms and the lifts of $e_2,\dots,e_r$ as
external links, and using the maximizer of $p^{(1)}$ in every sheet, gives
$\consB(H)\ge Mp^{(1)}$, so $p_H\ge p^{(1)}$ by
Proposition~\ref{prop:cons:compare}. Hence
\begin{equation}\label{eq:cons:conlower}
  A_M(t\log M)\ge\frac{1}{M!\,M}\,M^{tM(p^{(1)}-p_B)},
\end{equation}
and $L_\con(t)\ge t(p^{(1)}-p_B)-1>0$ for $t>t_1$. Therefore $\sigma=t_1$;
likewise $L(t)\ge t(p^{(1)}-p_B)-1>0$ for $t>t_1$ gives $\tau=t_1$.

Part~3. Since $\Phi(\lambda_1)=\lambda_1p_B$, we have
$t_1\log M\,U_H=M\log M(\lambda_1p_H-\Phi(\lambda_1))$. By
Theorem~\ref{thm:cons:second} with $i=1$ and $f=0$,
\begin{multline*}
  \limsup_{M\to\infty}\frac1M\log A_M(t_1\log M)\le\lim_{M\to\infty}\frac1M\log\E_0e^{t_1\log M\,U_H} \\
  =\max_{0\le x\le1}\bigl\{x-x\log x-(r-1)\one_{\{h\ne0\}}H_2(x)\bigr\}=1,
\end{multline*}
because $x-x\log x$ is nondecreasing on $[0,1]$ with value $1$ at $x=1$ and
$H_2\ge0$, $H_2(1)=0$. Conversely~\eqref{eq:cons:conlower} with $t=t_1$ gives
$A_M(t_1\log M)\ge M^M/(M!\,M)=e^{M+O(\log M)}$.
\end{proof}

\begin{remark}[Connectivity at every kink but the last]\label{rem:cons:allkinks}
More generally, for $1\le i\le r-1$, inserting $\one_\con$ into the
expectation in~\eqref{eq:cons:second} does not change the limit. The upper
bound is trivial. For the lower bound, modify the event $E_s$ in the proof of
Proposition~\ref{prop:cons:fixedpoints} using the later permutation
$\pi_{i+1}$, which exists because $i<r$. If $h=0$, require $\pi_{i+1}$ to be
an $M$-cycle; this costs a factor $1/M$ and does not affect the bound
$\consB(H)\ge Mp(x)$, since all optimal magnetizations vanish. If $h\ne0$,
$\pi_{i+1}$ already preserves $A$; require it to be a single cycle on each
nonempty group (a factor at least $M^{-2}$), and if both groups are nonempty
exchange the images of one input from each group, which merges the two cycles
into an $M$-cycle. The exchange changes two lifts, hence $\log Z_H$ by at
most $4u_{i+1}$, does not change $\pi_i$, and the resulting map is at most
$M^2$-to-one. The modified covers are connected, satisfy
$p_H\ge p(x)-O(1/M)$, and have probability at least $\PP_0(E_s)M^{-4}$. Since
the contribution of $|p_H-p(x)|\ge\eta$ is controlled by the upper bound
without the indicator (the proof of Theorem~\ref{thm:cons:second}), the same
lower bound with $e^{Mf(p_H)}$ inserted follows, and hence the same limit
$\max\{S_i+f\circ p\}$. At the first kink and $f=0$ this is part~3 of
Proposition~\ref{prop:cons:counterexample}.
\end{remark}

\end{document}